\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\usepackage{bookmark}
\usepackage{etoolbox}
\usepackage{multicol}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\newcommand{\BookAuthor}{Ernst Lindelöf}
\newcommand{\DestPrefix}{Lindelof-1905-}
\newcommand{\PdfTitle}{Ernst Lindelöf, Le calcul des résidus et ses applications à la théorie des fonctions, 1905. Original text with an AI translation into English}
\newcommand{\PdfSubject}{Lindelöf's book of 1905 on Cauchy's calculus of residues, in French and English. Generated under the coordination of Floris Alderliefste.}
\newcommand{\OrigCode}{fr}
\newcommand{\OrigName}{French}
\newcommand{\OrigBabel}{french}

\hypersetup{pdflinkmargin=0pt,pdftitle={\PdfTitle},pdfsubject={\PdfSubject},pdfauthor={\BookAuthor},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\DestPrefix#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\Here}{\OrigCode}\newcommand{\Other}{en}
\newcommand{\HereName}{\OrigName}\newcommand{\OtherName}{English}
\newcommand{\EnterOriginal}{\edef\Here{\OrigCode}\def\Other{en}\let\HereName\OrigName\def\OtherName{English}\expandafter\selectlanguage\expandafter{\OrigBabel}}
\newcommand{\EnterEnglish}{\def\Here{en}\edef\Other{\OrigCode}\def\HereName{English}\let\OtherName\OrigName\selectlanguage{english}}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\Code}[1]{\uppercase\expandafter{#1}}
\newcommand{\LangCodes}{\ifnum\pdfstrcmp{\Here}{en}=0 \Go{\OrigCode-\Current}{\Code\OrigCode}\hskip.5em{\bfseries EN}\else{\bfseries\Code\OrigCode}\hskip.5em\Go{en-\Current}{EN}\fi}
\newcommand{\UnitName}[3]{\@namedef{U@#1@#2}{#3}}
\newcommand{\UName}[1]{\@nameuse{U@\Here @#1}}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries \BookAuthor}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries \BookAuthor}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}\newlength{\TitleCol}
\AtBeginDocument{\setlength{\TitleCol}{\dimexpr\linewidth-20mm-2\PageCol\relax}}
\newcommand{\PagePair}[1]{\makebox[\PageCol][r]{\sffamily\small\Go{\OrigCode-#1}{\PageFor{\OrigCode-#1}}}\makebox[\PageCol][r]{\sffamily\small\Go{en-#1}{\PageFor{en-#1}}}}
\newcommand{\THead}{\noindent\hbox to\linewidth{\sffamily\footnotesize\bfseries\color{Ink}\hfil\makebox[\PageCol][r]{\Code\OrigCode}\makebox[\PageCol][r]{EN}}\par\vskip 6pt\Rule}
\newcommand{\URow}[5]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\color{Ochre}\bfseries \if\relax\detokenize{#2}\relax\else\strut#2\par\vskip 1pt\fi{\normalfont\sffamily\footnotesize\color{Ink}\strut#3\par}}%
\parbox[t]{\TitleCol}{\raggedright\Go{\OrigCode-#1}{\foreignlanguage{\OrigBabel}{\strut#4}}\par\vskip 1pt\Go{en-#1}{\itshape\strut#5\strut}}%
\hfil\PagePair{#1}}\par\vfil\Rule}
\newcommand{\SRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=19mm\raggedright\noindent\sffamily\small\color{Ink}\strut\enspace#2\par}%
\parbox[t]{\TitleCol}{\small\raggedright\Go{\OrigCode-s-#1}{\foreignlanguage{\OrigBabel}{\strut#3}}\par\Go{en-s-#1}{\itshape\strut#4\strut}}%
\hfil\PagePair{s-#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PaperStart}[2]{%
 \ifnum#1=1 \else\par\addvspace{24pt plus 2pt minus 3pt}\Needspace{17\baselineskip}\fi
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#2}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries \UName{#1}\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\newif\ifAfterTitle
\newcommand{\PartTitle}[2]{\par\nobreak\vskip 14pt{\centering\normalfont\large\color{Ink}#1\par}\nobreak
 \if\relax\detokenize{#2}\relax\else\vskip 7pt\nobreak{\centering\LARGE\color{Ink}\interlinepenalty=10000 #2\par}\nobreak\fi\vskip 7pt\nobreak\global\AfterTitletrue}
\newcommand{\Sect}[4]{\par\ifAfterTitle\global\AfterTitlefalse\nobreak\vskip 11pt\nobreak\else\addvspace{17pt plus 3pt minus 2pt}\needspace{5\baselineskip}\fi
 {\centering\AtKey{\Here-s-#1}\bookmark[dest=\DestPrefix\Here-s-#1,level=2]{#4}\normalfont\large\bfseries\color{Ink}\interlinepenalty=10000 #2\if\relax\detokenize{#3}\relax\else\par\nobreak\vskip 2pt \normalsize #3\fi\par}\nobreak\vskip 6pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\SmallHead}[1]{\par\addvspace{11pt plus 2pt}\needspace{4\baselineskip}{\centering\normalfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\HEAD}[1]{\par\addvspace{16pt plus 3pt}\needspace{5\baselineskip}{\centering\normalfont\Large\color{Ink}#1\par}\nobreak\vskip 8pt\nobreak\@afterindentfalse\@afterheading}
\newcommand{\TocLine}[4]{\par{\noindent\hangindent=#1\hangafter=1\rightskip=4.2em plus 1fil\parfillskip=-\rightskip\relax#2#3\nobreak\enspace\leaders\hbox to .6em{\hss.\hss}\hfill\nobreak\makebox[4em][r]{#4}\par}}
\newcommand{\TocH}[5]{\par\addvspace{12pt}\needspace{4\baselineskip}{\centering\normalfont\small\color{Ink}\textls[80]{#2}\par}\nobreak\vskip 2pt\nobreak{\bfseries\TocLine{1.4em}{}{\Go{\Here-#1}{#3}}{\Go{\Here-p-#5}{#4}}}\nobreak\vskip 2pt\nobreak}
\newcommand{\TocE}[4]{\TocLine{4.2em}{\hskip1.4em\makebox[2.8em][l]{\Go{\Here-s-#1}{#2}}}{#3}{\Go{\Here-p-#4}{#4}}}
\newcommand{\PlacePrint}[4]{\csgappto{Side@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-p-#2}{#2}}}}}
\AddToHook{shipout/foreground}{\csname Side@\number\c@page\endcsname}
\newcommand{\Pg}[1]{\AtKey{\Here-p-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X\ignorespaces}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\Sic}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}}
\newcommand{\Mis}[5]{\par\noindent\begin{minipage}{\linewidth}\vskip 2.5pt\small\AtKey{sic-#1}\parbox[t]{.085\linewidth}{\sffamily\Go{\OrigCode-p-#2}{p.~#2}}\parbox[t]{.30\linewidth}{\raggedright\strut #3\strut}\hspace{.01\linewidth}\parbox[t]{.30\linewidth}{\raggedright\strut #4\strut}\hfill\parbox[t]{.29\linewidth}{\raggedright\footnotesize\strut #5\strut}\vskip 2.5pt\end{minipage}\par\nointerlineskip\Rule}
\newcommand{\MisHead}{\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.085\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.29\linewidth][l]{Note}}\par\smallskip\Rule}
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.056\linewidth][l]{No.}\makebox[.378\linewidth][l]{\OrigName\ term}English\hfill
\makebox[.082\linewidth][r]{\OrigName}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[4]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{3.2pt}%
\noindent\AtKey{g-#1}\makebox[.056\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.362\linewidth}{\raggedright\foreignlanguage{\OrigBabel}{\Go{\OrigCode-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.376\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{\OrigCode-example-#1}{\PageFor{\OrigCode-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.056\linewidth\small\color{Ink}\noindent #4\strut\par\endgroup
\vskip 3pt\Rule\end{minipage}\par\penalty0}
\newcommand{\GRef}[3]{\par\addvspace{5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 5pt\Rule\end{minipage}\par}
\newcommand{\Sym}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}\raggedright
 \noindent{\color{Ink}\large #2}\hfill{\sffamily\small p.~#1\quad\Go{\OrigCode-p-#1}{\OrigName}\quad\Go{en-p-#1}{English}}\par\smallskip #3\par\vskip 6pt\Rule\end{minipage}\par}

\makeatother
\allowdisplaybreaks
\usepackage{tikz}
\usetikzlibrary{babel}
\edef\RestoreMarks{\catcode`;=\the\catcode`;\catcode`:=\the\catcode`:\catcode`!=\the\catcode`!\relax}\catcode`;=12 \catcode`:=12 \catcode`!=12
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newunicodechar{…}{\ldots}
\newcommand{\Abbr}[2]{\ifnum\pdfstrcmp{\Here}{en}=0 #2\else #1\fi}
\newcommand{\EqnTag}[3]{\tag*{\AtKey{\Here-eq-#1.#2.#3}\ensuremath{\mathrm{(#3)}}}}
\newcommand{\EqnTagX}[2]{\tag*{\AtKey{\Here-eq-#1}\ensuremath{\mathrm{#2}}}}
\newcommand{\Eref}[3]{\Go{\Here-eq-#1.#2.#3}{\textup{(#3)}}}
\newcommand{\Eqr}[2]{\Go{\Here-eq-#1}{\textup{#2}}}
\newcommand{\Sref}[1]{\Go{\Here-n-#1}{\textup{#1}}}
\newcommand{\Pgref}[2]{\Go{\Here-p-#2}{#1~\textup{#2}}}

\AtBeginDocument{\let\no\ArtNo\let\nos\ArtNos}
\newcommand{\Ordinal}[1]{\textup{#1\textsuperscript{o}}}
\AtBeginDocument{\def\primo{\Ordinal{1}}\def\secundo{\Ordinal{2}}\def\tertio{\Ordinal{3}}\def\ieme{\textsuperscript{e}}\def\bsc#1{\textsc{#1}}}
\newcommand{\Paragraph}[2][]{\par\addvspace{10pt plus 3pt minus 1pt}\ArtNumber#2\relax{#1}}
\def\ArtNumber#1.\relax#2{\leavevmode\AtKey{\Here-n-#1}#2\textbf{#1.}\enspace\ignorespaces}
\newcommand{\Theorem}[2]{\par\addvspace{6pt plus 2pt}{\itshape#2}}
\newcommand{\CQFD}{{\small\Abbr{C.~Q.~F.~D.}{Q.~E.~D.}}}
\newcommand{\DateLine}[1]{\par\smallskip\noindent\hspace*{2.7em}{\small#1}\par}
\let\phi\varphi
\newcommand{\eps}{\varepsilon}
\newcommand{\Pow}[2]{{#1}^{#2}}
\newcommand{\Powfr}[2]{{#1}^{#2}}
\newcommand{\smfrac}[2]{\mathchoice{\dfrac{#1}{#2}}{\tfrac{#1}{#2}}{\tfrac{#1}{#2}}{\tfrac{#1}{#2}}}
\newcommand{\fnfrac}[2]{\smfrac{#1}{#2}}
\newcommand{\dint}{\int}
\newcommand{\Abs}[1]{{\left\lvert#1\right\rvert}}
\newcommand{\Segment}[2]{#1\;\rule[0.5ex]{18pt}{0.5pt}\;#2}
\newcommand{\arc}{\operatorname{arc}}
\newcommand{\tang}{\operatorname{\Abbr{tang}{tan}}}
\newcommand{\fsec}{\operatorname{\Abbr{s\acute{e}c}{sec}}}
\newcommand{\cosec}{\operatorname{\Abbr{cos\acute{e}c}{cosec}}}
\newcommand{\ResidueGlyph}{\begin{tikzpicture}[x=.037pt,y=.037pt,baseline=0pt]
 \useasboundingbox (0,-190) rectangle (285,222);
 \fill (238,166) .. controls (232,196) and (205,220) .. (167,220) .. controls (118,220) and (97,178) .. (97,122) .. controls (97,78) and (108,44) .. (104,14) .. controls (102,2) and (94,-8) .. (84,-15)
  .. controls (30,-34) and (0,-68) .. (0,-108) .. controls (0,-158) and (42,-187) .. (98,-187) .. controls (180,-187) and (252,-146) .. (282,-84) .. controls (284,-79) and (270,-73) .. (267,-79)
  .. controls (238,-128) and (178,-159) .. (118,-159) .. controls (66,-159) and (36,-134) .. (36,-98) .. controls (36,-62) and (64,-34) .. (104,-16) .. controls (128,-6) and (138,12) .. (138,40)
  .. controls (138,72) and (124,104) .. (124,146) .. controls (124,186) and (138,208) .. (165,208) .. controls (184,208) and (196,196) .. (201,176) -- cycle;
 \fill (219,165) ellipse [x radius=19,y radius=17,rotate=-20];
\end{tikzpicture}}
\newcommand{\residuesum}{\mathop{\hbox{\ResidueGlyph}}\nolimits}
\newcommand{\Figure}[2]{\par\addvspace{8pt}\needspace{12\baselineskip}\begin{center}\AtKey{\Here-fig-#1}\textup{Fig.~#1.}\par\nobreak\vskip 5pt\csname Fig#1\endcsname\end{center}}
\tikzset{fig/.style={y=-.1mm,x=.1mm,line width=.55pt,line cap=round,line join=round,every node/.style={inner sep=1.5pt}},
 pt/.style={circle,fill,inner sep=0pt,minimum size=2.4pt},dashy/.style={dash pattern=on 3pt off 2.2pt,line width=.45pt}}
\expandafter\def\csname Fig1\endcsname{\begin{tikzpicture}[fig]
 \begin{scope}
  \clip (471,223) .. controls (530,205) and (650,200) .. (817,284) -- (816,473) .. controls (740,560) and (545,660) .. (426,622) -- (428,470) .. controls (452,462) and (469,440) .. (469,418) -- cycle;
  \foreach \k in {-455,-441,...,400} \draw[line width=.25pt] (426+\k,190) -- ++(470,470);
 \end{scope}
 \draw (471,223) .. controls (530,205) and (650,200) .. (817,284) .. controls (850,308) and (868,342) .. (868,378) .. controls (868,415) and (848,446) .. (816,473)
  .. controls (740,560) and (545,660) .. (426,622) .. controls (388,612) and (363,585) .. (363,550) .. controls (363,510) and (393,483) .. (428,470) .. controls (452,462) and (469,440) .. (469,418)
  .. controls (469,395) and (445,383) .. (378,360) .. controls (364,350) and (356,333) .. (356,315) .. controls (356,296) and (364,280) .. (377,268) .. controls (400,246) and (432,233) .. (471,223);
 \draw (471,223)--(469,418) (377,268)--(378,360) (428,470)--(426,622) (817,284)--(816,473);
 \draw[dashy] (377,268)--(592,268) (428,471)--(816,471);
 \foreach \x/\y in {471/223,377/268,378/360,469/418,428/470,426/622,816/473,817/284,592/268,546/471} \node[pt] at (\x,\y) {};
 \node[anchor=south east] at (474,221) {$C'$}; \node[anchor=south east] at (376,268) {$D$}; \node[anchor=north east] at (378,360) {$D'$}; \node[anchor=east] at (426,462) {$A$};
 \node[anchor=north] at (416,626) {$A'$}; \node[anchor=north west] at (817,470) {$B$}; \node[anchor=south west] at (817,284) {$B'$};
 \node[anchor=west,fill=white,inner sep=.8pt] at (476,416) {$C$}; \node[anchor=west,fill=white,inner sep=.8pt] at (603,268) {$P_1$}; \node[anchor=north,fill=white,inner sep=.8pt] at (546,482) {$P_0$}; \node[fill=white,inner sep=.8pt] at (670,390) {$T_0$};
\end{tikzpicture}}
\expandafter\def\csname Fig2\endcsname{\begin{tikzpicture}[fig]
 \draw (1393,314) -- (1393,209) -- (2056,209) -- (2056,507) -- (1393,507) -- (1393,398) (1393,314) arc[start angle=90,end angle=-90,x radius=42,y radius=-42];
 \draw[dashy] (1575,209) -- (1575,314) arc[start angle=90,end angle=270,x radius=42,y radius=-42] -- (1575,507);
 \foreach \x in {1393,1435,1575,1758,1940,2056} \node[pt] at (\x,356) {};
 \node[anchor=east] at (1391,209) {$b'$}; \node[anchor=east] at (1391,306) {$a'$}; \node[anchor=east] at (1391,404) {$a''$}; \node[anchor=east] at (1391,500) {$b''$};
 \node[anchor=west] at (1424,306) {$c'$}; \node[anchor=west] at (1424,404) {$c''$}; \node[anchor=west] at (1440,356) {$\alpha$}; \node[anchor=west] at (1580,356) {$m$}; \node[anchor=west] at (1945,356) {$n$}; \node[anchor=west] at (2061,356) {$\beta$};
\end{tikzpicture}}
\expandafter\def\csname Fig3\endcsname{\begin{tikzpicture}[fig]
 \draw (150,1222) -- (835,1222) (387,1222) arc[start angle=180,end angle=0,x radius=68,y radius=-68];
 \draw[dashy] (387,1222) arc[start angle=180,end angle=360,x radius=68,y radius=-68];
 \node[pt] at (150,1222) {}; \node[pt] at (455,1222) {};
 \node[anchor=north] at (150,1226) {$O$}; \node[anchor=north east] at (386,1224) {$a$}; \node[anchor=north] at (452,1226) {$-ix'$}; \node[anchor=north west] at (524,1224) {$c$}; \node[anchor=north] at (795,1226) {$(\infty)$};
 \node[anchor=south] at (455,1154) {$b_1$}; \node[anchor=north] at (455,1290) {$b_2$};
\end{tikzpicture}}
\expandafter\def\csname Fig4\endcsname{\begin{tikzpicture}[fig]
 \draw (0,0) -- (510,0) (0,0) -- (-19.2:495);
 \draw (130,0) arc[start angle=0,end angle=19.2,x radius=130,y radius=-130] (394,0) arc[start angle=0,end angle=19.2,x radius=394,y radius=-394];
 \draw[line width=.4pt] (50,0) arc[start angle=0,end angle=19.2,x radius=50,y radius=-50];
 \foreach \p in {(130,0),(394,0),(-19.2:130),(-19.2:394)} \node[pt] at \p {};
 \node[anchor=north] at (0,3) {$O$}; \node[anchor=north] at (132,5) {$a$}; \node[anchor=north] at (394,5) {$A$}; \node[anchor=south east] at (-19.2:134) {$b$}; \node[anchor=south east] at (-19.2:394) {$B$}; \node[anchor=west] at (-19.2:500) {$D_\psi$};
 \node[inner sep=0pt] at (-9:85) {$\scriptstyle\psi$};
\end{tikzpicture}}
\RestoreMarks
\newcommand{\TitleOfPrint}[9]{\par\vskip 22pt{\centering\color{Ink}{\small #1\par}\vskip 3pt{\small #2\par}\vskip 14pt{\LARGE #3\par}\vskip 6pt{\large #4\par}\vskip 14pt{\small #5\par}\vskip 4pt{\large #6\par}\vskip 3pt{\small #7\par}\vskip 16pt{\small #8\par #9\par}}\vskip 20pt}
\newcommand{\ShortLine}[4]{\TocLine{6.6em}{\makebox[6.6em][l]{\Go{\Here-#1}{#2}}}{#3}{\Go{\Here-p-#4}{#4}}\vskip 3pt}
\newcommand{\TocNote}[3]{\TocLine{4.2em}{\hskip4.2em}{\Go{\Here-s-#1}{#2}}{\Go{\Here-p-#3}{#3}}}
\newcommand{\NoteAfterDisplay}[1]{\par\nobreak\footnotetext{#1}}
\makeatletter
\renewcommand{\@makefnmark}{\hbox{\,\normalfont\upshape\textsuperscript{(\@thefnmark)}}}
\AtBeginDocument{\renewcommand{\@makefntext}[1]{\parindent1em\noindent\hspace*{.9em}\@makefnmark\hskip.35em#1}}
\makeatother
\allowdisplaybreaks[2]

\UnitName{fr}{1}{Préface}
\UnitName{fr}{2}{Chapitre~I}
\UnitName{fr}{3}{Chapitre~II}
\UnitName{fr}{4}{Chapitre~III}
\UnitName{fr}{5}{Chapitre~IV}
\UnitName{fr}{6}{Chapitre~V}
\UnitName{fr}{7}{Table des matières}
\UnitName{en}{1}{Preface}
\UnitName{en}{2}{Chapter~I}
\UnitName{en}{3}{Chapter~II}
\UnitName{en}{4}{Chapter~III}
\UnitName{en}{5}{Chapter~IV}
\UnitName{en}{6}{Chapter~V}
\UnitName{en}{7}{Table of contents}

\begin{document}
\Drop{cover}{0}{Ernst Lindelöf}
\noindent\Series{READING EDITION IN TWO LANGUAGES}\hfill{\sffamily\small\color{Sea}1905}\par
\vspace*{12mm}
\noindent{\LARGE\color{Ink}Ernst Lindelöf}\par
\vskip 6mm
\noindent{\fontsize{29}{34}\selectfont\color{Ink}Le calcul des résidus\par}
\vskip 1mm
\noindent{\fontsize{15}{19}\selectfont\color{Ink}et ses applications à la théorie des fonctions\par}
\vskip 5mm
\noindent{\Large\color{Ink}The Calculus of Residues and Its Applications to the Theory of Functions\par}
\vskip 8mm\Rule\vskip 7mm
\noindent{\large Cauchy's calculus of residues and its use in the theory of analytic functions. The book treats implicit functions, meromorphic functions and definite integrals, and derives from one principle the summation formulas of Plana, Abel and Euler. These lead to integrals and asymptotic expansions for the gamma function and Riemann's zeta function, and to the analytic continuation of functions given by a Taylor series.\par}
\vskip 10mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 9pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 9pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 7pt\Rule
\ReadingChoice{fr-1}{Original text}{French, Paris 1905}
\ReadingChoice{en-1}{English translation}{AI translation of the whole book}
\endgroup
\vskip 10mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{The book in French and English}\par\smallskip
\Go{en-7}{The author's table of contents}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{French--English glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The letters at the top of a page lead to the same chapter in the other language. The numbers in the margin are the page numbers of the print; each leads to the same page in the other language.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The book in French and English}
\THead
\URow{1}{}{V--VII}{Titre, préface, index}{Title, preface, index}
\URow{2}{I}{1--19}{Principes et théorèmes fondamentaux}{Fundamental principles and theorems}
\URow{3}{II}{20--51}{Applications diverses du calcul des résidus}{Various applications of the calculus of residues}
\SRow{II-1}{I.}{Fonctions symétriques des racines d'une équation. Développement des fonctions implicites}{Symmetric functions of the roots of an equation. Expansion of implicit functions}
\SRow{II-2}{II.}{Quelques applications aux fonctions méromorphes}{Some applications to meromorphic functions}
\SRow{II-3}{III.}{Calcul de quelques intégrales définies}{Evaluation of some definite integrals}
\URow{4}{III}{52--86}{Formules sommatoires tirées du calcul des résidus}{Summation formulas derived from the calculus of residues}
\SRow{III-1}{I.}{Recherches de Cauchy. Transformations diverses des formules générales}{Cauchy's investigations. Various transformations of the general formulas}
\SRow{III-n}{}{Notes historiques}{Historical notes}
\SRow{III-2}{II.}{Quelques applications des formules précédentes}{Some applications of the preceding formulas}
\SRow{III-3}{III.}{La formule sommatoire d'Euler et autres formules analogues}{Euler's summation formula and other analogous formulas}
\URow{5}{IV}{87--107}{Les fonctions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}{The functions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}
\SRow{IV-1}{I.}{Expressions diverses de~$\log\Gamma(x)$ et de ses dérivées sous forme d'intégrales définies}{Various expressions for~$\log\Gamma(x)$ and its derivatives in the form of definite integrals}
\SRow{IV-2}{II.}{Développements asymptotiques de~$\log\Gamma(x)$}{Asymptotic expansions of~$\log\Gamma(x)$}
\SRow{IV-3}{III.}{Les fonctions $\zeta(s)$ et~$\zeta(s, w)$}{The functions $\zeta(s)$ and~$\zeta(s, w)$}
\URow{6}{V}{108--141}{Applications au prolongement analytique et à l'étude asymptotique des fonctions définies par un développement de Taylor}{Applications to the analytic continuation and asymptotic study of functions defined by Taylor's expansion}
\SRow{V-1}{I.}{Deux théorèmes généraux}{Two general theorems}
\SRow{V-2}{II.}{Applications diverses}{Various applications}
\SRow{V-3}{III.}{Nouvelle méthode de prolongement analytique}{A new method of analytic continuation}
\URow{7}{}{143}{Table des matières}{Table of contents}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterOriginal
\bookmark[dest=\DestPrefix\OrigCode-1,level=0]{\OrigName: the original text}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Titre, préface, index}
\TitleOfPrint{Collection de monographies sur la théorie des fonctions}{publiée sous la direction de M.~Émile Borel}{Le calcul des résidus}{et ses applications à la théorie des fonctions}{par}{Ernst Lindelöf}{Professeur à l'Université de Helsingfors}{Paris}{Gauthier-Villars, imprimeur-libraire\par du Bureau des Longitudes, de l'École Polytechnique\par Quai des Grands-Augustins, 55\par 1905}

\HEAD{\Pg{V}Préface.}
Les progrès réalisés depuis quelques années dans la théorie des \Example{32}fonctions analytiques ont fait ressortir combien sont toujours fécondes et efficaces les méthodes ingénieuses créées par Cauchy, parmi lesquelles il convient de citer en premier lieu le \Example{7}Calcul des \Example{68}résidus. Il n'est donc pas sans intérêt de revenir maintenant sur ce Calcul classique et d'étudier systématiquement le rôle qu'il joue dans la théorie des fonctions proprement dite. C'est ce que nous avons tâché de faire dans ce petit Livre, en vue de faciliter dans une certaine mesure l'accès des parties modernes de l'Analyse.

Dans le premier Chapitre, nous passons rapidement en revue les principes et théorèmes généraux dont nous aurons à faire usage, en cherchant d'ailleurs à varier un peu ce sujet tant de fois exposé. Ayant fait une étude détaillée des travaux de Cauchy, y compris quelques Mémoires peu répandus que M.~Mittag-Leffler a généreusement mis à notre disposition, nous avons tenu à relever les dates et à faire ressortir la portée de ses découvertes, ce qui nous a paru d'autant plus nécessaire qu'on rencontre souvent, dans la littérature, des indications assez peu exactes à ce sujet.

Le deuxième Chapitre contient diverses applications du Calcul des résidus, dues pour la plupart à Cauchy. Cependant les limites restreintes imposées à cet Ouvrage ne nous ont permis de donner qu'une idée très imparfaite du parti que Cauchy avait tiré lui-même de son Calcul. Parmi les applications faites par lui qui n'ont pu \Pg{VI} trouver place dans ce Chapitre, nous devons signaler surtout la méthode qu'il a employée pour obtenir des séries analogues à celle de Fourier, méthode dont on trouve une très belle exposition au Tome~II du \textit{Traité d'Analyse} de M.~Picard.

Le troisième Chapitre est consacré aux \Example{42}formules sommatoires. Le Calcul des résidus, appliqué systématiquement, permet de rattacher toutes ces formules, avec leurs conséquences multiples, à un même principe simple et naturel, et contribue ainsi à mettre plus d'ordre et d'unité dans cette partie si intéressante de l'Analyse.

Comme application de ces formules, nous en déduisons, au quatrième Chapitre, une grande partie des expressions et des \Example{21}développements trouvés, à différentes époques et par différentes méthodes, pour la \Example{34}fonction~\textit{gamma} et pour la \Example{41}fonction de Riemann. Ce Chapitre contient aussi quelques résultats nouveaux relatifs à la \Example{74}série de Stirling.

Enfin, au dernier Chapitre, nous donnons un aperçu de quelques résultats modernes relatifs au \Example{64}prolongement analytique et à l'étude asymptotique des fonctions définies par un \Example{23}développement de Taylor, en insistant surtout sur certains théorèmes généraux riches en applications et qui semblent présenter un caractère définitif. Ici encore nous avons dû être assez bref et laisser de côté bien des questions intéressantes, mais nous espérons néanmoins que notre exposition ne sera pas sans utilité pour ceux qui désirent approfondir le sujet.

Nous tenons à exprimer ici nos vifs remercîments à M.~Émile Borel, qui nous a invité à écrire ce Livre et qui, ensuite, en revoyant les épreuves, a bien voulu nous assister de ses précieux conseils.

\DateLine{Helsingfors, le 13~novembre 1904.}
\HEAD{\Pg{VII}Index.}
\ShortLine{2}{Chapitre~I.}{Principes et théorèmes fondamentaux}{1}
\ShortLine{3}{Chapitre~II.}{Applications diverses du calcul des résidus}{20}
\ShortLine{4}{Chapitre~III.}{Formules sommatoires tirées du calcul des résidus}{52}
\ShortLine{5}{Chapitre~IV.}{Les fonctions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}{87}
\ShortLine{6}{Chapitre~V.}{Applications au prolongement analytique et à l'étude asymptotique des fonctions définies par un développement de Taylor}{108}
\vskip 4pt\ShortLine{7}{Table des matières}{}{143}

\setcounter{footnote}{0}\PaperStart{2}{Chapitre I. Principes et théorèmes fondamentaux}
\PartTitle{\Pg{1}Chapitre~I.}{Principes et théorèmes fondamentaux}
\Paragraph{1.} Soient deux fonctions réelles des variables réelles $x$, $y$, $u(x,y)$ et $v(x, y)$, continues et \Example{40}uniformes dans un \Example{26}domaine connexe $T$, ainsi que leurs dérivées du premier ordre, et vérifiant les relations
\[
\frac{\partial u}{\partial x} =  \frac{\partial v}{\partial y}, \qquad
\frac{\partial u}{\partial y} = -\frac{\partial v}{\partial x},
\EqnTag{I}{I}{1}
\]
pour tout point de ce domaine. On dit que l'expression
\[
f(z) \equiv u(x,y) + i\,v(x, y)
\EqnTag{I}{I}{2}
\]
représente une \textit{fonction analytique de la variable complexe} $z \equiv x+iy$ qui est \textit{\Example{35}holomorphe} dans le domaine~$T$.

Désignons par $\Delta u$, $\Delta v$ les accroissements que prennent $u(x,y)$, $v(x,y)$ lorsqu'on passe d'un point $x,y$ de $T$ à un point voisin $x + \Delta x$, $y + \Delta y$, et posons $h = \sqrt{\Delta \Pow{x}{2}+\Delta\Pow{y}{2}}$; on obtient aisément, en se servant des relations~\Eref{I}{I}{1},
\[
\Delta u + i\,\Delta v =
\left(\frac{\partial u}{\partial x} +i\frac{\partial v}{\partial x}\right)
(\Delta x + i\Delta y) + h\,(h),
\]
\Pg{2} ou bien, en posant $\Delta z = \Delta x + i\Delta y$, d'où $\Abs{\Delta z} = h$,
\[
f(z + \Delta z) - f(z)
  = \left (\frac{\partial u}{\partial x} +
          i\frac{\partial v}{\partial x}\right)\Delta z
  + \Delta z\, (\Delta z),
\]
($h$), ($\Delta z$) tendant vers zéro avec $h$, $\Delta z$. La dernière \Example{27}égalité nous apprend que \textit{la fonction~$f(z)$ admet, pour chaque point du domaine~$T$, une dérivée} \textsc{unique}
\[
f'(z) = \frac{\partial u}{\partial x}
     + i\frac{\partial v}{\partial x},
\]
\textit{qui reste continue dans}~$T$.

Inversement, étant donnée une fonction quelconque de~$z$, continue et uniforme dans~$T$ et admettant, en chaque point de ce domaine, une dérivée unique qui y reste continue, on constate immédiatement qu'elle peut se mettre sous la forme~\Eref{I}{I}{2}, $u(x, y)$~et $v(x,y)$ jouissant des propriétés énoncées au début: c'est donc une fonction analytique de $z$, holomorphe dans le domaine~$T$.

Cette seconde définition met en évidence que, si $f(z)$~et~$\varphi(z)$ sont des fonctions analytiques, holomorphes dans un domaine donné, il en est de même de leurs somme, différence et produit, ainsi que de leur quotient, si le dénominateur ne s'annule pas dans le domaine.

\Paragraph{2.} Il nous semble commode de rattacher les propriétés fondamentales des fonctions analytiques au théorème suivant:

\Theorem{I.I.1}{Toute fonction analytique~$f(z)$, uniforme et holomorphe dans un domaine~$T$ à \Example{77}connexion simple, est la dérivée d'une autre fonction~$F(z)$ jouissant des mêmes propriétés. Cette \Example{37}fonction intégrale~$F(z)$ est déterminée à une constante additive près.}

\par\addvspace{6pt plus 2pt}

En posant $F(z) = U(x, y) + i\,V(x,y)$, la condition donnée: $F'(z)=f(z)$, ou bien $dF(z)=f(z)\,dz$, entraîne les deux suivantes:
\[
\left\{
\begin{aligned}
dU &= u\, dx - v\, dy,\\
dV &= v\, dx + u\, dy.
\end{aligned}
\right.
\EqnTag{I}{I}{3}
\]

On est donc ramené à démontrer l'existence, dans le domaine~$T$, d'une fonction intégrale continue et uniforme d'une \textit{\Example{24}différentielle \Pg{3} totale}
\[
M(x,y)\, dx + N(x,y)\, dy,
\EqnTag{I}{I}{4}
\]
les expressions $M(x,y)$ et~$N(x,y)$ étant elles-mêmes continues et uniformes dans~$T$, ainsi que leurs dérivées premières, et vérifiant en chaque point de ce domaine la \textit{\Example{11}condition d'intégrabilité}
\[
\frac{\partial M(x,y)}{\partial y} =
\frac{\partial N(x,y)}{\partial x}.
\]

On voit d'abord que, s'il existe deux fonctions intégrales jouissant des propriétés indiquées, leur différence se réduira nécessairement à une constante. En effet, les dérivées de cette différence étant nulles en chaque point de~$T$, elle gardera une valeur constante sur tout segment de droite intérieur à~$T$ et parallèle à l'un ou l'autre des axes de coordonnées. Or deux points pris arbitrairement dans~$T$ peuvent toujours être reliés par une ligne composée de semblables segments.

Ayant fixé à l'intérieur de~$T$ un point $x_0, y_0$, imaginons que, pour atteindre un autre point $x, y$ du même domaine, on chemine de $x_0,y_0$ parallèlement à l'axe des~$x$ jusqu'au point $x,y_0$, puis parallèlement à l'axe des~$y$ jusqu'au point considéré $x,y$. Cette \Example{47}ligne brisée sera comprise tout entière dans~$T$ si l'on suppose le point $x,y$ intérieur à une certaine portion de ce domaine que nous désignerons par~$T_0$.

Cela posé, en admettant qu'il existe une fonction continue et uniforme dont la différentielle totale soit égale à~\Eref{I}{I}{4} et qui, au point $x_0,y_0$, se réduise à une constante donnée~$A$, la valeur de cette fonction en un point quelconque $x,y$ du domaine~$T_0$ sera évidemment représentée par l'expression
\[
F_0(x,y)\equiv A + \int_{x_0}^x M(x,y_0)\, dx
                 + \int_{y_0}^y N(x,y)\,   dy,
\]
obtenue en ajoutant à la valeur initiale~$A$ les accroissements que prendra la fonction intégrale sur chacun des deux segments rectilignes qui relient les points $x_0,y_0$ et $x,y$.

Inversement, ayant formé l'expression ci-dessus, on constate immédiatement qu'elle définit, dans le domaine~$T_0$, une fonction intégrale continue et uniforme de la différentielle~\Eref{I}{I}{4}. En effet, la \Pg{4} chose est évidente pour ce qui concerne l'uniformité et la continuité et, en différentiant, on trouve de suite
\[
\frac{\partial F_0(x,y)}{\partial y} = N(x,y),
\]
puis, en utilisant la condition d'intégrabilité,
\[
\frac{\partial F_0(x,y)}{\partial x}
  = M(x, y_0) + \int^{y}_{y_0} \frac{\partial N}{\partial x}\, dy
  = M(x, y_0) + \int^{y}_{y_0} \frac{\partial M}{\partial y}\, dy
  = M(x,y).
\]

Le domaine~$T_0$, où est définie l'expression $F_0(x,y)$, s'obtient en menant dans~$T$ certaines \Example{14}coupures parallèles à l'axe des~$y$ (dans la figure ci-dessous, où $P_0$~désigne le point $x_0,y_0$ et où $T_0$~est l'aire couverte de hachures, ce sont les coupures $AA'$, $BB'$ et~$CC'$). Le domaine~$T$ étant, par hypothèse, à connexion simple, chacune de ces coupures en séparera une portion où, jusqu'à présent, la fonction intégrale n'est pas définie.

\Figure{1}{016}

À l'intérieur de~$T_0$, choisissons maintenant un point $x_1, y_1$ distinct de $x_0, y_0$ (dans la figure c'est le point~$P_1$), et formons l'expression
\[
F_1(x,y)\equiv F_0(x_1,y_1) + \int^{x}_{x_1} M(x,y_1)\, dx
                            + \int^{y}_{y_1} N(x,y)\, dy,
\]
analogue à $F_0(x, y)$ et prenant la même valeur que cette expression au point $x_1, y_1$. En raisonnant comme ci-dessus, on démontre que $F_1(x, y)$ représente une fonction intégrale continue et uniforme de la différentielle~\Eref{I}{I}{4} dans une certaine portion~$T_1$ du domaine~$T$, qui aura en commun avec~$T_0$ une aire~$T_{0,1}$, comprenant le point $x_1, y_1$.

Je dis qu'on a $F_1 (x, y) = F_0 (x, y)$ pour tout point de l'aire~$T_{0,1}$. \Pg{5} En effet, d'après ce que nous avons dit plus haut, la différence des expressions $F_1$ et~$F_0$ gardera dans cette aire une valeur constante, et, comme elles prennent la même valeur au point $x_1, y_1$, cette valeur constante est $0$.

Or, si l'on a choisi convenablement le point $x_1, y_1$, le domaine~$T_1$ renfermera aussi certaines aires extérieures à~$T_0$ et qui en sont séparées par l'une des coupures (dans la figure, c'est l'aire comprise entre $CC'$ et~$DD'$). L'expression $F_1(x, y)$ sert alors à \textit{prolonger} la fonction intégrale au delà des limites du domaine $T_0$, où elle était définie primitivement.

En \Example{13}continuant ce procédé, on pourra étendre de proche en proche le domaine d'existence de la fonction intégrale et, par un choix convenable des points $x_0, y_0$; $x_1, y_1$;~$\dotsc$, on arrivera même, en général, à représenter cette fonction, dans tout le domaine~$T$, par un nombre fini d'expressions $F_0(x,y)$, $F_1(x,y)$,~$\dotsc$. Il n'en est plus ainsi dans les cas où le contour de~$T$ présente des singularités d'un certain genre, mais cela a peu d'importance, car, dans la suite, nous resterons essentiellement dans l'intérieur de ce domaine.

En retournant maintenant aux conditions~\Eref{I}{I}{3}, nous pouvons affirmer qu'elles définissent dans le domaine~$T$ des fonctions continues et uniformes $U(x,y)$, $V(x,y)$, déterminées à des constantes additives près, et, par suite, l'expression
\[
F(z)\equiv U(x,y) + i\,V(x,y)
\]
nous donne bien une fonction intégrale de~$f(z)$, uniforme et holomorphe dans le domaine donné et renfermant une constante arbitraire.

\Paragraph{3.} Prenons à l'intérieur du domaine~$T$ deux points quelconques, $z_0\equiv x_0 + iy_0$ et $z\equiv x + iy$, et joignons-les par un chemin continu~$S$, n'ayant aucun point commun avec le contour de~$T$; puis choisissons sur ce chemin une \Example{79}suite de points, $z_1,~z_2, \dotsc,~z_n$, se succédant dans la direction de~$z_0$ à~$z$. On appelle \textit{\Example{43}intégrale définie de la fonction~$f(z)$, prise le long du chemin~$S$ de~$z_0$ à~$z$}, et l'on dénote par
\[
\int^{z}_{z_0(S)} f(z)\, dz
\]
\Pg{6} la limite vers laquelle tend la somme
\[
\sum^{n}_0 f(z_\nu)(z_{\nu+1} - z_\nu),\qquad (z_{n+1}=z),
\]
lorsque~$n$ \Example{17}croît indéfiniment, en même temps que la distance entre deux points consécutifs~$z_\nu$ quelconques tend vers zéro.

Or, en posant $z_\nu = x_\nu + iy_\nu$, $u_\nu = u(x_\nu, y_\nu)$, $v_\nu = v(x_\nu, y_\nu)$, la somme en question s'écrit
\[
    \sum^{n}_{0}\bigl[u_\nu (x_{\nu+1} - x_\nu)
                    - v_\nu (y_{\nu+1} - y_\nu)\bigr]
+ i \sum^{n}_{0}\bigl[v_\nu (x_{\nu+1} - x_\nu)
                    + u_\nu (y_{\nu+1} - y_\nu)\bigr]
\]
et, lorsque~$n$ augmente indéfiniment, cette expression tend vers la limite
\[
   \int^{x,y}_{x_0,y_0(S)} (u\,dx - v\,dy)
+i \int^{x,y}_{x_0,y_0(S)} (v\,dx + u\,dy),
\]
laquelle, en vertu des égalités~\Eref{I}{I}{3}, se réduit à son tour à
\[
U(x,y) - U(x_0,y_0) + i\, \bigl[V(x,y) - V(x_0,y_0)\bigr],
\]
c'est-à-dire à $F(z)-F(z_0)$. Toutes ces conclusions découlent immédiatement de la notion d'intégrale curviligne, si l'on admet que le chemin~$S$ se compose d'un nombre fini d'arcs de courbes continues à tangente continue, hypothèse qui suffit complètement aux besoins de la théorie des fonctions.

Nous avons donc trouvé
\[
\int^{z}_{z_0(S)}f(z)\,dz = F(z) - F(z_0),
\EqnTag{I}{I}{5}
\]
et cette égalité renferme deux résultats d'une importance capitale: comme le \Example{50}second membre ne dépend que des limites $z_0$ et~$z$ de l'intégrale, il en résulte d'abord que:

\Theorem{I.I.2}{L'intégrale $\dint f(z)\,dz$, prise entre des limites fixes, ne change pas de valeur, de quelque manière qu'on fasse varier le \Example{9}chemin d'intégration, à condition que ce chemin reste constamment intérieur à un domaine où la fonction~$f(z)$ est holomorphe.} \Pg{7}

\par\addvspace{6pt plus 2pt}

D'autre part, si les extrémités $z_0$ et~$z$ du chemin~$S$ se rapprochent jusqu'à se confondre, le second membre de l'égalité~\Eref{I}{I}{5} tendra vers zéro, d'où cette nouvelle conclusion:

\Theorem{I.I.3}{L'intégrale $\dint f(z)\,dz$ s'\Example{76}évanouit toutes les fois qu'on prend pour chemin d'intégration un contour fermé, compris dans un domaine simplement connexe où la fonction~$f(z)$ est holomorphe\footnotemark\footnotetext{On rattache généralement ce théorème à la formule
\[
\iint_T \left(\frac{\partial N}{\partial x}
            - \frac{\partial M}{\partial y}\right)\, dx\,dy
  = \int_C (M\,dx + N\,dy),
\]
les fonctions $M(x,y)$ et~$N(x,y)$, ainsi que leurs dérivées premières, étant continues et uniformes dans le domaine~$T$ et sur son contour~$C$.

\par\addvspace{6pt plus 2pt}

Dans son \textit{Mémoire sur les intégrales définies} de l'année~1814 (\textit{Œuvres complètes}, série~I, t.~I), Cauchy s'est servi de cette formule dans le cas où le domaine est un rectangle ou s'y ramène par une transformation \Example{81}bi-uniforme des coordonnées. C'est la même méthode qu'a adoptée Kronecker dans une Note insérée dans les \textit{Monatsberichte der Akademie der Wissenschaften zu Berlin},~1880, p.~688, et qu'on trouve développée dans le Chapitre~III de ses Leçons sur les intégrales définies, publiées par M.~Netto.

D'autre part, on trouve dans le \textit{Mémoire sur les rapports qui existent entre le calcul des résidus et le calcul des limites}, que Cauchy avait présenté à l'Académie de Turin le~27 novembre~1831 et dont un extrait assez étendu a été publié dans le \textit{Bulletin de Férussac}, t.~XVI,~1831, p.~116--128, une démonstration du théorème ci-dessus, fondée sur les mêmes principes et \textit{parfaitement générale}.

Enfin, dans une Note du~3 août~1846, intitulée \textit{Sur les intégrales qui s'étendent à tous les points d'une courbe fermée} (\textit{Œuvres}, série~I, t.~X, p.~70), Cauchy a généralisé notablement les résultats qu'il avait obtenus antérieurement.}.}

Supposons maintenant la fonction~$f(z)$ uniforme et holomorphe dans un domaine~$T$ à connexion multiple, et soient $C$, $C'$ des contours fermés, intérieurs à~$T$ et pouvant se réduire l'un à l'autre par une déformation continue, sans sortir jamais de ce domaine. Je dis qu'on aura
\[
\int_C f(z)\,dz = \int_{C'} f(z)\,dz.
\]

En effet, si $C$~et~$C'$ se coupent, les parties de ces contours comprises entre deux points d'intersection consécutifs correspondent à la même valeur de l'intégrale $\dint f(z)\, dz$, en vertu du théorème \Pg{8} de la \Pgref{page}{6}, d'où résulte l'égalité ci-dessus. Si les courbes $C$ et~$C'$ sont intérieures l'une à l'autre et si on les joint par une coupure, les deux \Example{4}bords de celle-ci formeront avec lesdites courbes le contour complet d'un domaine simplement connexe où~$f(z)$ est holomorphe. L'intégrale $\dint f(z)\,dz$ étendue à ce contour est donc égale à \textit{zéro} et, comme les parties de l'intégrale relatives aux deux bords de la coupure se détruisent, on en déduit bien l'égalité voulue. Donc:

\Theorem{I.I.4}{Si la fonction~$f(z)$ est uniforme et holomorphe dans un domaine donné~$T$ à connexion quelconque, l'intégrale $\dint f(z)\,dz$, étendue à un contour fermé situé dans~$T$, garde une valeur invariable lorsque ce contour se déforme d'une manière continue, en restant constamment intérieur à~$T$.}

\par\addvspace{6pt plus 2pt}

\Paragraph{4.} Soient~$f(z)$ une fonction analytique, holomorphe dans un domaine~$T$ à connexion simple, $C$~une \Example{15}courbe fermée située dans~$T$ et ne se coupant pas elle-même, $x$~un point intérieur à~$C$ et~$c$ un cercle de centre~$x$ et intérieur à~$C$. Le théorème ci-dessus nous donne
\[
\int_C \frac{f(z)}{z-x}\, dz = \int_c \frac{f(z)}{z-x}\, dz,
\]
les contours $C$ et~$c$ étant parcourus tous deux dans le \Example{72}sens direct. Or, si l'on pose $z-x = r\,\Pow{e}{i\varphi}$, $r$~étant le rayon du cercle~$c$, cette dernière intégrale prendra la forme
\[
i\int_0^{2\pi} f(x + r\,\Pow{e}{i\varphi})\, d\varphi,
\]
d'où l'on conclut qu'elle tend vers $2\pi i\,f(x)$ lorsque~$r$ s'annule. Comme elle est, d'autre part, indépendante de~$r$, toujours en vertu du même théorème, sa valeur sera précisément $2\pi i\,f(x)$. Par suite, l'égalité ci-dessus nous donne la formule fondamentale
\[
f(x) = \frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\, dz,
\EqnTag{I}{I}{6}
\]
qui aura lieu pour tout point~$x$ intérieur à~$C$.

\Pg{9} On en conclut d'abord, par la définition même de la dérivée, que la fonction~$f(x)$ admet dans son \Example{25}domaine d'holomorphie des dérivées de tous les ordres et que l'on a, à l'intérieur de~$C$,

\[
\Pow{f}{(\nu)}(x)
  = \frac{\nu!}{2\pi i} \int_C \frac{f(z)\, dz}{\Pow{(z-x)}{\nu+1}}.
\EqnTag{I}{I}{7}
\]

Prenons maintenant un point quelconque,~$a$, intérieur à~$C$ et distinct de~$x$, et posons
\[
\frac{1}{z-x} \equiv \frac{1}{z-a - (x-a)}
  = \sum_{0}^{n-1}
    \frac{\Pow{(x-a)}{\nu}}{\Pow{(z-a)}{\nu+1}}
    + \Pow{\left(\frac{x-a}{z-a}\right)}{n} \frac{1}{z-x}.
\]

La formule~\Eref{I}{I}{6} deviendra, en tenant compte de l'égalité~\Eref{I}{I}{7},
\[
f(x) = \sum_{0}^{n-1}
  \frac{\Pow{f}{(\nu)}(a)}{\nu!} \Pow{(x-a)}{\nu}
  + \frac{1}{2\pi i} \int_C
    \Pow{\left(\frac{x-a}{z-a}\right)}{n} \frac{f(z)}{z-x}\,dz.
\EqnTag{I}{I}{8}
\]

Soient $M$ le maximum de~$\Abs{f(z)}$ sur~$C$, $S$~la longueur totale de ce contour, $R$~la plus courte distance du point~$a$ à~$C$, $R'$~un nombre positif inférieur à~$R$, et supposons $\Abs{x-a}\leqq R'$. Le dernier terme de l'égalité ci-dessus aura son \Example{51}module inférieur à
\[
\frac{MS}{2\pi(R - R')} \Pow{\left(\frac{R'}{R}\right)}{n},
\]
et comme cette quantité s'annule lorsque~$n$ croît indéfiniment, on arrive à cette conclusion que, pour $\Abs{x-a}\leqq R'$, la fonction~$f(x)$ est représentée par son \emph{développement de Taylor}
\[
f(x) = \sum_{0}^{\infty} \frac{\Pow{f}{\nu}(a)\Sic{1}}{\nu!}
  \Pow{(x-a)}{\nu}.
\]

Comme $R'$ était un nombre quelconque inférieur à~$R$ et~$C$ un contour quelconque compris dans~$T$, cette égalité subsiste dans le cercle de centre~$a$ et tangent intérieurement au contour de~$T$\footnotemark\footnotetext{Cauchy a établi pour la première fois ce théorème dans son \textit{Mémoire sur la Mécanique céleste et sur un nouveau calcul appelé Calcul des limites}, qu'il présenta à l'Académie de Turin le 11~octobre 1831, et dont un résumé fut inséré la même année dans le \textit{Bulletin de Férussac}, t.~XV, p.~260--269. La partie la plus importante de ce travail, qui marque un des plus grands progrès qui aient jamais été réalisés dans l'Analyse, se trouve reproduite dans le Tome~II des \textit{Exercices d'Analyse} (1841).

Quant aux formules \Eref{I}{I}{6} et~\Eref{I}{I}{7}, il y avait longtemps que Cauchy les avait tirées du calcul des résidus, dans le cas particulier où le contour~$C$ se réduit à un cercle de rayon \emph{un}. \emph{Voir}, par exemple, \textit{Bulletin de la Société Philomathique}, 1822; \textit{Annales de Gergonne}, t.~XVII, p.~114, et un article de la première année (1826) des \textit{Exercices de Mathématiques} (\textit{Œuvres}, série~II, t.~VI, p.~270--271).

D'ailleurs, ces formules avaient déjà été remarquées par d'autres auteurs, notamment par Frullani et Poisson, qui y étaient arrivés \emph{en partant de la série de Taylor}. Mais, dans cet ordre d'idées, on doit surtout citer Parseval, auteur peu connu de notre temps, mais dont les travaux vraiment remarquables: \emph{Méthode générale pour sommer, par le moyen des intégrales définies, la suite donnée par Lagrange, et Mémoire sur les séries et sur l'intégration complète d'une équation aux différences partielles linéaires du second ordre, à coefficients constants} (\textit{Mémoires présentés par divers savants}, série~I, t.~I, 1806) ont exercé une grande influence sur les analystes du commencement du siècle dernier, et tout particulièrement sur Cauchy (\emph{voir}, par exemple, \textit{Œuvres}, série~II, t.~VI, p.~275).

Les remarques qui précèdent pourront servir à compléter ou à corriger, sur différents points, les intéressants articles que vient de publier M.~Stäckel sur l'histoire de la Théorie des fonctions (\textit{Bibliotheca Mathematica}, série~III, t.~I, p.~109--128 et t.~II, p.~111--121).}.

\Paragraph[\Pg{10}]{5.} Passons au \emph{théorème de Laurent}. Nous supposons la fonction~$f(z)$ uniforme et holomorphe à l'intérieur et sur le contour de la \Example{16}couronne comprise entre deux cercles concentriques, $C$ et~$c$, de centre~$a$. Prenons dans cette couronne un point arbitraire,~$x$, et joignons $C$~et~$c$ par une coupure ne passant pas par ce point. On aura un domaine simplement connexe où $f(z)$~est holomorphe, contour compris, et l'on pourra donc appliquer la formule~\Eref{I}{I}{6} en y étendant l'intégrale au contour complet de ce domaine. Or, comme~$f(z)$ est uniforme dans la couronne envisagée, les intégrales relatives aux deux bords de la coupure se détruisent, de sorte que nous trouvons
\[
f(x)=
\frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\, dz -
\frac{1}{2\pi i}\int_c \frac{f(z)}{z-x}\, dz,
\]
les contours $C$ et~$c$ étant tous deux parcourus dans le sens direct.

En raisonnant comme ci-dessus, on trouve d'abord \emph{pour tout point~$x$ intérieur au cercle~$C$},
\[
\frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\,dz
  = \sum^{\infty}_0 A_\nu \Pow{(x-a)}{\nu},
\]
\Pg{11} avec
\[
A_\nu = \frac{1}{2\pi i}\int_L \frac{f(z)\, dz}{\Pow{(z-a)}{\nu+1}}.
\]

En vertu du théorème de la \Pgref{page}{8}, il est permis de prendre pour contour d'intégration dans cette dernière intégrale, soit l'une des \Example{10}circonférences $C$ et~$c$, soit une courbe fermée quelconque,~$L$, intérieure à~$C$ et enveloppant~$c$, et ne se coupant pas elle-même.

D'autre part, en écrivant
\[
-\frac{1}{z-x} \equiv \frac{1}{x-a-(z-a)}
  = \sum^n_1 \frac{\Pow{(z-a)}{\nu-1}}{\Pow{(x-a)}{\nu}}
    + \Pow{\left( \frac{z-a}{x-a} \right)}{n} \frac{1}{x-z},
\]
et en observant que, si $\Abs{x-a}$ est supérieur au rayon du cercle~$c$, l'intégrale
\[
\frac{1}{2\pi i}\int_c
  \Pow{\left( \frac{z-a}{x-a} \right)}{n} \frac{f(z)\, dz}{x-z}
\]
s'évanouit pour $n = \infty$, on trouve le développement
\[
-\frac{1}{2\pi i}\int_c\frac{f(z)}{z-x}\, dz
  = \sum^{\infty}_1 \frac{B_\nu}{\Pow{(x-a)}{\nu}},
\]
où
\[
B_\nu = \frac{1}{2\pi i}\int_L f(z)\Pow{(z-a)}{\nu-1}\,dz,
\EqnTag{I}{I}{9}
\]
et qui reste valable \emph{pour tout point~$x$ extérieur au cercle~$c$}.

On aura, dès lors, dans la couronne comprise entre $C$ et~$c$,
\[
f(x) = \sum^{\infty}_0 A_\nu \Pow{(x-a)}{\nu}
     + \sum^{\infty}_1 \frac{B_\nu}{\Pow{(x-a)}{\nu}},
\EqnTag{I}{I}{10}
\]
égalité qui constitue précisément le théorème de Laurent.

\Paragraph{6.} Admettons, en particulier, que la fonction~$f(z)$ est uniforme et holomorphe pour tout point du cercle~$C$, excepté le centre~$a$. Le raisonnement qui précède restera vrai quelque petit qu'on prenne le rayon du cercle~$c$, et les valeurs des coefficients $A_\nu$, $B_\nu$ seront toujours les mêmes. Donc, la fonction~$f(x)$ sera représentée par le développement~\Eref{I}{I}{10} pour tout point~$x$ intérieur à~$C$ et distinct du point~$a$.

\Pg{12} Quant au caractère que présente la fonction~$f(x)$ dans le \Example{83}voisinage du point~$a$, deux cas sont \textit{a priori} possibles: ou il existe un entier~$n$ tel que, dans le cercle~$C$, le module du produit $\Pow{(x-a)}{n}f(x)$ reste inférieur à un nombre fini,~$M$, ou bien un tel entier n'existe pas.

Considérons d'abord le premier cas, et admettons que~$n$ est précisément le plus petit entier satisfaisant à la condition indiquée. En faisant $\nu = n + k$ et en prenant pour contour d'intégration un cercle de centre $a$ et de rayon $r$, on déduit de l'égalité~\Eref{I}{I}{9}
\[
\Abs{B_{n+k}} < M\, \Pow{r}{k},
\]
et, comme $M\,\Pow{r}{k}$ s'annule avec~$r$, pour $k\geqq 1$, tandis que les valeurs des coefficients~$B$ ne dépendent pas de~$r$, il en résulte que $B_{n+1} = B_{n+2} = \dotsb = 0$. Donc, le développement~\Eref{I}{I}{10} ne comprend qu'\textit{un nombre fini de termes à puissances négatives}\footnotemark\footnotetext{Cf.~\textit{Œuvres de Cauchy}, série~I, t.~XI, 1851, p.~384.}:
\[
f(x) = \frac{B_n}{\Pow{(x-a)}{n}\vphantom{\Pow{(x-a)}{n-1}}} +
       \frac{B_{n-1}}{\Pow{(x-a)}{n-1}}+ \dotsb +
       \frac{B_1}{x-a}
     + \sum^{\infty}_0 A_{\nu}\Pow{(x-a)}{\nu}.
\]
On aura d'ailleurs $B_n\neq 0$, sans quoi le produit $\Pow{(x-a)}{n-1}f(x)$ resterait fini dans le voisinage du point~$a$, contrairement à l'hypothèse.~--- On dit, dans ce cas, que le point~$a$ est \textit{un \Example{62}pôle d'ordre}~$n$ pour la fonction~$f(x)$.

Inversement, si~$a$ est un pôle de~$f(x)$, il existe évidemment un entier~$n$ jouissant de la propriété indiquée plus haut. Donc, dans le cas où un tel entier n'existe pas, la \Example{55}partie fractionnaire du développement~\Eref{I}{I}{10} comprendra une infinité de termes, et réciproquement. Alors, le point~$a$ est dit \textit{\Example{59}point \Example{60}singulier essentiel} pour la fonction donnée.

Le coefficient~$B_1$ de la première puissance négative dans le développement~\Eref{I}{I}{10} s'appelle \textit{le résidu de la fonction~$f(x)$ relatif au point singulier $x = a$}\footnotemark\footnotetext{Ce terme a été employé par Cauchy pour la première fois, à ce qu'il semble, dans un Mémoire présenté à l'Académie des Sciences le 28~décembre 1825 (voir p.~XIII de l'analyse des travaux de l'Académie pendant l'année 1825, par Fourier), puis dans les \textit{Exercices de Mathématiques}. Mais la notion de résidu est au fond identique à celle d'\textit{intégrale singulière} que Cauchy avait introduite dans son Mémoire de 1814, et qui se trouve exposée avec beaucoup de précision dans ses \textit{Leçons sur le Calcul infinitésimal} de l'année 1823 (\textit{Œuvres}, série~II, t.~IV 34\ieme{}~leçon).

Cauchy est bien des fois revenu sur les notions fondamentales du Calcul des résidus, cherchant à les préciser et à les simplifier autant que possible. \textit{Voir}, en particulier, \textit{Œuvres}, série~I, t.~XI, 1851, p.~306--314; t.~XII, 1855, p.~300--301 et 1857, p.~433--444.}. D'après~\Eref{I}{I}{9}, on a
\[
B_1 =\frac{1}{2\pi i} \int_L f(z)\, dz,
\]
\Pg{13} $L$ étant un contour fermé simple intérieur à~$C$ et enveloppant le point~$a$. Si $a$~est un \Example{61}pôle simple, on aura aussi cette autre définition:

\[
B_1 = \lim_{x=a}(x-a)f(x).
\]

Remarquons encore que le résidu~$B_1$ s'évanouit si~$f(z)$ est la dérivée d'une fonction qui reste uniforme dans le voisinage du point~$a$, ce qui résulte immédiatement de l'égalité~\Eref{I}{I}{5}, \Pgref{page}{6}.

\Paragraph{7.} Supposons maintenant la fonction~$f(x)$ holomorphe et uniforme dans la région du plan qui est extérieure à un certain cercle~$c$ ayant l'origine comme centre. On aura \textit{pour tout point de cette région}
\[
f(x) = \sum^{\infty}_0 A_\nu \Pow{x}{\nu}
     + \sum^{\infty}_1 \frac{B_\nu}{\Pow{x}{\nu}}
\EqnTag{I}{I}{11}
\]
avec
\[
A_{\nu} = \frac{1}{2\pi i}\int_L \frac{f(z)}{\Pow{z}{\nu+1}}\, dz, \qquad
B_{\nu} = \frac{1}{2\pi i}\int_L f(z) \Pow{z}{\nu-1}\, dz,
\]
$L$ étant un contour fermé simple enveloppant le cercle~$c$. En effet, en vertu du théorème de Laurent, cette égalité a lieu dans la couronne comprise entre~$c$ et un cercle concentrique~$C$, enveloppant le contour~$L$ et d'ailleurs aussi grand qu'on voudra.

Nous avons ici encore à distinguer deux cas:

Admettons d'abord qu'il existe un entier~$n$ tel que le module $\Abs{\Pow{z}{-n}f(z)}$ reste inférieur à une \Example{48}limite finie, quelque grand que soit~$\Abs{z}$, et soit d'ailleurs $n$ le plus petit entier satisfaisant à cette condition. On en conclut, par un raisonnement analogue à celui du \no\Sref{6}, $A_{n+1}=A_{n+2}=\dotsb =0$, $A_{n}\neq 0$, de sorte que~$\Pow{x}{n}$ est \Pg{14} la puissance la plus élevée de~$x$ qui figure dans le développement~\Eref{I}{I}{11}. On convient de dire, dans ce cas, que \textit{le \Example{57}point à l'infini est pour~$f(x)$ un pôle d'ordre~$n$}. Si, en particulier, $\Abs{f(z)}$ reste au-dessous d'une limite finie, à partir d'une certaine valeur de~$\Abs{z}$, le développement~\Eref{I}{I}{11} ne comprendra aucune puissance positive de~$x$; alors \textit{la fonction~$f(x)$ est holomorphe à l'infini}.

Dans le cas où il n'existe pas d'entier~$n$ vérifiant la condition indiquée, le développement~\Eref{I}{I}{11} comprendra au contraire une infinité de termes à puissances positives, et le point à l'infini est dit \textit{point singulier essentiel} pour~$f(x)$.

On convient d'appeler \textit{résidu de la fonction~$f(x)$ relatif au point~$\infty$} l'expression

\[
-B_1 = \frac{1}{2\pi i}\int_L f(z)\, dz,
\]
l'intégrale étant prise le long du contour~$L$ dans le sens \textit{indirect} par rapport à l'origine ou, ce qui revient au même, dans le sens direct par rapport au point~$\infty$. Remarquons que \textit{ce résidu est nul dans le cas où le produit $z\,f(z)$ \Example{80}tend uniformément vers zéro avec~$\smfrac{1}{z}$}, c'est-à-dire où l'inégalité $\Abs{z\,f(z)} < \eps$, quelque petit qu'on se donne~$\eps$, est vérifiée dès que~$\Abs{z}$ dépassera une certaine limite finie. En effet, en prenant pour contour~$L$ un cercle ayant l'origine comme centre et dont le rayon est supérieur à cette même limite, on trouvera $\Abs{B_1} < \eps$, d'où il suit $B_1 = 0$.

\Paragraph{8.} Soit une fonction analytique~$f(z)$ qui, dans un domaine donné à connexion simple, est uniforme et ne présente qu'un nombre fini de points singuliers, $a_1$,~$a_2$, $\dots,~a_n$, en étant d'ailleurs holomorphe sur le contour~$C$ de ce domaine. Entourons les points~$a$ de petites courbes fermées, $c_1, c_2, \dots, c_n$, extérieures les unes aux autres mais intérieures à~$C$, et joignons chacune de ces courbes avec~$C$ par une coupure. Un raisonnement analogue à celui du \no\Sref{5} nous donnera
\[
\frac{1}{2\pi i} \int_C f(z)\, dz
  = \sum_1^n \frac{1}{2\pi i} \int_{c_\nu} f(z)\, dz,
\]
tous les contours étant parcourus dans le sens direct. Or le second \Pg{15} membre est égal à la somme des résidus de la fonction~$f(z)$ relatifs à ses points singuliers intérieurs au contour~$C$, et, en désignant avec Cauchy cette somme par $\residuesum_C\bigl(f(z)\bigr)$, on pourra donc écrire l'égalité précédente sous la forme
\[
\frac{1}{2\pi i} \int_C f(z)\, dz = \residuesum_C \bigl(f(z)\bigr).
\EqnTag{I}{I}{12}
\]
C'est la formule sur laquelle repose tout le calcul des résidus\footnotemark\footnotetext{Sous cette forme générale, la formule~\Eref{I}{I}{12} a été établie par Cauchy dans le Mémoire du 27~novembre 1831 et publiée la même année dans le \textit{Bulletin de Férussac} (Cf.~la note \Pgref{p.}{7}).}.

Dans le cas où la fonction~$f(z)$ est uniforme et holomorphe dans la région extérieure au contour~$C$, le premier membre de~\Eref{I}{I}{12} est égal au résidu de cette fonction au point~$\infty$ pris avec le signe \textit{moins}, d'où cette proposition:

\Theorem{I.I.5}{La somme de tous les résidus d'une fonction analytique, uniforme dans tout le plan et n'ayant qu'un nombre fini de points singuliers, est égale à zéro.}

\par\addvspace{6pt plus 2pt}

Soit, en particulier, une fonction~$f(z)$, holomorphe dans tout le plan et dont le module reste inférieur à une certaine quantité finie, quel que soit~$z$, et considérons l'expression
\[
F(z) \equiv \frac{f(z)}{(z-x)(z-y)}\ \raisebox{0.3ex}{,}
\]
$x$ et~$y$ étant deux points distincts pris au hasard. Comme $z\,F(z)$ tend uniformément vers zéro avec~$\smfrac{1}{z}$, le résidu de~$F(z)$ à l'infini est égal à zéro, d'après la remarque faite \Pgref{page}{14}. En vertu de la proposition ci-dessus, il en est donc de même de la somme des résidus de~$F(z)$ relatifs aux points $x$ et~$y$ et, comme cette somme s'écrit $\smfrac{f(x)-f(y)}{x-y}$, il en résulte $f(x)=f(y)$. Donc \textit{la fonction~$f(z)$ se réduit à une constante}\footnotemark\footnotetext{Cf.~\bsc{Cauchy}, \textit{Œuvres complètes}, série~I, t.~VIII.\ 1844, p.~366--375. Dans cette Note, Cauchy démontre également qu'une fonction~$f(z)$, holomorphe dans tout le plan et telle qu'on ait $\Abs{\fnfrac{f(z)}{\Pow{z}{n}}} < M$ à partir d'une certaine valeur de~$\Abs{z}$, se réduit à un polynome d'un degré~$\leqq n$. Plus tard (\textit{Ibid}.,\ t.~XI, 1851, p.~376--380), il a tiré de la formule~\Eref{I}{I}{13} du texte l'expression générale d'une fonction uniforme n'ayant qu'un nombre fini de points singuliers, et montré, en particulier, que toute fonction n'ayant d'autres singularités que des pôles se réduit à une fraction rationnelle.}.

\Pg{16} En reprenant les hypothèses et les notations adoptées au début de ce numéro, appliquons maintenant la formule~\Eref{I}{I}{12} à la fonction
\[
\frac{f(z)}{z-x}\ \raisebox{0.3ex}{,}
\]
$x$ étant un point quelconque intérieur au contour~$C$ et distinct des points $a_1$,~$a_2$, $\dotsc,~a_n$. Le résidu de cette fonction au point~$x$ est égal à~$f(x)$. Pour trouver le résidu relatif à~$a_\nu$, écrivons
\[
f(z) = G_\nu \left(\frac{1}{z - a_\nu}\right) + H_\nu(z - a_\nu),
\]
$G_\nu$ désignant la partie fractionnaire et~$H_\nu$ la \Example{54}partie entière du développement de~$f(z)$ suivant les puissances de~$z-a_\nu$. Comme~$H_\nu$ est holomorphe au point~$a_\nu$, on voit d'abord que $\smfrac{f(z)}{z-x}$ aura en ce point le même résidu que l'expression
\[
\Phi (z) \equiv \frac{1}{z-x} G_\nu \left(\frac{1}{z - a_\nu}\right).
\]
Or celle-ci n'a d'autres points singuliers que $z = x$ et~$z = a_\nu$, et, comme $z\,\Phi(z)$ tend uniformément vers zéro avec~$\smfrac{1}{z}$, son résidu à l'infini est nul. En vertu de la proposition démontrée \Pgref{page}{15}, le résidu cherché est donc égal au résidu de~$\Phi(z)$ au point~$x$ pris avec le signe \textit{moins}, c'est-à-dire à $-G_\nu \left(\smfrac{1}{x - a_\nu}\right)$, et par suite la formule~\Eref{I}{I}{12} nous donnera
\[
f(x) = \sum^n_1 G_\nu \left( \frac{1}{x - a_\nu} \right)
     + \frac{1}{2\pi i} \int_C \frac{f(z)}{z-x}\, dz,
\EqnTag{I}{I}{13}
\]
autre formule fondamentale du Calcul des résidus dont Cauchy a fait un usage continuel dans ses recherches.

\Paragraph{9.} Nous devons rappeler le principe fondamental du \Pg{17} prolongement analytique, dont nous aurons constamment à faire usage dans cet Ouvrage.

\Theorem{I.I.6}{Si les fonctions $f_1(x)$ et~$f_2(x)$ sont holomorphes dans une aire connexe~$T$, et si l'égalité $f_1(x)=f_2(x)$ est vérifiée sur un segment de courbe arbitrairement petit~$\gamma$ intérieur à~$T$, elle subsistera pour tout point de cette aire\footnotemark\footnotetext{Dans une Note de Cauchy du 17~février 1845 (\textit{Œuvres}, série~I, t.~IX, p.~39) on trouve le principe en question énoncé en ces termes:

\par\addvspace{6pt plus 2pt}

\Theorem{I.I.7}{Supposons que deux fonctions de~$x$ soient toujours égales entre elles pour des valeurs de~$x$ très voisines d'une valeur donnée. Si l'on vient à faire varier~$x$ par degrés insensibles, ces deux fonctions seront encore égales tant qu'elles resteront l'une et l'autre fonctions continues de~$x$ \emph{(c'est-à-dire \emph{holomorphes}, d'après la terminologie actuelle)}.}

\par\addvspace{6pt plus 2pt}

Cauchy avait été conduit à ce résultat, qu'il énonce d'ailleurs aussi pour les fonctions de plusieurs variables, en généralisant une proposition établie par Cellérier, dans une \textit{Note relative à la théorie des imaginaires}, qui semble n'avoir jamais été publiée (Cf.~le Rapport de Cauchy, \textit{Œuvres}, série~I, t.~VIII, 1844, p.~160--162).

Cependant Cauchy n'a pas tiré d'applications de son principe, et c'est à Riemann et à Weierstrass que revient l'honneur d'avoir les premiers mis en évidence l'importance et la fertilité de la notion de prolongement analytique.}.}

D'un point~$a$ du segment~$\gamma$ comme centre, décrivons un cercle~$C$ ayant pour rayon la plus courte distance de ce point au contour de l'aire~$T$. À l'intérieur de ce cercle, les fonctions $f_1(x)$ et~$f_2(x)$ sont représentées par leurs développements de Taylor:
\[
f_1(x) = \sum \Pow{A}{(1)}_\nu \Pow{(x-a)}{\nu}, \quad
f_2(x) = \sum \Pow{A}{(2)}_\nu \Pow{(x-a)}{\nu}.
\]
Je dis que ces développements sont identiques, c'est-à-dire que l'on a $\Pow{A}{(1)}_\nu = \Pow{A}{(2)}_\nu$ pour chaque indice~$\nu$.

Supposons, en effet, qu'il n'en soit pas ainsi, et soit~$n$ le plus petit entier pour lequel l'égalité précédente n'ait pas lieu. On aurait, en posant pour abréger $\Pow{A}{(1)}_\nu - \Pow{A}{(2)}_\nu = A_\nu$,
\[
f_1(x) - f_2(x)
  = \Pow{(x-a)}{n} \bigl[A_n + A_{n+1}(x-a) + \dots\bigr] \quad (A_n \neq 0),
\]
et l'on pourrait donc trouver un nombre positif~$r$ assez petit pour que cette différence ne s'annule pour aucun point du domaine $0<\Abs{x-a}<r$. Or ceci est impossible, puisque le domaine dont il s'agit renferme une partie du segment~$\gamma$. \Pg{18}

On a donc $f_1(x) = f_2(x)$ pour tout point du cercle~$C$. En prenant maintenant un point quelconque~$b$ intérieur à~$C$, on démontre par le même raisonnement que cette égalité subsiste dans le cercle ayant~$b$ pour centre et tangent intérieurement au contour de~$T$ et, en continuant ce procédé, on arrivera évidemment à l'établir pour un point quelconque de l'aire~$T$.

\Paragraph{10.} En terminant ce Chapitre, nous démontrerons un théorème général dû à Weierstrass\footnote{ \textit{Monatsberichte der Akademie der Wissenschaften zu Berlin}, 1880.} et qui joue un rôle très important dans la théorie des fonctions:

\Theorem{I.I.8}{Soit une suite indéfinie de fonctions analytiques, $u_1(x),~u_2(x),~\dotsc$, holomorphes dans une aire connexe~$T$ et sur son contour~$C$, et supposons que la série
\[
F(x) = u_1(x) + u_2(x) + \dotsb + u_{\nu}(x) + \dotsb
\EqnTag{I}{I}{14}
\]
\Example{82}converge uniformément sur~$C$\footnote{ Cette condition implique que, ayant fixé un nombre positif arbitrairement petit~$\eps$, on pourra trouver un entier~$n$ tel qu'on ait
\[
\Abs{\sum^{n+p}_n u_{\nu}(x)} < \eps
\]
pour tout point du contour~$C$, et quel que soit l'entier positif~$p$. Or on sait, par une propriété bien connue des fonctions analytiques, que la plus grande valeur que prend le premier membre de cette inégalité sur le contour~$C$ est supérieure à sa valeur en un point quelconque intérieur à ce contour. Il en résulte que, si la série~\Eref{I}{I}{14} est uniformément convergente sur le contour~$C$, elle l'est aussi dans tout le domaine~$T$, contour compris.} ; la somme~$F(x)$ de cette série représentera une fonction analytique holomorphe dans le domaine~$T$, et la dérivée d'un ordre quelconque de cette fonction s'obtiendra en faisant la somme des dérivées du même ordre de chaque terme de la série.}

\par\addvspace{6pt plus 2pt}

La formule~\Eref{I}{I}{6} nous donne, pour tout point~$x$ intérieur à~$C$ et pour chaque indice~$\nu$,
\[
u_{\nu}(x) = \frac{1}{2\pi i}\int_C\frac{u_{\nu}(z)}{z-x}\, dz,
\]
et, comme l'intégrale d'une série uniformément convergente est \Pg{19} égale à la somme des intégrales de chacun de ses termes, on en déduit immédiatement que la série~\Eref{I}{I}{14} converge au point~$x$ et que sa somme est donnée par l'égalité
\[
F(x) = \frac{1}{2\pi i}\int_C\frac{F(z)}{z-x}\, dz,
\EqnTag{I}{I}{15}
\]
dont le second membre représente bien une fonction analytique de la variable~$x$ qui est holomorphe dans le domaine~$T$.

La seconde partie du théorème se démontre de même en partant de la formule~\Eref{I}{I}{7} qui nous donne, pour tout point~$x$ intérieur à~$C$,
\[
\Pow{u}{(n)}_{\nu}(x)
  = \frac{n!}{2\pi i} \int_C \frac{u_{\nu}(z)\, dz}{\Pow{(z-x)}{n+1}}.
\]
En effet, on en déduit l'égalité
\[
\sum^{\infty}_{\nu=1} \Pow{u}{(n)}_{\nu}(x)
  = \frac{n!}{2\pi i} \int_C \frac{F(z)\,dz}{\Pow{(z-x)}{n+1}},
\]
dont le second membre, d'après~\Eref{I}{I}{15}, est bien égal à~$\Pow{F}{(n)}(x)$.

On se convainc d'ailleurs aisément que la série figurant au premier membre de cette dernière égalité est uniformément convergente dans toute aire intérieure au domaine~$T$ et n'ayant aucun point commun avec son contour.

\setcounter{footnote}{0}\PaperStart{3}{Chapitre II. Applications diverses du calcul des résidus}
\PartTitle{\Pg{20}Chapitre~II.}{Applications diverses du calcul des résidus}
\Sect{II-1}{I.}{Fonctions symétriques des racines d'une équation. Développement des fonctions implicites.}{I. Fonctions symétriques des racines d'une équation. Développement des fonctions implicites}

\Paragraph{11.} Soit une fonction analytique,~$f(x)$, uniforme et n'ayant d'autres singularités que des pôles dans un domaine donné~$T$, holomorphe et différente de zéro sur le contour~$C$ de ce domaine.

Le nombre des pôles intérieurs à~$T$ est nécessairement fini, car, dans le cas contraire, ils admettraient au moins un point limite faisant partie de~$T$, et qui serait pour~$f(x)$ un point singulier d'un caractère autre que les pôles. Nous désignerons les pôles en question par $b_1,~b_2, \dotsc,~b_\nu$, et leurs ordres par $\beta_1,~\beta_2, \dotsc,~\beta_\nu$.

On voit de même que la fonction~$f(x)$, à moins qu'elle ne soit identiquement nulle, ne saurait avoir dans~$T$ qu'un nombre fini de zéros, $a_1,~a_2, \dotsc,~a_\mu$; soient $\alpha_1,~\alpha_2, \dotsc,~\alpha_\mu$ leurs ordres.

Considérons le quotient~$\smfrac{f'(x)}{f(x)}$. C'est évidemment une fonction holomorphe en tout point de~$T$ distinct des points $a$ et~$b$. Dans le voisinage du point~$a_k$, on aura\footnote{ Nous désignons par~$\mathfrak{P}(t)$ une série entière qui converge dans un certain voisinage de la valeur $t=0$, et qui d'ailleurs n'est pas la même dans les diverses égalités ci-dessus.}
\[
f(x) = A\Pow{(x-a_k)}{\alpha_k}\, \bigl[1 + (x-a_k)\mathfrak{P}(x-a_k)\bigr],
\]
$A$~étant une constante non nulle; il en résulte
\[
\frac{f'(x)}{f(x)} = \frac{\alpha_k}{x-a_k} + \mathfrak{P}(x-a_k).
\]
\Pg{21} Un calcul analogue nous donne, dans le voisinage du point~$b_k$,
\[
\frac{f'(x)}{f(x)} = -\frac{\beta_k}{x-b_k} + \mathfrak{P}(x-b_k).
\]

Cela posé, soit~$F(x)$ une fonction quelconque, holomorphe dans~$T$ et sur~$C$. D'après les égalités ci-dessus, les résidus de l'expression $F(x)\smfrac{f'(x)}{f(x)}$ relatifs aux points $a_k$ et~$b_k$ seront respectivement égaux à $\alpha_k F(a_k)$ et à $-\beta_k F(b_k)$, et la formule~\Eref{I}{I}{12}, \Pgref{page}{15}, nous permet donc d'écrire ce résultat:
\[
  \sum_1^{\mu} \alpha_k F(a_k)
- \sum_1^{\nu} \beta_k  F(b_k)
= \frac{1}{2\pi i} \int_C F(x)\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{1}
\]

Si, en particulier, la fonction $f(x)$ est holomorphe dans le domaine~$T$ et n'y admet que des zéros simples, $x_1,~x_2, \dotsc,~x_m$, on aura
\[
F(x_1) + F(x_2) + \dotsb + F(x_m)
= \frac{1}{2\pi i} \int_C F(x)\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{2}
\]
Cette formule restera d'ailleurs valable dans le cas où~$f(x)$ présente des zéros multiples, si, comme nous le ferons dès à présent, on convient d'écrire, dans la suite $x_1,~x_2, \dotsc,~x_m$, chaque zéro autant de fois que l'indique son ordre\footnote{La formule~\Eref{II}{I}{2} a été donnée par Cauchy, pour le cas où le contour~$C$ est un rectangle ou s'y ramène par une transformation bi-uniforme des coordonnées, dans le \textit{Journal de l'École Polytechnique}, Cahier~XIX, 1823, p.~580. \textit{Voir} aussi \textit{Œuvres de Cauchy}, série~II, t.~VI, 1826, p.~401--421. Mais les idées de Cauchy sur ce sujet remontent, à ce qu'il semble, à un Mémoire \textit{Sur la résolution des équations par le moyen des intégrales définies}, qu'il avait présenté à l'Académie le 22~novembre 1819, mais qui n'a pas été publié.}.

\Paragraph{12.} Pour $F(x) = 1$, la formule~\Eref{II}{I}{1} s'écrit
\[
\sum_1^\mu \alpha_k - \sum_1^{\nu} \beta_k
  = \frac{1}{2\pi i} \int_C \frac{f'(x)}{f(x)}\, dx.
\]
Soient $R$ et~$\Phi$ le module et l'\Example{2}argument de la fonction~$f(x)$, de sorte \Pg{22} que $f(x) = R\,\Pow{e}{i \Phi}$; on aura
\[
\frac{f'(x)}{f(x)}\, dx = \frac{df(x)}{f(x)}
                        = \frac{dR}{R} + i\, d\Phi
                        = d\log R + i\, d\Phi,
\]
et, par suite,
\[
  \frac{1}{2\pi i} \int_C \frac{f'(x)}{f(x)}\, dx
= \frac{1}{2\pi i} \int_C d\log R + \frac{1}{2\pi} \int_C d\Phi.
\]
Or le premier terme de cette somme est nul, puisque la fonction~$\log R$ est uniforme sur~$C$, et le second terme est égal à $\smfrac{\Delta\Phi}{2\pi}$, en désignant par $\Delta\Phi$ l'accroissement total que reçoit l'argument~$\Phi$ lorsque le point~$x$ décrit le contour~$C$ dans le sens direct. Nous arrivons donc au théorème suivant, qui joue un rôle important en Analyse, et qu'on peut d'ailleurs établir d'une manière élémentaire:

\Theorem{II.I.1}{Si une fonction~$f(x)$ est uniforme et ne présente d'autres singularités que des pôles dans un domaine donné~$T$, en étant d'ailleurs holomorphe et différente de zéro sur son contour~$C$, l'accroissement que reçoit l'argument de cette fonction lorsque le point~$x$ décrit le contour~$C$ dans le sens direct est égal au produit de~$2\pi$ par la différence entre le nombre de ses zéros et le nombre de ses pôles compris dans~$T$, chaque zéro et pôle étant compté autant de fois que l'indique son ordre.}

\par\addvspace{6pt plus 2pt}

On en déduit cet autre théorème, qui rend également de grands services dans diverses questions d'Analyse:

\Theorem{II.I.2}{Soient deux fonctions, $f(x)$ et~$\varphi(x)$, uniformes et holomorphes dans un domaine~$T$ et sur son contour~$C$, et admettons d'ailleurs que~$f(x)$ ne s'annule pas sur~$C$; si l'inégalité
\[
\Abs{\frac{\varphi(x)}{f(x)}} < 1
\]
est vérifiée pour tout point du contour~$C$, les fonctions $f(x)$~et $f(x) + \varphi(x)$ ont le même nombre de zéros dans le domaine~$T$.}

\par\addvspace{6pt plus 2pt}

Écrivons, en effet,
\[
f(x) + \varphi(x) = f(x)\psi(x),
\]
\Pg{23} d'où
\[
\psi(x) = 1 + \frac{\varphi(x)}{f(x)}.
\]
Lorsque le point~$x$ parcourt le contour~$C$, le point dont l'\Example{1}affixe est égal à~$\psi(x)$ décrit une courbe fermée qui, en vertu de l'inégalité ci-dessus, est intérieure au cercle passant par l'origine et ayant pour centre le point $x = 1$. Quand le point~$x$ sera revenu au point de départ, l'argument de~$\psi(x)$ reprendra donc sa valeur initiale et, par conséquent, l'accroissement total de l'argument de $f(x) + \varphi(x)$ sera le même que pour la fonction~$f(x)$, d'où résulte la proposition énoncée.

\Paragraph{13.} Démontrons maintenant ce théorème:

\Theorem{II.I.3}{Les zéros d'une fonction analytique de la variable~$x$, $f(x,t)$, qui dépend d'un paramètre~$t$, et qui est continue par rapport aux deux variables $x$ et~$t$, sont eux-mêmes des fonctions continues du paramètre~$t$.}

\par\addvspace{6pt plus 2pt}

Soient $t_0$ une valeur particulière du paramètre~$t$, $x_0$~un zéro de $f(x, t_0)$ et $m$~l'ordre de ce zéro [on suppose $f(x, t_0)$ holomorphe dans le voisinage du point~$x_0$]. Il s'agit de démontrer que, pour les valeurs~$t$ peu différentes de~$t_0$, la fonction $f(x, t)$ admet précisément $m$~zéros tendant vers~$x_0$ lorsque~$t$ tend vers~$t_0$.

Du point~$x_0$ comme centre, décrivons un cercle d'un rayon~$\eps$ assez petit pour que la fonction $f(x, t_0)$ soit holomorphe et différente de zéro pour $0 < \Abs{x-x_0} \leqq \eps$. Sur la circonférence de ce cercle, le module $\Abs{f(x, t_0)}$ aura un minimum positif que nous désignerons par~$\eta$. Choisissons encore un nombre positif~$\delta$ tel que, pour $\Abs{x-x_0} = \eps$, $\Abs{t-t_0} < \delta$, on ait
\[
\Abs{f(x,t) - f(x,t_0)} < \eta
\]
et, par suite,
\[
\Abs{\frac{f(x,t) -f(x,t_0)}{f(x, t_0)}} < 1,
\]
ce qui est possible en vertu de la continuité de $f(x,t)$.

Cela posé, il résulte de la proposition établie à la fin du \no\Sref{12} que, pour $\Abs{t - t_0} < \delta$, la fonction $f(x, t)$ admet, dans le cercle $\Abs{x - x_0} < \eps$, autant de zéros que la fonction $f(x, t_0)$, c'est-à-dire \Pg{24} précisément $m$~zéros, et comme ce résultat subsiste quelque petit que soit~$\eps$, à condition qu'on prenne en même temps le nombre~$\delta$ suffisamment petit, on voit bien que ces $m$~zéros tendent vers~$x_0$ lorsque~$t$ tend vers~$t_0$, comme nous l'avions avancé.

\Paragraph{14.} On peut préciser notablement ce résultat dans le cas où la fonction $f(x,t)$ est analytique par rapport aux deux variables $x$~et $t$. En simplifiant un peu les notations précédentes, admettons que cette fonction est holomorphe tant que les variables restent comprises dans les cercles $\Abs{x} < r$, $\Abs{t} < \rho$\footnotemark\footnotetext{ Cela signifie, d'après Cauchy, que la fonction $f(x,t)$ reste continue et admet, par rapport à chacune des variables, une dérivée \emph{unique} également continue, pour toutes les valeurs $x$, $t$ comprises dans les cercles indiqués. Pour une valeur donnée~$t$ de module inférieur à~$\rho$, $f(x, t)$ est donc une fonction analytique de~$x$, holomorphe pour $\Abs{x} <r$, et \emph{vice versa}. Si $G$~et~$\Gamma$ sont des contours fermés pris dans l'intérieur des cercles $\Abs{x} =r$, $\Abs{t} =\rho$, on trouve, en appliquant deux fois de suite la formule~\Eref{I}{I}{6}, \Pgref{page}{8},
\[
f(x,t) = \frac{1}{\Pow{(2\pi i)}{2}} \int_G \int_{\Gamma}
             \frac{f(\xi,\tau)\, d\xi\, d\tau}{(\xi- x)(\tau- t)},
\]
$x$ et~$t$ étant respectivement intérieurs aux contours $G$ et~$\Gamma$. De cette égalité on conclut que, dans son domaine d'holomorphie, la fonction $f(x,t)$ possède des dérivées de tous les ordres et peut se développer en série de Taylor.}, et que l'origine est un zéro d'ordre $m$ pour $f(x,0)$.

En raisonnant comme ci-dessus, on voit d'abord qu'on peut trouver deux nombres positifs, $r'(< r)$ et $\rho'(<\rho)$, tels qu'on ait
\[
\Abs{f(x,0)} \geqq \eta\quad (>0) \quad \text{pour}
\quad \Abs{x} =r'
\]
et, d'autre part,
\[
\Abs{\frac{f(x,t) - f(x,0)}{f(x,0)}} < 1 \quad\text{pour}\quad
\Abs{x} = r',\quad \Abs{t} \leqq \rho'.
\EqnTag{II}{I}{3}
\]

On en conclut que, pour $\Abs{t} \leqq \rho'$, la fonction $f(x,t)$ est différente de zéro sur le cercle $\Abs{x} = r'$ et admet à l'intérieur de ce cercle $m$~zéros, $x_1,~x_2, \dotsc,~x_m$, qui sont des fonctions continues de~$t$ et s'annulent en même temps que~$t$.

Soit maintenant $F(x, t)$ une fonction analytique quelconque des variables $x$, $t$, qui reste holomorphe pour $\Abs{x} \leqq r'$, $\Abs{t} \leqq \rho'$. Nous \Pg{25} allons démontrer que \textit{la somme}
\[
F(t) \equiv F(x_1, t) + F(x_2, t) + \dotsb + F(x_m, t)
\]
\textit{est une fonction holomorphe de~$t$ dans le cercle} $\Abs{t} <\rho'$.

Pour une valeur donnée~$t$ de module $\leqq \rho'$, $f(x,t)$ et $F(x,t)$ représentent des fonctions analytiques de~$x$ qui sont holomorphes pour $\Abs{x} \leqq r'$ et, de plus, $f(x,t)$ ne s'annule pas sur le cercle $\Abs{x} = r'$. D'après la formule~\Eref{II}{I}{2}, on aura donc l'égalité
\[
F(t) = \frac{1}{2\pi i} \int_G
           \Phi(x,t)\, dx \quad\text{pour}\quad \Abs{t} \leqq \rho',
\EqnTag{II}{I}{4}
\]
où $G$ désigne la circonférence $\Abs{x} = r'$ et $\Phi(x,t)$ l'expression
\[
\Phi(x,t) = F(x,t) \frac{f'_x(x,t)}{f(x,t)}.
\]

D'autre part, si~$x$ est l'affixe d'un point quelconque de~$G$, cette dernière expression définit une fonction analytique de~$t$ qui est holomorphe pour $\Abs{t} \leqq \rho'$, puisque, dans ces conditions, le dénominateur $f(x,t)$ est différent de zéro. Par la formule~\Eref{I}{I}{8}, \Pgref{page}{9}, on aura donc, pour $\Abs{t} < \rho'$, $\Gamma$~désignant la circonférence $\Abs{\tau} = \rho'$,
\[
\Phi(x,t) = \sum^{n-1}_0 \Pow{D}{(\nu)}_t \Phi(x,0) \frac{\Pow{t}{\nu}}{\nu!}
    + \frac{1}{2\pi i} \int_{\Gamma}
      \Pow{\left(\frac{t}{\tau}\right)}{n} \frac{\Phi(x,\tau)}{\tau-t}\, d\tau.
\EqnTag{II}{I}{5}
\]

Comme les zéros $x_1,~x_2, \dotsc,~x_m$ de $f(x,t)$ se confondent avec l'origine pour $t = 0$, les dérivées $\Pow{D}{(\nu)}_t\Phi(x,0)$ sont des fonctions holomorphes de~$x$ pour $0 < \Abs{x} \leqq r'$.

En substituant l'expression~\Eref{II}{I}{5} dans l'égalité~\Eref{II}{I}{4}, on trouve\footnote{ On remarquera que la fonction $\Phi(x,t)$ est, en vertu de nos hypothèses, continue pour $\Abs{x} = r'$, $\Abs{t} = \rho'$, de sorte que les intégrations à effectuer dans le dernier terme de la formule~\Eref{II}{I}{6} n'impliquent aucune difficulté.}
\[
F(t) = \sum^{n-1}_0 A_\nu \Pow{t}{\nu}
     + \frac{1}{\Pow{(2\pi i)}{2}} \int_G \int_{\Gamma}
       \Pow{\left(\frac{t}{\tau}\right)}{n} \frac{\Phi(x,\tau)}{\tau-t}\,dx\, d\tau,
\EqnTag{II}{I}{6}
\]
où $A_{\nu}$ désigne \textit{le résidu de $\smfrac{1}{\nu!}\Pow{D}{(\nu)}_t \Phi(x,0)$ relatif à l'origine}:
\[
A_{\nu} = \frac{1}{2\pi i}\int_G \frac{1}{\nu!} \Pow{D}{(\nu)}_t \Phi(x,0)\, dx.
\]
\Pg{26} Or le dernier terme de~\Eref{II}{I}{6} a son module inférieur à la quantité
\[
\frac{r'\rho'M}{\rho'- \Abs{t}}\, \Pow{\Abs{\frac{t}{\rho'}}}{n},
\EqnTag{II}{I}{7}
\]
$M$ étant le maximum de $\Abs{\Phi(x,\tau)}$ pour $\Abs{x} = r'$, $\Abs{\tau} = \rho'$, et comme cette quantité s'annule pour $n = \infty$, puisqu'on suppose $\Abs{t} < \rho'$, on voit que \textit{l'expression $F(t)$ est représentée dans tout le cercle $\Abs{t} <\rho'$ par le développement}
\[
F(t) = \sum^{\infty}_0 A_{\nu}\Pow{t}{\nu}.
\EqnTag{II}{I}{8}
\]
Nous avons donc démontré la proposition que nous avions en vue et trouvé en même temps une \Example{49}limite supérieure~\Eref{II}{I}{7} de l'erreur qu'on commet en arrêtant le développement~\Eref{II}{I}{8} après un terme déterminé.

En faisant $F(x, t)\equiv \Pow{x}{k}$, $k$~étant un entier positif, on conclut de la proposition ci-dessus que les sommes
\[
S_k \equiv \Pow{x}{k}_1 + \Pow{x}{k}_2 + \dotsb + \Pow{x}{k}_m
\]
sont des fonctions analytiques de~$t$, holomorphes pour $\Abs{t} <\rho'$ et s'annulant pour $t = 0$. Il en sera donc de même des coefficients des diverses puissances de~$x$ dans le développement du produit
\[
(x-x_1) (x-x_2)\dotsm (x-x_m),
\]
puisque ces coefficients sont des polynomes en $S_1,~S_2, \dotsc,~S_m$, et nous arrivons ainsi à ce théorème fondamental:

\Theorem{II.I.4}{Étant donnée une fonction analytique, $f(x,t)$, des deux variables $x$, $t$, qui est holomorphe tant que les modules de ces variables restent au-dessous de certaines limites; si l'origine est un zéro d'ordre~$m$ pour $f(x, 0)$, l'équation
\[
f(x, t) = 0
\]
admet précisément $m$~racines qui tendent vers zéro avec~$t$. Ces racines vérifient une équation de degré~$m$,
\[
\Pow{x}{m} + f_1(t)\Pow{x}{m-1} + f_2(t)\Pow{x}{m-2} + \dotsb + f_m(t) = 0,
\]
\Pg{27} dont les coefficients sont des fonctions analytiques de~$t$, holomorphes dans le voisinage de l'origine et nulles pour $t=0$\footnotemark\footnotetext{Les principaux résultats des \nos\Sref{12}--\Sref{15} ont été établis par Cauchy dans les Mémoires de l'année~1831 (Cf.~\textit{Bulletin de Férussac}, 1831, et \textit{Exercices d'Analyse}, t.~II).

\par\addvspace{6pt plus 2pt}

Vers 1860, le théorème ci-dessus, d'ailleurs sous une forme plus générale et avec des développements ultérieurs, a été retrouvé par Weierstrass qui, cependant, n'a publié ses résultats qu'en~1886, dans les \textit{Abhandlungen aus der Functionenlehre}. D'autre part, M.~Poincaré est, de son côté, arrivé au même théorème dans sa thèse: \textit{Sur les propriétés des fonctions définies par les équations aux différences partielles}, 1879. \textit{Voir} aussi É.~\bsc{Picard}, \textit{Traité d'Analyse}, t.~II, p.~243.

Cauchy est d'ailleurs à plusieurs reprises revenu sur la théorie des \Example{36}fonctions implicites, dans le but d'en simplifier les principes. \textit{Voir}, par exemple, \textit{Œuvres}, série~I, t.~IV, 1837, p.~48--60, et t.~V, 1840, p.~180--198. Dans la seconde de ces Notes se trouve (p.~193--198) une démonstration qui présente certaines analogies avec celle de Weierstrass.}.}

\Paragraph{15.} Appliquons les résultats précédents au cas où l'on a
\[
f(x,t) = x - t\varpi(x), \quad F(x,t) = F(x),
\]
les fonctions $\varpi(x)$ et~$F(x)$ étant holomorphes pour $\Abs{x}<r$. La condition~\Eref{II}{I}{3} s'écrit
\[
\Abs{\frac{t\varpi(x)}{x}} < 1\quad \text{pour}\quad
  \Abs{x} = r'(<r), \qquad \Abs{t} \leqq \rho'.
\]
Les nombres $r'$ et~$\rho'$ satisfaisant à ces conditions, comme l'on a actuellement $m = 1$, on peut conclure des résultats du \no\Sref{14} que, pour $\Abs{t}\leqq\rho'$, l'équation
\[
x - t\varpi(x) = 0
\]
admet à l'intérieur du cercle $\Abs{x}=r'$ une seule racine,~$\overline{x}$, qui est fonction holomorphe de~$t$, pour $\Abs{t} < \rho'$, et s'annule pour $t = 0$.

D'autre part, en développant l'expression
\[
\Phi(x,t) \equiv F(x) \frac{1 - t\varpi'(x)}{x - t\varpi(x)}
\]
suivant les puissances de~$t$, on trouve que le coefficient de~$\Pow{t}{\nu}$ s'écrit
\[
F(x) \left\{ \frac{\Pow{[\varpi(x)]}{\nu}}{\Pow{x}{\nu+1}}
            -\frac{\Pow{[\varpi(x)]}{\nu-1}\varpi'(x)}{\Pow{x}{\nu}}\right\}
    \equiv -\frac{1}{\nu} F(x) D_x
           \left\{ \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu} \right\},
\]
ou encore
\[
-\frac{1}{\nu} D_x
    \left\{ F(x) \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu} \right\}
  + \frac{1}{\nu} F'(x) \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu}.
\]
\Pg{28} Nous savons que le coefficient de~$\Pow{t}{\nu}$ dans le développement de la fonction~$F(\overline{x})$ est égal au résidu de cette expression à l'origine. Or, le résidu du premier terme est nul, puisque ce terme est la dérivée d'une fonction uniforme (\textit{voir} \Pgref{p.}{13}); et, d'après l'égalité~\Eref{I}{I}{7} \Pgref{page}{9}, le résidu du second terme est égal à la dérivée
\[
\frac{1}{\nu!} \Pow{D}{(\nu-1)}_x
  \Bigl\{F'(x) \Pow{[\varpi(x)]}{\nu} \Bigr\},
\]
prise pour $x=0$. En somme on aura donc, pour $\Abs{t}<\rho'$,
\[
F(\overline{x})
  = F(0) + \sum^{\infty}_1 \Pow{D}{(\nu-1)}_x
      \Bigl\{F'(x) \Pow{[\varpi(x)]}{\nu}\Bigr\}_{x=0}\,
      \frac{\Pow{t}{\nu}}{\nu!},
\]
et en particulier, pour $F(x)=x$,
\[
\overline{x}
  = \sum^{\infty}_1 \Pow{D}{(\nu-1)}_x
      \Bigl\{\Pow{[\varpi(x)]}{\nu}\Bigr\}_{x=0}\,
      \frac{\Pow{t}{\nu}}{\nu!}.
\]
Ce sont les célèbres développements établis par Lagrange.

\Paragraph{16.} En terminant cette section, nous allons déduire de la formule~\Eref{II}{I}{1} un résultat intéressant, en y faisant $F(x) = \log x$.

Prenons un cercle~$C$ ayant l'origine comme centre et de rayon~$r$, et désignons par $a_1,~a_2, \dotsc,~a_m$ les zéros et par $b_1,~b_2, \dotsc,~b_n$ les pôles de la fonction~$f(x)$ compris dans ce cercle, chaque zéro ou pôle figurant dans ces suites autant de fois que l'indique son ordre. Pour simplifier, supposons d'ailleurs $f(0)= 1$.

L'origine étant un \Example{58}point critique pour~$\log x$, nous l'exclurons de notre domaine par un petit cercle,~$c$, laissant à l'extérieur les points $a$ et~$b$; puis, en évitant toujours ces mêmes points, nous mènerons une coupure,~$L$, allant d'un point de~$c$ au point $x = r$ de~$C$. Nous obtenons ainsi un domaine simplement connexe,~$T$, dont le contour,~$S$, se compose des cercles $C$ et~$c$ et des deux bords de la coupure~$L$, et où la fonction~$\log x$ est uniforme et holomorphe. Pour tout fixer, convenons d'ailleurs de choisir, parmi les différentes \Example{5}branches de~$\log x$, celle qui prend la valeur réelle~$\log r$ au point $x = r$ du bord \textit{supérieur} de la coupure.

Cela posé, en faisant $F(x) = \log x$ et en prenant~$S$ pour contour \Pg{29} d'intégration, la formule~\Eref{II}{I}{1} nous donne
\[
\log\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}
  = \frac{1}{2\pi i} \int_S \log x\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{9}
\]
Intégrons \Example{45}par parties, en partant du point $x = r$ (du bord supérieur de la coupure~$L$); on aura
\[
\int^x_r \log x \frac{f'(x)}{f(x)}\, dx
  = \log x\log f(x) - \log r\log f(r) - \int^x_r \frac{\log f(x)}{x}\, dx.
\]
Lorsque le point~$x$, décrivant le contour~$S$ dans le sens direct, revient au point $x = r$, $\log x$~reprend sa valeur initiale~$\log r$. Quant à la fonction $\log f(x)$, laquelle peut se mettre sous la forme $\log R + i\Phi$, $R$ et~$\Phi$ étant respectivement le module et l'argument de~$f(x)$, il résulte du théorème de la \Pgref{page}{22} qu'elle prendra dans les mêmes circonstances la valeur $\log f(r) + 2\pi i(m-n)$, et l'égalité précédente deviendra donc, en divisant par~$2\pi i$,
\[
\frac{1}{2\pi i} \int_S \log x \frac{f'(x)}{f(x)}\, dx
  = (m-n) \log r - \frac{1}{2\pi i} \int_S \frac{\log f(x)}{x}\, dx.
\]

Si l'on convient de choisir pour $\log f(x)$ la détermination qui s'annule à l'origine, la fonction $\smfrac{\log f(x)}{x}$ sera holomorphe dans le cercle~$c$ et prendra la même valeur en des points correspondants situés respectivement sur les deux bords de la coupure~$L$. Il en résulte
\[
  \int_S\frac{\log f(x)}{x}\, dx
= \int_C\frac{\log f(x)}{x}\, dx
\equiv i\int^{2\pi}_0 \log f(r\,\Pow{e}{i\varphi})\, d\varphi,
\]
car l'intégrale prise sur~$c$ est nulle et les intégrales relatives aux deux bords de $L$ se détruisent; l'égalité~\Eref{II}{I}{9} devient donc
\[
\log\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}
  = (m-n)\log r - \frac{1}{2\pi} \int_0^{2\pi} \log f(r\,\Pow{e}{i\varphi})\, d\varphi,
\]
ou encore, en égalant les \Example{56}parties réelles des deux côtés,
\[
\log\Abs{\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}}
  = (m-n)\log r - \frac{1}{2\pi} \int_0^{2\pi}
        \log \Abs{f(r\,\Pow{e}{i\varphi})} d\varphi.
\]
Ce résultat constitue l'important théorème découvert par \Pg{30} M.~Jensen\footnote{\textit{Acta mathematica}, t.~XXII. C'est M.~Goursat qui a le premier rattaché ce théorème au calcul des résidus (\textit{Bulletin des Sciences mathématiques}, octobre 1902). \textit{Voir} aussi une Note récente de M.~Mittag-Leffler (\textit{Bulletin de la Société mathématique de France}, t.~XXXII).} et qui joue, en particulier, un rôle fondamental dans la théorie des \Example{33}fonctions entières.

\Sect{II-2}{II.}{Quelques applications aux fonctions méromorphes.}{II. Quelques applications aux fonctions méromorphes}

\Paragraph{17.} Soit une fonction \textit{\Example{38}méromorphe},~$f(z)$, c'est-à-dire une fonction analytique uniforme dans tout le plan et n'ayant à distance finie d'autres singularités que des pôles, et construisons de l'origine comme centre une suite illimitée de cercles
\[
c_1,\quad c_2, \quad \dotsc,\quad c_{\nu}, \quad \dotsc,
\]
qui ne passent par aucun pôle de~$f(z)$, et dont les rayons
\[
r_1,\quad r_2, \quad \dotsc,\quad r_{\nu}, \quad \dotsc,
\]
aillent en croissant indéfiniment. On aura pour chaque indice~$\nu$, en posant pour abréger $z_\nu = r_\nu \Pow{e}{i\psi}$,
\[
\residuesum_{c_\nu} \bigl(f(z)\bigr)
  = \frac{1}{2\pi i} \int_{c_\nu} f(z)\, dz
  = \frac{1}{2\pi}   \int^{2\pi}_{0} z_\nu f(z_\nu)\, d\psi.
\EqnTag{II}{II}{1}
\]

Il peut arriver que cette expression tende vers une limite finie et déterminée lorsque~$\nu$ croît indéfiniment. S'il en est ainsi, cette limite sera appelée \textit{le \Example{69}résidu intégral de la fonction}~$f(z)$ (relatif à la suite $c_1,~c_2,~\dotsc$)\footnotemark\footnotetext{\textit{Cf.~Œuvres de Cauchy}, série~II, t.~VII, 1827, p.~291--323. Dans cet article, qui est d'une remarquable précision, Cauchy donne d'ailleurs une définition plus générale du \textit{résidu intégral}, en considérant (p.~294), au lieu des cercles~$c_\nu$, un contour fermé quelconque dont la forme varie sans cesse et de manière que ses différents points s'éloignent indéfiniment de l'origine. Il utilise ainsi, dans toute sa généralité, la représentation géométrique des nombres complexes, ce qu'il n'est pas sans intérêt de noter, vu la date de cette publication.}{} et désignée par $\residuesum\bigl(f(z)\bigr)$. On aura donc, par définition,
\[
\residuesum\bigl(f(z)\bigr) = \residuesum_{c_1}
  + \left(\residuesum_{c_2} - \residuesum_{c_1}\right)
  + \left(\residuesum_{c_3} - \residuesum_{c_2}\right) + \dotsb
\EqnTag{II}{II}{2}
\]

\Pg{31} Cela posé, on tire facilement de l'égalité~\Eref{II}{II}{1} cette proposition:

\Theorem{II.II.1}{Si la condition
\[
\lim_{\nu=\infty} z_\nu f(z_\nu) = A
\EqnTag{II}{II}{3}
\]
est vérifiée uniformément pour $0 \leqq \psi \leqq 2\pi$, le résidu intégral de la fonction~$f(z)$ est égal à~$A$.}

\par\addvspace{6pt plus 2pt}

En effet, l'égalité~\Eref{II}{II}{1} nous donne
\[
\residuesum_{c_\nu} \bigl(f(z)\bigr) - A
  = \frac{1}{2\pi} \int_0^{2\pi} \bigl[z_\nu f(z_\nu) - A\bigr]\, d\psi,
\EqnTag{II}{II}{4}
\]
et, en vertu de l'hypothèse admise, on aura d'autre part, quelque petit que soit~$\eps$, $\Abs{z_\nu f(z_\nu) - A} < \eps$, dès que~$\nu$ dépassera une certaine limite. A partir de cette même limite, on aura donc aussi
\[
\Abs{\,\residuesum_{c_\nu} \bigl(f(z)\bigr) - A} < \eps,
\]
d'où résulte la proposition énoncée. Cette proposition subsiste dans le cas plus général où sont vérifiées les conditions suivantes:

\smallskip

\primo~\textit{$\Abs{z_\nu f(z_\nu)} < M$ pour tout indice~$\nu$, $M$~étant une constante.}

\secundo~\textit{La condition~\Eref{II}{II}{3} est vérifiée uniformément dans toute portion de l'intervalle $0 \leqq \psi \leqq 2\pi$ qui ne comprend pas certaines valeurs particulières $\psi_1,~\psi_2, \dotsc,~\psi_n$.}

\smallskip

En effet, si $\eps$ et~$\eta$ désignent deux nombres positifs arbitrairement petits, et si, de l'intervalle $0 \leqq \psi \leqq 2\pi$, on exclut les segments
\[
\psi_k - \eta < \psi < \psi_k + \eta \qquad (k = 1, 2, \dotsc, n),
\]
dont la longueur totale est au plus égale à~$2n\eta$, on a dans le reste de cet intervalle $\Abs{z_\nu f(z_\nu) - A} < \eps$ dès que~$\nu$ dépasse une certaine valeur~$\nu_0$. Le second membre de l'égalité~\Eref{II}{II}{4} est donc inférieur en valeur absolue à la quantité
\[
\eps + 2n\eta\, \frac{M + \Abs{A}}{2\pi}
\]
dès que $\nu > \nu_0$, et tend, par suite, vers zéro lorsque~$\nu$ croît indéfiniment.

\Pg{32} Par un raisonnement analogue, on démontre cette autre proposition dont nous aurons également à faire usage:

\Theorem{II.II.2}{Si le module du produit $z_\nu f(z_\nu)$ reste inférieur à une quantité fixe quel que soit~$\nu$, et si les conditions
\[
\begin{aligned}
  \lim_{\nu=\infty} z_\nu f(z_\nu) &= A\qquad \mathrm{pour} \\
  \lim_{\nu=\infty} z_\nu f(z_\nu) &= B\qquad \mathrm{pour}
\end{aligned}
\qquad
\begin{aligned}
  \psi_0 +       \eps &< \psi < \psi_0 +  \pi - \eps, \\[1ex]
  \psi_0 + \pi + \eps &< \psi < \psi_0 + 2\pi - \eps
\end{aligned}
\]
sont vérifiées uniformément dans les intervalles indiqués, quelque petit que soit~$\eps$, le résidu intégral de la fonction~$f(z)$ est égal à $\smfrac{1}{2}(A+B)$.}

\par\addvspace{6pt plus 2pt}

\Paragraph{18.} Comme première application, cherchons à évaluer les \textit{\Example{52}nombres de Bernoulli}, c'est-à-dire les nombres $B_1,~B_2,~\dotsc$ qui figurent dans le développement
\[
\frac{1}{\Pow{e}{z}-1} = \frac{1}{z} - \frac{1}{2}
  + \sum^{\infty}_1 \Pow{(-1)}{\nu-1} \frac{B_\nu}{(2\nu)!}\, \Pow{z}{2\nu-1}.
\EqnTag{II}{II}{5}
\]

Le coefficient $\Pow{(-1)}{k-1}\smfrac{B_k}{(2k)!}$ représente le résidu de la fonction
\[
f(z) \equiv \frac{1}{\Pow{z}{2k}}\, \frac{1}{\Pow{e}{z}-1}
\]
à l'origine. Les autres pôles de cette fonction méromorphe sont $\pm 2\pi i\nu$ ($\nu=1,~2,~\dotsc$) et les résidus correspondants $\Pow{(-1)}{k}\Pow{(2\pi\nu)}{-2k}$. Or, on constate facilement, en prenant $r_\nu = (2\nu-1)\pi$, que le module de l'expression~\Eref{II}{II}{5} reste inférieur à une quantité finie sur les cercles~$c_{\nu}$\footnotemark\footnotetext{De chacun des pôles de la fonction $\varphi(z)\equiv\fnfrac{1}{\Pow{e}{z}-1}$ comme centre, décrivons un cercle de rayon arbitrairement petit mais fixe, et désignons par~$T$ la région extérieure à ces cercles. Je dis que $\Abs{\varphi(z)}$ est inférieur à un nombre fini~$M$ pour tout point de~$T$. Soit, en effet, $a$~un nombre positif et posons $z=\tau +it$; on aura évidemment $\Abs{\varphi(z)} < \fnfrac{1}{\Pow{e}{a}-1}$ pour $\tau>a$, et $\Abs{\varphi(z)}<\fnfrac{1}{1-\Pow{e}{-a}}$ pour $\tau<-a$, et d'autre part on trouve, en tenant compte de la périodicité de~$\varphi(z)$, que $\Abs{\varphi(z)}$ aura un maximum fini dans la portion de~$T$ comprise dans la \Example{3}bande $-a\leqq\tau\leqq a$. On prendra pour $M$ la plus grande de ces trois limites.

Le nombre~$x$ étant assujetti à la condition $0 \leqq x \leqq 1$, on démontre de même que le module de la fonction $\fnfrac{\Pow{e}{xz}}{\Pow{e}{z}-1}$ reste au-dessous d'une limite finie~$M'$ dans le domaine~$T$. Ce module est, en effet, inférieur à $\fnfrac{1}{1-\Pow{e}{-a}}$ pour $\tau< -a$, inférieur à~$\Pow{e}{a}\,M$ dans la portion de~$T$ faisant partie de la bande $-a\leqq\tau\leqq a$, et, enfin, inférieur à $\fnfrac{1}{1-\Pow{e}{-a}}$ pour $\tau > a$, ce qui résulte de l'identité
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}-1} = \frac{\Pow{e}{-z(1-x)}}{1-\Pow{e}{-z}}.
\]
On pourra donc prendre $M'= \Pow{e}{a} M$.

Des remarques analogues s'appliquent à chacune des fonctions
\[
\fsec z,\quad \cosec z,\quad \tang z,\quad \cot z,\quad
\frac{\Pow{e}{xz}}{\Pow{e}{z}+1}\quad (0 \leqq x \leqq 1),\dotsc,
\]
dans les régions qu'on obtient en excluant leurs pôles par de petits cercles.}, et il en résulte que le produit $z_\nu f(z_\nu)$ tend \Pg{33} uniformément vers zéro pour $0 \leqq \psi \leqq 2\pi$ lorsque $\nu$~croît indéfiniment. D'après le \no\Sref{17}, le résidu intégral de la fonction~$f(z)$ se réduit donc à zéro et, par suite, le coefficient considéré ci-dessus est égal et de signe contraire à la somme des résidus de~$f(z)$ relatifs aux pôles $\pm 2\pi i\nu$, d'où l'on déduit
\[
B_k = \frac{2(2k)!}{\Pow{(2\pi)}{2k}} \sum^{\infty}_1 \frac{1}{\Pow{\nu}{2k}}.
\EqnTag{II}{II}{6}
\]

Par un raisonnement de tout point analogue on trouve pour les \textit{\Example{53}nombres d'Euler}, qui figurent dans l'égalité
\[
\fsec z = \sum^{\infty}_0
  \frac{E_\nu}{(2\nu)!}\, \Pow{z}{2\nu}\qquad (E_0 = 1),
\EqnTag{II}{II}{7}
\]
l'expression
\[
E_k = 2(2k)!\, \Pow{\left(\frac{2}{\pi}\right)}{2k+1}
        \sum^{\infty}_{\nu=0} \frac{\Pow{(-1)}{\nu}}{\Pow{(2\nu+1)}{2k+1}}
        \quad (k = 0, 1, \dotsc).
\EqnTag{II}{II}{8}
\]

Cherchons maintenant les coefficients $\varphi_\nu(x)$ du développement
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}-1}
  = \frac{1}{z} + \sum^{\infty}_1 \frac{\varphi_\nu(x)}{\nu!}\, \Pow{z}{\nu-1}.
\EqnTag{II}{II}{9}
\]
En multipliant~\Eref{II}{II}{5} par la série qui définit~$\Pow{e}{xz}$, on obtient
\[
\varphi_\nu(x)
  = \Pow{x}{\nu} - \frac{\nu}{2} \Pow{x}{\nu-1}
          + C_\nu^{(2)} B_1 \Pow{x}{\nu-2}
          - C_\nu^{(4)} B_2 \Pow{x}{\nu-4}
          + C_\nu^{(6)} B_3 \Pow{x}{\nu-6} - \dotsb,
\]
\Pg{34} les lettres~$C$ désignant les coefficients binomiaux. Mais nous allons obtenir une autre expression de ces polynomes, en observant que~$\smfrac{\varphi_n(x)}{n!}$ représente le résidu relatif à l'origine de la fonction
\[
f(z) \equiv \frac{1}{\Pow{z}{n}}\, \frac{\Pow{e}{xz}}{\Pow{e}{z}-1}.
\EqnTag{II}{II}{10}
\]

Soit d'abord $n > 1$, et supposons la variable~$x$ réelle et comprise dans l'intervalle $0 \leqq x \leqq 1$. D'après la remarque faite ci-dessus, le produit $z_\nu f(z_\nu)$ tendra uniformément vers zéro pour $0\leqq\psi\leqq 2\pi$ lorsque $\nu$~croît indéfiniment, en prenant toujours $r_\nu = (2\nu -1)\pi$. Le résidu intégral de la fonction~$f(z)$ est donc égal à zéro, et l'on en déduit après quelques réductions faciles, pour $k = 1,~2,~\dotsc$,
\[
\left\{
\begin{aligned}
\varphi_{2k}(x)
&= \phantom{1+{}}
   \Pow{(-1)}{k+1}\, 2(2k)!\,   \sum^{\infty}_{\nu=1}
       \dfrac{\cos2\nu\pi x}{\Pow{(2\nu\pi)}{2k}}
   \equiv \overline{\varphi}_{2k}(x), \\
\varphi_{2k+1}(x)
&= \Pow{(-1)}{k+1}\, 2(2k+1)!\, \sum^{\infty}_{\nu=1}
       \dfrac{\sin2\nu\pi x}{\Pow{(2\nu\pi)}{2k+1}}
   \equiv \overline{\varphi}_{2k+1}(x),
\end{aligned}
\right.
\EqnTag{II}{II}{11}
\]
formules valables tant que $0\leqq x\leqq 1$. En vue d'applications ultérieures, nous conviendrons de désigner par $\overline{\varphi}_{2k}(x)$, $\overline{\varphi}_{2k+1}(x)$ les fonctions périodiques de période~$1$ qui figurent aux seconds membres de ces formules.

Lorsque $n=1$, le résidu intégral de la fonction~\Eref{II}{II}{10} est encore égal à zéro, pourvu que~$x$ reste dans l'intervalle $0<x<1$, \textit{les limites étant exclues}. C'est ce qu'on déduit des résultats de la \Pgref{page}{31}, en remarquant, d'une part, que le module du produit
\[
zf(z)\equiv\frac{\Pow{e}{xz}}{\Pow{e}{z}-1}
\EqnTag{II}{II}{12}
\]
reste au-dessous d'une limite finie sur les cercles~$c_\nu$, d'après la note de la \Pgref{page}{32}, et, d'autre part, que ce produit tend uniformément vers zéro lorsque $z$~s'éloigne indéfiniment de l'origine en restant intérieur à l'un des angles
\[
-\frac{\pi}{2} + \eps < \psi <  \frac{\pi}{2}-\eps,\quad
 \frac{\pi}{2} + \eps < \psi < \frac{3\pi}{2}-\eps,
\]
$\eps$ étant un nombre positif aussi petit qu'on le voudra.

\Pg{35} On aura donc, pour $0<x<1$,
\[
\varphi_1(x) \equiv x - \frac{1}{2}
             = -\sum^{\infty}_1 \frac{\sin 2\nu\pi x}{\nu \pi}.
\EqnTag{II}{II}{13}
\]
Nous désignerons par~$\overline{\varphi}_1(x)$ la fonction périodique
\[
\overline\varphi_1(x) = -\sum^{\infty}_1 \frac{\sin2\nu\pi x}{\nu \pi},
\EqnTag{II}{II}{14}
\]
fonction qui se confond avec $x - \nu - \smfrac{1}{2}$ pour $\nu< x <\nu+1$.

$m$~étant un entier positif quelconque, on aura, pour $0< x < 1$,
\[
\sum^{\infty}_m \frac{\sin 2\nu\pi x}{\nu\pi}
  = -\frac{1}{2\pi i} \int_{c_m} \frac{\Pow{e}{xz}}{\Pow{e}{z}-1}\, \frac{dz}{z},
\EqnTag{II}{II}{15}
\]
et comme, d'après la note de la \Pgref{page}{32}, le module de l'expression~\Eref{II}{II}{12} reste inférieur à la quantité finie~$M'$ sur les cercles~$c_{\nu}$, et comme, d'ailleurs, la somme~\Eref{II}{II}{15} admet la période~$1$ et s'annule pour les valeurs entières de~$x$, on peut en conclure que \textit{la somme~\Eref{II}{II}{15} reste inférieure en valeur absolue à la quantité~$M'$ pour toutes les valeurs réelles de~$x$, quel que soit l'entier positif~$m$}. D'autre part, on peut déduire de l'égalité~\Eref{II}{II}{15} ce fait bien connu que \textit{la série~\Eref{II}{II}{14} converge uniformément dans l'intervalle $\eps\leqq x\leqq 1-\eps$, quelque petit que soit le nombre positif~$\eps$}.

On appelle \textit{\Example{63}polynomes de Bernoulli} les polynomes~$P$ définis par les égalités
\begin{align*}
P_{2k}(x)   &= \varphi_{2k}(x) + \Pow{(-1)}{k}B_k, \\
P_{2k+1}(x) &= \varphi_{2k+1}(x).
\end{align*}

Conformément à la notation adoptée ci-dessus, nous conviendrons de désigner par $\overline{P}_{2k}(x)$, $\overline{P}_{2k+1}(x)$ les fonctions périodiques de période~$1$ qui coïncident respectivement avec ces polynomes dans l'intervalle $0\leqq x\leqq 1$.

Ayant à nous occuper souvent des polynomes $\varphi$ et~$P$ dans la suite de cet ouvrage, nous en signalerons ici quelques propriétés importantes qui se déduisent immédiatement de nos formules.

\Pg{36} En rapprochant l'égalité~\Eref{II}{II}{9} de celle qu'on obtient en la différentiant par rapport à~$x$, on trouve les relations
\[
\varphi'_{\nu+1}(x) = (\nu+1) \varphi_\nu(x)\quad (\nu=1, 2, \dotsc),
\EqnTag{II}{II}{16}
\]
qu'on pourrait aussi déduire des formules~\Eref{II}{II}{11}. De celles-ci on conclut immédiatement
\[
\varphi_{2k}(1-x)   =  \varphi_{2k}(x),\qquad
\varphi_{2k+1}(1-x) = -\varphi_{2k+1}(x),
\]
puis
\[
\varphi_{2k+1}(0) = \varphi_{2k+1}\left(\smfrac{1}{2}\right)
                  = \varphi_{2k+1}(1) = 0,
\]
et, en tenant compte de l'égalité~\Eref{II}{II}{6},
\[
\varphi_{2k}(0) = \varphi_{2k}(1) = \Pow{(-1)}{k+1}B_k,\qquad
\varphi_{2k}\left(\smfrac{1}{2}\right) = \Pow{(-1)}{k} B'_k,
\EqnTag{II}{II}{17}
\]
où

\[
B'_k = \frac{2(2k)!}{\Pow{(2\pi)}{2k}}
           \sum^{\infty}_{\nu=1} \frac{\Pow{(-1)}{\nu+1}}{\Pow{\nu}{2k}}
     = \left(1 - \frac{1}{\Pow{2}{2k-1}}\right)B_k.
\]

La plus grande valeur numérique de $\overline\varphi_{2k}(x)$ étant égale à~$B_k$, d'après~\Eref{II}{II}{11}, on voit que \textit{le polynome~$P_{2k}(x)$ s'annule pour $x = 0$ et pour $x= 1$, en gardant dans l'intervalle compris entre ces valeurs un signe invariable, à savoir celui de~$\Pow{(-1)}{k}$}. Signalons aussi l'égalité
\[
\int^1_0 P_{2k}(x)\, dx = \Pow{(-1)}{k} B_k,
\EqnTag{II}{II}{18}
\]
qu'on vérifie de suite en intégrant la première des formules~\Eref{II}{II}{11}.

Considérons encore, avec Hermite\footnote{\textit{Journal de Crelle}, t.~116, p.~144.}, les polynomes~$\chi(x)$ qui figurent dans le développement
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}  +1}
  = \sum^{\infty}_0 \frac{\chi_\nu(x)}{\nu!}\, \Pow{z}{\nu}
        \qquad \left[\chi_0(x) \equiv \smfrac{1}{2}\right].
\EqnTag{II}{II}{19}
\]

\Pg{37} Un raisonnement analogue au précédent conduit aux égalités
\begin{flalign*}
\EqnTag{II}{II}{20}
&\left\{
\begin{aligned}
\chi_{2k}(x)
&= \phantom{{}+1^{+1}} \Pow{(-1)}{k}\, 2(2k)!\,
   \sum^{\infty}_{\nu=0} \frac{\sin(2\nu+1)\pi x}{\Pow{[(2\nu +1)\pi]}{2k+1}}
   \equiv \overline\chi_{2k}(x) \\[1ex]
\chi_{2k+1} (x)
&= \Pow{(-1)}{k+1}\, 2(2k+1)!\,
   \sum^{\infty}_{\nu=0} \frac{\cos(2\nu+1)\pi x}{\Pow{[(2\nu +1)\pi]}{2k+2}}
   \equiv \overline\chi_{2k+1}(x)
\end{aligned}
\quad
\begin{aligned}
  & (k=1, 2, \dotsc),\vphantom{\Bigg|} \\[1ex]
  & (k=0, 1, \dotsc),\vphantom{\Bigg|}
\end{aligned}
\right.
\end{flalign*}
qui sont valables pour $0\leq x \leq 1$. Les expressions qui figurent aux seconds membres, et que nous désignerons par $\overline\chi_{2k}(x)$, $\overline\chi_{2k+1}(x)$, admettent la période~$2$ et changent de signe lorsqu'on ajoute à la variable~$x$ une demi-période, c'est-à-dire l'unité.

Nous désignerons de même par $\overline{\chi}_{0}(x)$ la fonction périodique

\[
\overline{\chi}_{0} (x)
  = 2\sum^{\infty}_{0} \frac{\sin(2\nu+1)\pi x}{(2\nu +1)\pi},
\EqnTag{II}{II}{21}
\]
dont la valeur est égale à~$\smfrac{1}{2}$, pour $2\nu < x < 2\nu+1$, et à~$-\smfrac{1}{2}$ pour $2\nu+1 < x < 2\nu+2$, $\nu$~étant un entier quelconque. Quant à la convergence de la série qui figure au second membre de l'égalité~\Eref{II}{II}{21}, on pourra répéter mot à mot ce qui a été dit au sujet de la série~\Eref{II}{II}{14}.

Des égalités \Eref{II}{II}{19} et~\Eref{II}{II}{20} on déduit les relations
\begin{gather*}
\chi'_{\nu+1}(x) = (\nu + 1) \chi_\nu(x)\qquad (\nu=0, 1, 2, \dotsc), \\
\chi_{2k}(1-x)   =  \chi_{2k}(x),\qquad
\chi_{2k+1}(1-x) = -\chi_{2k+1}(x), \\
\chi_{2k}(0) = \chi_{2k}(1) = 0,\qquad
\chi_{2k+1}\left(\smfrac{1}{2}\right) = 0,
\EqnTag{II}{II}{22}
\end{gather*}
et, enfin, en tenant compte de l'égalité~\Eref{II}{II}{8},
\[
\chi_{2k}\left(\smfrac{1}{2}\right) = \frac{\Pow{(-1)}{k}}{2} \frac{E_k}{\Pow{4}{k}}.
\EqnTag{II}{II}{23}
\]

\Paragraph{19.} À l'aide des considérations du \no\Sref{17} on peut, dans certains cas, décomposer une fonction méromorphe en fractions rationnelles\footnote{Cf.~\textit{Œuvres de Cauchy}, série~II, t.~VII, 1827, p.~324--344, et série~I, t.~VIII, 1844, p.~378--385.}.

Supposons, par exemple, qu'il soit possible de choisir les \Pg{38} cercles~$c_\nu$ de telle sorte que, si l'on pose toujours $z_\nu = r_\nu \Pow{e}{i\psi}$, le module $\Abs{f(z_\nu)}$ reste au-dessous d'une limite finie, quels que soient $\psi$ et~$\nu$, et que, d'autre part, l'égalité
\[
\lim_{\nu=\infty} f(z_\nu) = A
\]
soit vérifiée uniformément dans l'intervalle $0\leqq \psi\leqq 2\pi$ ou, plus généralement, dans toute portion de cet intervalle qui ne comprend pas certaines valeurs particulières, $\psi_1,~\psi_2, \dotsc,~\psi_n$. Il en sera alors de même, quel que soit~$x$, de l'égalité
\[
\lim_{\nu=\infty} z_\nu\, \frac{f(z_\nu)}{z_\nu - x} = A,
\]
et l'on en déduit, d'après le théorème de la \Pgref{page}{31},
\[
\residuesum \left(\frac{f(z)}{z-x}\right) = A.
\]

Or le résidu de $\smfrac{f(z)}{z-x}$ au point $z = x$ est égal à~$f(x)$, et nous pouvons donc écrire le résultat précédent sous la forme
\[
f(x) = A + \residuesum \frac{\bigl(f(z)\bigr)}{x-z}
\EqnTag{II}{II}{24}
\]
où la somme $\residuesum$ ne comprend, cette fois, que les résidus de~$\smfrac{f(z)}{x-z}$ relatifs aux pôles de~$f(z)$\footnotemark\footnotetext{À l'exemple de Cauchy, nous désignerons désormais par les notations $\residuesum \varphi(z)\bigl(f(z)\bigr)$, et $\residuesum \smfrac{\varphi(z)}{\bigl(f(z)\bigr)}$ la somme des résidus des expressions $\varphi(z)f(z)$, $\smfrac{\varphi(z)}{f(z)}$, relatifs respectivement aux points singuliers des fonctions $f(z)$ et~$\smash[t]{\smfrac{1}{f(z)}}$.}.

Si l'on suppose les conditions
\[
\begin{alignedat}{3}
  \lim_{\nu=\infty} f(z_\nu) &= A        &&\text{pour}
  &&\phantom{\pi+{}}\psi_0 + \eps < \psi < \psi_0 +  \pi - \eps \\
  \lim_{\nu=\infty} f(z_\nu) &= B \qquad &&\text{pour}\qquad
  &&          \psi_0 + \pi + \eps < \psi < \psi_0 + 2\pi - \eps
\end{alignedat}
\]
vérifiées uniformément dans les intervalles indiqués, quelque petit que soit~$\eps$, et si $\Abs{f(z)}$ reste d'ailleurs au-dessous d'une limite finie sur les cercles~$c_\nu$, on trouve, par le même raisonnement que \Pg{39} ci-dessus, en utilisant le dernier théorème du \no\Sref{17},
\[
f(x) = \smfrac{1}{2}(A+B) + \residuesum \frac{\bigl(f(z)\bigr)}{x-z}.
\EqnTag{II}{II}{25}
\]

Considérons encore le cas où~$f(z)$ est une fonction \textit{impaire}, telle que le quotient $\smfrac{f(z_\nu)}{z_\nu}$ tende uniformément vers zéro pour $0\leqq \psi\leqq 2\pi$ lorsque $\nu$~croît indéfiniment. Je dis que le résidu intégral de $\smfrac{f(z)}{z-x}$ se réduit à zéro, de sorte qu'on pourra appliquer la formule~\Eref{II}{II}{24} en y faisant $A = 0$. En effet, on a
\[
\residuesum_{c_\nu}\left(\frac{f(z)}{z-x}\right)
  = \frac{1}{2\pi} \int^{2\pi}_0 \frac{z_\nu f(z_\nu)}{z_\nu - x}\, d\psi
  = \frac{x}{\pi}  \int^{\pi}_0  \frac{z_\nu f(z_\nu)}
                                      {\Pow{z}{2}_\nu - \Pow{x}{2}}\, d\psi,
\]
et, sous la condition indiquée, cette dernière expression a évidemment pour limite~$0$ lorsque $\nu$~tend vers l'infini.

Dans le cas où~$f(z)$ n'admet que des pôles simples, $a_1,~a_2, \dotsc,~a_\nu,~\dotsc$, on aura
\[
\residuesum \frac{\bigl(f(z)\bigr)}{x-z}
  = \sum^{\infty}_1 \frac{A_\nu}{x - a_\nu},
\]
$A_\nu$ étant le résidu de~$f(z)$ relatif au pôle~$a_\nu$. Mais il importe de remarquer que, dans cette série, on doit réunir les termes en groupes comme l'indique l'égalité~\Eref{II}{II}{2}, c'est-à-dire en comprenant dans un même groupe les termes provenant des pôles compris entre deux cercles consécutifs dans la suite $c_1,~c_2,~\dotsc$.

\Paragraph{20.} Appliquons les considérations précédentes à la fonction
\[
f(z) = \pi\cot\pi z \equiv \frac{D_z \sin \pi z}{\sin\pi z}.
\]

La fonction $\sin\pi z$ admettant les points $z = 0$,~$\pm1, \pm 2,~\dotsc$ comme zéros simples, ces mêmes points seront, d'après le \no\Sref{11}, pour~$f(z)$ des pôles simples de résidu~$1$. La fonction~$f(z)$ est d'ailleurs impaire et, d'après la note de la \Pgref{page}{32}, son module restera au-dessous d'une limite finie sur les cercles~$c_\nu$, si l'on prend $r_\nu = \nu - \smfrac{1}{2}$.

On peut donc appliquer la formule~\Eref{II}{II}{24} en y faisant $A = 0$, et \Pg{40} l'on trouve ainsi la formule connue
\[
\pi \cot \pi x
  = \frac{1}{x} + \sum^{\infty}_{\nu = 1}
        \left(\frac{1}{x - \nu} + \frac{1}{x + \nu}\right)
  = \frac{1}{x} + 2x \sum^{\infty}_1 \frac{1}{\Pow{x}{2} - \Pow{\nu}{2}}.
\]

Soit, en second lieu,
\[
f(z) = \frac{\Pow{e}{az}}{\Pow{e}{z} -1}\qquad (0<a<1).
\]

En prenant $r_\nu = (2\nu-1)\pi$, nous savons, d'après la \Pgref{page}{34}, que le module $\Abs{f(z_{\nu})}$ reste au-dessous d'une limite finie sur les cercles~$c_\nu$, et que l'égalité $\lim\limits_{\nu=\infty} f(z_{\nu}) = 0$ est vérifiée uniformément pour
\begin{align*}
-\smfrac{\pi}{2} + \eps &< \psi < \smfrac{\pi}{2}  - \eps \\
\intertext{et pour}
 \smfrac{\pi}{2} + \eps &< \psi < \smfrac{3\pi}{2} - \eps,
\end{align*}
quelque petit que soit~$\eps$. On aura donc l'égalité~\Eref{II}{II}{24} avec $A= 0$, ce qui donne
\[
\frac{\Pow{e}{ax}}{\Pow{e}{x} - 1}
  = \lim_{n=\infty}\sum^{+n}_{-n} \frac{\Pow{e}{2\pi i\nu a}}{x - 2\pi i\nu}
    \quad (0<a<1).
\]

Si $a = 0$, on aura
\[
\lim_{\nu=\infty} f(z_{\nu}) = -1\qquad \text{pour}\qquad
\smfrac{\pi}{2} + \eps < \psi < \smfrac{3\pi}{2} - \eps,
\]
les autres conditions étant les mêmes que ci-dessus. Dans ce cas, on doit donc appliquer l'égalité~\Eref{II}{II}{25} en y faisant $A = 0$, $B =-1$, et l'on trouve ainsi
\[
\frac{1}{\Pow{e}{x} - 1}
  = -\frac{1}{2} + \frac{1}{x}
  + 2x\sum^{\infty}_1 \frac{1}{\Pow{x}{2} + 4\Pow{\pi}{2}\Pow{\nu}{2}}.
\]

Comme dernière application, proposons-nous, en suivant toujours Cauchy, de décomposer la fonction entière
\[
F(z) = \sin z - az\cos z,
\]
où $a$~désigne une constante, en un produit de \Example{31}facteurs primaires.

A cet effet, mettons~$F(z)$ sous la forme
\[
F(z) = -az\cos z \left(1 - \frac{\tang z}{az}\right),
\]
\Pg{41} et décrivons, de l'origine comme centre, des cercles~$c_\nu$ de rayons $\nu\pi$ ($\nu = 1,~2,~\dotsc$). Dès que $\nu$~dépassera une certaine valeur~$\nu_0$, on aura (\textit{Cf}.~la note \Pgref{page}{32})
\[
\Abs{\frac{\tang z}{az}} < 1\quad \text{sur}\quad c_\nu,
\]
et il en résulte, d'après le théorème de la \Pgref{page}{22}, que la fonction~$F(z)$ a, dans le cercle~$c_\nu$, autant de zéros que la fonction $z\cos z$, c'est-à-dire $2\nu + 1$ zéros. Donc $F(z)$ admet, en dehors de l'origine qui en est un zéro simple si l'on suppose $a\neq 1$, une infinité d'autres zéros, deux à deux égaux et de signes contraires, que nous désignerons par $\pm\lambda_1,~\pm\lambda_2, \dotsc,~\pm\lambda_\nu,~\dotsc$. D'ailleurs,
pour $\nu > \nu_0$, les zéros~$\pm\lambda_{\nu}$ seront compris entre les cercles $c_{\nu-1}$ et~$c_{\nu}$.

Cela posé, formons la \Example{20}dérivée logarithmique de~$F(z)$:
\[
\frac{F'(z)}{F(z)} = \frac{(1-a)\cos z + az\sin z}{\sin z - az\cos z}
  = \frac{\vphantom{\bigg|}\smfrac{1-a}{az} + \tang z}
         {\vphantom{\bigg|}\smfrac{\tang z}{az} - 1}.
\]

Cette dernière expression met en évidence que le module de $\smfrac{F'(z)}{F(z)}$ reste inférieur à une quantité finie sur les cercles~$c_{\nu}$, au moins pour $\nu>\nu_0$, et, comme c'est d'ailleurs une fonction impaire de~$z$, les résultats établis au \no\Sref{19} nous permettent d'écrire
\[
\frac{F'(x)}{F(x)}
  = \frac{1}{x} + \sum^{\infty}_{1}
        \left(\frac{1}{x - \lambda_\nu} + \frac{1}{x + \lambda_\nu}\right).
\]

En intégrant cette égalité et en observant que $F'(0) = 1-a$, on en déduit l'expression cherchée
\[
\sin x - ax\cos x
  = (1-a)x \prod^{\infty}_1 \left(
    1 - \frac{\Pow{x}{2}}{\Pow{\lambda}{2}_\nu}
  \right).
\]

\Paragraph{21.} Si les considérations qui précèdent ne s'appliquent pas à la fonction donnée~$f(z)$, il sera parfois possible de trouver une fonction rationnelle ou méromorphe~$\chi(z)$, se réduisant à l'unité pour $z = 1$ et telle que les conditions énoncées au \no\Sref{19} soient vérifiées \Pg{42} pour le produit $f(z)\chi\left(\smfrac{z}{x}\right)$, quel que soit~$x$\footnotemark\footnotetext{Cauchy a fait cette remarque (\textit{Œuvres}, série~I, t.~VIII, p.~114, 381), sans toutefois en tirer grand profit. Pour le sujet que nous traitons ici, \textit{voir} \bsc{Hermite}, \textit{Cours d'Analyse}, 4\ieme{}~édition, 10\ieme{}~Leçon; \bsc{Picard}, \textit{Traité d'Analyse}, t.~II, Chapitre~VI; \bsc{Borel}, \textit{Leçons sur les fonctions méromorphes}, Chapitre~IV.}. Le résidu intégral de l'expression
\[
\frac{f(z)\,\chi\!\left(\smfrac{z}{x}\right)}{z-x}
\EqnTag{II}{II}{26}
\]
aura alors une valeur finie qui dépendra en général de~$x$, $\varphi(x)$, et, comme le résidu de cette expression au point $z=x$ est égal à~$f(x)$, on en déduit
\[
f(x) = \varphi(x) + \residuesum
         \frac{\Bigl(f(z)\,\chi\bigl(\smfrac{z}{x}\bigr)\Bigr)}{x-z}.
\EqnTag{II}{II}{27}
\]

Supposons par exemple qu'il soit possible de choisir les cercles~$c_\nu$ de telle sorte que l'égalité
\[
\lim_{\nu=\infty} \frac{f(z_\nu)}{\Pow{z}{p}_\nu} = 0,
\]
où $p$ désigne un entier positif, ait lieu uniformément pour
\[
0\leqq \psi\leqq 2\pi.
\]

Dans ce cas, il suffit de prendre $\chi(z) = \Pow{z}{-p}$, car l'expression~\Eref{II}{II}{26} devient alors
\[
\frac{f(z)}{\Pow{z}{p}}\, \frac{\Pow{x}{p}}{z-x},
\]
et, en vertu de l'hypothèse admise, elle aura donc zéro pour résidu intégral, quel que soit~$x$. Par suite, l'égalité~\Eref{II}{II}{27} nous donne
\[
f(x) = \residuesum \frac{\Pow{x}{p}}{x-z} \left(\frac{f(z)}{\Pow{z}{p}}\right).
\]

Admettons en particulier que les pôles $a_1,~a_2,~\dotsc$ de~$f(z)$ soient tous simples et distincts de l'origine, et soit~$A_\nu$ le résidu du pôle~$a_\nu$. Dans ce cas, le résidu de l'expression
\[
\frac{\Pow{x}{p}}{x-z}\, \frac{f(z)}{\Pow{z}{p}}
  \equiv f(z) \left(\frac{1}{x-z} + \frac{1}{z} + \frac{x}{\Pow{z}{2}}
      + \dotsb + \frac{\Pow{x}{p-1}}{\Pow{z}{p}}\right)
\]
\Pg{43} relatif au pôle~$a_\nu$ est égal à
\[
\frac{A_\nu}{x - a_\nu} \Pow{\left(\frac{x}{a_\nu}\right)}{p}
\equiv A_\nu \left(\frac{1}{x - a_\nu} + \frac{1}{a_\nu}
                 + \frac{x}{\Pow{a}{2}_\nu} + \dotsb
                 + \frac{\Pow{x}{p-1}}{\Pow{a}{p}_\nu}\right),
\]
tandis que son résidu à l'origine est, d'après l'égalité~\Eref{I}{I}{7}, \Pgref{page}{9},
\[
f(0) + f'(0)x + \dotsb + \Pow{f}{(p-1)}(0)\frac{\Pow{x}{p-1}}{(p-1)!},
\]
de sorte que la fonction~$f(x)$ sera représentée par l'expression
\[
f(x) = f(0) + f'(0)x + \dotsb + \Pow{f}{(p-1)}(0)\frac{\Pow{x}{p-1}}{(p-1)!}
     + \sum^{\infty}_1 \frac{A_\nu}{x - a_\nu}
       \Pow{\left(\frac{x}{a_\nu}\right)}{p}.
\]

Dans cette dernière somme, on doit d'ailleurs réunir les termes en groupes comme nous l'avons expliqué plus haut.

\Sect{II-3}{III.}{Calcul de quelques intégrales définies.}{III. Calcul de quelques intégrales définies}

\Paragraph{22.} Le calcul des résidus constitue la source naturelle des intégrales définies, et Cauchy en a tiré des méthodes générales qui lui ont fourni toutes les intégrales obtenues antérieurement et une multitude d'intégrales nouvelles\footnotemark\footnotetext{En dehors du Mémoire déjà cité de l'année~1814, on consultera en particulier: \textit{Journal de l'École Polytechnique}, Cahier~XIX, 1823, p.~571--592; \textit{Œuvres de Cauchy}, série~II, t.~VI, 1826, p.~256--285, et, avant tout, l'Ouvrage intitulé \textit{Mémoire sur les intégrales définies, prises entre des limites imaginaires} (1825), dont une traduction allemande vient d'être publiée par M.~Stäckel.}. Nous devons nous borner ici à rappeler brièvement les plus importantes de ces méthodes, en les illustrant par quelques exemples caractéristiques.

Nous commençons par tirer de la formule connue
\[
\int^{\infty}_0 \Pow{e}{-\Pow{z}{2}}\, dz = \smfrac{\sqrt{\pi}}{2}
\EqnTag{II}{III}{1}
\]
quelques résultats dont nous aurons à faire usage plus loin.

Posons $z = \rho\,\Pow{e}{i\psi}$, et considérons l'intégrale $\dint \Pow{e}{-\Pow{z}{2}}\,dz$ étendue au contour du secteur formé par l'axe réel positif, le rayon \Pg{44} d'argument $\psi=\smfrac{\pi}{4}$, et l'arc~$S$ du cercle $\Abs{z} = R$ compris entre ces deux droites. La valeur de cette intégrale est égale à zéro, quelque grand que soit~$R$, puisque la fonction~$\Pow{e}{-\Pow{z}{2}}$ est partout holomorphe. Or je dis que \textit{l'intégrale prise sur l'arc~$S$ s'évanouit lorsque $R$~croît indéfiniment}. En effet, le module de cette intégrale est inférieur à
\[
\int^{\fnfrac{\pi}{4}}_0  \Pow{e}{-\Pow{R}{2}\cos 2\psi}R\,d\psi
  \equiv \frac{1}{2} \int^{\fnfrac{\pi}{2}}_0 \Pow{e}{-\Pow{R}{2}\cos\psi}R\,d\psi,
\]
et, en désignant par~$a$ un nombre positif inférieur à~$\smfrac{\pi}{2}$, on a
\[
\int^a_0  \Pow{e}{-\Pow{R}{2}\cos\psi}R\,d\psi
  < \Pow{e}{-\Pow{R}{2}\cos a} \int^a_0 R\,d\psi
  = aR\,\Pow{e}{-\Pow{R}{2}\cos a},
\]
expression qui s'annule évidemment pour $R = \infty$, et, d'autre part,
\[
\int^{\fnfrac{\pi}{2}}_a \Pow{e}{-\Pow{R}{2}\cos\psi}R\, d\psi
  < \frac{1}{\sin a} \int^{\fnfrac{\pi}{2}}_a \Pow{e}{-\Pow{R}{2}\cos\psi}R\sin\psi\,d\psi
  = \frac{1}{R\sin a} (1 - \Pow{e}{-\Pow{R}{2}\cos a}),
\]
d'où résulte la proposition énoncée.

Par suite l'intégrale~\Eref{II}{III}{1}, prise le long de l'axe réel positif, aura la même valeur que si l'on y prend pour chemin d'intégration le \Example{66}rayon d'argument~$\smash[b]{\smfrac{\pi}{4}}$, et, en posant dans ce dernier cas $z=\Powfr{e}{\fnfrac{\pi i}{4}}\rho$, d'où $\Pow{z}{2} = i\Pow{\rho}{2}$, on aura donc
\[
\int^{\infty}_0 \Pow{e}{-i\Pow{\rho}{2}}\, d\rho
  = \Powfr{e}{-\fnfrac{\pi i}{4}}\, \smfrac{\sqrt{\pi}}{2},
\EqnTag{II}{III}{2}
\]
ou encore, en séparant les parties réelles et imaginaires,
\[
  \int^{\infty}_0 \cos(\Pow{\rho}{2})\,d\rho
= \int^{\infty}_0 \sin(\Pow{\rho}{2})\,d\rho
= \smfrac{1}{2} \sqrt{\smfrac{\pi}{2}}.
\]

De l'égalité~\Eref{II}{III}{2} on déduit, en remplaçant~$\rho$ par $a\left(t + \smfrac{b}{\Pow{a}{2}}\right)$,
\[
\int^{+\infty}_{-\infty} \Pow{e}{-i\Pow{a}{2} \Pow{t}{2} - 2ibt}\,dt
  = \smfrac{\sqrt{\pi}}{a}
    \Powfr{e}{-\fnfrac{\pi i}{4} + i\fnfrac{b^2}{a^2}},
\]
et, en ajoutant à cette égalité celle qui en résulte en changeant~$b$ \Pg{45} en~$-b$, on obtient une formule qui nous sera utile:
\[
\int^{\infty}_0 \Pow{e}{-i \Pow{a}{2} \Pow{t}{2}}\cos 2bt\,dt
  = \smfrac{\sqrt{\pi}}{2a} \Powfr{e}{-\fnfrac{\pi i}{4}
  + i\fnfrac{b^2}{a^2}}.
\EqnTag{II}{III}{3}
\]

\Paragraph{23.} Voici maintenant une méthode aussi simple que féconde, et dont Cauchy a fait un usage continuel dès ses premières recherches sur ce sujet. Supposons que la fonction~$f(z)$ soit uniforme et ne présente qu'un nombre fini de points singuliers dans le \Example{19}demi-plan~$P_1$ situé au-dessus de l'axe réel, en étant d'ailleurs holomorphe sur cet axe, et soit~$R$ un nombre positif assez grand pour que les points singuliers en question soient tous intérieurs au cercle décrit de l'origine comme centre avec le rayon~$R$. En désignant par~$C_R$ l'arc de ce cercle compris dans le demi-plan~$P_1$, on aura alors, par le théorème fondamental du calcul des résidus,
\[
\int^{+R}_{-R} f(z)\,dz + \int_{C_R} f(z)\,dz
  = 2\pi i\, \residuesum_{P_1}\bigl(f(z)\bigr),
\]
et, dans les cas où est vérifiée la condition
\[
\lim_{R=\infty}\int_{C_R} f(z)\,dz = 0,
\EqnTag{II}{III}{4}
\]
on en conclut, en faisant tendre~$R$ vers l'infini,
\[
\int^{+\infty}_{-\infty} f(z)\,dz
  = 2\pi i\, \residuesum_{P_1}\bigl(f(z)\bigr).
\EqnTag{II}{III}{5}
\]

On trouverait de même, sous des conditions analogues,
\[
\int^{+\infty}_{-\infty} f(z)\,dz
= -2\pi i\, \residuesum_{P_2}\bigl(f(z)\bigr).
\EqnTagX{II.III.5pr}{(5')}
\]
$P_2$~désignant le demi-plan situé au-dessous de l'axe réel.

La condition~\Eref{II}{III}{4} est certainement remplie si l'égalité
\[
\lim_{R=\infty} R\, f(R\, \Pow{e}{i\psi}) = 0
\EqnTag{II}{III}{6}
\]
a lieu uniformément pour $0\leqq \psi\leqq \pi$. Il en résulte, en particulier, que la formule~\Eref{II}{III}{5} est applicable toutes les fois que~$f(z)$ est une \Example{39}fonction rationnelle, holomorphe sur l'axe réel et admettant le point \Pg{46} à l'infini comme zéro du second ordre (ou d'ordre supérieur), ou bien le produit d'une telle fonction par une expression de la forme
\[
[\Pow{(z-z_1)}{\alpha_1}\, \Pow{(z-z_2)}{\alpha_2}\, \dotsm]\,
\Bigl\{\Pow{[\log(z-z_1)]}{\beta_1}\,
       \Pow{[\log(z-z_2)]}{\beta_2}\, \dotsm\Bigr\},
\EqnTag{II}{III}{7}
\]
où $z_1,~z_2,~\dotsc$ sont les affixes de points situés au-dessous de l'axe réel, et où la partie réelle de la somme $\alpha_1 + \alpha_2 + \dotsb$ est inférieure à l'unité (ou même égale à l'unité, si la partie réelle de la somme $\beta_1 + \beta_2 + \dotsb$ est négative).

Mais l'hypothèse~\Eref{II}{III}{4} est encore vérifiée si l'on a
\[
\lim_{R=\infty} \int^{\pi}_0 R\Abs{f(R\, \Pow{e}{i\psi})}\, d\psi = 0,
\EqnTag{II}{III}{8}
\]
condition qui est évidemment plus générale que~\Eref{II}{III}{6}. On en déduit, en particulier, que la formule~\Eref{II}{III}{5} est applicable pour
\[
f(z) = \Pow{e}{iaz}\,\varphi(z),
\]
si l'on suppose la constante~$a$ positive et l'égalité $\lim\limits_{R=\infty}\varphi(R\,\Pow{e}{i\psi})=0$ vérifiée uniformément pour $0\leqq\psi\leqq\pi$, $\varphi(z)$~jouissant d'ailleurs, dans le demi-plan~$P_1$ et sur l'axe réel, des propriétés indiquées au début de ce numéro.

En effet, en désignant par~$\eps(R)$ le maximum de $\Abs{\varphi(R\,\Pow{e}{i\psi})}$ pour $0\leqq\psi\leqq\pi$, on aura
\[
\int^{\pi}_0 R\Abs{f(R\, \Pow{e}{i\psi})}\, d\psi
< \eps(R) \int^{\pi}_0 R\, \Pow{e}{-aR\sin\psi}\,d\psi.
\]

Or l'intégrale qui figure au second membre, et qui peut s'écrire
\[
2\int^{\fnfrac{\pi}{2}}_0 R \Pow{e}{-aR\sin\psi}\, d\psi,
\]
reste au-dessous d'une limite finie quel que soit~$R$, car, en désignant par~$b$ un nombre positif inférieur à~$\smfrac{\pi}{2}$, on a
\[
\int^{\fnfrac{\pi}{2}}_b R\, \Pow{e}{-aR\sin\psi}\, d\psi
< \left(\smfrac{\pi}{2} - b\right) R\,\Pow{e}{-aR\sin b},
\]
\Pg{47} expression qui s'annule pour $R = \infty$, et d'autre part
\[
\int^b_0 R\, \Pow{e}{-aR\sin \psi}\, d\psi
< \frac{1}{\cos b} \int^b_0 \Pow{e}{-aR\sin\psi}\, R\cos\psi\, d\psi
= \frac{1}{a\cos b} (1 - \Pow{e}{-aR\sin b}).
\]

Comme d'ailleurs, par hypothèse, $\eps(R)$ s'évanouit pour $R = \infty$, on voit bien que la condition~\Eref{II}{III}{8} est remplie et que, par suite, la formule~\Eref{II}{III}{5} est applicable dans l'hypothèse considérée.

On pourra, par exemple, choisir pour~$\varphi(z)$ une fonction rationnelle, holomorphe sur l'axe réel et admettant le point à l'infini comme zéro du premier ordre (ou d'ordre supérieur), ou bien le produit d'une telle fonction par une expression de la forme~\Eref{II}{III}{7}, les points $z_1,~z_2,~\dotsc$ étant situés dans le demi-plan~$P_2$, et la partie réelle de $\alpha_1 + \alpha_2 + \dotsb$ étant inférieure à l'unité (ou même égale à l'unité, si la partie réelle de la somme $\beta_1 + \beta_2 + \dotsb$ est négative).

On trouve, par exemple, en désignant par~$r$ une constante dont la partie réelle est positive,
\[
\int^{+\infty}_{-\infty} \frac{\Pow{e}{iaz}}{z - ir}\, dz
  = 2\pi i\, \Pow{e}{-ar},\qquad
\int^{+\infty}_{-\infty} \frac{\Pow{e}{iaz}}{z+ir}\, dz = 0
\]
et, en formant la somme et la différence de ces deux égalités, on en déduit les formules de Laplace
\[
  \int^{\infty}_0 \frac{z\sin az}{\Pow{z}{2} + \Pow{r}{2}}\, dz
= \int^{\infty}_0 \frac{r\cos az}{\Pow{z}{2} + \Pow{r}{2}}\, dz
= \frac{\pi}{2}\Pow{e}{-ar}.
\]

\Paragraph{24.} Voici une autre méthode générale dont Cauchy\footnote{ \textit{Voir} en particulier \textit{Œuvres}, série~I, t.~I, 1825, p.~235--285.} et Hermite\footnote{\textit{Cours d'Analyse}, 13\ieme{}~Leçon.} ont fait un usage étendu, et sur laquelle nous aurons d'ailleurs à revenir au Chapitre suivant. En posant $z = \tau + it$, admettons que la fonction~$f(z)$ soit uniforme et ne présente qu'un nombre fini de points singuliers dans le domaine~$B_1$, défini par les inégalités $a < \tau < b$, $t>0$, en étant d'ailleurs holomorphe sur le contour de ce domaine, et admettons en outre que la condition
\[
\lim_{t=\infty} f(\tau + it) = H_1, \qquad (H_1 = \text{const}.),
\EqnTag{II}{III}{9}
\]
soit vérifiée uniformément pour $a\leqq\tau\leqq b$.

\Pg{48} Prenons un nombre positif~$\delta$ assez grand pour que les points singuliers de~$f(z)$ compris dans~$B_1$ soient tous intérieurs au rectangle retranché de ce domaine par la droite $t = \delta$. En intégrant la fonction~$f(z)$ autour du périmètre de ce rectangle, on aura l'égalité
\[
\left\{
\begin{aligned}
\int^b_a f(\tau)\, d\tau
&= i\int^{\delta}_0 \bigl[f(a+it)-f(b +it)\bigr]\, dt \\
&\quad +\int^b_a f(\tau + i\delta)\, d\tau
       + 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr);
\end{aligned}
\right.
\EqnTag{II}{III}{10}
\]
on en déduit, en tenant compte de l'hypothèse~\Eref{II}{III}{9},
\[
\left\{
\begin{aligned}
\int^b_a f(\tau)\, d\tau
&= i\int^{\infty}_0 \bigl[f(a+it)-f(b +it)\bigr]\, dt \\
&\quad + (b-a)H_1 + 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr).
\end{aligned}
\right.
\EqnTag{II}{III}{11}
\]

Dans le cas où la fonction~$f(z)$ admet la période $b-a$, le premier terme disparaîtra du second membre de cette formule.

En supposant des conditions analogues à celles qui précèdent vérifiées dans le domaine~$B_2$, symétrique de~$B_1$ par rapport à l'axe réel, on trouve une formule analogue à~\Eref{II}{III}{11} et que nous nous dispenserons d'écrire ici.

Appliquons cette méthode au cas où l'on a
\[
f(z) = \frac{z}{u - \Pow{e}{-iz}},\qquad a = -\pi,\qquad b = \pi,
\]
$u$ étant une quantité réelle et positive. La fonction~$f(z)$ admet pour pôles les points
\[
z = i \log u + 2\pi\nu\qquad (\nu = 0, \pm 1, \pm 2,\dotsc).
\]
Donc, si $u>1$, le pôle $i \log u$ sera intérieur à~$B_1$, tandis que ce domaine ne comprendra aucun pôle de~$f(z)$ lorsque~$u<1$. Il en résulte que le dernier terme de l'expression~\Eref{II}{III}{11} est, dans le premier cas, égal à $\smfrac{2\pi i\log u}{u}$ et, dans le second cas, à zéro.

D'autre part, on trouve
\[
f(a+it) - f(b+it) = - \smfrac{2\pi}{u + \Pow{e}{t}},
\]
d'où il résulte, par un calcul élémentaire, que le premier terme de \Pg{49} l'expression~\Eref{II}{III}{11} a pour valeur
\[
-\smfrac{2\pi i}{u} \log(1+u).
\]
Comme, d'ailleurs, $H_1=0$, nous pouvons donc conclure de la formule~\Eref{II}{III}{11} que l'intégrale
\[
\int^{+\pi}_{-\pi} \frac{z\, dz}{u - \Pow{e}{-iz}}
\]
est égale à $\smfrac{2\pi i}{u} \log\Bigl(\smfrac{u}{1+u}\Bigr)$ ou à $\smfrac{2\pi i}{u} \log\Bigl(\smfrac{1}{1+u}\Bigr)$, suivant que l'on a $u > 1$ ou $u < 1$, et, en séparant les parties réelle et imaginaire, on en déduit pour l'intégrale
\[
\int^{\pi}_0 \frac{z\sin z\,dz}{\Pow{u}{2} - 2u\cos z + 1}
\]
la valeur $\smfrac{\pi}{u}\log\smfrac{1+u}{u}$, si $u > 1$, et la valeur $\smfrac{\pi}{u}\log(1+u)$, si $u < 1$.

Calculons encore, par la même méthode, la valeur de l'intégrale
\[
\int^1_0 \log(\sin \pi z)\, dz,
\EqnTag{II}{III}{12}
\]
qui nous sera utile plus loin, et, dans ce but, appliquons la formule~\Eref{II}{III}{10} en y faisant $a = 0$, $b= 1$, $f(z)=\log(\sin\pi z)$. On s'assure en effet aisément que cette formule reste applicable lorsque la fonction~$f(z)$ devient infinie aux points $a$ et~$b$, pourvu que son ordre d'infinitude y soit inférieur à l'unité, comme dans le cas présent. On trouve, par une discussion élémentaire,

\[
f(a + it) -f(b+it)
  \equiv \log\left[\frac{\sin\pi it}{\sin\pi(1+it)}\right]
   = +\pi i,
\]
d'où il résulte
\[
i\int^{\delta}_0 \bigl[f(a+it) - f(b+it)\bigr]\, dt = -\pi\delta,
\]
et, d'autre part, on déduit de l'égalité $\sin\pi z = \smfrac{1}{2i}(\Pow{e}{\pi iz} - \Pow{e}{-\pi iz})$
\[
\sin\pi(\tau + it) = \smfrac{i}{2} \Pow{e}{\pi t - \pi i\tau}
  \bigl[1 + \eps(t)\bigr]\footnotemark,
\postdisplaypenalty=10000 \]
\NoteAfterDisplay{Pour éviter des redites incessantes, nous conviendrons dès maintenant de désigner indifféremment par~$\eps(t),~\eps(\delta),~\dotsc$, toute fonction tendant vers zéro lorsque $t,~\delta,~\dotsc$ tendent vers l'infini.}\noindent\ignorespaces \Pg{50} d'où
\[
f(\tau + i\delta)
  = \smfrac{\pi i}{2} - \log 2 + \pi\delta - \pi i\tau + \eps(\delta)
\]
et, par suite,

\[
\int^b_a f(\tau+i\delta)\, d\tau = \pi\delta - \log 2 + \eps(\delta).
\]

Comme, d'ailleurs, dans l'hypothèse actuelle, le dernier terme de la formule~\Eref{II}{III}{10} est nul, nous pouvons en conclure, en faisant tendre~$\delta$ vers l'infini, que \textit{la valeur de l'intégrale~\Eref{II}{III}{12} est égale à~$-\log2$}.

\Paragraph{25.} Soit encore à calculer l'intégrale
\[
\int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz,
\]
$a$ étant une constante dont la partie réelle est positive et inférieure à \textit{un}, et~$\varphi(z)$ une fonction rationnelle, s'annulant à l'infini et holomorphe à l'origine et sur l'axe réel positif.

Traçons de l'origine comme centre un cercle~$c$ de rayon~$\eps$ et un autre cercle~$C$ de rayon~$R$, de telle sorte qu'ils comprennent entre eux tous les pôles de~$\varphi(z)$, et désignons par~$S$ le contour fermé qui se compose de ces cercles et des deux bords d'une coupure menée suivant l'axe réel positif. On aura
\[
\int_S \Pow{z}{a-1} \varphi (z)\, dz
  = 2\pi i\, \residuesum \Pow{z}{a-1}\bigl(\varphi(z)\bigr),
\]
la somme $\residuesum$ s'étendant à tous les pôles de~$\varphi(z)$.

Faisons maintenant tendre~$\eps$ vers zéro et~$R$ vers l'infini. Les parties de l'intégrale ci-dessus qui sont relatives aux cercles $c$ et~$C$, tendront vers zéro, en vertu de nos hypothèses. Comme d'ailleurs $\Pow{z}{a-1} = \Pow{e}{(a-1)\log z}$ et que $\log z$ augmente de $2\pi i$ lorsqu'on passe d'un point du bord supérieur au point correspondant du bord inférieur de la coupure, le premier membre de l'égalité précédente deviendra
\[
(1 - \Pow{e}{2\pi ia}) \int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz,
\]
\Pg{51} et, par suite, on trouve pour l'intégrale donnée l'expression
\[
\int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz
= \frac{2\pi i}{1 - \Pow{e}{2\pi ia}}\, \residuesum \Pow{z}{a-1}\bigl(\varphi(z)\bigr).
\EqnTag{II}{III}{13}
\]

Pour $\varphi(z) = \smfrac{1}{1+z}$, on obtient la formule, due à Euler:
\[
\int^{\infty}_0 \frac{\Pow{z}{a-1}}{1 + z}\, dz
= \frac{2\pi i}{1 - \Pow{e}{2\pi ia}} \Pow{e}{\pi i(a-1)}
= \frac{\pi}{\sin \pi a}.
\]

En différentiant l'égalité~\Eref{II}{III}{13} $n$~fois par rapport à la constante~$a$, on trouve la valeur de l'intégrale
\[
\int^{\infty}_0 \Pow{z}{a-1} \Pow{(\log z)}{n} \varphi(z)\, dz.
\]

D'autre part, si $\varphi(z)$ admet le point à l'infini comme zéro d'un ordre $\geqq 2$, les résultats précédents seront valables pour $a = 1 + \eps$, dès que $0 <\eps< 1$, et, en faisant tendre~$\eps$ vers zéro, on en déduit les formules
\[
\int^{\infty}_0 \varphi(z)\, dz
= \lim_{\eps = 0} \left\{\frac{2\pi i}{1 - \Pow{e}{2\pi i\eps}}\,
                  \residuesum \Pow{z}{\eps} \bigl(\varphi(z)\bigr)\right\}
\]
et
\[
\int^{\infty}_0 \varphi(z)\Pow{(\log z)}{n}\, dz
= \lim_{\eps = 0} \Pow{D}{(n)}_{\eps}
                  \left\{\frac{2\pi i}{1 - \Pow{e}{2\pi i\eps}}\,
                  \residuesum \Pow{z}{\eps} \bigl(\varphi(z)\bigr)\right\}.
\]

On trouverait, par exemple,
\[
\int^{\infty}_0 \frac{\Pow{(\log z)}{2}}{1+\Pow{z}{2}}\, dz
  = \lim_{\eps=0} \Pow{D}{(2)}_{\eps}
    \Biggl(\frac{\pi}{2\cos\smfrac{\pi\eps}{2}}\Biggr)
  =\frac{\Pow{\pi}{3}}{8}.
\]

\setcounter{footnote}{0}\PaperStart{4}{Chapitre III. Formules sommatoires tirées du calcul des résidus}
\PartTitle{\Pg{52}Chapitre~III.}{Formules sommatoires tirées du calcul des résidus}
\Sect{III-1}{I.}{Recherches de Cauchy. Transformations diverses des formules générales.}{I. Recherches de Cauchy. Transformations diverses des formules générales}

\Paragraph{26.} Le calcul des résidus permet d'exprimer par une intégrale définie la somme des valeurs que prend une fonction analytique~$f(z)$ pour des valeurs entières successives de la variable $z$. En effet, on a vu (\Pgref{p.}{39}) que la fonction $\pi\cot \pi z$ admet tout nombre entier~$\nu$ comme pôle simple de résidu \textit{un}, et il en résulte que la valeur~$f(\nu)$ est égale au résidu de l'expression $\pi\cot \pi z\,f(z)$ relatif au point $z=\nu$, pourvu que~$f(z)$ y soit holomorphe. Traçons donc un contour fermé simple~$C$ enveloppant les points $m,~m+1, \dotsc,~n$, mais laissant à l'extérieur tout autre point dont l'affixe est un nombre entier, et supposons que, à l'intérieur de ce contour, la fonction~$f(z)$ soit uniforme et ne présente qu'un nombre fini de points singuliers, distincts des points $m,~m + 1, \dotsc,~n$, en étant d'ailleurs holomorphe sur~$C$. Dans ces conditions, on conclut du théorème général des résidus, en utilisant la notation qui a été expliquée \Pgref{page}{38},
\[
\frac{1}{2\pi i} \int_C \pi \cot \pi z\, f(z)\,dz
= \sum^n_m f(\nu) + \residuesum_C \pi \cot \pi z\bigl(f(z)\bigr),
\EqnTag{III}{I}{1}
\]
d'où
\[
\sum^n_m f(\nu)
  = \frac{1}{2\pi i} \int_C \pi \cot \pi z f(z)\,dz
    - \residuesum_C \pi \cot \pi z\bigl(f(z)\bigr),
\EqnTag{III}{I}{2}
\]

Si, en particulier, la fonction~$f(z)$ est holomorphe à l'intérieur de~$C$, le dernier terme de cette égalité disparaîtra.

\Pg{53} En observant que le résidu de la fonction $\smfrac{\pi}{\sin\pi z}$ relatif au pôle $z = \nu$ est égal à~$\Pow{(-1)}{\nu}$, on arrive de même à la formule
\[
\sum^{n}_m \Pow{(-1)}{\nu} f(\nu)
  = \frac{1}{2\pi i} \int_C \frac{\pi}{\sin\pi z} f(z)\,dz
    - \residuesum_C \frac{\pi}{\sin \pi z}\bigl(f(z)\bigr),
\EqnTag{III}{I}{3}
\]
les hypothèses restant les mêmes que ci-dessus.

Les formules qu'on vient d'écrire conduisent facilement à la sommation de certaines séries particulières, renfermant un nombre infini de termes\footnotemark\footnotetext{ Cf.~\textit{Œuvres de Cauchy}, série~II, t.~VII, 1827, p.~345--362.}.

Soit, par exemple, $f(z)$ une fonction rationnelle ou méromorphe, telle que le résidu intégral de l'expression $\pi \cot \pi z\,f(z)$ s'annule (\textit{voir} le \no\Sref{17}). En prenant pour le contour~$C$ un cercle ayant l'origine comme centre et en faisant croître indéfiniment le rayon de ce cercle par des valeurs convenablement choisies, l'intégrale~\Eref{III}{I}{1} tendra vers zéro, de sorte que l'égalité~\Eref{III}{I}{2} deviendra
\[
\sum^{+\infty}_{-\infty} f(\nu) = -\residuesum\pi\cot \pi z\bigl(f(z)\bigr).
\EqnTag{III}{I}{4}
\]

Si le résidu intégral de l'expression $\smfrac{\pi}{\sin \pi z} f(z)$ se réduit à zéro, on déduit de même de l'égalité~\Eref{III}{I}{3} la formule
\[
\sum^{+\infty}_{-\infty}\Pow{(-1)}{\nu}f(\nu)
  = -\residuesum \frac{\pi}{\sin \pi z}\bigl(f(z)\bigr).
\EqnTag{III}{I}{5}
\]

On suppose, bien entendu, que les séries qui figurent dans les égalités \Eref{III}{I}{4} et~\Eref{III}{I}{5} soient convergentes et que leurs termes soient réunis en groupes comme l'indique l'égalité~\Eref{II}{II}{2}, \Pgref{page}{30}.

Comme les modules $ \Abs{\cot \pi z}$ et $\Abs{\smfrac{1}{\sin \pi z}}$ restent au-dessous d'une limite finie sur les cercles $\Abs{z} = \nu - \tfrac{1}{2}$, $\nu = 1,~2,~\dotsc$ (\textit{voir} la note de la \Pgref{page}{32}), on peut conclure des résultats établis au \no\Sref{17} que les conditions énoncées ci-dessus sont vérifiées toutes les fois que~$f(z)$ est une fonction rationnelle admettant le point à l'infini \Pg{54} comme zéro d'un ordre $\geqq 2$. Dans ce cas, les séries \Eref{III}{I}{4} et~\Eref{III}{I}{5} seront d'ailleurs absolument convergentes.

Si~$f(z)$ est une fonction rationnelle ayant $z =\infty$ comme zéro simple, on pourra l'écrire sous la forme $f(z) = \smfrac{A}{z} + \varphi(z)$, $A$~étant une constante et~$\varphi(z)$ une fonction rationnelle admettant $z =\infty$ comme zéro d'un ordre $\geqq 2$. Comme les résidus intégraux des expressions $\smfrac{\cot\pi z}{z}$ et~$\smfrac{1}{z\sin\pi z}$ se réduisent à zéro, puisque leurs termes se détruisent deux à deux, il en sera de même, d'après ce que nous venons de dire, des résidus intégraux des expressions $\pi \cot\pi z f(z)$ et $\smfrac{\pi}{\sin\pi z} f(z)$ et, par suite, les formules \Eref{III}{I}{4} et~\Eref{III}{I}{5} seront encore applicables, en réunissant toutefois, dans la série~\Eref{III}{I}{4}, les termes correspondant à des valeurs égales et de signes contraires de l'indice~$\nu$.

L'égalité~\Eref{III}{I}{4} nous donne, en faisant par exemple $f(z)=\smfrac{1}{\Pow{(x+z)}{2}}$,
\[
\sum_{-\infty}^{+\infty} \frac{1}{\Pow{(x+\nu)}{2}} = \frac{\Pow{\pi}{2}}{\Pow{\sin}{2} \pi x},
\]
et, pour $f(z)=\smfrac{1}{a + b\Pow{z}{2}}$,
\[
\sum_{0}^{\infty} \frac{1}{a + b\Pow{\nu}{2}}\Sic{2}
  = - \frac{1}{2a} - \frac{1}{2}\, \residuesum \frac{\pi \cot\pi z}{(a+b\Pow{z}{2})}
  = - \frac{1}{2a} + \frac{\pi}{2\sqrt{ab}}
        \frac{\Powfr{e}{\pi\sqrt{\fnfrac{a}{b}}} + \Powfr{e}{-\pi\sqrt{\fnfrac{a}{b}}}}
             {\Powfr{e}{\pi\sqrt{\fnfrac{a}{b}}} - \Powfr{e}{-\pi\sqrt{\fnfrac{a}{b}}}}.
\]

La formule~\Eref{III}{I}{5} reste valable si l'on pose $f(z) = \varphi(z) \sin az$ ou $f(z) = \varphi(z) \cos az$, $\varphi(z)$~étant une fonction rationnelle s'annulant à l'infini et $a$~une constante réelle comprise entre $-\pi$ et~$\pi$. En effet, en remplaçant les fonctions trigonométriques par des exponentielles, on constate aisément (\textit{Cf}.~la note \Pgref{p.}{32}), que les expressions
\[
\Abs{\frac{\sin az}{\sin\pi z}}\quad \text{et}\quad
\Abs{\frac{\cos az}{\sin\pi z}\vphantom{\frac{\sin az}{\sin\pi z}}}
\]
restent au-dessous d'une limite finie sur les cercles
\[
\Abs{z} = \nu - \smfrac{1}{2}\qquad (\nu = 1, 2, \dotsc)
\]
et, d'autre part, que ces mêmes expressions tendent uniformément \Pg{55} vers zéro lorsque le point $z\equiv \rho\,\Pow{e}{i\psi}$ tend vers l'infini en restant intérieur à l'un des angles $\eps < \psi < \pi-\eps$, $\pi+\eps < \psi < 2\pi-\eps$, $\eps$~étant un nombre positif aussi petit que l'on voudra. Comme le module $\Abs{z\varphi(z)}$, par hypothèse, reste inférieur à une quantité finie à partir d'une certaine valeur de $\Abs{z}$, ces mêmes remarques seront applicables au produit de l'une quelconque des expressions
\[
\frac{\pi}{\sin\pi z}\, \varphi(z) \sin az
\quad \text{et} \quad
\frac{\pi}{\sin\pi z}\, \varphi(z) \cos az
\]
par le facteur~$z$, et, d'après le \no\Sref{17}, les résidus intégraux de ces expressions se réduiront donc à zéro, ce qui justifie notre assertion. On aura par suite, sous les conditions énoncées,
\begin{align*}
  \sum_{1}^{\infty} \Pow{(-1)}{\nu}
    \bigl[\varphi(\nu) - \varphi(-\nu)\bigr] \sin\nu a
  &= -\pi\, \residuesum \frac{\sin az}{\sin\pi z} \bigl(\varphi(z)\bigr), \\
  \varphi(0) +
  \sum_{1}^{\infty} \Pow{(-1)}{\nu}
    \bigl[\varphi(\nu) + \varphi(-\nu)\bigr] \cos\nu a
  &= -\pi\, \residuesum \frac{\cos az}{\sin\pi z} \bigl(\varphi(z)\bigr).
\end{align*}

On trouve, par exemple, pour $\varphi(z) = \smfrac{1}{x-z}$,
\begin{align*}
  \sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\nu \sin\nu a}{\Pow{x}{2} - \Pow{\nu}{2}}
  &= \frac{\pi}{2} \frac{\sin ax}{\sin\pi x}, \\
  \sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\cos\nu a}{\Pow{x}{2} - \Pow{\nu}{2}}
  &= -\frac{1}{2\Pow{x}{2}} + \frac{\pi}{2x} \frac{\cos ax}{\sin\pi x}.
\end{align*}

Dans certains cas, les formules \Eref{III}{I}{4}~et \Eref{III}{I}{5} permettent de transformer une série donnée en une autre dont la convergence est plus rapide. Ainsi, en faisant dans~\Eref{III}{I}{5} $f(z) = \smfrac{z}{\Pow{e}{\pi az} - \Pow{e}{-\pi az}}$, $a$~étant une constante réelle quelconque, Cauchy en déduit l'égalité
\[
\sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\nu}{\Pow{e}{\pi a\nu} - \Pow{e}{-\pi a\nu}}
  = - \frac{1}{4\pi a}
    - \frac{1}{\Pow{a}{2}} \sum_{1}^{\infty} \Pow{(-1)}{\nu}
          \frac{\nu}{\Powfr{e}{\fnfrac{\pi\nu}{a}} - \Powfr{e}{-\fnfrac{\pi\nu}{a}}}.
\]

Pour les petites valeurs numériques de~$a$, la convergence du second membre est évidemment très rapide, tandis que le premier membre converge lentement.

\Paragraph{27.} Nous allons maintenant transformer les formules générales \Pg{56} établies au début de ce Chapitre, en commençant par la formule~\Eref{III}{I}{2}. Pour simplifier, nous supposerons d'abord la fonction~$f(z)$ holomorphe à l'intérieur du contour~$C$, de sorte que le second membre de cette formule se réduit à son premier terme.

Soient $\alpha$ et~$\beta$ les points où~$C$ est coupé par l'axe réel

\[
m - 1 < \alpha < m,\quad  n < \beta < n + 1,
\EqnTag{III}{I}{6}
\]
et désignons par~$\alpha\gamma'\beta$ la partie supérieure et par~$\alpha\gamma''\beta$ la partie inférieure de ce contour. Nous laissant guider par cette observation que $\smfrac{1}{i} \cot\pi z$ tend vers~$-1$ dans la direction de l'axe imaginaire positif et vers~$+ 1$ dans la direction opposée, nous substituerons, dans le second membre de la formule~\Eref{III}{I}{2},
\[
\frac{1}{i} \cot\pi z = -1 - \frac{2}{\Pow{e}{-2\pi iz} - 1}\qquad
    \text{sur l'arc $\alpha\gamma' \beta$}\phantom{'.}
\]
et
\[
\frac{1}{i} \cot\pi z = \phantom{-} 1 + \frac{2}{\Pow{e}{2\pi iz} - 1}\phantom{{}^-}\qquad
    \text{sur l'arc $\alpha\gamma''\beta$}.
\]

Par ces substitutions, l'expression en question devient
\[
    \frac{1}{2} \int_{\alpha\gamma''\beta} f(z)\, dz
  - \frac{1}{2} \int_{\beta\gamma'\alpha}  f(z)\, dz
  + \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}
  - \int_{\beta\gamma'\alpha}  \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}.
\]

Or on a, en posant $z = \tau + it$,
\[
  \int_{\alpha\gamma''\beta} f(z)\, dz
  = - \int_{\beta\gamma'\alpha} f(z)\, dz
  = \int_{\alpha}^{\beta} f(\tau)\, d\tau,
\EqnTag{III}{I}{7}
\]
puisqu'on suppose la fonction~$f(z)$ holomorphe à l'intérieur de~$C$; la formule~\Eref{III}{I}{2} prendra donc la forme suivante:
\[
    \sum_{m}^{n} f(\nu) = \int_{\alpha}^{\beta} f(\tau)\, d\tau
  + \int_{\alpha\gamma'\beta}  \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
  + \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}.
\EqnTag{III}{I}{8}
\]

Prenons, en particulier, pour le contour~$C$ un rectangle symétrique par rapport à l'axe réel et dont les côtés verticaux passent respectivement par les points $z = \alpha$ et~$z = \beta$. En désignant par~$2\delta$ la hauteur de ce rectangle, la formule~\Eref{III}{I}{8} deviendra
\[
  \sum_{m}^{n} f(\nu) = \int_{\alpha}^{\beta} f(\tau)\, d\tau
  + I(\alpha, \delta) - I(\beta, \delta) + R(\delta),
\EqnTag{III}{I}{9}
\]
\Pg{57} en posant, pour abréger,
\begin{align*}
I(\tau,\delta)
&= \int^{\tau + i\delta}_{\tau} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
 + \int^{\tau - i\delta}_{\tau} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}, \\[1ex]
R(\delta)
&= \int^{\beta}_{\alpha}
    \frac{f(\tau + i\delta)\, d\tau}{\Pow{e}{-2\pi i\tau + 2\pi\delta} - 1}
 + \int^{\beta}_{\alpha}
    \frac{f(\tau - i\delta)\, d\tau}{\Pow{e}{ 2\pi i\tau + 2\pi\delta} - 1}.
\end{align*}

La formule~\Eref{III}{I}{9} se simplifie dans le cas où sont vérifiées les conditions suivantes:

\smallskip

\primo~\textit{La fonction~$f(z)$ est holomorphe pour $\alpha \leqq \tau \leqq \beta$, quel que soit~$t$};

\secundo~\textit{L'égalité}
\[
\lim_{t=\pm\infty} \Pow{e}{-2\pi\Abs{t}}f(\tau +it) = 0
\EqnTag{III}{I}{A}
\]
\textit{a lieu uniformément pour} $\alpha \leqq \tau \leqq \beta$.

\smallskip

En effet, dans ces conditions, la formule~\Eref{III}{I}{9} reste valable quelque grand que soit~$\delta$ et, lorsque $\delta$~croît indéfiniment, $R(\delta)$~tendra vers zéro, de sorte qu'on obtient
\[
\sum^n_m f(\nu)
= \int^{\beta}_{\alpha} f(\tau)\, d\tau
+ \lim_{\delta=\infty} \bigl[I(\alpha,\delta) - I(\beta,\delta)\bigr].
\EqnTag{III}{I}{I}
\]

Resserrons davantage les hypothèses en supposant que:

\smallskip

\primo~\textit{La fonction~$f(z)$ est holomorphe pour $\tau \geqq \alpha$, quel que soit}~$t$;

\secundo~\textit{La condition~\Eref{III}{I}{A} est vérifiée uniformément pour $\alpha \leqq \tau \leqq \beta$, quelque grand que soit}~$\beta$;

\tertio~\textit{La fonction~$f(z)$ est assujettie à la condition}
\[
\lim_{\tau=\infty} \int^{+\infty}_{-\infty}
  \Pow{e}{-2\pi\Abs{t}}\, \Abs{f(\tau +it)}\, dt = 0.
\EqnTag{III}{I}{B}
\]

La formule~\Eref{III}{I}{I} subsistera quelque grand que soit~$n$, et comme l'on a, en posant $\beta = n + \smfrac{1}{2}$, $z = \beta + it$,
\[
\Abs{I(\beta,\delta)}
< \int^{+\delta}_{-\delta}
    \frac{\Abs{f(\beta + it)}}{\Pow{e}{2\pi\Abs{t}} + 1}\, dt
< \int^{+\delta}_{-\delta}
    \Pow{e}{-2\pi\Abs{t}}\, \Abs{f(\beta + it)}\, dt,
\]
\Pg{58} on voit que l'intégrale $I(\beta,\infty)$ a un sens et qu'elle tend vers zéro lorsque~$n$ ou~$\beta$ augmente indéfiniment, de sorte que la formule en question deviendra
\[
  \sum_{m}^{\infty} f(\nu)
  = \int_{\alpha}^{\infty} f(\tau)\, d\tau
    + \int_{\alpha}^{\alpha + i\infty} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
    + \int_{\alpha}^{\alpha - i\infty} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1},
\EqnTag{III}{I}{II}
\]
si la série qui figure au premier membre est convergente, et, si cette série diverge,
\[
\left\{
\begin{aligned}
\lim_{n=\infty} &\biggl[\, \sum_{m}^{n} f(\nu)
  - \int_{\alpha}^{n + \frac{1}{2}} f(\tau)\, d\tau\biggr] \\
&\quad= \int_{\alpha}^{\alpha + i\infty} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
+ \int_{\alpha}^{\alpha - i\infty} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}.
\end{aligned}
\right.
\EqnTagX{III.I.IIa}{(II)_a}
\]

\Paragraph{28.} Nous introduirons dès maintenant certaines notations dont nous aurons à faire un usage continuel dans la suite de cet ouvrage. En écrivant toujours $z = \tau +it$, nous poserons
\[
\frac{1}{\Pow{e}{-2\pi iz} - 1} = \Psi(\tau, t) + iX(\tau, t),
\EqnTag{III}{I}{10}
\]
d'où
\[
\left\{
\begin{aligned}
  \Psi(\tau,t)
  &= \frac{\cos 2\pi\tau - \Pow{e}{-2\pi t}}
          {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}}, \\[1ex]
  X(\tau,t)
  &= \frac{\sin 2\pi\tau}
          {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}},
\end{aligned}
\right.
\EqnTag{III}{I}{11}
\]
et, d'autre part,
\[
\left\{
\begin{aligned}
  p(\tau,t) &= \smfrac{1}{2}\, \bigl[f(\tau+it) + f(\tau-it)\bigr], \\[1ex]
  q(\tau,t) &= \smfrac{1}{2i}  \bigl[f(\tau+it) - f(\tau-it)\bigr],
\end{aligned}
\right.
\EqnTag{III}{I}{12}
\]
de sorte que $p(\tau, t)$ et~$iq(\tau, t)$ représentent respectivement les parties réelle et imaginaire de la fonction~$f(\tau+it)$, dans le cas où celle-ci est réelle pour $t = 0$.

Avec ces notations, le premier terme de l'expression~$I(\tau, \delta)$ s'écrit
\[
i\int_{0}^{\delta} \bigl[p(\tau, t) + iq(\tau, t)\bigr]
  \bigl[ \Psi(\tau, t) + iX(\tau, t) \bigr]\, dt,
\]
\Pg{59} et comme le second terme se déduit du premier en changeant $i$ en~$-i$, il en résulte
\[
I(\tau,\delta) = -2\int^{\delta}_0 Q(\tau,t)\, dt,
\]
où
\[
Q(\tau,t) = p(\tau,t)\, X(\tau,t) + q(\tau,t)\, \Psi(\tau,t).
\EqnTag{III}{I}{13}
\]

On pourra donc écrire les égalités \Eref{III}{I}{I} et~\Eref{III}{I}{II} sous la forme
\begin{align*}
\sum^n_m f(\nu)
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
    - 2\int^{\infty}_0 \bigl[Q(\alpha,t) - Q(\beta,t)\bigr]\, dt,
\EqnTagX{III.I.Ipr}{(I')}
 \\[1ex]
\sum^{\infty}_m f(\nu)
&= \int^{\infty}_{\alpha} f(\tau)\, d\tau
    - 2\int^{\infty}_0 Q(\alpha,t)\, dt,
\EqnTagX{III.I.IIpr}{(II')}
\end{align*}

Dans le cas où l'on a
\[
\alpha = m-\smfrac{1}{2}\qquad \text{ou}\qquad \beta = n+\smfrac{1}{2},
\]
ces formules se simplifient, en vertu de l'égalité
\[
Q\left(\nu + \smfrac{1}{2}, t\right)
  = -\frac{q(\nu + \frac{1}{2}, t)}{\Pow{e}{2\pi t} + 1},
\EqnTag{III}{I}{14}
\]
qui a lieu pour tout nombre entier~$\nu$.

\Paragraph{29.} Les formules qu'on vient d'établir supposent essentiellement les nombres $\alpha$ et~$\beta$ compris entre les limites~\Eref{III}{I}{6}, et doivent être modifiées si l'une de ces limites est atteinte.

Faisons d'abord tendre~$\alpha$ vers~$m-1$, et cherchons la modification qui en résultera pour la formule~\Eref{III}{I}{9}. Pour simplifier le calcul, nous allons reprendre un moment l'égalité~\Eref{III}{I}{8}, en choisissant le contour d'intégration comme l'indique la figure ci-dessous, où les arcs $c'$ et~$c''$ font partie d'un cercle décrit du point~$m-1$ comme centre avec le rayon~$\eps$, et où l'on a
\begin{gather*}
\alpha = m-1+\eps,\qquad a' = m-1+i\eps,\qquad b' = m-1+i\delta, \\
a'' = m-1-i\eps,\qquad b'' = m-1-i\delta.
\end{gather*}

Le contour~$C$ étant ainsi choisi, on doit d'abord substituer~$m-1$ à~$\alpha$ dans le terme~$R(\delta)$ de l'égalité~\Eref{III}{I}{9}, et, d'autre part, les deux \Pg{60} intégrales qui figurent dans l'expression $I(\alpha, \delta)$ doivent être prises respectivement le long du chemin~$\alpha a'b'$ (composé de l'arc $c'$~et du segment rectiligne~$a'b'$) et le long du chemin symétrique~$\alpha a''b''$.

\Figure{2}{072}

La somme des intégrales relatives aux segments $a'b'$ et~$a''b''$ s'écrit, en posant $z = m-1+it$, et en utilisant la notation~\Eref{III}{I}{12},
\[
i\int^{\delta}_{\eps} \frac{f(m-1+it) - f(m-1-it)}{\Pow{e}{2\pi t} - 1}\, dt
  = -2\int^{\delta}_{\eps} \frac{q(m-1,t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]

Sur l'arc~$c'$ on a
\[
\frac{f(z)}{\Pow{e}{-2\pi iz} - 1}
  = -\frac{1}{2\pi i} \frac{f(z)}{z-(m-1)} + \varphi(z),
\]
le module de~$\varphi(z)$ restant au-dessous d'une limite finie lorsque~$\eps$ décroît vers zéro. Il en résulte que l'intégrale prise le long de cet arc et qui s'écrit, en posant $z-(m-1) = \eps\,\Pow{e}{i\psi}$,
\[
-\frac{1}{2\pi} \int^{\fnfrac{\pi}{2}}_0 f(m - 1 + \eps\,\Pow{e}{i\psi})\, d\psi
+ i\eps \int^{\fnfrac{\pi}{2}}_0 \varphi(z)\, \Pow{e}{i\psi}\, d\psi,
\]
tend vers~$-\smfrac{1}{4} f(m-1)$ lorsque~$\eps$ s'annule, et un raisonnement identique montre qu'il en est de même de l'intégrale prise sur l'arc~$c''$. Donc la somme de ces deux intégrales aura pour limite~$-\smfrac{1}{2} f(m-1)$\footnotemark\footnotetext{Il importe d'observer, en vue d'applications ultérieures, que ce résultat repose sur la seule hypothèse que la fonction~$f(z)$ prend une valeur finie et déterminée au point $z = m-1$ (qu'elle y soit holomorphe ou non), de telle sorte que la différence $f(z) - f(m-1)$ tende uniformément vers zéro avec~$\eps$ pour $-\smfrac{\pi}{2}\leqq\psi\leqq\smfrac{\pi}{2}$.}.

On voit, en somme, en choisissant le contour d'intégration comme il a été dit et en faisant ensuite tendre~$\eps$ vers zéro, que \Pg{61} l'égalité~\Eref{III}{I}{9} subsiste encore pour $\alpha = m-1$, à condition de poser
\[
I(m-1,\delta) = -\frac{1}{2}f(m-1)
    - 2\int^{\delta}_0 \frac{q(m-1, t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]
En modifiant le contour comme l'indique la ligne marquée dans la figure en pointillé, et en faisant ensuite s'évanouir le rayon du \Example{18}demi-cercle, on conclut de même que l'égalité en question subsiste aussi pour $\alpha = m$, si l'on pose
\[
I(m,\delta) = \frac{1}{2}f(m)
    - 2\int^{\delta}_0 \frac{q(m, t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]

Des remarques analogues s'appliquent à l'expression $I(\beta,\delta)$, lorsque le nombre~$\beta$ tend vers l'une ou l'autre des deux limites entre lesquelles il est compris.

Les résultats qui précèdent permettent de modifier de différentes manières les formules établies aux \nos\Sref{27} et~\Sref{28}.

Ainsi, en faisant dans l'égalité~\Eref{III}{I}{9} $\alpha = m$, $\beta = n$, $\delta = \infty$, on en déduit la formule
\[
\left\{
\begin{aligned}
\sum^n_m f(\nu) &= \frac{1}{2}\bigl[f(m) + f(n)\bigr] \\
&\quad
  + \int^n_m f(\tau)\, d\tau
  - 2\int^{\infty}_0 \frac{q(m,t) - q(n,t)}{\Pow{e}{2\pi t} - 1}\, dt,
\end{aligned}
\right.
\EqnTag{III}{I}{III}
\]
qui subsiste lorsque les deux premières conditions de la \Pgref{page}{57} sont vérifiées pour $\alpha= m$, $\beta = n$.

Si les trois dernières conditions de la \Pgref{page}{57} sont remplies pour $\alpha = m$, on pourra faire croître indéfiniment le nombre~$n$ dans la formule précédente, et l'on trouve alors
\[
\sum^{\infty}_m f(\nu) = \frac{1}{2} f(m) + \int^{\infty}_m f(\tau)\, d\tau
  - 2\int^{\infty}_0 \frac{q(m, t)\, dt}{\Pow{e}{2\pi t} - 1}.
\EqnTag{III}{I}{IV}
\]

Dans le cas où lesdites conditions se trouvent vérifiées pour $\alpha = m-1$, on aura aussi
\[
\sum^{\infty}_m f(\nu)
  = -\frac{1}{2} f(m-1) + \int^{\infty}_{m-1} f(\tau)\, d\tau
      - 2\int^{\infty}_0 \frac{q(m-1,t)}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{III}{I}{V}
\]
\Pg{62} formule qui reste encore valable dans le cas où $f(z)$~présente au point $z = m-1$ le caractère indiqué dans la note de la \Pgref{page}{60}.

Si la série qui figure au premier membre des deux dernières formules était \Example{75}divergente, on devrait les remplacer par d'autres analogues à~\Eqr{III.I.IIa}{(II)$_a$}.

\Paragraph{30.} Appliquons à la fonction~$f(x+z)$ la formule~\Eref{III}{I}{9} en posant $m = n = 0$, et faisons tendre~$\alpha$ vers~$0$, $\beta$ vers~$1$ et~$\delta$ vers~$\infty$, ce qui est permis si l'on suppose les deux premières conditions de la \Pgref{page}{57} vérifiées pour $x_1\leqq\tau\leqq x_1 + 1$, $x_1$~désignant la partie réelle de~$x$. En tenant compte des résultats établis au \no\Sref{29}, on trouvera
\begin{align*}
f(x) = -\frac{1}{2} \bigl[f(x+1) - f(x)\bigr]
&+ \int_0^1 f(x + \tau)\, d\tau \\
&+ 2\int_0^\infty \frac{q(x+1,t) - q(x,t)}{\Pow{e}{2\pi t} - 1}\, dt.
\end{align*}

Comme d'ailleurs $\dint_0^1 f(x+\tau)\,d\tau = \int_x^{x+1} f(x)\,dx$, il en résulte que la fonction
\[
\Phi(x) = -\frac{1}{2}f(x) + \int^x f(x)\, dx
        + 2\int_0^\infty \frac{q(x,t)\, dt}{\Pow{e}{2\pi t} - 1}
\EqnTag{III}{I}{VI}
\]
(en supposant, bien entendu, que la dernière intégrale ait un sens, ce qui ne résulte pas nécessairement des conditions de la \Pgref{page}{57}, et en fixant convenablement la limite inférieure de la première intégrale) jouit de la propriété
\[
\Phi(x+1) - \Phi(x) = f(x).
\]

En d'autres termes, $\Phi(x)$~est ce qu'on appelait autrefois \textit{l'\Example{44}intégrale finie de la fonction}~$f(x)$, et qu'on désignait par~$\sum f(x)$.

\Paragraph{31.} Voici une autre transformation de la formule~\Eref{III}{I}{8} qui nous sera utile plus loin. En y substituant
\[
\left\{
\begin{alignedat}{5}
\frac{1}{\Pow{e}{-2\pi iz} - 1} &= \Pow{e}{ 2\pi iz} &&+ \Pow{e}{ 4\pi iz} &&+ \dotsb
&&+ \Pow{e}{ 2\mu\pi iz} &&+ \frac{\Pow{e}{ 2\mu\pi iz}}{\Pow{e}{-2\pi iz} - 1}, \\[1ex]
\frac{1}{\Pow{e}{ 2\pi iz} - 1} &= \Pow{e}{-2\pi iz} &&+ \Pow{e}{-4\pi iz} &&+ \dotsb
&&+ \Pow{e}{-2\mu\pi iz} &&+ \frac{\Pow{e}{-2\mu\pi iz}}{\Pow{e}{ 2\pi iz} - 1},
\end{alignedat}
\right.
\EqnTag{III}{I}{15}
\]
\Pg{63} et en remarquant qu'on a, pour chaque indice~$\nu$,
\[
  \int_{\alpha\gamma'\beta}  \Pow{e}{ 2\nu\pi iz}\, f(z)\, dz
+ \int_{\alpha\gamma''\beta} \Pow{e}{-2\nu\pi iz}\, f(z)\, dz
= 2\int^{\beta}_{\alpha} f(\tau)\cos 2\nu\pi\tau\, d\tau,
\]
puisque la fonction~$f(z)$ est, par hypothèse, holomorphe à l'intérieur du contour $C$, on trouve d'abord
\[
\left\{
\begin{aligned}
\sum^n_m f(\nu)
& = \int^{\beta}_{\alpha} f(\tau)\, d\tau
  + 2\sum^{\mu}_1 \int^{\beta}_{\alpha} f(\tau)\cos 2\nu\pi\tau\, d\tau \\
&\quad + \int_{\alpha\gamma'\beta}
    \frac{\Pow{e}{ 2\mu\pi iz}\, f(z)}{\Pow{e}{-2\pi iz} - 1}\, dz
  + \int_{\alpha\gamma''\beta}
    \frac{\Pow{e}{-2\mu\pi iz}\, f(z)}{\Pow{e}{ 2\pi iz} - 1}\, dz.
\end{aligned}
\right.
 \EqnTag{III}{I}{16}
\]

Supposons maintenant la condition
\[
\lim_{t=\pm\infty} \Pow{e}{-2(\mu+1)\pi\Abs{t}}\, f(\tau + it) = 0
\]
vérifiée uniformément pour $\alpha\leqq\tau\leqq\beta$ et la fonction~$f(z)$ holomorphe dans la bande correspondante.

En choisissant pour le contour~$C$ le même rectangle que \Pgref{page}{56}, et en faisant croître~$\delta$ indéfiniment, on trouve alors que les parties des deux dernières intégrales ci-dessus qui sont relatives aux côtés horizontaux de ce rectangle tendent vers zéro, de sorte que la formule~\Eref{III}{I}{16} se simplifie.

Admettons, en particulier, que les conditions énoncées tout à l'heure soient remplies pour $0 \leqq \tau \leqq n$; remplaçons dans l'égalité~\Eref{III}{I}{16} $n$~par~$n-1$ et~$m$ par l'unité, faisons tendre~$\alpha$ vers~$0$, $\beta$ vers~$n$ et~$\delta$ vers~$\infty$, et ajoutons aux deux membres le terme~$f(0)$. En suivant fidèlement la méthode exposée au \no\Sref{29}, nous trouvons ainsi la formule dont nous aurons bientôt à faire usage:
\[
\left\{
\begin{aligned}
\sum^{n-1}_0 f(\nu)
&= \frac{1}{2}\bigl[f(0) - f(n)\bigr] + \int^n_0 f(\tau)\, d\tau \\
&\quad
  + 2\sum^{\mu}_1 \int^n_0 f(\tau)\, \cos 2\nu\pi\tau\, d\tau \\
&\quad
  + 2\int^{\infty}_0\bigl[q(n,t) - q(0,t)\bigr]\,
                   \frac{\Pow{e}{-2\mu\pi t}}{\Pow{e}{2\pi t} - 1}\, dt.
\end{aligned}
\right.
\EqnTag{III}{I}{VII}
\]

\Paragraph{32.} Nous avons établi les formules des \nos\Sref{27}--\Sref{31} en supposant \Pg{64} la fonction~$f(z)$ holomorphe en tout point de la région limitée par le contour d'intégration. Mais il est facile de voir comment se modifient ces formules dans le cas où~$f(z)$, tout en restant uniforme dans cette région, y possède un nombre fini de points singuliers.

Pour fixer les idées, supposons que la fonction~$f(z)$ présente ce caractère dans la bande~$B$, définie par les inégalités $\alpha < \tau < \beta$, et cherchons comment se modifie la formule~\Eref{III}{I}{I}. Pour arriver à un résultat simple et précis, nous admettrons qu'aucun des points singuliers de~$f(z)$ compris dans~$B$ n'est situé sur l'axe réel.

Reprenons alors la formule~\Eref{III}{I}{2}, en choisissant le contour~$C$ comme à la \Pgref{page}{56}, mais en prenant~$\delta$ assez grand pour que les points singuliers dont il s'agit soient tous intérieurs à ce contour.

Dans l'hypothèse actuelle, on doit d'abord tenir compte du dernier terme de la formule~\Eref{III}{I}{2}, qui s'écrit $-\residuesum_B \pi\cot\pi z\bigl(f(z)\bigr)$, ce qui constitue une première modification du raisonnement donné au \no\Sref{27}; d'autre part, les égalités~\Eref{III}{I}{7} devront maintenant être remplacées par les suivantes:
\begin{align*}
\int_{\alpha \gamma' \beta}  f(z)\, dz
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
   - 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr), \\[1ex]
\int_{\alpha \gamma'' \beta} f(z)\, dz
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
   + 2\pi i\, \residuesum_{B_2}\bigl(f(z)\bigr),
\end{align*}
$B_1$ et~$B_2$ désignant respectivement les moitiés supérieure et inférieure de la bande~$B$. Le reste de notre raisonnement ne subit aucune modification, et nous arrivons donc à cette conclusion que, \textit{dans l'hypothèse admise ci-dessus, on doit retrancher du second membre de la formule~\Eref{III}{I}{I} l'expression}
\[
\residuesum_B \pi\cot\pi z\bigl(f(z)\bigr)
+ \pi i\, \biggl\{\residuesum_{B_1}\bigl(f(z)\bigr)
                - \residuesum_{B_2}\bigl(f(z)\bigr)\biggr\},
\]
laquelle, à l'aide des substitutions indiquées au début du \no\Sref{27}, peut encore être mise sous la forme
\[
2\pi i\, \biggl\{
    \residuesum_{B_2} \frac{\bigl(f(z)\bigr)}{\Pow{e}{ 2\pi iz} - 1}
  - \residuesum_{B_1} \frac{\bigl(f(z)\bigr)}{\Pow{e}{-2\pi iz} - 1}
  \biggr\}.
\]

Les autres formules subiront des modifications analogues.

\Paragraph[\Pg{65}]{33.} Voici une dernière transformation de la formule~\Eref{III}{I}{2} qui s'opère immédiatement, et dont nous aurons à tirer parti plus loin. Supposons de nouveau la fonction~$f(z)$ holomorphe sur~$C$ et à l'intérieur de ce contour. Il en sera alors de même de sa fonction intégrale~$F(z)$, et, en intégrant par parties, on pourra donc écrire la formule dont il s'agit sous la forme
\[
\sum^n_m f(\nu) = \frac{1}{2\pi i} \int_C
    \Pow{\left(\frac{\pi}{\sin \pi z}\right)}{2} F(z)\, dz.
\]

Admettons, en particulier, que les trois dernières conditions de la \Pgref{page}{57} soient vérifiées pour la fonction~$F(z)$, et choisissons le contour~$C$ comme au \no\Sref{27}. En observant que le module de~$\sin\pi z$ se comporte asymptotiquement comme l'expression~$\smfrac{1}{2}\Pow{e}{\pi \Abs{t}}$ sur toute droite parallèle à l'axe imaginaire, on s'assure qu'il est permis de faire tendre successivement~$\delta$ et~$n$ vers l'infini, dans l'égalité ci-dessus, et l'on obtient ainsi la formule
\[
\sum^{\infty}_m f(\nu)
= -\frac{1}{2\pi i} \int^{\alpha + i\infty}_{\alpha - i\infty}
    \Pow{\left(\frac{\pi}{\sin \pi z}\right)}{2} F(z)\, dz,
\EqnTag{III}{I}{VIII}
\]
$\alpha$~étant un nombre quelconque compris entre $m-1$~et~$m$.

\Paragraph{34.} Passons à la formule~\Eref{III}{I}{3} et indiquons-en rapidement quelques transformations, analogues à celles que nous avons fait subir plus haut à la formule~\Eref{III}{I}{2}.

Admettons que \textit{la fonction~$f(z)$ est holomorphe dans la bande $\alpha\leqq \tau \leqq \beta$} et que \textit{l'égalité}
\[
\lim_{t=\pm\infty} \Pow{e}{-\pi\Abs{t}}\, f(\tau + it) = 0
\EqnTagX{III.I.A1}{(A_1)}
\]
\textit{a lieu uniformément pour $\alpha\leqq \tau \leqq \beta$}.

En choisissant le contour~$C$ comme au \no\Sref{27}, la formule~\Eref{III}{I}{3} est alors applicable quel que soit~$\delta$, et devient pour $\delta =\infty$:
\[
\left\{
\begin{aligned}
&\sum^n_m \Pow{(-1)}{\nu} f(\nu) \\
&\quad
  = \frac{1}{2\pi i}\, \lim_{\delta=\infty} \left[\,
    \int^{\beta + i\delta}_{\beta - i\delta}  \frac{\pi}{\sin\pi z}\, f(z)\, dz
  - \int^{\alpha + i\delta}_{\alpha - i\delta}\frac{\pi}{\sin\pi z}\, f(z)\, dz
  \right].
\end{aligned}
\right.
\EqnTag{III}{I}{IX}
\]

\Pg{66} Si l'on pose
\[
\frac{1}{2i\, \sin\pi z} \equiv \frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
  = - \bigl[\Psi_1(\tau,t) + iX_1(\tau,t)\bigr],
\]
d'où
\[
\left\{
\begin{aligned}
\Psi_1(\tau,t)
&= \frac{\cos\pi\tau(\Pow{e}{\pi t} - \Pow{e}{-\pi t})}
        {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}}, \\[1ex]
X_1(\tau,t)
&= \frac{\sin\pi\tau(\Pow{e}{\pi t} + \Pow{e}{-\pi t})}
        {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}},
\end{aligned}
\right.
\EqnTag{III}{I}{17}
\]
et d'autre part, en se servant toujours de la notation~\Eref{III}{I}{12}, \Pgref{page}{58},
\[
Q_1(\tau,t) = p(\tau,t)\, X_1(\tau,t) + q(\tau,t)\, \Psi_1(\tau,t),
\EqnTag{III}{I}{18}
\]
on pourra écrire~\Eref{III}{I}{IX} sous la forme
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
  = 2\int^{\infty}_0 \bigl[Q_1(\beta,t) - Q_1(\alpha,t)\bigr]\, dt.
\EqnTagX{III.I.IXpr}{(IX')}
\]

Resserrons les hypothèses, en supposant que \textit{les conditions énoncées ci-dessus sont vérifiées quelque grand que soit~$\beta$}, et que \textit{la fonction~$f(z)$ est assujettie à la condition}
\[
\lim_{\tau = \infty} \int^{+\infty}_{-\infty}
  \Pow{e}{-\pi\Abs{t}}\, \Abs{f(\tau +it)}\, dt = 0.
\EqnTagX{III.I.B1}{(B_1)}
\]
On pourra alors faire croître indéfiniment le nombre~$n$ dans les formules ci-dessus, et l'on trouve ainsi
\[
\sum^{\infty}_m \Pow{(-1)}{\nu} f(\nu)
  = -\int^{\alpha + i\infty}_{\alpha - i\infty}
     \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
  = -2\int^{\infty}_0 Q_1(\alpha,t)\, dt.
\EqnTag{III}{I}{X}
\]

Lorsque~$\alpha = m-\smfrac{1}{2}$ ou~$\beta = n + \smfrac{1}{2}$, les formules précédentes prennent un aspect plus simple, à cause de la relation
\[
Q_1\left(\nu + \smfrac{1}{2}\right)\Sic{3}
  = \Pow{(-1)}{\nu}\, \frac{p\left(\nu + \smfrac{1}{2},t\right)}
                    {\Pow{e}{\pi t} + \Pow{e}{-\pi t}}.
\EqnTag{III}{I}{19}
\]
D'autres modifications de ces formules s'obtiennent en faisant coïncider $\alpha$ ou~$\beta$ avec l'une des limites~\Eref{III}{I}{6}. Ainsi la formule~\Eref{III}{I}{IX} \Pg{67} devient, pour $\alpha = m$, $\beta = n$,
\[
\left\{
\begin{aligned}
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
&= \Pow{(-1)}{m} \frac{f(m)}{2} + \Pow{(-1)}{n} \frac{f(n)}{2} \\
&\quad -2 \int^{\infty}_0
    \frac{\Pow{(-1)}{m} q(m,t) - \Pow{(-1)}{n} q(n, t)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}\, dt,
\end{aligned}
\right.
\EqnTag{III}{I}{XI}
\]
et la formule~\Eref{III}{I}{X}, pour $m = 1$, $\alpha = 0$,
\[
\sum^{\infty}_1 \Pow{(-1)}{\nu+1} f(\nu)
= \smfrac{1}{2}f(0)
  + 2\int^{\infty}_0 \frac{q(0,t)\, dt}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}.
\EqnTag{III}{I}{XII}
\]

En adoptant les notations du \no\Sref{27}, on pourra écrire la formule~\Eref{III}{I}{3} sous la forme suivante:
\[
\sum^{n}_m \Pow{(-1)}{\nu} f(\nu)
= \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
- \int_{\alpha\gamma' \beta} \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}},
\]
la fonction~$f(z)$ étant toujours supposée holomorphe à l'intérieur du contour~$C$. Substituons respectivement dans les deux intégrales
\begin{align*}
\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
&= \phantom{-}
    \sum^{\mu-1}_0 \Pow{e}{-(2\nu+1)\pi iz}
        + \frac{\Pow{e}{-2\mu\pi iz}}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}, \\
\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
&= -\sum^{\mu-1}_0 \Pow{e}{ (2\nu+1)\pi iz}
        + \frac{\Pow{e}{ 2\mu\pi iz}}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}};
\end{align*}
nous obtenons une formule qui nous sera utile plus loin:
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu) = 2\sum^{\mu-1}_0 \int^{\beta}_{\alpha}
    f(\tau)\, \cos(2\nu+1)\pi\tau\, d\tau + R_\mu,
\EqnTag{III}{I}{20}
\]
avec
\[
R_\mu
= \int_{\alpha\gamma''\beta} \frac{\Pow{e}{-2\mu\pi iz}\, f(z)}
                                  {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, dz
- \int_{\alpha\gamma' \beta} \frac{\Pow{e}{ 2\mu\pi iz}\, f(z)}
                                  {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, dz.
\]

Dans le cas où la fonction~$f(z)$, tout en étant uniforme et en vérifiant les autres conditions indiquées ci-dessus, présente dans la bande~$B$, définie par l'inégalité $\alpha<\tau<\beta$, un nombre fini de points singuliers, distincts des points $m,~m + 1, \dotsc,~n$, on doit \Pg{68} dans les formules précédentes retrancher du second membre le terme $\residuesum_B\smfrac{\pi}{\sin\pi z}\bigl(f(z)\bigr)$, comme le montre l'égalité~\Eref{III}{I}{3}.

\Paragraph{35.} \AtKey{\Here-s-III-n}{\small\textit{Notes historiques.}~--- L'histoire des formules sommatoires que nous venons d'établir est des plus intéressantes, et montre clairement avec quelle difficulté les idées générales se sont fait jour dans l'Analyse. Nous publierons ici les données que nous avons pu recueillir sur ce sujet, sans avoir d'ailleurs la prétention d'être complet.

C'est la formule~\Eref{III}{I}{VI}, \Pgref{page}{62}, qui a attiré d'abord l'attention des géomètres. Elle a été donnée en~1820 par \bsc{Plana}, dans un Mémoire intitulé: \textit{Sur une nouvelle expression analytique des nombres bernoulliens, propre à exprimer en termes finis la formule générale pour la sommation des suites} (\textit{Memorie della Accademia di Torino}, t.~XXV, p.~403--418). Comme l'indique le titre de son Mémoire, Plana avait établi cette formule, \textit{aussi remarquable par sa simplicité que par sa généralité}, en partant de la formule sommatoire d'Euler, donc par un calcul purement formel.

Trois ans plus tard, \bsc{Abel} est de son côté arrivé à cette formule \textit{très remarquable}, en suivant identiquement la même voie que Plana. \textit{Voir} la Note: \textit{Solution de quelques problèmes à l'aide d'intégrales définies} (\textit{Œuvres complètes d'Abel}, édition Sylow-Lie, t.~I, p.~11--27), où se trouve aussi (p.~27) la formule~\Eref{III}{I}{XII} du \no\Sref{34}. Dans une deuxième Note de l'année~1825: \textit{L'intégrale finie $\sum\limits^n \varphi(x)$ exprimée par une intégrale définie simple} (\textit{ibid}.,\ p.~34--39), Abel a donné diverses généralisations et une nouvelle démonstration de la formule~\Eref{III}{I}{VI}, mais cette démonstration n'est pas plus rigoureuse que la première.

Seule la théorie des fonctions d'une variable complexe pouvait servir de fondement aux formules qui nous occupent, et, en effet, c'est \bsc{Cauchy} qui, sans connaître les travaux de Plana et d'Abel, a donné le premier une démonstration parfaitement exacte des formules \Eref{III}{I}{I} et~\Eref{III}{I}{III}, dans son \textit{Mémoire sur les développements des fonctions en séries périodiques}, lu à l'Académie le 27~février 1826 (\textit{Mémoires de l'Institut}, t.~VI, p.~603--612), Mémoire dont nous aurons à nous occuper ultérieurement. La démonstration de Cauchy, fondée sur la théorie des intégrales singulières, et qui est, à un certain point de vue, la plus simple qu'on puisse donner, fournit immédiatement ces formules sous leur forme générale; mais cependant Cauchy les a établies uniquement pour le cas où la somme figurant au premier membre se réduit à un seul terme.

Il restait donc encore une lacune à combler, et c'est ce qu'a fait \bsc{Schaar} dans un travail intitulé: \textit{Mémoires sur les intégrales eulériennes et sur la convergence d'une certaine classe de séries} (\textit{Mémoires couronnés et Mémoires des savants étrangers publiés par l'Académie de Belgique}, t.~XXII, 1848, p.~3--25), travail qui aurait bien mérité de ne pas tomber dans l'oubli.

\Pg{69} Il en est de même du Mémoire de \bsc{Genocchi}: \textit{Sulla formula sommatoria di Eulero et sulla\Sic{4} teorica dei residui quadratici} (\textit{Annali di Scienze matematiche et fisiche\Sic{5}}, t.~III, 1852, p.~406--436), qui renferme des applications importantes dont nous parlerons plus loin, ainsi que d'un second Mémoire du même auteur: \textit{Intorno ad alcune formule sommatorie} (\textit{ibid}.,\ t.~VI, 1855, p.~70--114), où sont précisées les conditions dans lesquelles sont applicables les formules de Cauchy et Schaar.

Citons aussi deux Mémoires de moindre importance, mais ayant rapport au même sujet, par \bsc{Tortolini}: \textit{Sopra gli integrali à differenze\Sic{6} finite espressi per integrali definiti} (\textit{Annali di Scienze mat.\ et fis\Sic{7}}.,\ t.~IV, 1853), et par \bsc{Mainardi}: \textit{Intorno ad una equazione di Poisson} (\textit{ibid}.).

A partir de cette époque, il semble que les formules en question soient restées à peu près inaperçues des géomètres, jusqu'en~1889, date à laquelle \bsc{Kronecker} est revenu sur le sujet dans son Mémoire: \textit{Bemerkungen über die Darstellung von Reihen durch Integrale} (\textit{Journal de Crelle}, t.~105, p.~345--354), en prenant pour point de départ les Mémoires d'Abel, et sans connaître ni celui de Cauchy, ni ceux de Schaar et de Genocchi.

De son côté, M.~\bsc{Petersen} a donné une démonstration et diverses applications de la formule d'Abel, dans ses \textit{Vorlesungen über Funktionstheorie} (Copenhague,~1898). D'autres applications des formules sommatoires ont été données par \bsc{Hermite} et par MM.~\bsc{Mellin}, \bsc{Jensen} et~H.~\bsc{Weber}, dans des Mémoires que nous citerons ultérieurement.

Ayant de notre côté retrouvé les formules données ci-dessus, nous en avons développé de nombreuses conséquences dans un Mémoire intitulé: \textit{Quelques applications d'une formule sommatoire générale} (\textit{Acta Societatis Scientiarum Fennicæ}, t.~XXXI, \no3, 1902), dont un extrait a été publié dans le Tome~XXVII des \textit{Acta Mathematica}, et auquel nous avons beaucoup emprunté dans cet ouvrage.\par}

\Sect{III-2}{II.}{Quelques applications des formules précédentes.}{II. Quelques applications des formules précédentes}

\Paragraph{36.} Comme première application, faisons dans la formule~\Eref{III}{I}{III} $f(z)=\log z$, d'où il résulte, d'après la seconde des égalités~\Eref{III}{I}{12},
\[
q(\tau,t) = \arc\tang \frac{t}{\tau}.
\]
En prenant $m = 1$, nous trouvons ainsi
\begin{align*}
\log(1\cdot2\dotsm\dotsm n)
= \left(n+\smfrac{1}{2}\right)\log n -n +1
&- 2\int^{\infty}_0 \arc\tang t\,\frac{dt}{\Pow{e}{2\pi t } - 1} \\
&+ 2\int^{\infty}_0 \arc\tang \frac{t}{n}\, \frac{dt}{\Pow{e}{2\pi t } - 1}.
\end{align*}

\Pg{70} On a d'autre part, par la formule de Stirling,
\[
\log(1\cdot2\dotsm\dotsm n)
= \left(n+\smfrac{1}{2}\right)\log n - n + \log\sqrt{2\pi} + \eps(n),
\EqnTag{III}{II}{1}
\]
$\eps(n)$~tendant vers zéro lorsque~$n$ croît indéfiniment, et, comme le dernier terme de l'égalité précédente jouit de la même propriété, on en déduit
\[
1 - 2\int^{\infty}_0 \arc\tang t\, \frac{dt}{\Pow{e}{2\pi t} - 1}
  = \log\sqrt{2\pi}.
\EqnTag{III}{II}{2}
\]

Soit, en second lieu, $f(z)=\smfrac{1}{z}$, d'où $q(\tau,t)=-\smfrac{t}{\Pow{\tau}{2}+\Pow{t}{2}}$, et appliquons encore la formule~\Eref{III}{I}{III}. On aura, en faisant tendre~$n$ vers l'infini,
\[
\lim_{n=\infty} \biggl(\sum^n_m \frac{1}{\nu} - \log n\biggr)
  = \smfrac{1}{2m} - \log m
    + 2\int^{\infty}_0 \frac{t}{\Pow{m}{2} +\Pow{t}{2}}\, \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

Pour $m = 1$, le premier membre est, par définition, égal à \textit{la \Example{12}constante d'Euler}; en la désignant par~$C$, on aura donc
\[
C = \smfrac{1}{2}
    + 2\int^{\infty}_0 \frac{t}{1 + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{III}{II}{3}
\]
expression due à Poisson\footnotemark\footnotetext{\textit{Mémoires de l'Institut de France}, Année~1811, seconde Partie, p.~223.}. D'autre part, en ajoutant aux deux membres de l'égalité ci-dessus la somme $1 + \smfrac{1}{2} + \dotsb +\smfrac{1}{m-1}$, on en déduit la formule, avantageuse pour le calcul de~$C$:
\[
C = 1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{m-1} + \smfrac{1}{2m} - \log m
    + 2\int^{\infty}_0 \frac{t}{\Pow{m}{2} + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

Les applications qui précèdent avaient été données déjà par Plana et Abel, dans les Mémoires cités \Pgref{page}{68}.

\Paragraph{37.} Faisons maintenant dans nos formules $f(z) = \Pow{e}{-xz}$, d'où
\[
p(\tau,t)= \Pow{e}{-x\tau}\, \cos xt, \quad
q(\tau,t)=-\Pow{e}{-x\tau}\, \sin xt,
\]
Ceci est permis si l'on suppose~$x$ \textit{réel et positif}, car les conditions de la \Pgref{page}{57} sont alors vérifiées quels que soient $\alpha$ et~$\beta$.

\Pg{71} Appliquons d'abord la formule~\Eref{III}{I}{V}, \Pgref{page}{61}, avec $m = 1$; il vient
\[
\frac{1}{\Pow{e}{x}-1} = - \smfrac{1}{2} + \smfrac{1}{x}
  + 2\int^{\infty}_0 \frac{\sin xt}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{III}{II}{4}
\]
égalité due à Legendre. En développant le dernier terme suivant les puissances de~$x$, et en comparant le résultat avec l'égalité~\Eref{II}{II}{5}, \Pgref{page}{32}, on en déduit pour les nombres de Bernoulli l'expression
\[
B_k = 4k \int^{\infty}_0 \frac{\Pow{t}{2k-1}\, dt}{\Pow{e}{2\pi t} - 1}
= \frac{2k(2k-1)}{\pi} \int^{\infty}_0
    \Pow{t}{2k-2}\, \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt,
\EqnTag{III}{II}{5}
\]
qui, sous une forme différente, avait été donnée déjà par Euler. C'est précisément en partant de cette expression que Plana et Abel avaient établi leur formule sommatoire.

La formule~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, nous donne, en faisant $m = 1$, $0 <\alpha < 1$, et en multipliant les deux membres par~$\Pow{e}{\alpha x}$,
\[
\frac{\Pow{e}{\alpha x}}{\Pow{e}{x} - 1} = \smfrac{1}{x}
  + 2\int^{\infty}_0 \Psi(\alpha,t)\, \sin xt\, dt
  - 2\int^{\infty}_0    X(\alpha,t)\, \cos xt\, dt.
\]

En remplaçant dans cette égalité $\alpha$ et~$x$ respectivement par~$x$ et~$z$, et en développant ensuite le second membre suivant les \Example{65}puissances ascendantes de~$z$, on en déduit, par comparaison avec l'égalité~\Eref{II}{II}{9}, \Pgref{page}{33}, pour les polynomes~$\varphi_\nu(x)$ les expressions\footnotemark\footnotetext{Lorsqu'on substitue, dans les formules~\Eref{III}{II}{6}, aux expressions~$\Psi(x, t)$ et~$X(x, t)$ leurs développements
\[
\Psi(x,t) = \sum^{\infty}_1 \Pow{e}{-2\nu\pi t}\, \cos 2\nu\pi x,\qquad
   X(x,t) = \sum^{\infty}_1 \Pow{e}{-2\nu\pi t}\, \sin 2\nu\pi x,
\]
qui se déduisent immédiatement de l'égalité~\Eref{III}{I}{10}, \Pgref{page}{58}, on retrouve les formules \Eref{II}{II}{11} et~\Eref{II}{II}{13} du \no\Sref{18}.}
\[
\EqnTag{III}{II}{6}
\left\{
\begin{aligned}
\varphi_{2k}(x)
&= \Pow{(-1)}{k+1} 4k \int^{\infty}_0 \Pow{t}{2k-1}\, \Psi(x,t)\, dt \\
\varphi_{2k+1}(x)
&= \Pow{(-1)}{k+1} (4k+2) \int^{\infty}_0 \Pow{t}{2k}\,  X(x,t)\, dt
\end{aligned}
\qquad
\begin{aligned}
&(k=1, 2, \dotsc),   \vphantom{\Bigg|} \\
&(k=0, 1, 2, \dotsc).\vphantom{\Bigg|}
\end{aligned}
\right.
\]

Il est facile de voir que ces expressions représentent des fonctions analytiques holomorphes de~$x$ dans la bande comprise entre l'axe imaginaire et la parallèle à cet axe passant par le point $x = 1$. Comme nous avons démontré les égalités~\Eref{III}{II}{6} pour $0<x<1$, il \Pg{72} en résulte, d'après le principe fondamental du prolongement analytique, qu'elles sont vérifiées pour tout point de cette bande.

Comme les seconds membres des égalités~\Eref{III}{II}{6} sont des fonctions périodiques de~$x$ de période~$1$, nous pouvons affirmer d'autre part qu'ils se confondent, pour les valeurs réelles de~$x$, avec les fonctions désignées plus haut par $\overline{\varphi}_{2k}(x)$, $\overline{\varphi}_{2k+1}(x)$ (\textit{voir} \Pgref{p.}{34}).

Passons aux formules du \no\Sref{34}. En faisant dans la formule~\Eref{III}{I}{X} $m = 1$, $\alpha =\smfrac{1}{2}$, multipliant les deux membres par~$\Powfr{e}{\fnfrac{x}{2}}$, et remplaçant~$x$ par~$2iz$, on en déduit
\[
\fsec z = 2 \int_0^\infty
              \frac{\Pow{e}{2zt} + \Pow{e}{-2zt}}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\]
Développons le second membre suivant les puissances de~$z$ et comparons le résultat à l'égalité~\Eref{II}{II}{7}, \Pgref{page}{33}; il viendra\footnotemark\footnotetext{Cette expression est due à \bsc{Catalan} (\textit{Mémoires de la Société des Sciences de Liége}, série~II, t.~XII, p.~110).}
\[
E_k = \Pow{4}{k+1} \int_0^\infty \frac{\Pow{t}{2k}\, dt}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}.
\EqnTag{III}{II}{7}
\]

Pour une valeur quelconque de~$\alpha$ comprise entre $0$ et~$1$, la même formule~\Eref{III}{I}{X} nous donne, en multipliant par~$\Pow{e}{\alpha x}$,
\[
\frac{\Pow{e}{\alpha x}}{\Pow{e}{x} + 1}
  = 2 \int_0^\infty    X_{1}(\alpha,t)\, \cos xt\, dt
  - 2 \int_0^\infty \Psi_{1}(\alpha,t)\, \sin xt\, dt,
\]
et la comparaison de cette égalité avec l'égalité~\Eref{II}{II}{19}, \Pgref{page}{36}, conduit aux expressions suivantes des polynomes~$\chi_\nu(x)$:
\[
\left\{
\begin{aligned}
  \chi_{2k}(x)   &= \Pow{(-1)}{k}   2 \int_0^\infty \Pow{t}{2k}\,   X_1(x,t)\, dt \\
  \chi_{2k+1}(x) &= \Pow{(-1)}{k+1} 2 \int_0^\infty \Pow{t}{2k+1}\, \Psi_1(x,t)\, dt
  \end{aligned}
  \right.
  \qquad (k=0, 1, 2, \dotsc).
\EqnTag{III}{II}{8}
\]

Les égalités~\Eref{III}{II}{8} sont valables dans la même bande que les égalités~\Eref{III}{II}{6} et, pour les valeurs réelles de~$x$, leurs seconds membres se confondent avec les fonctions périodiques $\overline{\chi}_{2k}(x)$, $\overline{\chi}_{2k+1}(x)$, définies \Pgref{page}{37}. Elles mettent d'ailleurs en évidence que, dans \Pg{73} l'intervalle $0<x<1$, le polynome~$\chi_{2k}(x)$ garde un signe invariable, à savoir celui de~$\Pow{(-1)}{k}$, et que~$\chi_{2k+1}(x)$ n'y admet pas d'autre zéro que $x =\smfrac{1}{2}$\footnotemark\footnotetext{On attribue généralement les formules~\Eref{III}{II}{6} à Raabe et les formules~\Eref{III}{II}{8} à Hermite. Mais en fait ces formules se trouvent dans le Mémoire de Cauchy de l'année~1814 (\textit{Œuvres}, série~I, t.~I, p.~458--460) et, au dire de Cauchy, elles se déduisent de divers résultats trouvés par Euler.}.

\Paragraph{38.} En terminant ces applications, qu'il serait d'ailleurs facile de multiplier, nous ferons voir comment se déduisent de nos formules générales les propriétés des sommes
\[
\sum_{\nu=0}^{n-1} \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{\nu}{2}}
\EqnTag{III}{II}{9}
\]
que Gauss a le premier introduites dans l'Analyse. Les nombres $n$ et~$p$ sont des entiers positifs sans diviseur commun dont l'un est pair et l'autre impair\footnote{ Si $n$ et~$p$ sont tous deux impairs, la somme~\Eref{III}{II}{9} est évidemment égale à~$1$.}.

A cet effet, reportons-nous aux résultats établis au \no\Sref{31}; en faisant $f(z) = \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{z}{2}}\!\!$, on aura les deux égalités:
\begin{gather*}
  q(\tau,t) = \smfrac{i}{2}\,
    \Powfr{e}{ \fnfrac{ p\pi i}{n}(\Pow{\tau}{2} - \Pow{t}{2}) }
    \biggl(\Powfr{e}{ \fnfrac{2p\pi}{n}\tau t}
         - \Powfr{e}{-\fnfrac{2p\pi}{n}\tau t}\biggr)\,, \\
  \Abs{f(\tau + it)} = \Powfr{e}{-\fnfrac{2p\pi}{n}\tau t}.
\end{gather*}
Cette dernière égalité montre que l'expression
\[
\Pow{e}{-2p\pi \Abs{t}}\, f(\tau + it)
\]
tend uniformément vers zéro pour $0\leqq\tau\leqq n-\eps$, quelque petit que soit~$\eps$, lorsque~$t$ tend vers~$\pm\infty$, et que, d'autre part, le module de cette expression reste inférieur ou égal à l'unité pour $0\leqq\tau\leqq n$, quel que soit~$t$. Il en résulte que, si l'on fait dans l'égalité~\Eref{III}{I}{16}, \Pgref{page}{63}, $\mu = p-1$, $\alpha = 0$, $\beta = n$, les intégrales prises le long des côtés horizontaux du contour~$C$ s'annuleront lorsque $\delta$~croît indéfiniment, de sorte qu'on pourra appliquer la formule~\Eref{III}{I}{VII} en posant \Pg{74} $\mu=p-1$. Comme on a d'ailleurs $q(0, t) = 0$ et~$f(0)-f(n)=0$, on trouve ainsi pour la somme~\Eref{III}{II}{9} l'expression
\[
\int_0^n F_0(\tau)\, d\tau
  + 2 \sum_1^{p-1} \int_0^n F_\nu(\tau)\, d\tau
  + i \int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2}}
    \left(\frac{\Pow{e}{2\pi t} - \Pow{e}{-(4p-2)\pi t}}{\Pow{e}{2\pi t} - 1}\right)\, dt,
\EqnTag{III}{II}{10}
\]
où $F_\nu(z) = \Powfr{e}{\fnfrac{p\pi i}{n}\, \Pow{z}{2}}\, \cos 2\nu\pi z$. Écrivons
\[
\int_0^n F_\nu(\tau)\, d\tau
  = \int_0^\infty F_\nu(\tau)\, d\tau
  - \int_n^\infty F_\nu(\tau)\, d\tau.
\]
D'après l'égalité~\Eref{II}{III}{3}, \Pgref{page}{45}, on aura, pour $\nu=0,~1, \dotsc,~p-1$,
\[
\int_0^\infty F_\nu(\tau)\, d\tau
  = \smfrac{1}{2}\sqrt{\smfrac{n}{p}}\,
      \Powfr{e}{\fnfrac{\pi i}{4} - \fnfrac{n\pi i}{p}\Pow{\nu}{2}},
\]
et, d'autre part, on conclut facilement de l'inégalité
\[
\Abs{F_\nu(\tau + it)} < \Powfr{e}{-\fnfrac{2\pi t}{n}(p\tau - \nu n)}
  \qquad (t>0),
\EqnTag{III}{II}{11}
\]
qui se vérifie immédiatement, qu'on pourra écrire
\[
\int_n^\infty F_\nu(\tau)\, d\tau = i\int_0^\infty F_\nu(n+it)\, dt
  \equiv \frac{i}{2} \int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2} - 2p\pi t}
  (\Pow{e}{2\nu\pi t} + \Pow{e}{-2\nu\pi t})\, dt.
\]
En effet, le théorème fondamental de Cauchy nous donne, en désignant par~$n'$ et~$\delta$ des nombres positifs dont~$n'>n$,
\[
\int_n^{n'} F_\nu(\tau)\, d\tau
  = i\int_0^\delta F_\nu(n+it)\, dt
    +  \int_n^{n'} F_\nu(\tau+i\delta)\, d\tau
    - i\int_0^\delta F_\nu(n'+it)\, dt,
\]
et comme l'on a $p\tau - \nu n>0$ pour $\tau \geqq n$, $\nu$~ayant l'une quelconque des valeurs $0,~1, \dotsc,~p-1$, il résulte de l'inégalité~\Eref{III}{II}{11} que, lorsqu'on fait tendre d'abord~$\delta$ et ensuite~$n'$ vers l'infini, les deux derniers termes du second membre s'évanouiront successivement, de sorte qu'on obtiendra bien l'égalité voulue.

Par conséquent la somme des deux premiers termes de l'expression~\Eref{III}{II}{10} peut se mettre sous la forme
\[
\Powfr{e}{\fnfrac{\pi i}{4}} \sqrt{\frac{n}{p}}\, \Biggl(
  \smfrac{1}{2} + \sum_{\nu=1}^{p-1} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}}
  \Biggr)
  + i\int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n}\Pow{t}{2}} \biggl(
    \frac{\Pow{e}{-(4p-2)\pi t} - 1}{\Pow{e}{2\pi t} - 1}\biggr)\, dt,
\]
\Pg{75} de sorte que l'expression elle-même devient
\[
\Powfr{e}{\fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}}\, \Biggl(
  \smfrac{1}{2} + \sum^{p-1}_{\nu=1} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}}
  \Biggr)
  + i\int^{\infty}_0 \Powfr{e}{-\fnfrac{p\pi i}{n}\Pow{t}{2}}\, dt.
\]
Or on a, d'après l'égalité~\Eref{II}{III}{2}, \Pgref{page}{44},
\[
i\int^{\infty}_0 \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2}}\, dt
  = \smfrac{i}{2}\, \Powfr{e}{-\fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}}
  = \smfrac{1}{2}\, \Powfr{e}{ \fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}},
\]
et nous arrivons donc finalement à cette relation remarquable
\[
\sum^{n-1}_{\nu=0} \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{\nu}{2}}
  = \Powfr{e}{\fnfrac{\pi i}{4}}\sqrt{\smfrac{n}{p}}\,
      \sum^{p-1}_{\nu=0} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}},
\]
qui est due à Schaar\footnote{ \textit{Mém.\ cour.\ et autres Mém.\ publiés par l'Académie de Belgique}, t.~XXIV et~XXV. Dans le premier des Mémoires cités \Pgref{page}{69}, Genocchi avait déduit des formules sommatoires la relation de Schaar et d'autres relations plus générales du même genre, mais son raisonnement n'est pas rigoureux. \textit{Voir} aussi un Mémoire de M.~\bsc{Landsberg}: \textit{Zur Theorie der Gauss'schen Summen und der linearen Transformationen der Thetafunctionen} (\textit{Journal de Crelle}, t.~111, 1893).}, et d'où l'on déduit immédiatement, pour $p = 2$, le résultat de Gauss:
\[
\sum^{n-1}_{\nu=0} \Powfr{e}{\fnfrac{2\pi i}{n}\Pow{\nu}{2}}
  = \frac{1 - \Pow{i}{n}}{1-i}\sqrt{n},
\]
$n$~étant un entier positif impair\footnotemark\footnotetext{C'est Kronecker qui le premier a établi rigoureusement cette formule à l'aide du calcul des résidus (\textit{Journal de Crelle}, t.~105, p.~267). \textit{Voir} aussi un Mémoire de M.~H.~\bsc{Weber}: \textit{Ueber Abel's Summation endlicher Differenzenreihen (Acta Mathematica}, t.~XXVII).}.

\Sect{III-3}{III.}{La formule sommatoire d'Euler et autres formules analogues.}{III. La formule sommatoire d'Euler et autres formules analogues}

\Paragraph{39.} Les applications qui précèdent ont déjà montré l'utilité des formules sommatoires établies plus haut, et les Chapitres suivants en feront encore ressortir l'importance pour le prolongement et pour l'étude asymptotique des fonctions. S'il s'agit de calculs \Pg{76} numériques, il est cependant préférable de transformer ces formules, en développant en séries les intégrales définies qu'elles renferment. Il est vrai que les séries que l'on obtient ainsi sont pour la plupart divergentes, de sorte qu'elles ne sauraient fournir une approximation indéfinie. Mais, en revanche, elles jouissent souvent de cette propriété intéressante, et qui pour le calcul est précisément la plus importante, à savoir que leurs termes successifs, ainsi que leur \Example{70}reste, commencent par décroître rapidement, d'où il résulte qu'on pourra souvent atteindre une grande précision en ne calculant qu'un petit nombre de termes.

Les séries en question s'obtiennent en développant dans les formules générales les expressions $p(\tau,t)$ et~$q(\tau,t)$ suivant les puissances ascendantes de~$t$. On a généralement par le théorème de Taylor, en supposant la fonction~$F(t)$ (réelle ou imaginaire) continue ainsi que ses $\mu$~premières dérivées,
\[
F(t) = F(0) + F'(0)\frac{t}{1!} +
  \dotsb + \Pow{F}{(\mu-1)}(0) \frac{\Pow{t}{\mu-1}}{(\mu-1)!} + R_\mu,
\]
avec
\[
R_\mu = \frac{\Pow{t}{\mu}}{(\mu-1)!}
     \int^1_0 \Pow{(1-u)}{\mu-1} \Pow{F}{(\mu)}(ut)\, du.
\]
Or on conclut des égalités~\Eref{III}{I}{12}, \Pgref{page}{58}, lorsque $\nu$~est \textit{pair},
\[
\Pow{D}{(\nu)}_t p(\tau,0) = \Powfr{(-1)}{\fnfrac{\nu}{2}}\, \Pow{f}{(\nu)}(\tau),\qquad
\Pow{D}{(\nu)}_t q(\tau,0) = 0,
\]
et, pour $\nu$~\textit{impair},
\[
\Pow{D}{(\nu)}_t p(\tau,0) = 0,\qquad
\Pow{D}{(\nu)}_t q(\tau,0) = \Powfr{(-1)}{\fnfrac{\nu-1}{2}}\, \Pow{f}{(\nu)}(\tau),
\]
et, par suite, en appliquant aux expressions $p(\tau, t)$, $q(\tau, t)$ l'égalité ci-dessus, avec $\mu= 2k$ ou~$\mu= 2k+1$, on trouve:
\begin{align*}
p(\tau,t)
&= f(\tau) - f''(\tau)\, \frac{\Pow{t}{2}}{2!} + \dotsb
    + \Pow{(-1)}{k-1}\,\Pow{f}{(2k-2)}(\tau)\, \frac{\Pow{t}{2k-2}}{(2k-2)!}
    + p_{2k}(\tau,t), \\
q(\tau,t)
&= f'(\tau)t - f'''(\tau)\, \frac{\Pow{t}{3}}{3!} + \dotsb
    + \Pow{(-1)}{k-1}\, \Pow{f}{(2k-1)}(\tau)\, \frac{\Pow{t}{2k-1}}{(2k-1)!}
    + q_{2k+1}(\tau,t),
\end{align*}
$p_{2k}(\tau,t)$ et~$q_{2k+1}(\tau,t)$ désignant respectivement les expressions
\[
\frac{\Pow{(-1)}{k}}{2}\, \frac{\Pow{t}{2k}}{(2k-1)!}
  \int^1_0 \Pow{(1-u)}{2k-1}\bigl[\Pow{f}{(2k)}(\tau+iut)
                                + \Pow{f}{(2k)}(\tau-iut)\bigr]\, du,
\]
\Pg{77} et
\[
\frac{\Pow{(-1)}{k}}{2}\, \frac{\Pow{t}{2k+1}}{(2k)!}
  \int^1_0 \Pow{(1-u)}{2k} \bigl[\Pow{f}{(2k+1)}(\tau+iut)
                               + \Pow{f}{(2k+1)}(\tau-iut)\bigr]\, du.
\]

En substituant maintenant à $p(\tau, t)$ et~$q(\tau, t)$ les développements qu'on vient d'écrire, on trouve successivement, d'après l'égalité~\Eref{III}{II}{5}, \Pgref{page}{71},
\begin{align*}
2\int^{\infty}_0 \frac{q(\tau,t)\, dt}{\Pow{e}{2\pi t} - 1}
&= \frac{B_1}{2}\, f'(\tau) - \frac{B_2}{4}\, \frac{f'''(\tau)}{3!} + \dotsb \\
&\quad + \Pow{(-1)}{k-1} \frac{B_k}{2k}\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!}
  + 2\int^{\infty}_0 \frac{q_{2k+1}(\tau,t)}{\Pow{e}{2\pi t} - 1}\, dt;
\end{align*}
d'après l'égalité~\Eref{III}{I}{13}, \Pgref{page}{59}, et les égalités~\Eref{III}{II}{6}, \Pgref{page}{71},
\begin{align*}
2\int^{\infty}_0 Q(\tau, t)\, dt
&= -\overline{\varphi}_1(\tau)\, f(\tau)
   + \frac{\overline{\varphi}_2(\tau)}{2}\, \frac{f'(\tau)}{1!}
   - \dotsb
   + \frac{\overline{\varphi}_{2k}(\tau)}{2k}\,
     \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!} \\
&\quad + 2\int^{\infty}_0 \bigl[
    p_{2k}(\tau,t)\, X(\tau,t) + q_{2k+1}(\tau,t)\, \Psi(\tau,t)\bigr]\, dt,
\end{align*}
formule qui, pour $\tau = \nu+\smfrac{1}{2}$, en vertu des égalités~\Eref{III}{I}{14}, \Pgref{page}{59}, et~\Eref{II}{II}{17}, \Pgref{page}{36}, se réduit à la suivante:
\begin{align*}
2\int^{\infty}_0 \frac{q(\tau,t)\, dt}{\Pow{e}{2\pi t} + 1}
&= \frac{B'_1}{2}\, f'(\tau)
 - \frac{B'_2}{4}\, \frac{f'''(\tau)}{3!} + \dotsb \\
&\quad
 + \Pow{(-1)}{k-1} \frac{B'_k}{2k}\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!}
 + 2\int^{\infty}_0 \frac{q_{2k+1}(\tau,t)}{\Pow{e}{2\pi t} + 1}\, dt;
\end{align*}
d'après les égalités~\Eref{III}{I}{18}, \Pgref{page}{66}, et~\Eref{III}{II}{8}, \Pgref{page}{72},
\begin{align*}
2\int^{\infty}_0 Q_1(\tau,t)\, dt
&= \overline{\chi}_0(\tau)\, f(\tau)
  -\overline{\chi}_1(\tau)\, \frac{f'(\tau)}{1!}
  + \dotsb
  -\overline{\chi}_{2k-1}(\tau)\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!} \\
&\quad + 2\int^{\infty}_0 \bigl[
    p_{2k}(\tau, t)\, X_1(\tau,t) + q_{2k+1}(\tau,t)\, \Psi_1(\tau,t)\bigr]\, dt,
\end{align*}
et enfin, d'après l'égalité~\Eref{III}{II}{7}, \Pgref{page}{72},
\begin{align*}
2\int^{\infty}_0 \frac{p(\tau, t)\, dt}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}
&= \frac{1}{2} \left[
     E_0\,f(\tau) - \frac{E_1}{4}\, \frac{f''(\tau)}{2!} + \dotsb \right. \\
&\qquad\
   \left. + \Pow{(-1)}{k-1}\, \frac{E_{k-1}}{\Pow{4}{k-1}}\,
                      \frac{\Pow{f}{(2k-2)}(\tau)}{(2k-2)!} \right]
   + 2\int^{\infty}_0 \frac{p_{2k}(\tau,t)}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\end{align*}

\Paragraph{40.} En substituant les développements ci-dessus dans les formules établies dans la première section de ce Chapitre, on en déduit \Pg{78} diverses formules sommatoires connues. Ainsi les formules~\Eref{III}{I}{III}, \Pgref{page}{61}, et~\Eqr{III.I.Ipr}{(I${}'$)}, \Pgref{page}{59}, donnent respectivement:
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \smfrac{1}{2} \bigl[f(m)+f(n)\bigr] + \int^n_m f(\tau)\, d\tau \\
&\quad
  + \sum^k_{\nu=1} \Pow{(-1)}{\nu-1} \frac{B_\nu}{2\nu}\,
    \dfrac{\Pow{f}{(2\nu-1)}(n) - \Pow{f}{(2\nu-1)}(m)}{(2\nu-1)!} + R;
\qquad
\end{aligned}
\right.
\EqnTag{III}{III}{1}
\end{flalign*}
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau \\
&\quad
  + \sum^{2k}_1 \frac{\Pow{(-1)}{\nu}}{\nu}\
    \frac{\overline{\varphi}_\nu(\beta)\,  \Pow{f}{(\nu-1)}(\beta)
         -\overline{\varphi}_\nu(\alpha)\, \Pow{f}{(\nu-1)}(\alpha)}{(\nu-1)!}
  + R,
\end{aligned}
\right.
\EqnTag{III}{III}{2}
\end{flalign*}
et, en faisant $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$ (\textit{voir} \Pgref{p.}{36}),
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \int^{n+\frac{1}{2}}_{m-\frac{1}{2}} f(\tau)\, d\tau \\
&\quad
  + \sum^k_1 \Pow{(-1)}{\nu}\, \frac{B'_\nu}{2\nu}\,
    \frac{\Pow{f}{(2\nu-1)}(n + \fnfrac{1}{2})
        - \Pow{f}{(2\nu-1)}(m - \fnfrac{1}{2})}{(2\nu-1)!} + R.
\end{aligned}
\right.
\EqnTag{III}{III}{3}
\end{flalign*}
La formule~\Eqr{III.I.IXpr}{(IX${}'$)}, \Pgref{page}{66}, nous donne:
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
= \sum^{2k-1}_0 \Pow{(-1)}{\nu}\,
      \frac{\overline{\chi}_\nu(\beta)\,  \Pow{f}{(\nu)}(\beta)
           -\overline{\chi}_\nu(\alpha)\, \Pow{f}{(\nu)}(\alpha)}{\nu!} + R,
\EqnTag{III}{III}{4}
\]
et en particulier, pour $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$,
\[
\left\{
\begin{aligned}
&\sum^n_m \Pow{(-1)}{\nu} f(\nu) \\
&\quad
  = \frac{1}{2} \sum^{k-1}_0 \Pow{(-1)}{\nu}\, \frac{E_\nu}{\Pow{4}{\nu}}\,
      \frac{\Pow{(-1)}{n}\, \Pow{f}{(2\nu)}(n + \frac{1}{2})
          + \Pow{(-1)}{m}\, \Pow{f}{(2\nu)}(m - \frac{1}{2})}{(2\nu)!} + R.
\end{aligned}
\right.
\EqnTag{III}{III}{5}
\]
Enfin, en faisant tendre~$\alpha$ vers~$m$ et~$\beta$ vers~$n$ dans~\Eref{III}{III}{4}, ou bien en utilisant la formule~\Eref{III}{I}{XI}, \Pgref{page}{67}, on trouve
\[
\EqnTag{III}{III}{6}
\left\{
\begin{aligned}
\sum^n_m &\Pow{(-1)}{\nu}
f(\nu) = \smfrac{1}{2} \bigl[\Pow{(-1)}{m} f(m) + \Pow{(-1)}{n} f(n)\bigr] \\
& + \sum^k_1 \Pow{(-1)}{\nu-1}\, \frac{(\Pow{2}{2\nu} - 1)\,B_\nu}{2\nu}\,
  \frac{\Pow{(-1)}{n}\, \Pow{f}{(2\nu-1)}(n) - \Pow{(-1)}{m}\, \Pow{f}{(2\nu-1)}(m)}
       {(2\nu - 1)!}
  + R.
\end{aligned}
\right.
\]

\Pg{79} D'autres formules encore pourraient se déduire de l'égalité~\Eref{III}{I}{20}, \Pgref{page}{67}, et des égalités \Eref{III}{I}{16} et~\Eref{III}{I}{VII}, \Pgref{page}{63}\footnotemark\footnotetext{La formule qui se déduit de~\Eref{III}{I}{VII} en y développant le dernier terme en série, a été remarquée par Kronecker (\textit{Sitzungsberichte der Akademie zu Berlin}, 1885, p.~862).}.

L'égalité~\Eref{III}{III}{1} constitue la célèbre formule sommatoire découverte par Euler et Mac-Laurin\footnotemark\footnotetext{Des applications de la formule~\Eref{III}{I}{III} à la formule d'Euler ont été indiquées successivement par Schaar, Genocchi et~Petersen dans leurs travaux cités au \no\Sref{35}. Voir aussi p.~17--23 de notre Mémoire.}; la formule~\Eref{III}{III}{6} a été donnée par Boole, la formule~\Eref{III}{III}{2} par Sonin et Hermite\footnotemark\footnotetext{\textit{Journal de Crelle}, t.~116, p.~133--156.}, la formule~\Eref{III}{III}{4} par Hermite\footnotemark\footnotetext{\textit{Ibid}.,\ p.~145.}.

Les résultats du \no\Sref{39} fournissent immédiatement l'expression exacte du reste~$R$ dans les formules précédentes, et permettent facilement d'en calculer une limite supérieure.

Supposons, par exemple, qu'on ait, pour toute valeur réelle de~$t$,
\[
\Abs{\Pow{f}{(\mu)}(\tau+it)} < M_\mu(\tau),
\]
$M_{\mu}(\tau)$ étant une quantité positive qui dépendra, en général, de~$\tau$ et de~$\mu$; il en résulte
\begin{align*}
\Abs{p_{2k}(\tau,t)}   &< M_{2k}(\tau)\,   \frac{\Pow{t}{2k}}{(2k)!}, \\
\Abs{q_{2k+1}(\tau,t)} &< M_{2k+1}(\tau)\, \frac{\Pow{t}{2k+1}}{(2k+1)!}.
\end{align*}
En se servant des égalités~\Eref{III}{II}{5}, \Pgref{page}{71}, et~\Eref{III}{II}{7}, \Pgref{page}{72}, on en déduit pour le reste de la formule d'Euler~\Eref{III}{III}{1} l'inégalité
\[
\Abs{R} < \frac{B_{k+1}}{(2k+2)!}\,
                  \bigl[M_{2k+1}(m) + M_{2k+1}(n)\bigr],
\]
et, pour le reste de la formule~\Eref{III}{III}{5},
\[
\Abs{R} < \frac{1}{2(2k)!}\;\frac{E_k}{\Pow{4}{k}}\,
  \Bigl[M_{2k}\bigl(m - \smfrac{1}{2}\bigr)
      + M_{2k}\bigl(n + \smfrac{1}{2}\bigr)\Bigr].
\]

Dans le cas où la fonction~$f(z)$ admet des points singuliers à l'intérieur de la bande $\alpha <\tau < \beta$, les formules ci-dessus doivent être modifiées comme il a été dit aux \nos\Sref{32} et~\Sref{34}.

\Paragraph[\Pg{80}]{41.} Les expressions trouvées ci-dessus pour le reste de la formule d'Euler et des formules analogues sont différentes de celles qu'on rencontre dans les théories élémentaires de ces formules. Mais nous allons voir que ces dernières expressions se rattachent encore tout naturellement à nos résultats généraux.

Reprenons, à cet effet, la formule~\Eref{III}{I}{16}, \Pgref{page}{63}, en y faisant croître indéfiniment le nombre~$\mu$. Les deux derniers termes tendront évidemment vers \textit{zéro}, de sorte qu'on obtient
\[
\sum^n_m f(\nu) = \int^{\beta}_{\alpha}f(\tau)\, d\tau
  + 2\sum^{\infty}_1 \int^{\beta}_{\alpha} f(\tau)\, \cos 2\nu\pi\tau\, d\tau.
\EqnTag{III}{III}{7}
\]

On a, d'ailleurs, en intégrant par parties,
\begin{align*}
&2\int^{\beta}_{\alpha} f(\tau)\, \cos 2\nu\pi\tau\, d\tau \\
& \quad
  = f(\beta)\,  \frac{\sin 2\nu\pi\beta}{\nu\pi}
  - f(\alpha)\, \frac{\sin 2\nu\pi\alpha}{\nu\pi}
  - \int^{\beta}_{\alpha} f'(\tau)\, \frac{\sin 2\nu\pi\tau}{\nu\pi}\, d\tau,
\end{align*}
et, en se servant de l'égalité~\Eref{II}{II}{14}, \Pgref{page}{35}, on pourra donc écrire l'équation~\Eref{III}{III}{7} sous la forme
\[
\EqnTag{III}{III}{8}
\sum^n_m f(\nu) = \int^{\beta}_{\alpha} f(\tau)\, d\tau
+ \overline{\varphi}_1(\alpha)\, f(\alpha)
- \overline{\varphi}_1(\beta)\,  f(\beta)
+ \int^{\beta}_{\alpha} \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau
 \]

Cependant cette dernière conclusion demande quelque précaution, car nous y avons supposé tacitement que l'expression
\[
  \int^{\beta}_{\alpha}f'(\tau)\, \overline{\varphi}_1(\tau)\, d\tau
+ \int^{\beta}_{\alpha}f'(\tau) \sum^k_1\frac{\sin 2\nu\pi\tau}{\nu\pi}\, d\tau
\EqnTag{III}{III}{9}
\]
s'annule pour $k = \infty$, ce qui n'est nullement évident, puisque la série qui définit~$\overline{\varphi}_1(\tau)$ ne converge pas uniformément entre les limites d'intégration. Notre conclusion n'en est pas moins exacte, car il résulte des remarques faites \Pgref{page}{35} que le module de la somme
\[
\overline{\varphi}_1(\tau) + \sum^k_1\frac{\sin 2\nu\pi\tau}{\nu\pi}
\]
reste inférieur à une quantité finie~$M$ pour toute valeur de~$k$ et \Pg{81} pour tout point~$\tau$ de l'intervalle $\alpha\leqq \tau \leqq \beta$, et d'autre part que, ayant exclu de cet intervalle, de part et d'autre de chacun des points $m,~m + 1, \dotsc,~n$, un segment de longueur~$\eps$ aussi petite qu'on voudra, on pourra choisir l'entier~$k$ assez grand pour que, dans le reste de l'intervalle, la somme en question soit numériquement inférieure à tout nombre~$\eta$ fixé d'avance. Dans ces conditions, la valeur absolue de l'expression~\Eref{III}{III}{9} sera donc inférieure au produit de $\eta(\beta -\alpha) + 2\eps M(n-m+1)$ par le maximum de $\Abs{f'(\tau)}$ dans l'intervalle $\alpha\leqq \tau \leqq \beta$, d'où l'on conclut que cette expression s'annule effectivement pour $k = \infty$.

À l'aide des relations [voir l'égalité~\Eref{II}{II}{16} \Pgref{page}{36}]
\[
\overline{\varphi}'_{\nu+1}(\tau)
  = (\nu+1)\overline{\varphi}_\nu(\tau)\qquad (\nu=1, 2,\dotsc),
\]
on trouve successivement, en intégrant par parties,
\begin{align*}
\int^{\beta}_{\alpha} \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau
&= \smfrac{1}{2!} \bigl[\overline{\varphi}_2(\beta)  f'(\beta)
                       -\overline{\varphi}_2(\alpha) f'(\alpha)\bigr]
  - \int^{\beta}_{\alpha} \overline{\varphi}_2(\tau)\,
      \frac{f''(\tau)}{2!}\, d\tau, \\[1ex]
\int^{\beta}_{\alpha} \overline{\varphi}_2(\tau)\, \frac{f''(\tau)}{2!}\, d\tau
&= \smfrac{1}{3!} \bigl[\overline{\varphi}_3(\beta)\,  f''(\beta)
                     -\overline{\varphi}_3(\alpha)\, f''(\alpha)\bigr]
  - \int^{\beta}_{\alpha} \overline{\varphi}_3(\tau)\,
      \frac{f'''(\tau)}{3!}\, d\tau,
\end{align*}
et ainsi de suite; de l'égalité~\Eref{III}{III}{8} on peut donc tirer la suivante:
\[
\EqnTag{III}{III}{10}
\sum^n_m f(\nu) = \int^{\beta}_{\alpha}\, f(\tau)\, d\tau
  + \sum^{2k}_1 \frac{\Pow{(-1)}{\nu}}{\nu}\
      \frac{\overline{\varphi}_\nu(\beta)\,  \Pow{f}{(\nu-1)}(\beta)
           -\overline{\varphi}_\nu(\alpha)\, \Pow{f}{(\nu-1)}(\alpha)}{(\nu-1)!}
  + R,
\]
où
\[
R = -\frac{1}{(2k)!} \int^{\beta}_{\alpha}
      \overline{\varphi}_{2k}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau.
\]
C'est la formule~\Eref{III}{III}{2}, avec une nouvelle expression du reste.

Faisons maintenant tendre~$\alpha$ vers~$m$ et~$\beta$ vers~$n$. Les expressions $\overline{\varphi}_1(\alpha)$ et~$\overline{\varphi}_1(\beta)$ tendront respectivement vers~$\smfrac{1}{2}$ et vers~$-\smfrac{1}{2}$, de sorte que l'égalité~\Eref{III}{III}{8} devient
\[
\sum^n_m f(\nu)
  = \int^n_m f(\tau)\, d\tau
  + \smfrac{1}{2} \bigl[f(m) + f(n)\bigr]
  + \int^n_m \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau,
\EqnTag{III}{III}{11}
\]
et d'autre part, en vertu des propriétés des fonctions~$\overline{\varphi}_\nu(\tau)$ démontrées \Pgref{page}{36}, l'égalité~\Eref{III}{III}{10} se réduira à la formule d'Euler avec \Pg{82} cette nouvelle expression du reste, due à Poisson:
\[
R = -\frac{1}{(2k)!} \int^n_m
       \overline{\varphi}_{2k}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau,
\]
En intégrant par parties, on obtient d'abord
\[
R = \frac{1}{(2k+1)!}\int^n_m
      \overline{\varphi}_{2k+1}(\tau)\, \Pow{f}{(2k+1)}(\tau)\, d\tau,
\]
puis, en observant que $\overline{\varphi}_{2k+1}(\tau)=\smfrac{\overline{P}'_{2k+2}(\tau)}{2k+2}$
\[
R = -\frac{1}{(2k+2)!} \int^n_m
       \overline{P}_{2k+2}(\tau)\, \Pow{f}{(2k+2)}(\tau)\, d\tau,
\EqnTag{III}{III}{12}
\]
expression due à Jacobi.

Pour $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$, l'égalité~\Eref{III}{III}{10} nous donne la formule~\Eref{III}{III}{3} avec le reste
\[
R = \frac{1}{(2k+1)!} \int^{n + \frac{1}{2}}_{m - \frac{1}{2}}
      \overline{\varphi}_{2k+1}(\tau)\, \Pow{f}{(2k+1)}(\tau)\, d\tau,
\]

Ces transformations s'appliquent également à la formule~\Eref{III}{I}{20}, \Pgref{page}{67}. Ainsi l'on en déduit, en faisant croître~$\mu$ vers l'infini,
\[
\sum^n_m \Pow{(-1)}{\nu}\, f(\nu)
  = 2\sum^{\infty}_0 \int^{\beta}_{\alpha} f(\tau)\, \cos(2\nu + 1)\pi\tau\, d\tau,
\EqnTag{III}{III}{13}
\]
puis, en intégrant par parties et utilisant l'égalité~\Eref{II}{II}{21}, \Pgref{page}{37},
\[
\sum^n_m \Pow{(-1)}{\nu}\, f(\nu)
  = \overline{\chi}_0(\beta)f(\beta) - \overline{\chi}_0(\alpha)f(\alpha)
    - \int^{\beta}_{\alpha} \overline{\chi}_0(\tau)\, f'(\tau)\, d\tau.
\EqnTag{III}{III}{14}
\]
En transformant le dernier terme de cette égalité à l'aide des relations~\Eref{II}{II}{22}, \Pgref{page}{37}, on retrouve la formule~\Eref{III}{III}{4} avec
\[
R = \frac{1}{(2k-1)!} \int^{\beta}_{\alpha}
      \overline{\chi}_{2k-1}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau,
\]
expression due à Hermite. En faisant tendre~$\alpha$ vers~$m$, $\beta$ vers~$n$ \Pg{83} (\textit{voir} \Pgref{p.}{37}), on en déduit la formule~\Eref{III}{III}{6} de Boole avec le reste
\[
R = -\frac{1}{(2k)!} \int^n_m
       \overline{\chi}_{2k}(\tau)\,\Pow{f}{(2k+1)}(\tau)\, d\tau,
\]
donné par M.~Darboux\footnotemark\footnotetext{\textit{Sur les développements en série des fonctions d'une seule variable (Journal de Mathématiques}, 3\ieme{}~série, t.~II, 1876).}. D'autre part, en faisant $\alpha = m-\smfrac{1}{2}$, $\beta = n+\smfrac{1}{2}$ on retrouve la formule~\Eref{III}{III}{5} avec une nouvelle expression du reste.

Le raisonnement qui nous a fourni les égalités \Eref{III}{III}{8} et~\Eref{III}{III}{14} suppose essentiellement que la fonction~$f(z)$ est holomorphe sur le segment $\alpha\leqq \tau \leqq \beta$ de l'axe réel. Cette condition est d'ailleurs suffisante, car, en la supposant vérifiée, on pourra prendre la hauteur du rectangle~$C$, qui nous a servi de contour d'intégration, assez petite pour que~$f(z)$ soit holomorphe à l'intérieur et sur le contour de ce rectangle, d'où il résulte que les égalités~\Eref{III}{I}{16}, \Pgref{page}{63}, et~\Eref{III}{I}{20}, \Pgref{page}{67}, et par conséquent aussi les égalités \Eref{III}{III}{8} et~\Eref{III}{III}{14}, seront valables.

Mais, une fois établies les égalités \Eref{III}{III}{8} et~\Eref{III}{III}{14}, on constate immédiatement qu'elles subsistent dès que~$f(\tau)$ et~$f'(\tau)$ sont finis et continus pour $\alpha\leqq \tau \leqq \beta$\footnotemark\footnotetext{Il en résulte, d'après le raisonnement de la \Pgref{page}{80}, que les formules \Eref{III}{III}{7} et~\Eref{III}{III}{13} subsistent également sous la condition indiquée.}. En effet, on trouve en intégrant ($voir$ \Pgref{page}{35}):
\[
\int^{\nu+1}_{\nu} \overline{\varphi}_1(\tau)\, f'(\tau )\, d\tau
  = \smfrac{1}{2} \bigl[f(\nu) + f(\nu + 1)\bigr]
    - \int^{\nu+1}_{\nu} f(\tau)\, d\tau.
\]
Faisons ici successivement $\nu = m,~m + 1, \dotsc,~n-1$ et ajoutons les résultats: nous aurons l'égalité~\Eref{III}{III}{11}, et les égalités \Eref{III}{III}{8} et~\Eref{III}{III}{14} se vérifient de la même manière.

Or nous venons de voir que les formules sommatoires \Eref{III}{III}{1} à~\Eref{III}{III}{6}, avec les expressions du reste~$R$ données ci-dessus, se déduisent des égalités \Eref{III}{III}{8} et~\Eref{III}{III}{14} par de simples intégrations. Nous pouvons donc affirmer que chacune des formules en question est valable dès que la fonction~$f(\tau)$ et ses dérivées, jusqu'à l'ordre le plus élevé qui y figure, sont finies et continues pour $\alpha\leqq \tau \leqq \beta$. \Paragraph[\Pg{84}]{42.} En faisant dans la formule~\Eref{III}{III}{7} $m = n = 0$, $\alpha = -x$, $\beta = 1-x$, $f(z)=F(z+x)$, et en supposant d'ailleurs $0<x<1$, on en déduit
\[
F(x) = \int^1_0 F(\tau)\, d\tau
  + 2\sum^{\infty}_1 \int^1_0 F(\tau)\, \cos 2\nu\pi(\tau-x)\, d\tau.
\EqnTag{III}{III}{15}
\]
C'est \textit{le développement de Fourier} qui, d'après la remarque faite en bas de la \Pgref{page}{83}, se trouve ainsi établi en supposant $F(x)$ et~$F'(x)$ finis et continus pour $0\leqq x\leqq 1$\footnotemark\footnotetext{Lorsque~$F(x)$ présente une discontinuité au point~$x$, le premier membre de l'égalité~\Eref{III}{III}{15} sera remplacé par $\lim\limits_{\eps=0}\fnfrac{1}{2}\bigl[F(x-\eps) + F(x+\eps)\bigr]$, ce qu'on conclut encore facilement du calcul indiqué à la fin du \no\Sref{41}.

L'égalité~\Eref{III}{III}{13} conduit à une autre forme du développement de Fourier.}.

Indiquons encore la méthode par laquelle Cauchy a établi ce développement dans son Mémoire de~1826\footnotemark\footnotetext{Le raisonnement de Cauchy dans ce Mémoire très condensé est assez embrouillé en ce qui concerne la convergence du développement de Fourier, et les critiques que lui a adressées Dirichlet dans son célèbre Mémoire: \textit{Sur la convergence des séries trigonométriques qui servent à représenter une fonction arbitraire entre des limites données} (\textit{Journal de Crelle}, t.~4, 1829) sont, sans contredit, parfaitement justes. Cependant le Mémoire de Cauchy renferme tous les éléments d'une démonstration exacte, telle que nous la présentons ici, et il est curieux que Dirichlet ne s'en soit pas aperçu.}, cité \Pgref{page}{68}, et qui, dans bien des cas, permet d'en calculer les coefficients avec une grande facilité. Nous admettrons les hypothèses suivantes:

\primo~\textit{$F(z)$ est une fonction analytique de la variable $z \equiv \tau +it$ qui est holomorphe dans la bande $0\leqq\tau\leqq 1$};

\secundo~\textit{L'égalité $\lim\limits_{t=\pm\infty} \Pow{e}{-2\pi\Abs{t}}\,F(\tau+it)=0$ a lieu uniformément pour $0\leqq\tau\leqq 1$}.

Ceci posé, reprenons la formule~\Eref{III}{I}{8}, \Pgref{page}{56}, en choisissant le contour~$C$ comme il a été dit, et en faisant les mêmes substitutions que ci-dessus dans la formule~\Eref{III}{III}{7}, et, en outre, les substitutions~\Eref{III}{I}{15} de la \Pgref{page}{62}. Lorsqu'on fait tendre~$\delta$ vers l'infini, les intégrales prises suivant les côtés horizontaux du contour~$C$ s'évanouiront, en vertu de la condition~\secundo. D'autre part, les termes $\Pow{e}{2\nu\pi iz}$ et~$\Pow{e}{-2\nu\pi iz}$ qui figurent dans les expressions~\Eref{III}{I}{15} donneront naissance à quatre intégrales, dont la somme se réduit à la partie \Pg{85} réelle de l'expression
\[
2i\int_0^\infty \Pow{e}{-2\nu\pi i\,(x-it)}\, \bigl[F(it) - F(1+it)\bigr]\, dt,
\]
ou bien, en posant $F(\tau\pm i t) = p(\tau,t)\pm i q(\tau,t)$, et
\[
\left\{
\begin{aligned}
A_\nu
&= \phantom{-}2\int_0^\infty \Pow{e}{-2\nu\pi t} \bigl[q(1,t)-q(0,t)\bigr]\, dt, \\[1ex]
B_\nu
&=           -2\int_0^\infty \Pow{e}{-2\nu\pi t} \bigl[p(1,t)-p(0,t)\bigr]\, dt,
\end{aligned}
\right.
\EqnTag{III}{III}{16}
\]
à
\[
A_\nu\, \cos 2\nu\pi x + B_\nu\, \sin 2\nu\pi x.
\]
En somme, on trouvera donc
\[
F(x) = A_0 + \sum_1^\mu (A_\nu\, \cos 2\nu\pi x
                       + B_\nu\, \sin 2\nu\pi x) + R_\mu,
\]
où $A_0 = \dint_0^1 F(\tau)\, d\tau$, et où le terme-reste~$R_\mu$ est égal à la partie réelle de l'expression
\[
2i\int_0^\infty \frac{\Pow{e}{-2\mu\pi t - 2\mu\pi ix}}
                     {\Pow{e}{2\pi t + 2\pi ix} - 1}\,
  \bigl[F(it) - F(1+it)\bigr]\, dt.
\]
Or $R_\mu$ s'annule évidemment pour $\mu=\infty$, de sorte qu'on obtient\footnotemark\footnotetext{Ces résultats restent encore valables si la fonction~$F(z)$, tout en vérifiant les autres conditions énoncées ci-dessus, devient infinie pour~$z=0$ ou pour~$z=1$ d'un ordre inférieur à \textit{un}, ce qu'on démontre facilement par un raisonnement analogue à celui du \no\Sref{29}.}
\[
F(x) = A_0 + \sum_1^\infty (A_\nu\, \cos 2\nu\pi x
                          + B_\nu\, \sin 2\nu\pi x)\qquad (0<x<1).
\EqnTag{III}{III}{17}
\]

Soit comme premier exemple $F(z) = \log(\sin\pi z)$. En tenant compte de la note ci-dessous, on s'assure immédiatement que les résultats précédents sont applicables. Or on a dans l'hypothèse actuelle $F(1 + it) - F(it) = -\pi i$ (\textit{voir} \Pgref{p.}{49}), et par suite
\[
p(1,t) - p(0,t) = 0,\qquad  q(1,t) - q(0,t) = -\pi.
\]
Il en résulte, d'après~\Eref{III}{III}{16}, $A_\nu = -\smfrac{1}{\nu}$, $B_\nu = 0$, et comme l'on a \Pg{86} d'ailleurs, d'après la \Pgref{page}{50}, $A_0 = -\log 2$, l'égalité~\Eref{III}{III}{17} devient
\[
\log(\sin \pi x) = -\log 2 - \sum^{\infty}_1 \frac{\cos 2\nu\pi x}{\nu}.
\EqnTag{III}{III}{18}
\]

Faisons en second lieu $F(z) = \log\Gamma(z)$, hypothèse dans laquelle les résultats précédents seront encore applicables, ainsi qu'il résulte des propriétés de~$\Gamma(z)$ démontrées au \Go{fr-5}{Chapitre~IV}.

L'égalité $\Gamma(1+z) = z\Gamma (z)$ nous donne
\[
F(1+it) - F(it) = \log it = \log t + \smfrac{\pi i}{2},
\]
d'où
\[
p(1,t) - p(0,t) = \log t,\qquad q(1,t) - q(0,t) = \smfrac{\pi}{2},
\]
et, par suite,
\[
A_\nu = \pi\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, dt = \smfrac{1}{2\nu},\qquad
B_\nu =  -2\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \log t\, dt.
\]

La valeur de~$B_\nu$ s'obtient en différentiant l'égalité
\[
\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \Pow{t}{\eps}\, dt
  = \Gamma(1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}.
\]
par rapport à~$\eps$, ce qui donne
\[
\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \Pow{t}{\eps}\,\log t\, dt
  = \Gamma'(1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}
  - \Gamma (1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}\, \log(2\nu\pi),
\]
et en faisant ensuite tendre~$\eps$ vers zéro. Comme on a~$\Gamma(1)=1$, $\Gamma'(1) = -C$, on trouve ainsi

\[
B_\nu = \frac{C + \log(2\nu\pi)}{\nu\pi}.
\]
Nous montrerons d'ailleurs plus loin (\Pgref{p.}{90}) que $A_0=\log \sqrt{2\pi}$, et, en tenant compte du résultat~\Eref{III}{III}{18} ci-dessus et de l'égalité~\Eref{II}{II}{13}, \Pgref{page}{35}, nous aurons finalement le développement dû à Kummer:
\begin{align*}
\log\Gamma(x)
&= \log\sqrt{2\pi} - (C+\log 2\pi) \left(x-\smfrac{1}{2}\right) \\
&\quad
  - \smfrac{1}{2}\log(2\sin\pi x)
  + \smfrac{1}{\pi} \sum^{\infty}_1 \frac{\log\nu}{\nu}\, \sin 2\nu\pi x.
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{Chapitre IV. Les fonctions Γ(x), ζ(s), ζ(s,w)}
\PartTitle{\Pg{87}Chapitre~IV.}{Les fonctions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}
\Sect{IV-1}{I.}{Expressions diverses de~$\log\Gamma(x)$ et de ses dérivées sous forme d'intégrales définies.}{I. Expressions diverses de log Γ(x) et de ses dérivées sous forme d'intégrales définies}

\Paragraph{43.} Pour déduire ces expressions des formules générales établies au Chapitre précédent, nous allons nous servir de l'égalité
\[
\Pow{D}{(2)}_x\log\Gamma(x) = \sum^{\infty}_0 \frac{1}{\Pow{(x+\nu)}{2}}.
\EqnTag{IV}{I}{1}
\]

Nous devons donc substituer dans nos formules
\[
f(z) = \frac{1}{\Pow{(x+z)}{2}},
\EqnTag{IV}{I}{2}
\]
d'où il résulte, d'après les égalités~\Eref{III}{I}{12}, \Pgref{page}{58},
\[
p(\tau,t) =  \frac{\Pow{(x+\tau)}{2} - \Pow{t}{2}}
                  {\Pow{[\Pow{(x+\tau)}{2}+\Pow{t}{2}]}{2}},
\qquad
q(\tau,t) = -\frac{2(x+\tau)t}
                  {\Pow{[\Pow{(x+\tau)}{2} + \Pow{t}{2}]}{2}}.
\]

Admettons que \textit{la partie réelle de la variable $x$ est positive}. Les trois dernières conditions énoncées à la \Pgref{page}{57} seront alors vérifiées dans le demi-plan~$\tau\geqq 0$, de sorte qu'on pourra appliquer la formule~\Eref{III}{I}{IV}, \Pgref{page}{61}, en y faisant~$m=0$. On trouve ainsi
\[
\Pow{D}{(2)}_x\log\Gamma(x) = \frac{1}{x} + \frac{1}{2\Pow{x}{2}}
  + 4x \int^{\infty}_0 \frac{t}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
                       \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
puis, en intégrant et en désignant par~$K$ la constante d'intégration,

\[
D_x\log\Gamma(x)
  = K + \log x - \smfrac{1}{2x}
    - 2\int^{\infty}_0 \frac{t}{\Pow{x}{2} + \Pow{t}{2}}\,
                       \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
\Pg{88} et, par une deuxième intégration,
\[
\log\Gamma(x) = K' + Kx + \left(x - \smfrac{1}{2}\right)\log x - x + J(x),
\EqnTag{IV}{I}{3}
\]
$K'$~désignant une nouvelle constante et~$J(x)$ l'expression
\[
J(x) = 2\int^{\infty}_0 \arc\tang\frac{t}{x}\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{IV}{I}{4}
\]
qu'on peut écrire encore, en intégrant par parties,
\[
J(x) = \frac{1}{\pi} \int^{\infty}_0 \frac{x}{\Pow{x}{2} + \Pow{t}{2}}\,
         \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt.
\EqnTagX{IV.I.4pr}{(4')}
\]

Les valeurs des constantes $K$ et~$K'$ s'obtiennent immédiatement en rapprochant~\Eref{IV}{I}{3} de l'égalité~\Eref{III}{II}{1} de la \Pgref{page}{70}. Mais, si l'on ne veut pas se servir de cette dernière égalité, on arrivera encore facilement à déterminer $K$ et~$K'$ en s'appuyant sur les propriétés bien connues de la fonction~$\Gamma(x)$ qui s'expriment par les équations
\[
\Gamma(x+1) = x\Gamma(x),\qquad \Gamma(x)\Gamma(1-x) = \frac{\pi}{\sin\pi x}.
\EqnTag{IV}{I}{5}
\]

En effet, si l'on retranche l'égalité~\Eref{IV}{I}{3} de celle qu'on en déduit en changeant $x$ en~$x+1$, on trouve, en vertu de la première propriété,
\[
(K-1) + \left(x + \smfrac{1}{2}\right)\log\left(1 + \smfrac{1}{x}\right)
  + J(x+1) - J(x) = 0.
\]
Or, lorsque $x$~croît indéfiniment, les deux derniers termes s'évanouiront, tandis que le second terme tendra vers~$1$. Donc~$K=0$.

D'après la seconde propriété, on aura, pour $x = \smfrac{1}{2} + iu$,
\[
\Gamma\left(\smfrac{1}{2} + iu\right)
\Gamma\left(\smfrac{1}{2} - iu\right)
  = \frac{2\pi \Pow{e}{-\pi u}}{1 + \Pow{e}{-2\pi u}},
\]
d'où résulte l'égalité

\[
\text{Partie réelle de }
\log\Gamma\left(\smfrac{1}{2} + iu\right)
  = \log\sqrt{2\pi} - \smfrac{\pi u}{2} + \eps(u)\ \footnotemark,
\postdisplaypenalty=10000 \]
\NoteAfterDisplay{Pour la notation~$\eps(u)$, \textit{voir} la note de la \Pgref{page}{49}.}\noindent\ignorespaces dont s'est déjà servi Stieltjes pour une question analogue\footnotemark\footnotetext{\textit{Sur le développement de~$\log\Gamma(a)$} (\textit{Journal de Liouville}, t.~V, 1889).}.

\Pg{89} Faisons d'autre part $x =\smfrac{1}{2}+iu$ dans l'égalité~\Eref{IV}{I}{3}. Un calcul élémentaire donne
\[
\text{Partie réelle de }\left(x-\smfrac{1}{2}\right) \log x
  = -u\arc\tang 2u
  = -\smfrac{\pi u}{2} + \smfrac{1}{2} + \eps(u),
\]
et comme d'ailleurs, d'après l'égalité~\Eqr{IV.I.4pr}{($4'$)}, $J\left(\smfrac{1}{2}+iu\right)$~s'annule pour~$u =\infty$\ \footnotemark\footnotetext{En effet, on a
\[
\Abs{\Pow{x}{2} + \Pow{t}{2}} \geqq \Abs{u}
\]
pour toute valeur~$t$ et, d'autre part,
\[
\Abs{\Pow{x}{2} + \Pow{t}{2}} > \fnfrac{\Pow{u}{2}}{2}\qquad\text{pour}\qquad
\Pow{t}{2} < \fnfrac{\Pow{u}{2}}{2},
\]
d'où l'on déduit aisément la proposition énoncée.}, on aura
\[
\text{Partie réelle de }\log \Gamma \left(\smfrac{1}{2} + iu\right)
  = K' - \smfrac{\pi u}{2}+\eps(u).
\]

La comparaison de cette expression avec la précédente donne
\[
K' = \log\sqrt{2\pi},
\]
et, par suite, on aura en définitive\footnote{ La formule~\Eref{IV}{I}{7} est due à \bsc{Poisson} (\textit{Mémoires de l'Institut}, Année~1811, seconde Partie, p.~221).~--- \textit{Voir} aussi \bsc{Legendre}, \textit{Exercices de Calcul intégral}, 5\ieme{}~Partie, p.~190. C'est \bsc{Schaar} qui a le premier appliqué la formule~\Eref{III}{I}{IV} à l'étude de la fonction~$\Gamma(x)$, dans le Mémoire cité à la \Pgref{page}{68}.}
\begin{gather*}
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x + J(x),
\EqnTag{IV}{I}{6} \\
D_x \log\Gamma(x) = \log x - \smfrac{1}{2x} + J'(x).
\EqnTag{IV}{I}{7}
\end{gather*}

On peut écrire~\Eref{IV}{I}{6} sous la forme asymptotique
\[
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x +\eps(x),
\EqnTag{IV}{I}{8}
\]
et, en remplaçant~$x$ par~$x+\xi$, on en déduit aisément
\[
\log\Gamma(x + \xi)
  = \log\sqrt{2\pi} + \left(x + \xi - \smfrac{1}{2}\right)\log x - x + \eps(x).
\EqnTag{IV}{I}{9}
\]

\Pg{90} À l'aide de~\Eref{IV}{I}{8} nous allons calculer \textit{l'intégrale de Raabe}
\[
R(v) \equiv \int^{v+1}_{v} \log\Gamma(x)\, dx.
\]
En intégrant le second membre de cette égalité~\Eref{IV}{I}{8}, il vient
\[
R(v) = \log\sqrt{2\pi} + v\log v - v + \eps(v).
\]
Mais, d'autre part, on a
\[
R'(v) = \log\Gamma(v+1) - \log\Gamma(v) = \log v,
\]
d'où il résulte, en intégrant et désignant par~$K$ une constante,
\[
R(v) = K + v\log v - v.
\]
La comparaison de ces expressions donne $K=\log\sqrt{2\pi}$, $\eps(v)\equiv 0$, et, par suite,
\[
\int^{v+1}_{v}\log\Gamma(x)\, dx = \log\sqrt{2\pi} + v\log v - v.
\]

Pour $v = 0$, cette expression se réduit à~$\log\sqrt{2\pi}$ (\textit{cf}.~\Pgref{p.}{86}).

\Paragraph{44.} Pour établir l'égalité~\Eref{IV}{I}{6}, nous avons dû supposer la partie réelle de la variable~$x$ positive, et, en effet, il est aisé de voir que l'axe imaginaire constitue une \textit{coupure} pour l'intégrale~$J(x)$, de sorte que celle-ci représente des fonctions analytiques distinctes à droite et à gauche de cet axe\footnotemark\footnotetext{\textit{Cf}.~deux Mémoires de Hermite insérés dans les Tomes 91 et~92 du \textit{Journal de Crelle}. La notion de coupure était d'ailleurs familière à Cauchy, qui en avait rencontré des exemples dès ses premières recherches sur les intégrales définies. \textit{Voir}, par exemple, \textit{Œuvres}, série~II, t.~VI, 1826, p.~271, où Cauchy démontre que l'intégrale
\[
\int^{\pi}_{-\pi}\frac{f(\Pow{e}{ip})\, dp}{1 - s\,\Pow{e}{-ip}}
\]
est égale à~$2\pi\,f(s)$ ou à~$0$, suivant que $\Abs{s}<1$ ou~$\Abs{s}>1$. On trouve des réflexions générales relatives à ce sujet dans le \textit{Mémoire sur les fonctions continues} (\textit{Œuvres}, série~I, t.~VIII, 1844, p.~145--160) et dans le \textit{Mémoire sur diverses propriétés remarquables et très générales des fonctions continues} (\textit{Ibid}.,\ t.~IX, 1845, p.~32--53).}. Pour mieux fixer, nous conviendrons de désigner ces fonctions respectivement par~$J_{+}(x)$ et~$J_{-}(x)$.

\Pg{91} Cherchons la différence des valeurs que prennent ces deux fonctions en un point~$x'$ situé sur l'axe imaginaire positif. L'expression
\[
\varphi(t,x) \equiv \frac{1}{\pi}\, \frac{x}{\Pow{x}{2} + \Pow{t}{2}}
  \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right),
\]
sur laquelle porte l'intégrale~$J(x)$, admet les points~$t=\pm ix$ comme pôles du premier ordre. Lorsque la différence~$x-x'$ tend vers \textit{zéro}, sa partie réelle restant positive, le pôle~$t=-ix$ viendra, du côté inférieur de l'axe réel, se confondre avec le point~$-ix'$ de cet axe, de sorte que l'intégrale~$J(x)$ n'aura plus de sens. Mais, pour remédier à cet inconvénient, il suffit de déformer le chemin d'intégration dans~$J(x)$ de manière à éviter le point singulier en question; par exemple, en remplaçant un petit segment~$ac$ de l'axe réel, renfermant le point~$-ix'$, par un demi-cercle~$ab_1c$ tournant la convexité vers le haut, comme l'indique la figure ci-dessous. La valeur que prend la fonction~$J_{+}(x)$ au point~$x'$ sera alors représentée par l'intégrale $\dint \varphi(t,x')\,dt$ prise suivant le chemin~$0\,ab_1\,c\,\infty$ et, par un raisonnement analogue, on montre que la valeur~$J_{-}(x')$ est égale à cette même intégrale étendue au chemin symétrique~$0\,ab_2\,c\infty$. Donc la différence $J_{+}(x') - J_{-}(x')$ s'exprime par l'intégrale $\dint\varphi(t,x')\,dt$ prise le long du contour fermé~$ab_1\,cb_2\,a$, intégrale qui est égale au produit de~$-2\pi i$ par le résidu de~$\varphi(t,x')$ relatif au pôle~$t=-ix'$, c'est-à-dire à $-\log(1 - \Pow{e}{2\pi ix'})$.

\Figure{3}{103}

On aura donc, pour tout point de l'axe imaginaire positif,
\[
J_{+}(x) = J_{-}(x) - \log(1 - \Pow{e}{2\pi ix}),
\]
et il en résulte, d'après le principe établi au \no\Sref{9}, que l'expression $J(x) - \log(1 - \Pow{e}{2\pi ix})$ fournit le prolongement analytique de la fonction~$J_{+}(x)$ au delà de cette droite. On démontre de même que le prolongement de~$ J_{+}(x)$ au delà de la partie négative de l'axe \Pg{92} imaginaire est donné par l'expression~$J(x) - \log(1 - \Pow{e}{-2\pi ix})$ et, en fin de compte, nous arrivons donc à cette conclusion que, \textit{dans le cas où la partie réelle de la variable~$x$ est négative, la formule~\Eref{IV}{I}{6} doit être remplacée par la suivante:}
\[
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x + J(x)
              - \log(1 - \Pow{e}{\pm 2\pi ix}),
\EqnTag{IV}{I}{10}
\]
\textit{où l'on doit choisir, dans le dernier terme, le signe $+$~ou le signe~$-$, suivant que le point~$x$ se trouve au-dessus ou au-dessous de l'axe réel}\footnote{ On suppose l'argument de la variable~$x$ compris entre les limites $-\pi$ et~$\pi$.}.

Mais il existe une autre méthode beaucoup plus directe pour effectuer le prolongement de la fonction~$ J_{+}(x)$. En effet, il suffit d'appliquer à l'intégrale~$J(x)$ le procédé bien connu qui consiste à faire tourner d'un angle convenable la droite qui sert de chemin d'intégration\footnotemark\footnotetext{Il semble que M.~Mellin soit le premier qui ait appliqué cette idée à l'intégrale~$J(x)$ (\textit{Acta Societatis Scientiarum Fennicæ}, t.~XXXI, \no2, 1902, p.~45).}, procédé dont nous aurons encore à faire un usage étendu au dernier Chapitre de cet ouvrage.

Désignons par~$J_{\psi}(x)$ l'intégrale $\dint\varphi(t,x)\,dt$, prise de~$0$ à~$\infty$ le long du rayon~$D_\psi$ qui forme l'angle~$\psi$ avec l'axe réel positif, et supposons d'ailleurs $-\smfrac{\pi}{2} < \psi<\smfrac{\pi}{2}$. Lorsque le point~$t$ décrit le rayon~$D_\psi$, les deux seuls points singuliers~$\pm it$ de l'expression~$\varphi(t,x)$, considérée comme fonction de~$x$, resteront sur la droite perpendiculaire à~$D_\psi$ et passant par l'origine. Dans chacun des demi-plans situés de part et d'autre de cette droite, $J_\psi(x)$~représentera évidemment une fonction continue de~$x$ admettant une dérivée continue, donc une fonction analytique holomorphe. Nous entendrons désormais par $J_\psi(x)$ celle de ces fonctions qui est définie dans le demi-plan renfermant l'axe réel positif, de sorte que, si l'on pose $x=r\,\Pow{e}{i\theta}$, l'angle~$\theta$ restera compris entre les limites
\[
\psi - \smfrac{\pi}{2} < \theta < \psi + \smfrac{\pi}{2}.
\EqnTag{IV}{I}{11}
\]

Cela posé, je dis que~$J_\psi(x)$ \textit{donne le prolongement analytique de~$J_{+}(x)$ dans le domaine~\Eref{IV}{I}{11}}. Il suffit de faire voir que les \Pg{93} deux fonctions prennent les mêmes valeurs sur l'axe réel positif. $A$~cet effet, je trace de l'origine comme centre deux arcs de cercles, l'un~$ab$ de rayon~$\eps$, l'autre~$AB$ de rayon~$R$, et tous les deux compris entre l'axe réel positif et le rayon~$D_\psi$, comme l'indique la \Go{fr-fig-4}{figure~4}.

La variable~$x$ ayant une valeur positive quelconque, l'intégrale $\dint\varphi(t,x)\,dt$, étendue au contour du quadrilatère mixtiligne~$aABba$, se réduira évidemment à \textit{zéro} puisque $\varphi(t,x)$ est holomorphe dans tout ce domaine, quels que soient d'ailleurs $\eps$ et~$R$.

\Figure{4}{105}

Je fais maintenant tendre~$\eps$ vers \textit{zéro} et~$R$ vers l'infini. Le produit~$t\varphi(t,x)$ tendant uniformément vers \textit{zéro} sur chacun des arcs $ab$ et~$AB$, les intégrales relatives à ces arcs s'évanouiront à la limite. Donc l'intégrale $\dint\varphi(t,x)\,dt$, prise le long de l'axe réel positif, aura la même valeur que si l'on prend pour chemin d'intégration le rayon~$D_\psi$, c'est-à-dire qu'on aura $J_{+}(x) = J_\psi(x)$ pour toute valeur positive de~$x$. \hfill\CQFD

\Paragraph{45.} Après cette digression, qui nous a fourni l'occasion de rappeler deux méthodes générales d'un fréquent usage dans la théorie des fonctions, nous reviendrons à l'expression~\Eref{IV}{I}{1} et nous lui appliquerons la formule~\Eqr{III.I.IIpr}{(II${}'$)} de la \Pgref{page}{59}, en y faisant~$m = 0$, $\alpha = -\xi$ ($0 < \xi < 1$). Nous trouvons ainsi, en remplaçant encore~$x$ par~$x + \xi$, et en supposant la partie réelle de la variable~$x$ positive,
\[
\Pow{D}{(2)}_x \log\Gamma(x+\xi)
  = \frac{1}{x}
  + \int^{\infty}_0 \frac{2(\Pow{x}{2}
    - \Pow{t}{2})}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\, X(\xi,t)\, dt
  + \int^{\infty}_0 \frac{4xt}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
      \Psi(\xi,t)\, dt.
\]

En intégrant, on en déduit
\[
D_x \log\Gamma(x+\xi)
  = \log x - \int^{\infty}_0 \frac{2x}{\Pow{x}{2} + \Pow{t}{2}}\, X(\xi,t)\, dt
  - \int^{\infty}_0 \frac{2t}{\Pow{x}{2} + \Pow{t}{2}}\, \Psi(\xi,t)\, dt.
\]
En effet, la constante d'intégration est nulle, car le second \Pg{94} membre peut s'écrire $\log x + \eps(x)$, et l'expression asymptotique du premier membre, d'après~\Eref{IV}{I}{7}, est précisément de cette forme.

Avant d'effectuer la seconde intégration, nous allons transformer les intégrales en nous servant des relations\footnotemark\footnotetext{On obtient immédiatement ces relations en observant que le quotient~\Eref{III}{I}{10} de la \Pgref{page}{58} est la dérivée de l'expression $-\smfrac{1}{2\pi i}\log(\Pow{e}{2\pi iz} - 1)$, laquelle, en faisant $z = \tau + it$, peut se mettre sous la forme $i[\,\overline{\Psi}(\tau,t) + i\overline{X}(\tau,t)]$.}
\[
\Psi(\tau,t) = D_t \overline{\Psi}(\tau,t),\qquad
X(\tau,t)    = D_t \overline{X}(\tau,t),
\EqnTag{IV}{I}{12}
\]
où
\begin{align*}
  \overline{\Psi}(\tau,t)
  &=  \smfrac{1}{4\pi} \log(1 - 2\Pow{e}{-2\pi t}\, \cos 2\pi\tau + \Pow{e}{-4\pi t}), \\
  \overline{X}(\tau,t)
  &= -\smfrac{1}{2\pi} \arc\tang\left(
          \frac{\sin 2\pi\tau}{\Pow{e}{2\pi t} - \cos 2\pi\tau}
  \right).
\end{align*}
En intégrant par parties et en observant que
\[
\overline{\Psi}(\tau,\infty) = 0,\qquad
\overline{X}(\tau,\infty) = 0,\qquad
\overline{X}(\tau,0) = \smfrac{1}{2}\left(\tau - \smfrac{1}{2}\right),
\]
on trouve que~$D_x\log\Gamma(x+\xi)$ peut se mettre sous la forme
\[
\log x + \frac{\xi-\smfrac{1}{2}}{x}
  - \int^{\infty}_0 \frac{4xt}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\, \overline{X}(\xi,t)\, dt
  + \int^{\infty}_0 \frac{2(\Pow{x}{2} - \Pow{t}{2})}
                         {\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
    \overline{\Psi}(\xi,t)\, dt.
\]

Effectuant une nouvelle intégration, on aura maintenant
\[
\log\Gamma(x+\xi) = \log\sqrt{2\pi}
  + \left(x + \xi - \smfrac{1}{2}\right)\log x - x + J(x,\xi),
\EqnTag{IV}{I}{13}
\]
avec
\[
J(x,\xi) = \int^{\infty}_0 \frac{2t}{\Pow{x}{2} + \Pow{t}{2}}\,
             \overline{X}(\xi,t)\, dt
  - \int^{\infty}_0 \frac{2x}{\Pow{x}{2} + \Pow{t}{2}}\,
             \overline{\Psi}(\xi,t)\, dt.
\EqnTag{IV}{I}{14}
\]

La valeur~$\log\sqrt{2\pi}$ de la constante d'intégration s'obtient par comparaison avec la formule asymptotique~\Eref{IV}{I}{9}, en observant que~$J(x, \xi)$ s'annule pour $x = \infty$. L'expression~\Eref{IV}{I}{13} est due à M.~Landsberg, qui l'a trouvée par une autre voie\footnotemark\footnotetext{\textit{Sur un nouveau développement de la fonction gamma (Mém.\ cour.\ et autres Mém.\ publiés par l'Académie de Belgique}, t.~LV, 1897).}.

\Paragraph[\Pg{95}]{46.} Appliquons maintenant la formule~\Eref{III}{III}{8}, \Pgref{page}{80}, avec $m = 0$, $\alpha=-\xi$ ($0<\xi<1$), remplaçons $x$ par~$x + \xi$ et faisons tendre~$n$ vers l'infini. En observant que $\overline{\varphi}_1(-\xi)=\smfrac{1}{2}-\xi$, on trouve
\[
\Pow{D}{(2)}_x \log\Gamma(x+\xi)
  = \smfrac{1}{x} - \frac{\xi - \fnfrac{1}{2}}{\Pow{x}{2}}
  - 2 \int^{\infty}_{-\xi}
    \frac{\overline{\varphi}_1(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{3}},
\EqnTag{IV}{I}{15}
\]
puis, en intégrant et déterminant la constante comme plus haut,
\[
D_x\log\Gamma(x+\xi)
  = \log x + \frac{\xi - \fnfrac{1}{2}}{x}
  + \int^{\infty}_{-\xi}
    \frac{\overline{\varphi}_1(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{2}}
\EqnTag{IV}{I}{16}
\]

Je dis que le dernier terme est la dérivée de l'expression
\[
-\int^{\infty}_{-\xi} \frac{\overline{\varphi}_1(\tau)\, d\tau}
                           {x + \xi + \tau}.
\EqnTag{IV}{I}{17}
\]
On le vérifie immédiatement, en admettant que cette expression ait un sens. Or il en est bien ainsi, car l'égalité $\varphi(\tau)\Sic{8} = \tau - \nu - \smfrac{1}{2}$, qui a lieu pour $\nu < \tau < \nu + 1$ (\textit{voir} \Pgref{p.}{35}), nous donne
\[
-\int^{\nu+1}_{\nu} \frac{\overline{\varphi}_1 (\tau)}{x + \tau}\, d\tau
  = \left(x + \nu + \smfrac{1}{2}\right)
      \log\left(1 + \smfrac{1}{x + \nu}\right) - 1,
\EqnTag{IV}{I}{18}
\]
et le développement du second membre suivant les puissances descendantes de~$x + \nu$ commence par un terme en~$\Pow{(x + \nu)}{-2}$. On en conclut encore que l'expression~\Eref{IV}{I}{17} s'annule pour~$x = \infty$.

On trouve dès lors, en intégrant l'égalité~\Eref{IV}{I}{16} et en tenant compte de la formule asymptotique~\Eref{IV}{I}{9},
\[
\log\Gamma(x+\xi)
  = \log\sqrt{2\pi} + \left(x+\xi-\smfrac{1}{2}\right)\log x - x
  - \int^{\infty}_{-\xi} \frac{\overline{\varphi}_1(\tau)\, d\tau}{x+\xi+\tau},
\EqnTag{IV}{I}{19}
\]
et, en se reportant à l'égalité~\Eref{IV}{I}{13} ci-dessus, on en conclut que l'intégrale~\Eref{IV}{I}{17} fournit une nouvelle expression de~$J(x,\xi)$.

Il résulte des remarques faites \Pgref{page}{83} que l'égalité~\Eref{IV}{I}{15} a lieu pour toute valeur~$x$ telle que la fonction~\Eref{IV}{I}{2} et sa dérivée première, après qu'on y aura remplacé~$x$ par~$x + \xi$, soient finies et continues pour les valeurs réelles de~$z$ supérieures ou égales à~$-\xi$. Donc cette égalité est vérifiée dans tout le plan, excepté l'axe réel \Pg{96} négatif, et, d'après le raisonnement qui précède, il en sera de même des égalités \Eref{IV}{I}{16} et~\Eref{IV}{I}{19}\footnotemark\footnotetext{L'expression~$J(x,\xi)$ est susceptible d'autres formes, que nous indiquerons en quelques mots. En remplaçant, dans~\Eref{IV}{I}{17}, $\overline{\varphi}_1(\tau)$~par la série~\Eref{II}{II}{14} (\Pgref{p.}{35}), on en déduit, par un raisonnement qui demande d'ailleurs quelque précaution,
\[
J(x,\xi) = \sum^{\infty}_1 \int^{\infty}_{-\xi}
  \frac{\sin 2\nu\pi\tau}{\nu\pi}\, \frac{d\tau}{x+\xi+\tau},
\]
développement qui converge uniformément dans toute aire finie n'ayant aucun point commun avec l'axe réel négatif.

En remplaçant dans ce développement $\sin 2\nu\pi\tau$~par des exponentielles et en utilisant la notation
\[
\text{Ei}(z) = \int^{z}_{\infty} \frac{\Pow{e}{-z}}{z}\, dz,
\]
on arrive, après des réductions faciles, à cette nouvelle expression
\[
J(x,\xi) = \lim_{n=\infty} \sideset{}{'}\sum^{+n}_{-n}
  \Pow{e}{2\nu\pi i(x+\xi)}\, \frac{\text{Ei}(2\nu\pi ix)}{2\nu\pi i}\qquad
  (\nu \neq 0),
\]
qui a été donnée par M.~Landsberg dans le Mémoire cité \Pgref{page}{94}.}.

Pour $\xi = 0$, l'égalité~\Eref{IV}{I}{19} nous rend la formule~\Eref{IV}{I}{6} avec cette nouvelle expression de~$J(x)$:
\[
J(x) = -\int^{\infty}_0 \frac{\overline{\varphi}_1(\tau)}{x+\tau}\, d\tau,
\EqnTag{IV}{I}{20}
\]
dont s'est servi Stieltjes dans ses recherches sur la formule de Stirling (\textit{voir} le Mémoire cité \Pgref{page}{88}).

L'égalité~\Eref{IV}{I}{18} nous permet encore d'écrire
\[
J(x) = \sum^{\infty}_0 \left[\left(x + \nu + \smfrac{1}{2}\right)\,
     \log\frac{x + \nu + 1}{x + \nu} - 1\right],
\]
expression due à Gudermann et qui donne le prolongement analytique dans tout le plan de la fonction~$J_{+}(x)$.

\Sect{IV-2}{II.}{Développements asymptotiques de~$\log\Gamma(x)$.}{II. Développements asymptotiques de log Γ(x)}

\Paragraph{47.} Le célèbre \Example{22}développement asymptotique qui sert à calculer~$\log\Gamma(x)$ pour les grandes valeurs de~$x$, et qu'on appelle \Pg{97} généralement, par extension, \textit{série de Stirling}, se déduit de la formule~\Eref{IV}{I}{6} en y développant l'intégrale~$J(x)$ suivant les puissances descendantes de~$x$.

En se servant de l'expression~\Eqr{IV.I.4pr}{($4'$)} et de l'égalité~\Eref{III}{II}{5}, \Pgref{page}{71}, on trouve
\[
J(x) = \frac{B_1}{1\cdot 2}\, \frac{1}{x}
     - \frac{B_2}{3\cdot 4}\, \frac{1}{\Pow{x}{3}} + \dotsb
     + \Pow{(-1)}{k-1}\frac{B_k}{(2k-1)2k}\, \frac{1}{\Pow{x}{2k-1}} + J_k(x),
\EqnTag{IV}{II}{1}
\]
avec
\[
J_k(x) = \frac{\Pow{(-1)}{k}}{\Pow{x}{2k+1}}\, \frac{1}{\pi}
  \int^{\infty}_0 \frac{\Pow{t}{2k}}{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}\,
      \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt.
\EqnTag{IV}{II}{2}
\]

On arrive au même développement en intégrant par parties l'expression~\Eref{IV}{I}{20}, par des calculs parfaitement analogues à ceux de la \Pgref{page}{81}, mais le reste~$J_k(x)$ se présente alors sous la forme
\[
J_k(x) = -\frac{1}{(2k+2)}
  \int^{\infty}_0 \frac{\overline{P}_{2k+2}(\tau)}{\Pow{(x+\tau)}{2k+2}}\, d\tau.
\EqnTag{IV}{II}{3}
\]

Développons maintenant le reste~$J(x,\xi)$ de la formule~\Eref{IV}{I}{13} suivant les puissances descendantes de~$x$, et, à cet effet, utilisons d'abord l'expression~\Eref{IV}{I}{14}. En observant que les égalités~\Eref{III}{II}{6} (\Pgref{p.}{71}), en vertu des relations~\Eref{IV}{I}{12} (\Pgref{p.}{94}), peuvent s'écrire
\begin{align*}
  \varphi_{2k}(x)
  &= \Pow{(-1)}{k}\, (2k-1)2k \int^{\infty}_0 2\Pow{t}{2k-2}\, \overline{\Psi}(x,t)\, dt, \\[1ex]
  \varphi_{2k+1}(x)
  &= \Pow{(-1)}{k}\, 2k(2k+1) \int^{\infty}_0 2\Pow{t}{2k-1}\, \overline{X}(x,t)\, dt,
\end{align*}
on trouve immédiatement
\[
J(x,\xi)
  = \frac{\varphi_2(\xi)}{1\cdot 2}\,    \frac{1}{x}
  - \frac{\varphi_3(\xi)}{2\cdot 3}\,    \frac{1}{\Pow{x}{2}} + \dotsb
  + \frac{\varphi_{2k}(\xi)}{(2k-1)2k}\, \frac{1}{\Pow{x}{2k-1}} + J_k(x,\xi)
\EqnTag{IV}{II}{4}
\]
avec
\[
J_k(x,\xi)
  = \frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k-1}} \int^{\infty}_0
      \frac{2\Pow{t}{2k}}{\Pow{x}{2}
      + \Pow{t}{2}}\, \overline{\Psi}(\xi,t)\, dt
  + \frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k-2}} \int^{\infty}_0
      \frac{2\Pow{t}{2k-1}}{\Pow{x}{2}
      + \Pow{t}{2}}\, \overline{X}(\xi,t)\, dt.
\]

En intégrant par parties l'expression~\Eref{IV}{I}{17} (\textit{voir} le \no\Sref{41}) on retrouve le développement~\Eref{IV}{II}{4} avec cette nouvelle expression du reste:
\[
J_k(x,\xi) = - \frac{1}{2k} \int^{\infty}_{-\xi}
  \frac{\overline{\varphi}_{2k}(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{2k}}.
\]

\Pg{98} Le développement de~$J(x,\xi)$ a été donné par Hermite et Sonin\footnotemark\footnotetext{\textit{Journal de Crelle}, Tomes 115 et~116.}.

Pour $\xi =\frac{1}{2}$, on déduit de la formule~\Eref{IV}{I}{13}, en y remplaçant $J(x,\xi)$~par le développement~\Eref{IV}{II}{4} et en tenant compte des égalités~\Eref{II}{II}{17} (\Pgref{p.}{36}),
\[
\log\Gamma\left(x + \smfrac{1}{2}\right)
  = \log\sqrt{2\pi} + x\log x - x
  + \sum^k_1 \Pow{(-1)}{\nu} \frac{B'_\nu}{(2\nu-1)2\nu}\,
             \frac{1}{\Pow{x}{2\nu-1}} + R_k,
\]
avec
\[
R_k = \frac{\Pow{(-1)}{k+1}}{\pi}\, \frac{1}{\Pow{x}{2k-1}}
  \int^{\infty}_0 \frac{\Pow{t}{2k}}{\Pow{x}{2} + \Pow{t}{2}}\, \log(1 + \Pow{e}{-2\pi t})\, dt,
\]
ou encore
\[
R_k = -\frac{1}{2k}\int^{\infty}_{-\fnfrac{1}{2}}\;
  \frac{\overline{\varphi}_{2k}(\tau)\, d\tau}
       {\Pow{\Bigl(x + \smfrac{1}{2} + \tau\Bigr)}{2k}}.
\]
Ce développement est dû à Gauss, à l'expression du reste près.

\Paragraph{48.} Proposons-nous maintenant d'évaluer une limite supérieure du reste $J_k(x)$ de la série de Stirling et, à cet effet, partons d'abord de l'expression~\Eref{IV}{II}{3}. Pour abréger, nous désignerons par~$T_\nu$ le terme général de la série en question:
\[
T_\nu = \Pow{(-1)}{\nu-1}\, \frac{B_\nu}{(2\nu-1)2\nu}\, \frac{1}{\Pow{x}{2\nu-1}},
\]
de sorte que le terme qui précède immédiatement~$J_k(x)$ s'écrit~$T_k$.

Supposons d'abord~$x$ \textit{réel et positif}. Comme l'expression~$\overline{P}_{2k+2}(\tau)$ a le signe de $\Pow{(-1)}{k+1}$ (\textit{cf}.~\Pgref{p.}{36}), on voit que~$J_k(x)$ \textit{est de même signe que le terme}~$T_{k+1}$, et comme d'ailleurs
\[
J_k (x) = T_{k+1} + J_{k+1}(x),
\]
et que $J_{k+1}(x)$ et~$T_{k+1}$ sont de signes contraires, on en conclut que~$J_k(x)$ \textit{est numériquement inférieur à}~$T_{k+1}$.

Soit maintenant~$x = r\,\Pow{e}{i\theta}$, l'argument~$\theta$ étant compris entre $-\pi$ \Pg{99} et~$\pi$. On aura
\[
\Pow{\Abs{x+\tau}}{2} = \Pow{r}{2} + 2r\tau\,\cos\theta + \Pow{\tau}{2}
  = \Pow{(r + \tau)}{2} - 4r\tau\, \Pow{\sin}{2}\smfrac{\theta}{2},
\]
et, par suite, pour~$\tau>0$, en remarquant que $4r\tau\leqq\Pow{(r+\tau)}{2}$,
\[
\Pow{\Abs{x+\tau}}{2}\geqq \Pow{(r+\tau)}{2}\, \Pow{\cos}{2}\smfrac{\theta}{2}.
\]

Il en résulte, d'après~\Eref{IV}{II}{3}, que le module de~$J_k(x)$ est inférieur à
\[
\frac{\Pow{\left( \fsec\smfrac{\theta}{2} \right)}{2k+2}}{2k+2}
  \int^{\infty}_0 \frac{\Abs{\overline{P}_{2k+2}(\tau)}}
                       {\Pow{(r+\tau)}{2k+2}}\, d\tau
  \equiv \Pow{\left(\fsec\smfrac{\theta}{2}\right)}{2k+2}\, \Abs{J_k(r)},
\]
et, en tenant compte du résultat démontré ci-dessus, on trouve donc finalement l'inégalité due à Stieltjes:
\[
\Abs{J_k(r\, \Pow{e}{i\theta})}
  < \Pow{\left(\fsec\smfrac{\theta}{2}\right)}{2k+2}\, \Abs{T_{k+1}}\qquad
  (-\pi < \theta < \pi).
\EqnTag{IV}{II}{5}
\]

On peut atteindre des résultats plus précis en partant de l'expression~\Eref{IV}{II}{2}, ce que nous ferons voir aussi brièvement que possible.

Lorsque $t$~croît de~$0$ à~$\infty$, le point dont l'affixe est~$1+\smfrac{\Pow{t}{2}}{\Pow{x}{2}}$, partant du point~$1$, décrit une droite formant l'angle~$-2\theta$ avec l'axe réel positif. On en conclut
\[
\begin{aligned}
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}} &\geqq 1\phantom{\sin2\theta}\qquad\text{pour} \\[1ex]
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}} &\geqq \Abs{\sin 2\theta}\qquad\text{pour}
\end{aligned}
\qquad
\begin{aligned}
  \Abs{\theta} &\leqq \smfrac{\pi}{4},\vphantom{\bigg|} \\[1ex]
  \smfrac{\pi}{4} \leqq \Abs{\theta} &< \smfrac{\pi}{2},\vphantom{\bigg|}
\end{aligned}
\]
et par suite, en utilisant l'égalité~\Eref{III}{II}{5} (\Pgref{p.}{71}),
\[
\left\{
\begin{aligned}
  &\Abs{J_k(r\,\Pow{e}{i\theta})} < \Abs{T_{k+1}}\;
      \qquad\text{pour} \\[1ex]
  &\Abs{J_k(r\,\Pow{e}{i\theta})} < \Abs{\smfrac{T_{k+1}}{\sin 2\theta}}
      \qquad\text{pour}
\end{aligned}
\qquad
\begin{aligned}
  \Abs{\theta} &\leqq \smfrac{\pi}{4}, \\[1ex]
  \smfrac{\pi}{4} \leqq \Abs{\theta} &< \smfrac{\pi}{2}.
\end{aligned}
\right.
\EqnTag{IV}{II}{6}
\]

Pour trouver une limite de~$J_k(x)$ dans le cas où $\Abs{\theta} \geqq \smfrac{\pi}{2}$, nous allons nous servir de l'égalité
\[
J'_k(x) = 2\frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k+2}}
    \int^{\infty}_0 \frac{\Pow{t}{2k+1}}{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}\,
                    \frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{IV}{II}{7}
\]
\Pg{100} qu'on vérifie immédiatement en développant suivant les puissances descendantes de~$x$ l'expression de la dérivée~$J'(x)$ qui figure dans la dernière formule de la \Pgref{page}{87}. En prenant pour chemin d'intégration, dans l'intégrale ci-dessus, le rayon formant avec l'axe réel positif un angle~$\psi$ compris entre $-\smfrac{\pi}{2}$ et~$\smfrac{\pi}{2}$, cette égalité sera valable dans le demi-plan $\psi - \smfrac{\pi}{2} < \theta < \psi + \smfrac{\pi}{2}$, ce qu'on démontre en raisonnant comme à la \Pgref{page}{93}.

Or, en faisant~$t = u\,\Pow{e}{i\psi}$, $x=r\,\Pow{e}{i\theta}$, on aura, pour~$u >0$,
\begin{align*}
  \Abs{\Pow{e}{2\pi t} - 1}
    &\geqq \Pow{e}{2\pi u\, \cos\psi} - 1, \\
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}
    &\geqq \Abs{\sin 2(\theta-\psi)}.
\end{align*}
d'où il résulte, d'après~\Eref{IV}{II}{7},
\[
\Abs{J'_k(x)} < \Abs{\frac{2}{\sin2(\theta-\psi)}\, \frac{1}{\Pow{x}{2k+2}}}
    \int^{\infty}_0 \frac{\Pow{u}{2k+1}\, du}{\Pow{e}{2\pi u\, \cos\psi} - 1}.
\]

En substituant $u\cos\psi =v$, on en déduit, d'après l'égalité~\Eref{III}{II}{5} (\Pgref{p.}{71}),
\[
\Abs{J'_k(x)} < K\, \frac{B_{k+1}}{2k+2}\,\Abs{\frac{1}{\Pow{x}{2k+2}}},
\]
avec
\[
K = \Abs{\frac{1}{\sin 2(\theta -\psi)\, \Pow{(\cos\psi)}{2k+2}}},
\]
et, par suite, en intégrant~$J'_k(x)$ depuis l'infini jusqu'au point~$x$, le long du rayon vecteur passant par ce point,
\[
\Abs{J_k(r\,\Pow{e}{i\theta})} < K\, \Abs{T_{k+1}},
\EqnTag{IV}{II}{8}
\]
résultat qui subsiste dès que les conditions $\Abs{\psi} < \smfrac{\pi}{2}$ et~$\Abs{\theta -\psi} < \smfrac{\pi}{2}$ sont vérifiées simultanément.

Si l'on fait, par exemple, $\psi = \theta \mp\smfrac{\pi}{4}$ suivant que~$\theta \gtrless 0$, on aura
\[
K = \Pow{\Bigl[\fsec \bigl(\Abs{\theta} - \smfrac{\pi}{4}\bigr)\Bigr]}{2k+2},
\]
et l'inégalité~\Eref{IV}{II}{8} sera valable pour $\Abs{\theta} < \smfrac{3}{4}\pi$. Jointe à la première des inégalités~\Eref{IV}{II}{6}, elle nous donnera donc, pour~$\Abs{J_k}$, une limite \Pg{101} qui est plus précise que celle de Stieltjes tant que $\Abs{\theta} < \smfrac{\pi}{2}$, et qui se confond avec cette dernière pour~$\Abs{\theta} = \smfrac{\pi}{2}$.

Mais afin d'obtenir le résultat le plus avantageux, pour un argument donné~$\theta$, on devra évidemment choisir l'angle~$\psi$ de manière à rendre minimum la constante $K$, ce qui donne la condition
\[
\tang\psi\, \tang 2(\theta - \psi) = -\smfrac{1}{k+1}.
\]

Soit, par exemple, $\Abs{\theta} = \smfrac{\pi}{2}$; on trouve
\[
\Abs{\tang\psi} = \smfrac{1}{\sqrt{2k+3}},
\]
d'où il résulte
\[
K = \sqrt{\smfrac{k+2}{2}}
    \Powfr{\left(1 + \smfrac{1}{2k+3}\right)}{\fnfrac{2k+3}{2}},
\]
et, comme le second facteur de cette expression est inférieur à~$\sqrt{e}$, on aura, pour~$\theta = \pm\smfrac{\pi}{2}$,
\[
\Abs{J_k(x)} < \sqrt{\smfrac{(k+2)e}{2}}\, \Abs{T_{k+1}},
\]
limite bien plus précise que celle de Stieltjes, qui s'écrit~$\Pow{2}{k+1}\Abs{T_{k+1}}$.

La limite que fournit notre méthode pour~$\Abs{J_k}$ devient moins précise que celle de Stieltjes lorsque~$\Abs{\theta}$ dépasse une certaine valeur, supérieure à~$\smfrac{\pi}{2}$. Mais il faut remarquer que, dès que $\Abs{\theta} > \smfrac{\pi}{2}$, l'égalité~\Eref{IV}{I}{10} (\Pgref{p.}{92}) conduira, en général, à des résultats plus précis que l'une quelconque de ces méthodes. En effet, l'intégrale~$J(x)$ sera toujours représentée par le développement~\Eref{IV}{II}{1}, et, comme~$J_k(x) \equiv -J_k(-x)$ et que l'argument de~$-x$ est compris entre $-\smfrac{\pi}{2}$ et~$\smfrac{\pi}{2}$, on pourra appliquer à~$J_k(x)$ les résultats obtenus ci-dessus dans le cas où $\Abs{\theta} < \smfrac{\pi}{2}$. Quant au dernier terme de l'égalité~\Eref{IV}{I}{10}, son module est inférieur à
\[
\Abs{\log(1 - \Pow{e}{-2\pi r\, \Abs{\sin\theta}})},
\]
quantité qui sera en général très petite par rapport à la limite \Pg{102} qu'on trouve pour~$\Abs{J_k}$. Il n'en serait plus ainsi si le point~$x$ était très près de l'axe réel négatif, mais alors on prendrait évidemment le parti de calculer la valeur exacte du terme en question.

\Sect{IV-3}{III.}{Les fonctions $\zeta(s)$ et~$\zeta(s, w)$.}{III. Les fonctions ζ(s) et ζ(s, w)}

\Paragraph{49.} La fonction~$\zeta(s)$ est représentée par la série
\[
\zeta(s) = 1 + \frac{1}{\Pow{2}{s}}
             + \frac{1}{\Pow{3}{s}} + \dotsb
             + \frac{1}{\Pow{n}{s}} + \dotsb,
\EqnTag{IV}{III}{1}
\]
tant que la partie réelle de la variable complexe
\[
s \equiv \xi + i\eta
\]
est supérieure à l'unité. Sous la même condition, on aura encore
\[
\zeta(s) = \frac{1}{\Gamma(s)} \int^{\infty}_0 \frac{\Pow{x}{s-1}\, dx}{\Pow{e}{x} - 1},
\EqnTag{IV}{III}{2}
\]
ce qu'on démontre facilement en se servant de l'égalité
\[
\frac{1}{\Pow{\nu}{s}}
  = \frac{1}{\Gamma(s)} \int^{\infty}_0 \Pow{e}{-\nu x}\, \Pow{x}{s-1}\, dx
\]

C'est en partant de l'expression~\Eref{IV}{III}{2} que Riemann\footnotemark\footnotetext{\textit{Ueber die Anzahl der Primzahlen unter einer gegebenen Grenze},~1859.}\ est arrivé, par une application ingénieuse du calcul des résidus, à prolonger~$\zeta(s)$ dans tout le plan et à découvrir les propriétés si intéressantes de cette fonction. Nous allons déduire ces mêmes propriétés des formules sommatoires du Chapitre précédent.

A cet effet, posons $f(z) = \Pow{z}{-s}$, d'où
\begin{align*}
  p(\tau,t) &= \phantom{-}\Powfr{(\Pow{\tau}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \cos\left(s \arc\tang \smfrac{t}{\tau}\right), \\[1ex]
  q(\tau,t) &=           -\Powfr{(\Pow{\tau}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \sin\left(s \arc\tang \smfrac{t}{\tau}\right).
\end{align*}

Les trois dernières conditions de la \Pgref{page}{57} sont vérifiées dans le demi-plan~$\tau> 0$; en supposant $\xi > 1$, de sorte que la série~\Eref{IV}{III}{1} \Pg{103} converge, et en faisant~$m = 1$, on trouvera donc, d'après la formule~\Eref{III}{I}{IV}, \Pgref{page}{61},
\[
\zeta(s) = \frac{1}{2} + \frac{1}{s-1} +
    2\int^{\infty}_0 \Powfr{(1 + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
      \sin(s \arc\tang t)\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{IV}{III}{3}
\]
et, d'après la formule~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, pour~$\alpha = \smfrac{1}{2}$,
\[
\zeta(s) = \frac{\Pow{2}{s-1}}{s-1}
  - 2\int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                           {-\fnfrac{s}{2}}\,
       \sin(s \arc\tang 2t)\,\frac{dt}{\Pow{e}{2\pi t} + 1}.
\EqnTag{IV}{III}{4}
\]

Une autre expression de~$\zeta(s)$ se déduit de la formule~\Eref{III}{I}{VIII}, \Pgref{page}{65}. En faisant $\alpha = \smfrac{1}{2}$, $z=\smfrac{1}{2} + it$, on trouve
\[
\zeta(s) = \frac{4\pi}{s-1}
  \int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                        {\fnfrac{1-s}{2}}\,
      \frac{\cos\bigl[(s-1) \arc\tang 2t\bigr]}
           {\Pow{(\Pow{e}{\pi t} + \Pow{e}{-\pi t})}{2}}\, dt.
\EqnTag{IV}{III}{5}
\]

Les trois expressions ci-dessus ont été données pour la première fois par M.~Jensen\footnotemark\footnotetext{\textit{L'Intermédiaire des Mathématiciens}, 1895, p.~346.}.

En partant de la relation
\[
\left(1 - \smfrac{1}{\Pow{2}{s-1}}\right)\, \zeta(s)
  = 1 - \frac{1}{\Pow{2}{s}}
      + \frac{1}{\Pow{3}{s}}
      - \frac{1}{\Pow{4}{s}} + \dotsb
\]
et en appliquant la formule~\Eref{III}{I}{X}, \Pgref{page}{66}, avec~$m = 1$, $\alpha = \smfrac{1}{2}$, on trouverait encore
\[
\zeta(s) = \frac{\Pow{2}{s}}{\Pow{2}{s-1} - 1}
    \int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                          {-\fnfrac{s}{2}}\,
      \frac{\cos(s \arc\tang 2t)}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\EqnTag{IV}{III}{6}
\]

Il est facile de voir que les intégrales définies figurant dans les expressions précédentes représentent des fonctions analytiques, holomorphes pour toute valeur finie de~$s$; d'après le principe établi au \no\Sref{9}, on peut en conclure que l'une quelconque de ces expressions donne le prolongement analytique de~$\zeta(s)$ dans tout le plan. Il en résulte que~$\zeta(s)$ est une fonction uniforme dont le seul point singulier à distance finie est le pôle simple $s = 1$ de résidu~$1$.

\Pg{104} D'autre part, on déduit de l'égalité~\Eref{IV}{III}{3}, pour $s = 0$,
\[
\zeta(0) = -\smfrac{1}{2},
\]
puis, en retranchant des deux membres~$\smfrac{1}{s-1}$, faisant ensuite tendre~$s$ vers l'unité, et tenant compte de l'égalité~\Eref{III}{II}{3}, \Pgref{page}{70},
\[
\lim_{s=1} \left[\zeta(s) - \frac{1}{s-1}\right] = \smfrac{1}{2}
  + 2\int^{\infty}_0 \frac{t}{1 + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1} = C,
\]
et enfin, en différentiant par rapport à~$s$, faisant~$s = 0$ et utilisant l'égalité~\Eref{III}{II}{2}, \Pgref{page}{70},
\[
\zeta'(0) = 2\int^{\infty}_0 \arc\tang t\, \frac{dt}{\Pow{e}{2\pi t}-1} - 1
  = -\log\sqrt{2\pi}.
\]

\Paragraph{50.} En appliquant maintenant la formule~\Eref{III}{I}{II}, \Pgref{page}{58}, avec~$m = 1$, $0<\alpha <1$, on obtient
\[
\zeta(s) = \frac{\Pow{\alpha}{1-s}}{s-1}
  + \int^{\alpha + i\infty}_{\alpha} \frac{\Pow{z}{-s}\, dz}{\Pow{e}{-2\pi iz} - 1}
  + \int^{\alpha - i\infty}_{\alpha} \frac{\Pow{z}{-s}\, dz}{\Pow{e}{ 2\pi iz} - 1},
\EqnTag{IV}{III}{7}
\]
expression qui représente encore~$\zeta(s)$ dans tout le plan.

Faisons tendre~$\alpha$ vers \textit{zéro} et, pour éviter toute difficulté, supposons $\xi <-1$, de sorte que les expressions sous les signes intégraux restent finies à l'origine. Le premier terme de l'expression ci-dessus s'annulera et, dans les deux autres termes, on aura simplement à remplacer $\alpha$ par~$0$. En substituant respectivement dans ces derniers termes $z = \Powfr{e}{\fnfrac{\pi i}{2}}t$ et~$z=\Powfr{e}{-\fnfrac{\pi i}{2}}t$, l'égalité~\Eref{IV}{III}{7} devient, après une réduction facile,
\[
\zeta(s) = 2\sin\smfrac{\pi s}{2}
    \int^{\infty}_0 \frac{\Pow{t}{-s}\, dt}{\Pow{e}{2\pi t} - 1}.
\EqnTag{IV}{III}{8}
\]

Comme le second membre de cette égalité représente une fonction holomorphe pour $\xi < 0$, l'égalité subsistera dans toute cette portion du plan, malgré l'hypothèse plus restreinte, $\xi < -1$, admise dans le cours de la démonstration.

L'égalité~\Eref{IV}{III}{8} nous montre que~$\zeta(s)$ admet les points $s=-2,~-4, \dotsc$, $-2n,~\dotsc$ comme zéros du premier ordre, et, d'après \Pg{105} l'égalité~\Eref{III}{II}{5}, \Pgref{page}{71}, on en déduit d'autre part
\[
\zeta[-(2n-1)] = \Pow{(-1)}{n}\, \frac{B_n}{2n};
\EqnTag{IV}{III}{9}
\]
enfin, en substituant~$2\pi t = x$, l'égalité~\Eref{IV}{III}{8} devient
\[
\zeta(s) = 2\Pow{(2\pi)}{s-1}\, \sin\frac{\pi s}{2}
     \int^{\infty}_0 \frac{\Pow{x}{-s}\, dx}{\Pow{e}{x} - 1},
\EqnTag{IV}{III}{10}
\]
d'où il résulte, par comparaison avec l'égalité~\Eref{IV}{III}{2},
\[
\zeta(s) = 2\Pow{(2\pi)}{s-1}\, \sin\frac{\pi s}{2}\, \Gamma(1-s)\,\zeta(1-s).
\EqnTag{IV}{III}{11}
\]
C'est l'\Example{29}équation fonctionnelle établie par Riemann, qui joue un rôle fondamental dans la théorie de la fonction~$\zeta(s)$.

La formule sommatoire d'Euler et les autres formules établies aux \nos\Sref{39}--\Sref{41} conduisent également à des résultats importants relatifs à l'étude asymptotique de la fonction~$\zeta(s)$ et au calcul numérique de ses zéros, mais nous ne pouvons nous étendre ici sur cette intéressante question\footnotemark\footnotetext{\textit{Voir} pour cette question: \bsc{Mellin}, \textit{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\textit{Acta Soc.\ Sc.\ Fenn.,}\ t.~XXIX, \no4, p.~48--49); \bsc{Gramm\Sic{9}}, \textit{Note sur les zéros de la fonction~$\zeta(s)$ de Riemann} (\textit{Acta Mathematica}, t.~XXVII); \bsc{Wirtinger}, \textit{Einige Anwendungen der Euler-Maclaurin'schen Summenformel} (\textit{ibid}.,\ t.~XXVI), et notre Mémoire cité au \no\Sref{35}.}.

\Paragraph{51.} Considérons maintenant la fonction
\[
\zeta(s,w) = \frac{1}{\Pow{w}{s}}
           + \frac{1}{\Pow{(w+1)}{s}}
           + \frac{1}{\Pow{(w+2)}{s}} + \dotsb,
\]
qui se réduit à~$\zeta(s)$ pour~$w = 1$. Nous devons substituer dans nos formules générales
\[
f(z) = \Pow{(z+w)}{-s},
\]
d'où
\begin{align*}
  p(\tau,t)
  &= \phantom{-}
      \Powfr{\bigl[\Pow{(\tau + w)}{2} + \Pow{t}{2}\bigr]}{-\fnfrac{s}{2}}\,
     \cos\left(s \arc\tang\smfrac{t}{\tau + w}\right),
\\[1ex]
  q(\tau,t)
  &= -\Powfr{\bigl[\Pow{(\tau + w)}{2} + \Pow{t}{2}\bigr]}{-\fnfrac{s}{2}}\,
     \sin\left(s \arc\tang\smfrac{t}{\tau + w}\right).
\end{align*}

Si l'on suppose la partie réelle de $w$ positive, la formule~\Eref{III}{I}{IV}, \Pg{106} \Pgref{page}{61}, sera applicable et nous donnera\footnotemark\footnotetext{Cette application de la formule~\Eref{III}{I}{IV} a été indiquée par Hermite (\textit{Annali di Matematica pura ed applicata}, 3\ieme{}~série, t.~V, 1900).}
\[
\zeta(s,w) = \frac{\Pow{w}{1-s}}{s-1} + \frac{\Pow{w}{-s}}{2}
  + 2\int^{\infty}_0 \Powfr{(\Pow{w}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \sin\left(s \arc\tang\smfrac{t}{w}\right)\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
expression valable dans tout le plan et qui montre que~$\zeta(s,w)$ est une fonction uniforme admettant pour seule singularité à distance finie le pôle~$s= 1$ de résidu~$1$. On en conclut, d'autre part, pour~$s=0$,
\[
\zeta(0,w) = \smfrac{1}{2} - w,
\]
puis, en retranchant~$\smfrac{1}{s-1}$ et en faisant tendre~$s$ vers l'unité,
\[
\lim_{s=1} \left[\zeta(s,w) - \smfrac{1}{s-1}\right]
  = -\log w + \smfrac{1}{2w}
    + 2\int^{\infty}_0 \frac{t}{\Pow{w}{2} + \Pow{t}{2}}\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
et enfin, en différentiant par rapport à~$s$ et faisant ensuite~$s = 0$,
\[
\zeta'_s(0,w) = \left(w - \smfrac{1}{2}\right) \log w - w
  + 2\int^{\infty}_0 \arc\tang\frac{t}{w}\, \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

En vertu des égalités \Eref{IV}{I}{7} et~\Eref{IV}{I}{6}, \Pgref{page}{89}, ces deux dernières expressions se réduisent respectivement à
\[
-\frac{\Gamma'(w)}{\Gamma(w)}\qquad\text{et à}\qquad
\log\Gamma(w) - \log\sqrt{2\pi}.
\]

Ces propriétés de~$\zeta(s, w)$ ont été établies par M.~Lerch en suivant une autre voie. Pour~$w = 1$, elles se réduisent aux propriétés de la fonction~$\zeta(s)$ signalées au \no\Sref{49}.

Appliquons maintenant la formule~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, avec~$m = 0$, $-1 < \alpha < 0$, et supposons la partie réelle de~$w$ supérieure à~$-\alpha$, de sorte que la fonction~$f(z)$ soit holomorphe pour~$\tau\geqq\alpha$. On aura
\[
\zeta(s,w) = \frac{\Pow{(w + \alpha)}{1-s}}{s-1}
  - 2 \int^{\infty}_0 \bigl[p(\alpha,t)\, X(\alpha,t)
                          + q(\alpha,t)\, \Psi(\alpha,t)\bigr]\, dt,
\]
expression valable pour toutes les valeurs de~$s$. Lorsque la quantité~$w$ est réelle et comprise entre $0$ et~$1$, on en déduit, en faisant \Pg{107} tendre~$\alpha$ vers~$-w$, et en supposant d'ailleurs la partie réelle de $s$~négative, de sorte que l'expression \Example{78}sous le signe intégral reste finie pour~$t = 0$,
\[
\zeta(s,w) = 2\sin\smfrac{\pi s}{2}
  \int^{\infty}_0 \Pow{t}{-s}\,\Psi(w,t)\, dt
  + 2\cos\smfrac{\pi s}{2} \int^{\infty}_0 \Pow{t}{-s}\, X(w,t)\, dt.
\]

On constate aisément que le second membre de cette égalité définit une fonction holomorphe de~$s$ tant que la partie réelle de cette variable est inférieure à~$1$, et que, pour une valeur donnée~$s$ vérifiant cette condition, la même expression définit une fonction analytique de~$w$ qui est holomorphe dans la bande comprise entre l'axe imaginaire et la parallèle à cet axe passant par le point~$w=1$. Donc, d'après le principe établi au \no\Sref{9}, l'égalité en question a lieu tant que $s$ et~$w$ restent dans les domaines indiqués.

En égalant~$s$ à un entier négatif,~$-\nu$, on déduit de la formule précédente, à l'aide des égalités~\Eref{III}{II}{6}, \Pgref{page}{71},
\[
\zeta(-\nu,w) = -\frac{\varphi_{\nu+1}(w)}{\nu+1}.
\]

D'autre part, en supposant $0 < w < 1$ et en substituant aux expressions $\Psi(w, t)$, $X(w, t)$ les développements indiqués dans la note de la \Pgref{page}{71}, on conclut
\[
\zeta(s,w) = 2\Gamma(1-s) \left[
  \sin\smfrac{\pi s}{2}
    \sum^{\infty}_1 \frac{\cos 2\nu\pi w}{\Pow{(2\nu\pi)}{1-s}}
+ \cos\smfrac{\pi s}{2}
    \sum^{\infty}_1 \frac{\sin 2\nu\pi w}{\Pow{(2\nu\pi)}{1-s}}
\right],
\]
résultat dû à M.~Hurwitz\footnotemark\footnotetext{\textit{Zeitschrift für Mathematik und Physik}, t.~XXVII, 1882.}. En faisant~$w = 1$, on retombe sur la formule~\Eref{IV}{III}{11}.

\setcounter{footnote}{0}\PaperStart{6}{Chapitre V. Applications au prolongement analytique et à l'étude asymptotique des fonctions définies par un développement de Taylor}
\PartTitle{\Pg{108}Chapitre~V.}{Applications au prolongement analytique et à l'étude asymptotique des fonctions définies par un développement de Taylor}
\Sect{V-1}{I.}{Deux théorèmes généraux.}{I. Deux théorèmes généraux}

\Paragraph{52.} Étant donnée une série de Taylor de la forme
\[
F(x) = \varphi(0) +\varphi(1)x + \dotsb +\varphi(\nu)\, \Pow{x}{\nu} + \dotsb,
\EqnTag{V}{I}{1}
\]
où~$\varphi$ est une fonction analytique de son argument, on peut se proposer d'\textit{étudier les propriétés de la fonction~$F(x)$, connaissant celles de la fonction~$\varphi$}.

Nous donnerons dans ce Chapitre un exposé succinct de certains résultats généraux et riches en conséquences relatifs à cette question, en y ajoutant d'ailleurs quelques applications nouvelles. Le peu d'espace dont nous disposons nous obligera cependant à laisser de côté bien des recherches intéressantes, pour lesquelles nous renverrons aux Mémoires originaux.

Pour la bibliographie, on consultera le beau petit livre de M.~\bsc{Hadamard}, \textit{La série de Taylor et son prolongement analytique} (\textit{Scientia}). Nous nous bornerons à citer ici, comme ayant un rapport direct au problème qui nous occupe, les remarquables travaux de M.~\bsc{Mellin}\footnotemark\footnotetext{Voici les titres des Mémoires de M.~Mellin ayant rapport au sujet qui nous occupe:

\textit{Ueber die fundamentale Wichtigkeit des Satzes von Cauchy für die Theorien der Gamma- und der hypergeometrischen Functionen (Acta Societatis Scientiarum Fennicæ}, t.~XX, \no12, 1895);

\textit{Zur Theorie zweier allgemeinen Klassen bestimmter Integrale} (\textit{ibid}.,\ t.~XXII, \no2, 1896);

\textit{Ueber eine Verallgemeinerung der Riemann'schen Funktion~$\zeta(s)$} (\textit{ibid}.,\ t.~XXIV, \no10, 1899);

\textit{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\textit{ibid}.,\ t.~XXIX, \no4, 1900).

\textit{Die Dirichlet'schen Reihen, die Zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht} (\textit{ibid}.,\ t.~XXXI, \no2, 1902).

\textit{Voir} aussi \textit{Acta Mathematica}, Tomes XXV et~XXVIII.}, le grand Mémoire de M.~\bsc{Le~Roy}, \textit{Sur les séries divergentes et les fonctions définies par un \Pg{109} développement de Taylor}\footnotemark\footnotetext{\textit{Annales de la Faculté des Sciences de Toulouse}, 2\ieme{}~série, t.~II, 1900.}, notre Mémoire cité au \no\Sref{35}, et une Note récente de M.~\bsc{Walter--B. Ford}\footnotemark\footnotetext{\textit{Journal de Mathématiques}, 1903.}.

\Paragraph{53.} Nous commençons par démontrer le théorème suivant, établi par M. Le~Roy, sous une forme moins générale, mais ayant une connexion étroite avec les résultats obtenus antérieurement par M. Mellin:

\textit{Soit une fonction analytique~$\varphi(z)$ de la variable $z \equiv \tau + it$ qui vérifie les deux conditions suivantes:}

\smallskip

\primo~\textit{$\varphi(z)$~est holomorphe dans un certain demi-plan $\tau\geqq \alpha$};

\secundo~\textit{Il existe un nombre~$\vartheta$ inférieur à~$\pi$ et tel que, $\eps$~désignant un nombre positif aussi petit qu'on voudra, on ait
\[
\Abs{\varphi(\alpha + \rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta+\eps)\rho}
  \qquad\text{pour}\qquad -\smfrac{\pi}{2} \leqq\psi\leqq \smfrac{\pi}{2},
\]
dès que~$\rho$ dépassera une certaine limite finie\footnotemark\footnotetext{Il résulte de cette hypothèse que le \Example{67}rayon de convergence de la série~\Eref{V}{I}{1} est au moins égal à~$\Pow{e}{-\vartheta}$.}}.

\textit{Dans ces conditions, on peut affirmer que la fonction~$F(x)$ de la variable~$x \equiv r\,\Pow{e}{i\theta}$ qui est définie par la série~\Eref{V}{I}{1}, est holomorphe pour tout point~$x$ intérieur à l'angle}
\[
\vartheta < \theta < 2\pi - \vartheta.
\EqnTag{V}{I}{2}
\]

\textit{En particulier, si la condition~\emph{\secundo} est remplie pour~$\vartheta=0$, la fonction~$F(x)$ sera holomorphe dans tout le plan, sauf peut-être sur le segment $\Segment{1}{+\infty}$ de l'axe réel}.

\smallskip

Pour démontrer ce théorème, nous pourrions nous servir des \Pg{110} formules établies au \Go{fr-4}{Chapitre~III}, mais nous préférons reprendre la question dès le début par une méthode légèrement modifiée.

Observons d'abord que, si les conditions ci-dessus sont vérifiées pour une valeur donnée de~$\alpha$, elles le seront également pour toute valeur~$\alpha$ supérieure à la première. On peut donc supposer que~$\alpha$ n'est pas entier et écrire $m-1 < \alpha < m$, $m$~étant un entier.

Cela posé, le théorème général des résidus nous donne
\[
\sum^n_m \varphi(\nu)\, \Pow{x}{\nu} = \int_S \Phi(x,z)\, dz,
\EqnTag{V}{I}{3}
\]
en désignant par~$S$ le contour qui se compose de la moitié~$C_R$ du cercle $\Abs{z-\alpha} = R \equiv n + \smfrac{1}{2} - \alpha$ comprise dans le demi-plan $\tau >\alpha$ et du diamètre de~$C_R$, et en posant
\[
\Phi(x,z) = \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}.
\]

Nous allons voir que, pour les valeurs~$x$ situées sur un certain segment $\Segment{-r_0}{0}$ de l'axe réel négatif, l'intégrale relative au demi-cercle~$C_R$ s'annule lorsqu'on fait tendre~$n$ et, par suite,~$R$ vers l'infini. En effet, en posant
\[
z = \alpha + R\,\Pow{e}{i\psi},\qquad x = r\,\Pow{e}{i\pi} \equiv -r,
\]
on aura
\[
\Phi(x,z) = \frac{\varphi(\alpha + R\,\Pow{e}{i\psi})}
                 {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, \Pow{r}{z}.
\]
Or la condition~\secundo{} donne, à partir d'une certaine valeur de~$R$,
\[
\Abs{\varphi(\alpha + R\,\Pow{e}{i\psi})\, \Pow{r}{z}}
  < \Pow{r}{\alpha} \Powfr{e}{-R\left(\log\fnfrac{1}{r}\cos\psi-\vartheta-\eps\right)},
\]
et, d'autre part, on aura sur~$C_R$ (\textit{voir} la note de la \Pgref{page}{32})
\[
\Abs{\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}} < k'\qquad\text{pour}\qquad
  \Abs{\psi} \leqq \smfrac{\pi}{2},
\]
et, en désignant par~$\psi_0$ un angle compris entre $0$ et~$\smfrac{\pi}{2}$,
\[
\Abs{\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}}
  < k''\, \Pow{e}{-\pi\, \Abs{\sin\psi} R}\qquad\text{pour}\qquad
  \psi_0 \leqq \Abs{\psi} \leqq \smfrac{\pi}{2},
\]
$k'$ et~$k''$ étant des quantités indépendantes de~$R$.

\Pg{111} En somme, lorsque~$r<1$, on aura sur~$C_R$ les inégalités suivantes:
\begin{align*}
&&&&  \Abs{\Phi(x,z)}
  &< k'\, \Pow{r}{\alpha}\,
       \Powfr{e}{-R\left(\log\fnfrac{1}{r}\,\cos\psi_0 - \vartheta - \eps\right)}
  && \quad \text{pour} & \Abs{\psi} &\leqq\psi_{0}, &&&& \\[1ex]
&&&&  \Abs{\Phi(x,z)}
  &< k''\, \Pow{r}{\alpha}\,
       \Pow{e}{-R\left(\pi\sin\psi_0 - \vartheta - \eps\right)}
  && \quad \text{pour} & \psi_0 \leqq \Abs{\psi} &\leqq \smfrac{\pi}{2}. &&&&
\end{align*}

Fixons maintenant l'angle~$\psi_0$ par la condition $\pi\sin\psi_0 = \vartheta'$, où $\vartheta<\vartheta'<\pi$, puis déterminons~$r_0$ de sorte que $\log\smfrac{1}{r_0}\,\cos\psi_0 = \vartheta'$. Tant que $r\leqq r_0$, on aura pour tout point de~$C_R$
\[
\Abs{\Phi(x,z)} < k\,\Pow{r}{\alpha}\, \Pow{e}{-(\vartheta' - \vartheta - \eps)R},
\]
$k$~désignant la plus grande des quantités $k'$ et~$k''$; par suite, en faisant tendre~$R$ vers l'infini et en supposant $-r_0<x<0$, l'intégrale $\dint\Phi(x,z)\,dz$ prise le long de~$C_R$ tendra effectivement vers zéro, comme nous l'avions dit, de sorte que l'égalité~\Eref{V}{I}{3} deviendra
\[
\sum_{m}^{\infty} \varphi(\nu)\, \Pow{x}{\nu}
       = -\int_{\alpha-i\infty}^{\alpha+i\infty} \Phi(x,z)\, dz
  \equiv -\int_{\alpha-i\infty}^{\alpha+i\infty}
               \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz.
\EqnTag{V}{I}{4}
\]

\Paragraph{54.} Nous allons maintenant démontrer que le second membre de cette formule définit une fonction holomorphe de~$x$ dans l'angle~\Eref{V}{I}{2}.

A cet effet, posons
\[
z = \alpha+it\qquad \text{et}\qquad x = r\,\Pow{e}{i(\pi+\theta_1)},
\]
de sorte que $\theta_1 \equiv \theta-\pi$ représente l'argument du point $x$ compté à partir de l'axe réel \emph{négatif}; on aura
\[
\Abs{\Phi(x,z)} = \Pow{r}{\alpha}\, \Pow{e}{-\theta_1 t}
  \Abs{\frac{\varphi(\alpha+it)}
            {\Pow{e}{\pi i\alpha - \pi t} - \Pow{e}{-\pi i\alpha + \pi t}}},
\EqnTag{V}{I}{5}
\]
d'où il résulte, en vertu de l'hypothèse~\secundo{} (\textit{voir} la note \Pgref{page}{49}),
\[
\Abs{\Phi(x,z)}
  < \Pow{r}{\alpha}\,\Pow{e}{-[\pi - \vartheta \pm \theta_1 + \eps(t)]\, \Abs{t}}.
\]
Dans le second membre de cette inégalité, on doit lire $+\theta_1$ ou~$-\theta_1$, suivant que~$t$ est positif ou négatif.

Supposons maintenant le point~$x$ intérieur au domaine
\[
r>0,\quad \vartheta + \sigma < \theta < 2\pi - \vartheta - \sigma
    \quad (\text{d'où}\quad \Abs{\theta_1} < \pi - \vartheta - \sigma),
\EqnTag{V}{I}{6}
\]
$\sigma$~étant une quantité positive aussi petite qu'on voudra, et \Pg{112} désignons par~$\eta$ un nombre positif inférieur à~$\sigma$. On aura, dès que~$\Abs{t}$ dépassera une certaine valeur~$T$, $\pi-\vartheta\pm\theta_1+\eps(t)>\eta$, d'où
\[
\Abs{\Phi(x,z)} < \Pow{r}{\alpha}\, \Pow{e}{-\eta\Abs{t}}\qquad\text{pour}\qquad
  \Abs{t} >T.
\EqnTag{V}{I}{7}
\]

On peut conclure de cette inégalité que le second membre de~\Eref{V}{I}{4} définit une fonction holomorphe de~$x$ dans le domaine~\Eref{V}{I}{6}. Pour le faire nettement voir, écrivons
\[
-\int^{\alpha+i\infty}_{\alpha-i\infty} \Phi(x,z)\, dz
  = -\sum^{+\infty}_{-\infty}
        \int^{\alpha+i(\nu+1)}_{\alpha+i\nu}\Phi(x,z)\, dz.
\]

En développant, dans l'expression~$\Phi(x,z)$, $\Pow{x}{z} \equiv \Pow{e}{z\log x}$ en série, on voit d'abord que chaque terme du second membre est une fonction entière de~$\log x$ et qu'il est, par suite, holomorphe dans le domaine~\Eref{V}{I}{6}. D'autre part, il résulte de l'inégalité~\Eref{V}{I}{7} que la série ci-dessus est uniformément convergente dans toute portion finie du domaine en question. Pour arriver à la conclusion voulue, nous n'avons dès lors qu'à recourir au théorème établi au \no\Sref{10}, qui nous montre en même temps que les dérivées de la fonction considérée sont représentées, dans le domaine~\Eref{V}{I}{6}, par les expressions qu'on obtient en différentiant sous le signe intégral\footnotemark\footnotetext{Cette méthode de démonstration, qui permet d'éviter des calculs parfois épineux et presque toujours peu élégants, avait déjà été mise en usage par d'autres auteurs, notamment par M.~Mellin.}.

Le résultat qui précède restant vrai quelque petit que soit~$\sigma$, il est donc démontré que le second membre de l'égalité~\Eref{V}{I}{4} définit une fonction holomorphe à l'intérieur de l'angle~\Eref{V}{I}{2}, et comme l'égalité en question a lieu sur le segment $-r_0<x<0$ qui est intérieur à l'angle~\Eref{V}{I}{2}, cette fonction donnera le prolongement analytique de la série~\Eref{V}{I}{4}, en vertu du principe établi au \no\Sref{9}.

Or on a d'après l'égalité~\Eref{V}{I}{4}, si $m$~est positif,
\[
F(x) = \sum^{m-1}_0 \varphi(\nu)\, \Pow{x}{\nu}
     - \int^{\alpha+i\infty}_{\alpha-i\infty}
           \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz
  \qquad(m-1 < \alpha < m),
\EqnTag{V}{I}{8}
\]
et, pour $m$~négatif, en posant~$m=-k$,
\[
F(x) = -\sum^k_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
       -\int^{\alpha+i\infty}_{\alpha-i\infty}
            \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz
  \qquad\bigl[-(k+1) < \alpha < -k\bigr],
\EqnTag{V}{I}{9}
\]
\Pg{113} tandis que, lorsque~$m=0$, la série~\Eref{V}{I}{4} se confond avec~$F(x)$. Donc, dans tous les cas, la fonction~$F(x)$ sera holomorphe à l'intérieur de l'angle~\Eref{V}{I}{2}, et notre théorème se trouve ainsi démontré\footnotemark\footnotetext{Si $m$~est positif, on suppose que $\varphi(z)$~prend des valeurs finies pour $z = 0,~1, \dotsc,~m-1$.}.

\Paragraph{55.} Les considérations qui précèdent conduisent encore à des conséquences intéressantes relatives aux propriétés asymptotiques de~$F(x)$. On en déduit, en effet, ce théorème important:

\Theorem{V.I.1}{Sous les conditions énoncées \Pgref{page}{109}, la fonction définie par la série~\Eref{V}{I}{1} et qui, d'après le théorème du \no\Sref{53}, est holomorphe dans le domaine~\Eref{V}{I}{2}, peut se mettre sous l'une ou l'autre des formes suivantes:
\begin{gather*}
  F(x) = \Pow{x}{\alpha}\, \eps(x)\qquad\text{si}\qquad \alpha > -1,
  \EqnTag{V}{I}{10} \\
  F(x) = -\sum^k_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
         + \Pow{x}{\alpha}\, \eps(x)
    \qquad\text{si}\qquad - (k+1) < \alpha \leqq -k,
    \EqnTag{V}{I}{11}
\end{gather*}
$\eps(x)$~désignant une fonction qui tend uniformément vers zéro lorsque~$x$ tend vers l'infini dans l'angle
\[
\vartheta + \sigma \leqq \theta \leqq 2\pi - \vartheta - \sigma,
\EqnTag{V}{I}{12}
\]
et cela quelque petite que soit la quantité positive~$\sigma$.}

\par\addvspace{6pt plus 2pt}

Il résulte immédiatement des relations \Eref{V}{I}{5} et~\Eref{V}{I}{7} que le module du produit
\[
\Pow{x}{-\alpha}\int^{\alpha+i\infty}_{\alpha-i\infty} \Phi(x,z)\, dz
\EqnTag{V}{I}{13}
\]
reste au-dessous d'une limite finie dans le domaine~\Eref{V}{I}{12}, et l'on en conclut, d'après les égalités \Eref{V}{I}{8} et~\Eref{V}{I}{9}, que la fonction~$F(x)$, lorsque~$\alpha$ n'est pas un entier, pourra se mettre sous l'une ou l'autre des formes \Eref{V}{I}{10} et~\Eref{V}{I}{11}, où \textit{le module de~$\eps(x)$ reste inférieur à une quantité finie dans le domaine~\Eref{V}{I}{12}}, si l'on exclut le voisinage de l'origine.

Cette forme moins précise du théorème suffit dans bien des recherches; on en trouve des applications importantes dans les Mémoires de M.~Mellin, cités plus haut.

\Pg{114} Si l'on veut démontrer que~$\eps(x)$ tend effectivement vers zéro avec~$\smfrac{1}{x}$ dans le domaine~\Eref{V}{I}{12}, des considérations plus délicates deviennent nécessaires. Admettons d'abord que \textit{le nombre~$\alpha$ n'est pas entier}. Il s'agit de démontrer que, $\eps$~étant fixé aussi petit qu'on le voudra, on pourra trouver une quantité~$R$ telle que le module de l'expression~\Eref{V}{I}{13} reste inférieur à~$\eps$ pour
\[
\vartheta + \sigma \leqq \theta \leqq 2\pi - \vartheta - \sigma,\qquad r > R.
\EqnTag{V}{I}{14}
\]

En vertu de l'inégalité~\Eref{V}{I}{7}, il est d'abord possible de déterminer le nombre~$t'$ de telle sorte que l'on ait
\[
\Pow{r}{-\alpha}\, \Abs{\,\int^{\alpha-it'}_{\alpha-i\infty} \Phi(x,z)\, dz
  + \int^{\alpha+i\infty}_{\alpha+it'} \Phi(x,z)\, dz} < \smfrac{\eps}{2}
\]
pour tout point du domaine~\Eref{V}{I}{12}. Il reste donc à montrer qu'on peut choisir $R$ de manière que l'on ait, dans le domaine~\Eref{V}{I}{14},
\[
\Abs{\, \Pow{x}{-\alpha}\int^{\alpha+it'}_{\alpha-it'} \Phi(x,z)\, dz}
  < \smfrac{\eps}{2}.
\EqnTag{V}{I}{15}
\]

En posant $z = \alpha + it$, $x = r\,\Pow{e}{i\theta}$, on aura
\[
\Pow{x}{-\alpha}\, \Phi(x,z)
  = \Pow{e}{-\theta t} \bigl[A(t) + iB(t)\bigr]\,
    \bigl[\cos(t\log r) + i\sin(t\log r)\bigr],
\EqnTag{V}{I}{16}
\]
$A$, $B$ étant des fonctions réelles de~$t$ qui sont holomorphes pour toute valeur réelle de cette variable.

Considérons, par exemple, l'intégrale
\[
\int^{t'}_{-t'} \Pow{e}{-\theta t}\, A(t)\sin(t\log r)\, dt.
\EqnTag{V}{I}{17}
\]
Je dis d'abord que \textit{le nombre des intervalles alternatifs de croissance et de décroissance que présente l'expression $\Abs{\Pow{e}{-\theta t}\, A(t)}$ entre les limites $-t'$ et~$t'$ est inférieur à un nombre fixe~$N$ quel que soit~$\theta$}.

En effet, les extrémités des intervalles en question qui sont comprises entre $-t'$ et~$t'$ correspondent, soit aux zéros de la fonction~$A(t)$, soit à ceux de la dérivée de~$\Pow{e}{-\theta t}\, A(t)$, c'est-à-dire aux racines de l'équation
\[
A'(t) - \theta A(t) = 0,
\]
\Pg{115} lesquelles, à leur tour, ou vérifient simultanément les conditions $A(t) = 0$, $A'(t) = 0$, ou bien correspondent aux points d'intersection de la courbe~$y = \smfrac{A'(t)}{A(t)}$ avec la droite~$y = \theta$. D'ailleurs, entre deux de ces points d'intersection consécutifs sera compris, soit un infini de la fonction~$\smfrac{A'(t)}{A(t)}$, c'est-à-dire un zéro de~$A(t)$, soit un zéro de sa dérivée, c'est-à-dire une racine de l'équation
\[
A(t)\, A''(t) - \Pow{\bigl[A'(t)\bigr]}{2} = 0.
\]

Or la fonction~$A(t)$ est holomorphe pour tout point de l'intervalle $-t' \leqq t \leqq t'$, et celui-ci ne saurait donc comprendre qu'un nombre fini de racines de chacune des équations
\[
A(t)=0,\qquad A'(t)=0,\qquad A(t)\, A''(t) - \Pow{\bigl[A'(t)\bigr]}{2}=0,
\]
d'où résulte l'exactitude de la proposition énoncée.

Ce point établi, soit~$M$ le maximum de~$\Abs{\Pow{e}{-\theta t}\, A(t)}$ pour $-t'\leqq t\leqq t'$, $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$. Je dis que \textit{la partie de l'intégrale~\Eref{V}{I}{17} relative à l'un quelconque des intervalles où~$\Abs{\Pow{e}{-\theta t}\,A(t)}$ varie constamment dans le même sens, est numériquement inférieure à~$\smfrac{2M}{\log r}$}.

Soit~$(a, b)$ l'un des intervalles en question et soient $t_1,~t_2, \dotsc,~t_\mu$ les multiples successifs de la quantité~$\smfrac{\pi}{\log r}$ compris entre $a$ et~$b$. Les parties de l'intégrale~\Eref{V}{I}{17} correspondant aux sous-intervalles
\[
(t_1,t_2),\quad (t_2,t_3), \quad \dotsc,\quad (t_{\mu-1},t_{\mu}),\quad (t_{\mu},b)
\]
sont alternativement de signes contraires, tandis que leurs valeurs numériques vont constamment en décroissant [en admettant, pour fixer les idées, que $\Abs{\Pow{e}{-\theta t}\, A(t)}$ décroît de~$a$ vers~$b$]. La somme de toutes ces intégrales sera donc numériquement plus petite et de même signe que la première d'entre elles. Comme d'ailleurs les parties de l'intégrale~\Eref{V}{I}{17} relatives aux intervalles $(a, t_1)$ et~$(t_1, t_2)$ sont de signes contraires, et que chacune d'elles est numériquement inférieure à la quantité
\[
M\int^{\tfrac{\pi}{\log r}}_0 \sin (t\log r)\, dt = \frac{2M}{\log r},
\]
on arrivera bien à la conclusion voulue.

\Pg{116} En somme, l'intégrale~\Eref{V}{I}{17} sera numériquement inférieure à~$\smfrac{2MN}{\log r}$, pour $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$, et tendra donc uniformément vers zéro dans cet angle lorsque $r$~croît indéfiniment. Comme la même conclusion s'applique à chacune des trois autres intégrales qui proviennent de l'expression~\Eref{V}{I}{16}, il en résulte qu'on pourra effectivement déterminer le nombre~$R$ de manière que l'inégalité~\Eref{V}{I}{15} ait lieu dans les conditions indiquées, et notre démonstration est ainsi achevée dans le cas où $\alpha$~n'est pas entier.

\Paragraph{56.} Lorsque \textit{le nombre~$\alpha$ est un entier}, les expressions \Eref{V}{I}{8} et~\Eref{V}{I}{9} ne sont plus valables, de sorte que la démonstration doit être modifiée. Nous nous placerons dans le cas le plus intéressant, à savoir celui où $\alpha = 0$ est la plus petite valeur pour laquelle soient vérifiées les conditions énoncées à la \Pgref{page}{109}.

En appliquant alors la formule~\Eref{V}{I}{8}, avec $m = 1$, et en faisant tendre~$\alpha$ vers zéro, on trouve, par un calcul analogue à celui du \no\Sref{29},
\[
F(x) = \smfrac{1}{2}\varphi(0)
  - \int^{i\infty}_{-i\infty} \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz,
\EqnTag{V}{I}{18}
\]
et cette formule sera valable pour tout point~$x$ intérieur à l'angle~\Eref{V}{I}{12}, ce qu'on démontre en raisonnant comme aux \nos\Sref{53}--\Sref{54}.

Pour plus de symétrie, posons $x = \Pow{e}{\pi i}x_1$, $(x_1 = r\,\Pow{e}{i\theta_1})$, et d'autre part $z=it$, $\varphi(\pm it) = p(t)\pm iq(t)$. L'expression ci-dessus deviendra
\[
F(x) = \smfrac{1}{2}\varphi(0)
  + \int^{\infty}_0 P(t,x_1)\, dt + \int^{\infty}_0 Q(t,x_1)\, dt
\EqnTagX{V.I.18pr}{(18')}
\]
avec
\begin{align*}
  P(t,x_1) &= -2p(t)\frac{\sin(t\log x_1)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}, \\[1ex]
  Q(t,x_1) &= -2q(t)\frac{\cos(t\log x_1)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}.
\end{align*}

Je dis que \textit{le dernier terme de l'expression~\Eqr{V.I.18pr}{\upshape($18'$)} tend uniformément vers zéro lorsque~$x$ tend, soit vers l'infini, soit vers zéro, en restant intérieur à l'angle~\Eref{V}{I}{12}}. En effet, comme
\[
\cos(t\log x_1)
  = \smfrac{1}{2}(\Pow{e}{\theta_1 t} + \Pow{e}{-\theta_1 t})\cos(t\log r)
  - \smfrac{i}{2}(\Pow{e}{\theta_1 t} - \Pow{e}{-\theta_1 t})\sin(t\log r),
\]
\Pg{117} on voit d'abord qu'il est possible de choisir le nombre~$t_0$ assez petit pour que l'on ait, par exemple,
\[
\Abs{\int^{t_0}_0 Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\EqnTag{V}{I}{19}
\]
pour tout point~$x$ du domaine~\Eref{V}{I}{12}\footnotemark\footnotetext{La fonction~$\varphi(z)$ étant, par hypothèse, holomorphe à l'origine, l'expression
\[
q(t) \equiv \fnfrac{1}{2i} \bigl[\varphi(it) - \varphi(-it)\bigr]
\]
renferme~$t$ en facteur, d'où il résulte que~$Q(t, x_1)$ est holomorphe pour~$t = 0$.}. D'autre part, pour les mêmes valeurs~$x$, on a $\Abs{\theta_1}\leqq \pi - \vartheta - \sigma$, et il s'ensuit que le module de l'expression~$Q(t, x_1)$ décroît plus vite qu'une certaine exponentielle~$\Pow{e}{-\eta t}$, où~$\eta >0$; par conséquent, on pourra choisir un nombre~$T$ tel que
\[
\Abs{\int^{\infty}_T Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\]
pour tout point~$x$ du domaine~\Eref{V}{I}{12}. Enfin, en raisonnant comme au \no\Sref{55}, on voit qu'il existe un nombre~$R$ tel que l'on ait
\[
\Abs{\int^{T}_{t_0} Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\]
pour $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$, $\Abs{\log r} > R$. Sous les mêmes conditions, le module du dernier terme de l'expression~\Eqr{V.I.18pr}{($18'$)} sera donc inférieur à~$\eps$, d'où résulte la proposition énoncée.

Cela posé, dans l'égalité~\Eqr{V.I.18pr}{($18'$)}, faisons tendre~$x$ vers l'origine, en restant dans l'angle~\Eref{V}{I}{12}. Comme $F(0) = \varphi(0)$, on conclut de la proposition ci-dessus que l'intégrale
\[
\int^{\infty}_0 P(t, x_1)\, dt
\]
tendra uniformément vers la limite~$\smfrac{1}{2}\varphi(0)$. Or, si l'on remplace~$x$ par~$\smfrac{1}{x}$ ou, ce qui revient au même, $x_1$ par~$\smfrac{1}{x_1}$, l'intégrale en question changera simplement de signe. Par suite, elle tendra uniformément vers la limite~$-\smfrac{1}{2}\varphi(0)$, lorsque~$x$ tend vers l'infini dans \Pg{118} l'angle~\Eref{V}{I}{12}, et, en utilisant encore une fois la proposition ci-dessus, on voit donc que, \textit{dans le cas où les conditions énoncées à la \Pgref{page}{109} sont vérifiées pour~$\alpha = 0$, la fonction~$F(x)$ tend uniformément vers zéro lorsque~$x$ tend vers l'infini en restant intérieur à l'angle}~\Eref{V}{I}{12}.

Ce résultat subsiste d'ailleurs dans des conditions plus générales que celles de la \Pgref{page}{109}. Ainsi il n'est pas nécessaire que la fonction~$\varphi(z)$ soit holomorphe à l'origine; il suffit, par exemple, qu'elle y prenne une valeur finie et déterminée et que, en outre, l'intégrale
\[
\int^t_0 \frac{\Abs{q(t)}}{t}\, dt
\EqnTag{V}{I}{20}
\]
ait un sens. En effet, en vertu de la première de ces hypothèses, la formule~\Eref{V}{I}{18} restera applicable (\textit{voir} la note de la \Pgref{page}{60}) et, en vertu de la seconde, il sera possible de satisfaire à l'inégalité~\Eref{V}{I}{19}, qui est la seule où intervienne le caractère de~$\varphi(z)$ à l'origine.

De même, on démontre aisément que le résultat ci-dessus reste valable dans le cas où $\varphi(z)$~présente sur l'axe imaginaire un nombre fini de points singuliers distincts de l'origine, $z_1,~z_2,~\dotsc$, tels que le produit~$(z - z_\nu)\,\varphi(z)$ tende uniformément vers zéro avec~$\Abs{z-z_\nu}$ et que l'intégrale
\[
\int^t_0 \Abs{\varphi(z_\nu + it)}\, dt
\]
ait une valeur finie pour les valeurs réelles de~$t$.

Supposons maintenant que~$\varphi(z)$ possède sur l'axe imaginaire un pôle~$z_0$, distinct de l'origine. La formule~\Eref{V}{I}{18} restera encore valable si l'on y modifie le chemin d'intégration, par exemple en remplaçant un petit segment passant par le point~$z_0$ par un demi-cercle tournant la convexité vers la \textit{gauche}, pourvu que, en même temps, on retranche du second membre le résidu de l'expression
\[
2\pi i\, \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
\]
relatif au pôle~$z_0$. On démontre facilement que, après cette modification, l'intégrale qui figure dans la formule~\Eref{V}{I}{18} tendra toujours \Pg{119} uniformément vers~$\smfrac{1}{2}\varphi(0)$, lorsque~$x$ tendra vers l'infini dans l'angle~\Eref{V}{I}{12}.

Or, si~$z_0$ est un pôle simple de~$\varphi(z)$, le résidu correspondant de l'expression ci-dessus s'écrit~$A\Pow{x}{z_0}$, A étant une constante. Dans ce cas, la fonction~$F(x)$ restera donc inférieure en valeur absolue à une quantité finie dans le domaine~\Eref{V}{I}{12}, en ne tendant d'ailleurs vers aucune limite fixe lorsque le point~$x$ s'\Example{71}éloigne indéfiniment. Si, au contraire, $z_0$~est un pôle d'ordre~$m > 1$, on conclut des remarques précédentes que la fonction~$F(x)$ devient infiniment grande de l'ordre de~$\Pow{(\log x)}{m-1}$ lorsque~$x$ tend vers l'infini en restant dans l'angle~\Eref{V}{I}{12}.

Les résultats que nous venons de démontrer dans ce numéro pour~$\alpha = 0$ s'étendent immédiatement au cas où $\alpha$~est un entier quelconque.

\Sect{V-2}{II.}{Applications diverses.}{II. Applications diverses}

\Paragraph{57.} Des théorèmes qui précèdent, nous allons tirer d'abord quelques conséquences intéressantes relatives aux fonctions entières. Soit~$\varphi(z) = \Pow{z}{-\sigma z}$, $\sigma$~étant un nombre positif~$<2$; cette fonction est holomorphe pour~$\tau\geqq 0$, sauf à l'origine, mais en ce point, $\varphi(z)$~prend une valeur finie, à savoir~$1$, et la condition concernant l'intégrale~\Eref{V}{I}{20} se trouve également vérifiée. D'autre part, en posant $z = \rho\,\Pow{e}{i\psi}$, on aura
\[
\Abs{\varphi(z)} = \Pow{e}{\sigma \rho(\psi\sin\psi - \log\rho\cos\psi)},
\]
et par suite, dès que $\rho > 1$,
\[
\Abs{\varphi(z)}
  < \Powfr{e}{\fnfrac{\pi\sigma}{2}\rho}\qquad\text{pour}\qquad
    -\smfrac{\pi}{2}\leqq \psi \leqq \smfrac{\pi}{2}.
\]

On pourra donc appliquer le théorème du \no\Sref{55} en faisant $\alpha = 0$, $\vartheta = \smfrac{\pi\sigma}{2}$, et l'on en conclut que la fonction entière
\[
\sum^{\infty}_0 \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}
\EqnTag{V}{II}{1}
\]
tend uniformément vers zéro lorsque~$x$ tend vers l'infini, en \Pg{120} restant dans l'angle
\[
\smfrac{\pi\sigma}{2} + \eps\leqq \theta
                            \leqq 2\pi - \smfrac{\pi\sigma}{2} - \eps.
\EqnTag{V}{II}{2}
\]

Ce résultat étant vrai quelque petits que soient les nombres positifs $\sigma$ et~$\eps$, on voit qu'\textit{il existe des fonctions entières tendant uniformément vers zéro, lorsque~$x$ augmente indéfiniment, dans un angle qui est inférieur à~$2\pi$ d'aussi peu qu'on le voudra}.

Cette remarque est due à M.~Mittag-Leffler, qui y a été conduit dans ses recherches sur la fonction\footnotemark\footnotetext{\textit{Comptes rendus}, 2~mars 1903.}
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Gamma(1 + \nu\sigma)}\qquad (\sigma > 0),
\EqnTag{V}{II}{3}
\]
qu'on déduit de~$F(x)$ en faisant $\varphi(z) = \smfrac{1}{\Gamma(1+\sigma z)}$. Cette fonction~$\varphi(z)$ est holomorphe dans tout le plan et, en se servant de la formule de Stirling, on trouve facilement que l'inégalité
\[
\Abs{\varphi(\alpha + \rho\,\Pow{e}{i\psi})}
  < \Powfr{e}{\left(\fnfrac{\pi\sigma}{2} + \eps\right)\rho},
\]
où $\alpha$~désigne une constante réelle quelconque et~$\eps$ un nombre positif arbitrairement petit, est vérifiée pour $-\smfrac{\pi}{2}\leqq \psi \leqq \smfrac{\pi}{2}$ dès que~$\rho$ est supérieur à une certaine limite finie. Le théorème du \no\Sref{55} nous permet donc d'affirmer, non seulement que la fonction~\Eref{V}{II}{3} tend uniformément vers zéro avec~$\smfrac{1}{x}$ dans l'angle~\Eref{V}{II}{2}, mais encore que l'on a, quelque grand que soit l'entier positif~$k$, la relation
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Gamma(1 + \nu\sigma)}
  = -\sum^k_1 \frac{\Pow{x}{-\nu}}{\Gamma(1 - \nu\sigma)}
    + \Pow{x}{-\alpha}\, \eps(x)\qquad (k < \alpha < k+1),
\]
où $\eps(x)$~jouit de la même propriété. Le second membre de cette égalité nous donne donc le développement asymptotique de la fonction~\Eref{V}{II}{3} dans l'angle $\smfrac{\pi\sigma}{2}<\theta <2\pi -\smfrac{\pi\sigma}{2}$.

Soit maintenant $\varphi(z) = \Pow{\bigl[\log (z+\beta)\bigr]}{-z}$; cette fonction est \Pg{121} holomorphe pour $\tau\geqq 0$, si l'on suppose~$\beta>1$; d'autre part, un calcul élémentaire nous donne
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})}
  = \Powfr{e}{\rho\left(\fnfrac{\psi\sin\psi + \eps(\rho)}{\log\rho}
       - \log\log\rho \centerdot \cos\psi\right)},
\]
d'où il résulte qu'on a, quelque petit que soit le nombre positif~$\eps$,
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho}\qquad\text{pour}\qquad
  -\smfrac{\pi}{2}\leqq \psi\leqq \smfrac{\pi}{2}
\]
dès que $\rho$~dépasse une certaine limite. Dans le cas présent, les conditions énoncées \Pgref{page}{109} sont donc vérifiées pour~$\alpha=0$, $\vartheta=0$, et nous arrivons ainsi à cette conclusion intéressante que \textit{la fonction entière
\[
E_\beta(x)
  \equiv \sum^{\infty}_0 \Pow{\biggl[\frac{x}{\log(\nu +\beta)}\biggr]}{\nu}
    \qquad(\beta > 1)
\EqnTag{V}{II}{4}
\]
tend vers zéro lorsque~$x$ tend vers l'infini suivant un rayon quelconque autre que l'axe réel positif}\footnotemark\footnotetext{\textit{Cf}.~une Note de l'auteur insérée dans le Tome~XXVII du \textit{Bulletin des Sciences mathématiques} (août~1903). D'autres fonctions du même genre ont été indiquées par MM.~Malmquist et~Mittag-Leffler (\textit{Comptes rendus}, 12~octobre 1903).}.

Lorsque~$\beta > 2$, les conditions de la \Pgref{page}{109} sont vérifiées pour~$\vartheta=0$ et pour une valeur de~$\alpha$ comprise entre $-2$ et~$-1$. On aura donc
\[
E_\beta(x) = -\frac{\log(\beta-1) + \eps(x)}{x},
\]
$\eps(x)$~tendant uniformément vers zéro avec~$\smfrac{1}{x}$ dans l'angle
\[
\eps\leqq \theta\leqq 2\pi - \eps,
\]
quelque petit que soit~$\eps$, et l'on en conclut immédiatement que, \textit{pour $\beta > 2$, les arguments des racines de l'équation $E_\beta(x) = 0$ tendent vers zéro lorsqu'on s'éloigne indéfiniment de l'origine}.

On peut rattacher à la fonction~\Eref{V}{II}{4} une remarque ingénieuse due à M.~Mittag-Leffler\footnotemark\footnotetext{\textit{Comptes rendus}, 12~octobre 1903. \textit{Voir} aussi un Mémoire de M.~Mittag-Leffler qui vient de paraître dans le Tome~XXIX des \textit{Acta Mathematica}.}. D'après ce qui précède, l'expression
\[
\Pow{e}{-E_\beta(x)}
\]
\Pg{122} définit une fonction entière tendant vers zéro suivant l'axe réel positif, mais vers l'unité suivant tout autre rayon. En désignant par~$\beta'$ un nombre réel supérieur à l'unité et distinct de~$\beta$, on arrive donc à cette conclusion curieuse que \textit{la fonction entière
\[
\Pow{e}{-E_\beta(x)} - \Pow{e}{-E_{\beta'}(x)}
\]
tend vers zéro lorsque~$x$ tend vers l'infini suivant un rayon quelconque}.

Ce paradoxe apparent s'explique par cette remarque que la fonction précédente, bien qu'elle converge vers zéro suivant un rayon quelconque, ne converge \textit{uniformément} vers cette limite dans aucun angle, si petit qu'il soit, qui renferme l'axe réel positif. Il n'est guère possible d'imaginer un exemple plus propre à mettre en évidence l'importance de la notion de \textit{convergence uniforme}.

\Paragraph{58.} En appliquant à la fonction~\Eref{V}{II}{1} la formule~\Eref{V}{I}{8}, \Pgref{page}{112}, avec $m = 1$, on trouve
\[
\sum^{\infty}_0 \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}
  = 1 - \int^{\alpha+i\infty}_{\alpha-i\infty}
      \frac{\Pow{z}{-\sigma z}\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz\qquad (0 < \alpha < 1),
\]
égalité valable pour tout point~$x$ intérieur à l'angle
\[
\smfrac{\pi\sigma}{2} < \theta < 2\pi - \smfrac{\pi\sigma}{2}.
\EqnTag{V}{II}{5}
\]
Ce résultat subsiste encore pour $\sigma=0$, puisque les conditions de la \Pgref{page}{109} sont vérifiées pour $\varphi (z)\equiv 1$, $\vartheta=0$, et l'on aura donc
\[
\frac{1}{1-x}
  = 1 - \int^{\alpha+i\infty}_{\alpha-i\infty} \frac{\Pow{x}{z}\, dz}{\Pow{e}{2\pi iz} - 1}
\]
dans tout le plan, excepté sur l'axe réel positif. Cela posé, nous allons démontrer la proposition suivante:

\Theorem{V.II.1}{Lorsque le paramètre~$\sigma$ tend vers zéro par des valeurs positives, la fonction entière~\Eref{V}{II}{1} tend uniformément vers~$\smfrac{1}{1-x}$ dans tout domaine fini n'ayant aucun point commun avec le segment $\Segment{1}{+\infty}$ de l'axe réel.}

\par\addvspace{6pt plus 2pt}

Ceci ayant évidemment lieu dans toute aire intérieure au cercle~$\Abs{x}=1$, \Pg{123} il suffira de démontrer la proposition pour un domaine~$X$ n'ayant aucun point commun avec la partie $\Segment{0}{+\infty}$ de l'axe réel. A cet effet, fixons d'abord un nombre positif~$\sigma_0$ tel que le domaine~$X$ soit intérieur à l'angle~\Eref{V}{II}{5} dès que~$\sigma\leqq\sigma_0$; on aura, pour tout point~$x$ du domaine~$X$, et pour~$\sigma\leqq\sigma_0$,
\[
\sum^{\infty}_0
  \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu} - \frac{1}{1-x}
  = \int^{\alpha+i\infty}_{\alpha-i\infty}
        \frac{(1 - \Pow{z}{-\sigma z})\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz.
\EqnTag{V}{II}{6}
\]
Or, en posant $z = \alpha + it$, on peut conclure des calculs du \no\Sref{54} que le module de l'expression sous le signe intégral, pour les valeurs considérées de~$x$ et de~$\sigma$ et pour les valeurs~$t$ de module suffisamment grand, reste inférieur à une certaine exponentielle $\Pow{e}{-\eta\Abs{t}}$, où~$\eta > 0$. Il est donc possible de trouver un nombre positif~$t'$ tel que les parties de l'intégrale ci-dessus qui correspondent aux valeurs~$t$ supérieures à~$t'$ ou inférieures à~$-t'$, donnent une somme numériquement inférieure, par exemple, à~$\eps$, et d'autre part, comme~$1 - \Pow{z}{-\sigma z}$ tend vers zéro avec~$\sigma$, on pourra assigner un nombre positif~$\sigma'_0\leqq \sigma_0$ tel que la partie restante de l'intégrale en question, celle où~$t$ varie entre les limites $-t'$ et~$t'$, soit inférieure en valeur absolue à~$\eps$ dès que $\sigma < \sigma'_0$. Le module de la différence~\Eref{V}{II}{6} sera donc inférieur à~$2\eps$ pour tout point du domaine~$X$ dès que $\sigma < \sigma'_0$, et notre proposition se trouve ainsi démontrée.

Soit maintenant une série de Taylor quelconque
\[
\sum^{\infty}_0 a_\nu \Pow{x}{\nu}
\EqnTag{V}{II}{7}
\]
ayant un rayon de convergence fini et non nul, et soit~$A$ son \textit{\Example{30}étoile principale de convergence}\footnotemark\footnotetext{Le domaine~$A$ comprend, de chaque rayon vecteur, le segment compris entre l'origine et le premier point singulier de la fonction~\Eref{V}{II}{7} qu'on rencontre en cheminant suivant ce rayon.}, suivant la terminologie de M.~Mittag-Leffler. En s'appuyant sur un théorème fondamental établi par M.~Borel\footnotemark\footnotetext{\textit{Mémoire sur les séries divergentes}, p.~63--64 et~133--134 (\textit{Annales de l'École Normale}, 1899) et \textit{Leçons sur les séries divergentes}.}, on déduit immédiatement de la proposition précédente l'intéressante conséquence que voici:

\Theorem{V.II.2}{Lorsque~$\sigma$ tend vers zéro par des valeurs positives, la \Pg{124} fonction entière $\sum\limits^{\infty}_0 a_\nu \Pow{\left(\smfrac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}$  converge uniformément vers la fonction définie par la série $\smash{\sum\limits^{\infty}_0 a_\nu \Pow{x}{\nu}}$ dans toute aire finie intérieure à l'étoile~$A$.}

\par\addvspace{6pt plus 2pt}

C'est là, nous semble-t-il, l'exemple le plus simple qu'on puisse trouver de ces expressions limites, réalisant le prolongement d'une série de Taylor en dehors de son \Example{8}cercle de convergence, dont MM.~Borel, Mittag-Leffler, Painlevé et d'autres ont ces dernières années enrichi l'Analyse. Du reste, cet exemple n'est qu'un cas très particulier d'un théorème général que nous avons démontré ailleurs\footnotemark\footnotetext{\textit{Comptes rendus}, 29~décembre 1902, et \textit{Journal de Mathématiques}, t.~IX, 1903.}.

\Paragraph{59.} Supposons maintenant vérifiées les hypothèses suivantes:

\primo~\textit{La fonction~$\varphi(z)$ est uniforme et ne présente qu'un nombre fini de points singuliers;}

\secundo~\textit{Ayant fixé un nombre positif arbitrairement petit~$\eps$, on peut trouver un autre nombre positif~$R$ tel que}
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})}
    < \Pow{e}{\eps\rho}\qquad\textit{pour}\qquad \rho > R.
\]

Le rayon de convergence de la série donnée sera égal à l'unité et, d'après le théorème de la \Pgref{page}{109}, la fonction~$F(x)$ que définit cette série restera holomorphe tant qu'on évitera le segment $\Segment{1}{+\infty}$ de l'axe réel. Cette branche de la fonction~$F(x)$ sera appelée, dans la suite, \emph{la \Example{6}branche principale}, et sera désignée par~$\overline{F}(x)$.

Mais nous allons voir que, dans le cas présent, on pourra étudier la fonction~$F(x)$ pour toute valeur de~$x$. Soit, en effet, $-n$~un entier négatif inférieur à la partie réelle de chacun des points singuliers de~$\varphi(z)$. On pourra appliquer la formule~\Eref{V}{I}{9} (\Pgref{p.}{112}) pour~$k = n$, à condition de retrancher de son second membre l'expression
\[
\Phi(x) \equiv 2\pi i\, \residuesum \frac{\bigl(\varphi(z)\bigr)\,\Pow{x}{z}}
                                         {\Pow{e}{2\pi iz} - 1},
\]
\Pg{125} la somme s'étendant à tous les points singuliers de~$\phi(z)$ situés \emph{à distance finie}. Remarquons en passant que \emph{$\Phi(x)$~est une fonction entière de~$\log x$}, ce qu'on voit immédiatement en exprimant les résidus qui y figurent par des intégrales définies, et en développant $\Pow{x}{z} \equiv \Pow{e}{z\log x}$ suivant les puissances ascendantes de~$\log x$.

On trouve donc pour~$F(x)$ l'expression suivante:

\[
F(x) = -\sum_1^n \frac{\phi(-\nu)}{\Pow{x}{\nu}} - \Phi(x)
       - \int_{\alpha-i\infty}^{\alpha+i\infty} \Phi(x,z)\, dz,
\EqnTag{V}{II}{8}
\]
où~$-(n + 1) < \alpha < -n$, expression qui est valable dans tout le plan, sauf sur la partie $\Segment{0}{+\infty}$ de l'axe réel.

Je dis que \emph{le dernier terme de cette expression s'évanouit lorsque $n$~croît indéfiniment, si le point~$x$ est situé sur le segment $\Segment{-\infty}{-1}$ de l'axe réel}. En effet, en posant

\[
\alpha = -\left(n + \smfrac{1}{2}\right),  \quad
  z    = \alpha + it,  \quad
  x    = \Pow{e}{\pi i}\, r \qquad (r > 1),
\]
on aura [\emph{voir} l'égalité~\Eref{V}{I}{5}, \Pgref{page}{111}]
\[
\Abs{\Phi(x,z)}
  = \Pow{r}\alpha\, \frac{\Abs{\phi(\alpha + it)}}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}},
\]
et, par suite, en vertu de l'hypothèse~\secundo{} ci-dessus,
\[
\Abs{\Phi(x,z)} < \Pow{r}{\alpha}\,
                  \Pow{e}{-\pi\Abs{t} + \eps\sqrt{\Pow{\alpha}{2} + \Pow{t}{2}}},
\]
$\eps$~tendant vers zéro lorsque~$\alpha$ tend vers~$-\infty$. Comme l'on a
\begin{align*}
  \sqrt{\Pow{\alpha}{2} + \Pow{t}{2}} < \sqrt{2} \Abs{\alpha}\qquad&\text{pour}\qquad
  \Abs{t} < \Abs{\alpha} \\
\intertext{et}
  \sqrt{\Pow{\alpha}{2} + \Pow{t}{2}} < \sqrt{2} \Abs{t}\qquad&\text{pour}\qquad
  \Abs{t} > \Abs{\alpha}
\end{align*}
le module du dernier terme de l'expression~\Eref{V}{II}{8} sera inférieur à la somme
\[
2\Pow{r}{\alpha}\, \Pow{e}{\eps\sqrt{2}\Abs{\alpha}} \int_0^{\Abs{\alpha}} \Pow{e}{-\pi t}\, dt
  + 2 \Pow{r}{\alpha} \int_{\Abs{\alpha}}^\infty \Pow{e}{-\pi t + \eps\sqrt{2}t}\, dt,
\]
dont les deux termes s'évanouissent pour~$\alpha =-\infty$, dès que~$r>1$.

Pour~$n=\infty$, l'égalité~\Eref{V}{II}{8} deviendra donc,
\[
F(x) = -\sum_1^\infty \frac{\phi(-\nu)}{\Pow{x}{\nu}} - \Phi(x),
\EqnTag{V}{II}{9}
\]
\Pg{126} en supposant d'abord la variable~$x$ réelle et inférieure à~$-1$. Mais, comme l'expression figurant au second membre est holomorphe en dehors du cercle~$\Abs{x}=1$, elle nous donnera le prolongement de la fonction~$F(x)$ dans toute cette région, en vertu du principe établi au \no\Sref{9}. Donc:

\Theorem{V.II.3}{Sous les conditions énoncées à la \Pgref{page}{124}, la fonction~$F(x)$ est holomorphe en dehors du cercle~$\Abs{x}=1$ {\upshape(}sauf peut-être à l'infini{\upshape)}.}

\par\addvspace{6pt plus 2pt}

Menons une coupure suivant l'axe réel de $1$ à~$+\infty$. Dans la région extérieure au cercle~$\Abs{x}=1$ et limitée par les deux bords de cette coupure, la branche~$\overline{F}(x)$ sera représentée par l'expression~\Eref{V}{II}{9}, où l'argument de~$x$ est compris entre $0$ et~$2\pi$, et la différence entre la valeur que prend cette branche en un point~$x$ situé sur le bord supérieur de la coupure, et sa valeur au point correspondant du bord inférieur, sera égale à
\[
-\Phi(x) + \Phi(\Pow{e}{2\pi i}\, x)
  \equiv -2\pi i\, \Biggl[\,
    \residuesum \frac{\bigl(\varphi(z)\bigr)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
  - \residuesum \frac{\bigl(\varphi(z)\bigr)\, \Pow{x}{z} \Pow{e}{2\pi iz}}{\Pow{e}{2\pi iz} - 1}
\Biggr]\,,
\]
expression qui se réduit à
\[
2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z},
\EqnTag{V}{II}{10}
\]
la somme~$\residuesum$ s'étendant aux points singuliers de~$\varphi(z)$ situés \textit{à distance finie}.

Les valeurs de l'expression

\[
\overline{F}_1(x) \equiv \overline{F}(x)
  + 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z},
\EqnTag{V}{II}{11}
\]
sur le bord inférieur de la coupure $\Segment{1}{+\infty}$ se confondent donc avec celles que prend la branche principale~$\overline{F}(x)$ sur le bord supérieur et, en invoquant toujours le principe établi au \no\Sref{9}, on en conclut que~$\overline{F}_1(x)$ \textit{donne le prolongement de~$\overline{F}(x)$ au delà de la coupure $\Segment{1}{+\infty}$, lorsqu'on la traverse de haut en bas}. Si l'on traverse la même coupure de bas en haut, le prolongement de~$\overline{F}(x)$ est fourni par l'expression
\[
\overline{F}_2(x)
  \equiv \overline{F}(x)
    - 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\,\Pow{x}{z}.
\EqnTag{V}{II}{12}
\]

\Pg{127} Or l'expression~\Eref{V}{II}{10}, étant une fonction entière de~$\log x$, admet pour seuls points singuliers l'origine et le point à l'infini, et notre discussion conduit donc au résultat suivant:

\Theorem{V.II.4}{Sous les conditions énoncées à la \Pgref{page}{124}, la fonction~$F(x)$ n'admet pas d'autres singularités que les points $1$,~$\infty$ et~$0$, l'origine étant en général point singulier pour toute branche de la fonction autre que la branche principale. En dehors du cercle~$\Abs{x}=1$, cette fonction est représentée par l'expression~\Eref{V}{II}{9} qui, jointe aux égalités \Eref{V}{II}{11} et~\Eref{V}{II}{12}, permet d'en poursuivre l'étude pour toutes les valeurs de~$x$\footnotemark\footnotetext{On a supposé tacitement que~$\varphi(z)$ ne devient infini pour aucune valeur entière de~$z$. Mais il est facile de voir comment doivent être modifiés les résultats qui précèdent dans le cas où cette condition n'est pas remplie.}.}

\par\addvspace{6pt plus 2pt}

\Paragraph{60.} Appliquons d'abord ce résultat au cas où $\varphi(z)$~n'a pas de points singuliers à distance finie. Alors, en vertu de l'hypothèse~\secundo, $\varphi(z)$~\textit{est une fonction entière dont le module croît moins vite que}~$\Pow{e}{\eps\Abs{z}}$, quelque petit que soit~$\eps$.

Les égalités \Eref{V}{II}{11} et~\Eref{V}{II}{12} se réduisent à~$\overline{F}_1(x) = \overline{F}_2(x) = \overline{F}(x)$, et la formule~\Eref{V}{II}{9} devient
\[
F(x) = -\sum^{\infty}_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
  \qquad\text{pour}\qquad \Abs{x} > 1,
\EqnTag{V}{II}{13}
\]
d'où il résulte que la fonction~$F(x)$ est uniforme dans tout le plan, admet~$x=1$ comme seul point singulier et s'annule à l'infini. Donc, d'après le théorème de Laurent, $F(x)$~\textit{est une fonction entière de~$\smfrac{1}{x-1}$, sans terme constant}\footnotemark\footnotetext{Ce résultat important a été établi à peu près simultanément par M.~Le~Roy (\textit{voir} p.~348 du Mémoire cité plus haut) et par M.~Wigert (\textit{Öfversigt af Svenska Vetenskapsakademiens Förhandlingar}, 1900). Voir aussi un Mémoire de M.~Leau (\textit{Journal de Mathématiques}, 1899).}.

Si, en particulier, $\varphi(z)$~est une fonction \emph{paire}, l'équation~\Eref{V}{II}{13} devient
\[
F(x) = -F\left(\smfrac{1}{x}\right) + \varphi(0).
\]

Pour $x = \Pow{e}{i\theta}$, cette égalité s'écrit $F(\Pow{e}{i\theta}) + F(\Pow{e}{-i\theta})=\varphi(0)$; donc \Pg{128} \textit{la partie réelle de $F(x)$ se réduit à la valeur constante $\smfrac{1}{2}\,\varphi(0)$ sur la circonférence} $\Abs{x} = 1$, si l'on suppose la fonction $\varphi(z)$ \emph{réelle} pour les valeurs réelles de $z$.

Si $\varphi(z)$~est \textit{impaire}, l'égalité~\Eref{V}{II}{13} prend la forme
\[
F(x) = F\left(\smfrac{1}{x}\right),
\]
et l'on en conclut, en particulier, que \textit{la partie imaginaire de~$F(x)$ s'annule sur la circonférence}~$\Abs{x} = 1$.

\Paragraph{61.} Soit en second lieu~$\varphi(z)$ une \emph{fonction rationnelle}, cas où les conditions de la \Pgref{page}{124} sont toujours vérifiées, et soit~$a$ un pôle de~$\varphi(z)$. Si c'est un pôle simple, la partie correspondante de l'expression~$\Phi(x)$ s'écrit~$A\Pow{x}{a}$, $A$~étant une constante. Si~$a$ est un pôle d'ordre~$m>1$, il surviendra des termes en $\Pow{x}{a}\,\log x,~\dotsc,~\Pow{x}{a}\Pow{(\log x)}{m-1}$. D'après l'égalité~\Eref{V}{II}{9}, on en conclut que, si les pôles de~$\varphi(z)$ ont tous leur partie réelle négative, toute branche de la fonction~$F(x)$ tend vers \emph{zéro} lorsque~$x$ s'éloigne indéfiniment dans une direction quelconque.

Soit, en particulier, $\varphi(z) = \Pow{z}{-k}$, $k$~étant un entier positif, et considérons la fonction
\[
F(x) = \sum^{\infty}_{\nu=1} \varphi(\nu)\, \Pow{x}{\nu}
     = \sum^{\infty}_{\nu=1} \frac{\Pow{x}{\nu}}{\Pow{\nu}{k}},
\EqnTag{V}{II}{14}
\]
qui a fait l'objet des recherches de Lambert,~Legendre, Abel, Kummer et de bien d'autres. On aura encore l'égalité~\Eref{V}{II}{9}, en désignant par~$\Phi(x)$ le résidu de l'expression
\[
\frac{1}{\Pow{z}{k}}\, \frac{2\pi i\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
\]
relatif à l'origine. Or, on trouve facilement, à l'aide de la formule~\Eref{II}{II}{9} (\Pgref{p.}{33}), que ce résidu est égal à $\smfrac{\Pow{(2\pi i)}{k}}{k!}\,\varphi_k\left(\smfrac{\log x}{2\pi i}\right)$, de sorte que l'égalité en question devient
\[
F(x) = \Pow{(-1)}{k+1}\, \sum^{\infty}_1 \frac{1}{\Pow{\nu}{k}}\,\frac{1}{\Pow{x}{\nu}}
  - \frac{\Pow{(2\pi i)}{k}}{k!}\, \varphi_k\left(\frac{\log x}{2\pi i}\right)
    \qquad (\Abs{x} > 1),
\]
\Pg{129} résultat dû à M.~Jonquière\footnotemark\footnotetext{\textit{Bihang till Svenska Vetenskapsakademiens Handlingar}, t.~XV, 1888.}. D'autre part, l'égalité~\Eref{V}{II}{11} s'écrit
\[
\overline{F}_1(x) = \overline{F}(x) + 2\pi i\, \frac{\Pow{(\log x)}{k-1}}{(k-1)!}.
\]

Ces relations permettent d'étudier~$F(x)$ dans tout le plan; pour~$k = 1$, on retrouve les propriétés connues de~$\log(1-x)$.

Les résultats du \no\Sref{59} restent encore applicables dans bien des cas où $\varphi(z)$~est une fonction méromorphe, mais pour cette question nous devons nous borner à renvoyer aux Mémoires de M.~Mellin, qui en a donné de nombreux exemples.

\Sect{V-3}{III.}{Nouvelle méthode de prolongement analytique.}{III. Nouvelle méthode de prolongement analytique}

\Paragraph{62.} On arrive à d'autres résultats généraux et dignes d'intérêt en se servant de la formule~\Eref{III}{I}{IV}, \Pgref{page}{61}\footnotemark\footnotetext{Pour cette Section, \textit{voir} pages 24--36 de notre Mémoire cité au~\no\Sref{35}.}.

Pour en faciliter l'énoncé, nous admettrons d'abord les hypothèses suivantes:

\smallskip

\primo~\textit{La fonction~$\phi(z)$ est holomorphe pour tout point $z\equiv \tau + it$ faisant partie du demi-plan~$\tau\geqq 0$};

\secundo~\textit{Quelque petit que soit le nombre positif~$\eps$, on aura
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho}
    \qquad\textit{pour}\qquad -\smfrac{\pi}{2}\leqq\psi\leqq \smfrac{\pi}{2},
\]
dès que $\rho$~dépassera une certaine limite finie}.

\smallskip

En posant $f(z) = \phi(z)\,\Pow{x}{z}$, on conclut immédiatement de la seconde hypothèse que la condition~\Eref{III}{I}{A} (\Pgref{p.}{57}), lorsque~$x$ est réel et positif, est vérifiée uniformément pour $0\leqq\tau\leqq n$, quelque grand que soit~$n$, et, par un calcul identique à celui de la \Pgref{page}{125}, on démontre que la condition~\Eref{III}{I}{B} est remplie si l'on suppose $0<x<1$. Pour ces valeurs de~$x$, on pourra donc appliquer la formule~\Eref{III}{I}{IV} avec $m = 0$, ce qui donne
\[
F(x) = \smfrac{1}{2}\varphi(0) + H(x) + I(x),
\EqnTag{V}{III}{1}
\]
\Pg{130} où
\begin{align*}
  H(x) &= i \int^{\infty}_0
            \frac{\varphi(it)\, \Pow{x}{it} - \varphi(-it)\, \Pow{x}{-it}}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{V}{III}{2} \\[1ex]
  I(x) &=   \int^{\infty}_0 \varphi(\tau)\, \Pow{x}{\tau}\, d\tau,
\EqnTag{V}{III}{3}
\end{align*}

L'étude de la fonction donnée~$F(x)$ est donc ramenée à celle des fonctions $H(x)$ et~$I(x)$.

En posant $x=r\,\Pow{e}{i\theta}$, on a
\[
\Abs{\Pow{x}{it}}  = \Pow{e}{-\theta t}, \qquad
\Abs{\Pow{x}{-it}} = \Pow{e}{ \theta t};
\]
d'après l'hypothèse~\secundo, le module de l'expression qui dans~\Eref{V}{III}{2} figure sous le signe intégral croîtra donc moins vite que~$\Pow{e}{-(2\pi - \Abs{\theta} - \eps)t}$, quelque petit que soit~$\eps$, et, en raisonnant comme à la \Pgref{page}{112}, on en déduit ce premier résultat:

\Theorem{V.III.1}{L'expression~$H(x)$ définit une fonction analytique de la variable~$x \equiv r\,\Pow{e}{i\theta}$ qui est holomorphe pour tout point du domaine
\[
-2\pi < \theta < 2\pi,\qquad r > 0.
\]
}

\par\addvspace{6pt plus 2pt}

Quant à l'expression~$I(x)$, nous nous bornerons pour le moment à constater qu'elle définit une fonction holomorphe à l'intérieur du cercle~$\Abs{x} = 1$, en exceptant l'origine. Ceci résulte immédiatement de l'inégalité
\[
\Abs{\varphi(\tau)\, \Pow{x}{\tau}}
  < \Powfr{e}{-\tau\left(\log\fnfrac{1}{r} - \eps\right)},
\]
qui, en vertu de l'hypothèse~\secundo, subsiste à partir d'une valeur finie de~$\tau$, quelque petit qu'on se donne le nombre positif~$\eps$.

La fonction~$F(x)$ est holomorphe pour~$\Abs{x}<1$, puisque, d'après l'hypothèse~\secundo, le rayon de convergence de la série donnée est au moins égal à \emph{un}. On peut donc conclure de l'égalité~\Eref{V}{III}{1} que~$H(x)$ est également holomorphe pour~$\Abs{x}<1$, sauf à l'origine qui est pour chacune des fonctions $H(x)$ et~$I(x)$ un \emph{point critique}, c'est-à-dire un point singulier autour duquel différentes branches de la fonction se permutent.

Désignons maintenant par~$\overline{H}(x)$ la branche de la fonction~$H(x)$ qui est définie par l'intégrale~\Eref{V}{III}{2} dans le domaine $-\pi<\theta<\pi$, et, de même, par~$\overline{I}(x)$ la branche de~$I(x)$ définie par l'intégrale~\Eref{V}{III}{3} \Pg{131} dans le domaine $-\pi<\theta<\pi$, $r<1$, et soient d'autre part~$\overline{H}_1(x)$, $\overline{I}_1(x)$ les nouvelles branches de ces mêmes fonctions qu'on obtient en prolongeant~$\overline{H}(x)$, $\overline{I}(x)$ le long d'une courbe fermée faisant le tour de l'origine dans le sens direct, et restant intérieure au cercle~$\Abs{x} = 1$. Comme la somme $H(x) + I(x)$ est uniforme dans ce même cercle, d'après l'égalité~\Eref{V}{III}{1}, on aura
\[
\overline{H}_1(x) + \overline{I}_1(x) = \overline{H}(x) + \overline{I}(x),
\]
ou bien
\[
\overline{H}_1(x) = \overline{H}(x) + \overline{I}(x) - \overline{I}_1(x),
\]
et il en résulte que, dans le domaine où était défini~$\overline{H}(x)$, la branche~$\overline{H}_1(x)$ ne saurait présenter d'autres singularités que celles de la fonction~$I(x)$. Cette conclusion s'étend successivement à toutes les branches de~$H(x)$, et, après un moment de réflexion, on arrive ainsi au résultat suivant, qui nous paraît intéressant:

\smallskip

\textit{Sous les conditions énoncées \Pgref{page}{129}, toute branche de la fonction~$F(x)$ peut se mettre sous la forme $\smfrac{1}{2}\varphi(0)+\overline{H}(x)$ plus ou moins certaines branches de la fonction~$I(x)$}.

\textit{L'étude de la fonction~$F(x)$ revient donc essentiellement à celle de la fonction~$I(x)$ et, en particulier, les singularités de~$F(x)$ sont toutes comprises parmi celles des différentes branches de~$I(x)$}.

\smallskip

Cette proposition reste encore vraie si l'on remplace la condition~\secundo{} par la suivante qui est plus générale:

\smallskip

\textit{Quelque petit que soit~$\eps$, on aura
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta + \eps)\rho}
  \qquad\textit{pour}\qquad -\smfrac{\pi}{2} \leqq \psi \leqq \smfrac{\pi}{2},
\]
dès que $\rho$~dépassera une certaine limite, $\vartheta$~étant un nombre positif inférieur à~$\pi$}.

\smallskip

L'intégrale~\Eref{V}{III}{2} définit dans ce cas une fonction holomorphe dans le domaine $\Abs{\theta} < 2\pi - \vartheta$, $r>0$.

Remarquons encore que la seconde partie de la proposition ci-dessus reste valable dans le cas où les conditions données sont vérifiées, non pas pour~$\varphi(z)$, mais pour~$\varphi(n_0+z)$, $n_0$~étant un entier positif quelconque, pourvu toutefois que~$\varphi(z)$ soit \Pg{132} holomorphe aussi sur le segment $0\leqq \tau \leqq n_0$ de l'axe réel. On le vérifie immédiatement, en appliquant les résultats précédents à la série
\[
\sum^{\infty}_0 \varphi(n_0+\nu)\, \Pow{x}{\nu}.
\]

\Paragraph{63.} La proposition précédente permet d'étudier complètement la fonction $F(x)$ toutes les fois qu'on sait calculer l'intégrale~$I(x)$ sous forme finie. Nous en donnerons plus loin des exemples; mais d'abord nous indiquerons un cas assez général où l'on peut poursuivre l'étude de la fonction~$I(x)$ et, par suite, celle de la fonction~$F(x)$, pour toutes les valeurs de la variable~$x$. Admettons les hypothèses suivantes:

\smallskip

\primo~\textit{La fonction~$\phi(z)$ est holomorphe dans le demi-plan~$\tau\geqq 0$}.

\secundo~\textit{L'angle~$\psi_0$ étant donné aussi grand qu'on le voudra, on peut trouver un nombre positif~$R$ tel que, en posant $z=\rho\,\Pow{e}{i\psi}$, la fonction~$\varphi(z)$ soit holomorphe pour $-\psi_0\leqq \psi\leqq \psi_0$, $\rho\geqq R$ {\upshape(}sauf peut-être à l'infini{\upshape)}.}

\tertio~\textit{Quelque grand que soit~$\psi_0$ et quelque petit que soit~$\eps$, on aura, dès que $\rho$~dépassera une certaine limite},
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho} \qquad\textit{pour}\qquad
    -\psi_0\leqq \psi\leqq \psi_0.
\]

Ces conditions portent sur \textit{la branche principale} de~$\varphi(z)$, c'est-à-dire sur celle qui fournit les coefficients de la série donnée.

Nous allons montrer que, \textit{sous les conditions énoncées ci-dessus, la fonction~$I(x)$ ne saurait présenter, à distance finie, d'autres points singuliers que l'origine et le point} ($r = 1$, $\theta = 0$).

\smallskip

Désignons par~$I(x,\psi)$ l'intégrale $\dint\varphi(z)\, \Pow{x}{z}\, dz$ prise de $0$ à~$\infty$ suivant le rayon formant avec l'axe réel positif l'angle~$\psi$, supposé compris entre $-\smash{\smfrac{\pi}{2}}$ et~$\smash{\smfrac{\pi}{2}}$. En posant $x = r\,\Pow{e}{i\theta}$, $z = \rho\,\Pow{e}{i\psi}$, on aura
\[
\Abs{\Pow{x}{z}} = \Pow{e}{\rho(\log r \cos\psi - \theta\sin\psi)},
\]
et comme~$\Abs{\varphi(z)}$ croît moins vite que~$\Pow{e}{\eps\rho}$ sur le rayon envisagé, en vertu de l'hypothèse~\tertio, on en conclut, en raisonnant comme à la \Pgref{page}{112}, que~$I(x, \psi)$ représente une fonction analytique holomorphe dans le domaine $T(\psi)$, défini par les inégalités
\[
\log r\cos\psi - \theta\sin\psi<0, \qquad r>0.
\EqnTag{V}{III}{4}
\]

\Pg{133} Je dis que cette fonction donne le prolongement de la fonction~$I(x)$, définie par l'intégrale~\Eref{V}{III}{3}, à l'intérieur du cercle~$\Abs{x} = 1$. Pour s'en assurer, on n'aura qu'à reprendre le raisonnement donné \Pgref{page}{93} et à observer que l'on a sur l'arc~$AB$, pour~$x$ réel et positif,
\[
\Abs{\Pow{x}{z}\, \varphi(z)} < \Pow{e}{-R(\cos\psi\log\fnfrac{1}{x} - \eps)},
\]
d'où il résulte que, si l'on suppose $0 < x < 1$, l'intégrale relative à cet arc s'évanouit lorsque~$R$ croît indéfiniment.

Le domaine~$T(\psi)$ comprend les points intérieurs à la spirale
\[
r = \Pow{e}{\theta\tang\psi}.
\EqnTag{V}{III}{5}
\]
Pour $\psi=0$, celle-ci se confond avec la circonférence $r = 1$. A mesure que~$\Abs{\psi}$ augmente, le domaine~$T(\psi)$ s'élargit et embrasse, pour $\psi = \smfrac{\pi}{2}$, tout point ayant un argument~$\theta > 0$ et, pour~$\psi=-\smfrac{\pi}{2}$, les points pour lesquels~$\theta<0$, d'où le résultat suivant:

\Theorem{V.III.2}{La fonction~$I(x)$ reste holomorphe de quelque manière qu'on fasse varier le point~$x$, à condition qu'il ne vienne se confondre ni avec l'origine, ni avec un point situé sur le segment $\Segment{\phantom{0}}{\infty}\Sic{10}$\ du rayon d'argument~$\theta=0$.}

\par\addvspace{6pt plus 2pt}

Lorsque $\Abs{\psi}$~croît au delà de~$\smfrac{\pi}{2}$, on doit dans l'expression~$I(x,\psi)$ modifier le chemin d'intégration de manière à éviter les points singuliers de la fonction~$\varphi(z)$. Pour fixer les idées, convenons de choisir pour ce chemin le contour~$\Gamma$ qui se compose: \primo~du segment $\Segment{0}{R}$ de l'axe réel; \secundo~de l'arc de la circonférence~$\Abs{z} = R$ compris entre les points $z = R$ et~$z = R\,\Pow{e}{i\psi}$; \tertio~de la partie du rayon d'argument~$\psi$ qui s'étend du point~$z = R\,\Pow{e}{i\psi}$ à l'infini. On suppose $R$~choisi de telle sorte que $\varphi(z)$~soit holomorphe à l'intérieur et sur le contour de la région comprise entre l'axe réel positif et le rayon d'argument~$\psi$, et extérieure au cercle~$\Abs{z} = R$.

Dans ces conditions, l'expression
\[
I(x,\psi) \equiv \int_{\Gamma} \varphi(z)\, \Pow{x}{z}\, dz
\]
représentera, pour toute valeur donnée de~$\psi$, une fonction analytique de~$x$ qui est holomorphe dans le domaine~$T(\psi)$, défini par~\Eref{V}{III}{4}, \Pg{134} et cette fonction donnera constamment le prolongement de la fonction~$I(x)$. En effet, si les valeurs $\psi'$ et~$\psi''$ sont suffisamment rapprochées, les domaines $T(\psi')$ et~$T(\psi'')$ auront une portion commune, et pour tout point~$x$ intérieur à cette portion les expressions $I(x, \psi')$ et~$I(x, \psi'')$ prendront des valeurs égales, ce qu'on démontre en raisonnant comme \Pgref{page}{93}. En intercalant entre $0$ et~$\psi$ une suite de valeurs suffisamment rapprochées et en comparant entre elles deux à deux les expressions~$I(x, \psi)$ correspondant à ces valeurs, on arrivera donc au résultat annoncé.

Quant au domaine~$T(\psi)$, sa forme se modifie sans cesse lorsque~$\psi$ varie. Ainsi, lorsque $\smfrac{\pi}{2}<\psi <\smfrac{3\pi}{2}$, de sorte que~$\cos\psi<0$, ce domaine comprend la portion du plan qui est \textit{extérieure} à la spirale~\Eref{V}{III}{5}, et, en particulier, pour~$\psi =\pi$, la portion extérieure à la circonférence~$\Abs{x} = 1$. Pour $\smash[b]{\psi = \smfrac{3\pi}{2}}$, $T(\psi)$~se réduit au domaine $\theta <0$; pour $\smfrac{3\pi}{2}<\psi<\smfrac{5\pi}{2}$, ce sera de nouveau la portion du plan intérieure à la spirale~\Eref{V}{III}{5}, laquelle, pour~$\psi= 2\pi$, se confond avec la circonférence~$\Abs{x} = 1$; et ainsi de suite. Pour les valeurs négatives de~$\psi$, les choses se passent d'une manière analogue.

Cette discussion, qui deviendrait plus claire à l'inspection d'une figure, conduit à la conclusion suivante: partant par exemple d'un point situé sur le segment $\Segment{0}{1}$ du rayon d'argument~$\theta = 0$, faisons décrire à la variable~$x$, d'un mouvement uniforme, une courbe~$S$ qui ne passe ni par l'origine, ni par le point~$(r = 1,\theta = 0)$, et qui aboutisse à un point quelconque~$x_1$ distinct de ces deux points; on pourra prescrire à l'angle~$\psi$ une variation continue, telle que le point~$x$, en décrivant la courbe~$S$, soit à chaque instant intérieur au domaine~$T(\psi)$ et que, par suite, l'expression~$I(x, \psi)$ soit holomorphe en ce point. Comme $I(x, \,\psi)$~donne le prolongement de~$I(x)$, d'après ce qui a été dit plus haut, il en résulte que la fonction~$I(x)$ est holomorphe en tout point de~$S$ et, en particulier, au point~$x_1$, et comme celui-ci était un point quelconque distinct des points $x = 0$ et~$(r = 1, \theta = 0)$, la proposition énoncée au début de ce numéro se trouve donc démontrée.

En se reportant maintenant à la proposition démontrée \Pgref{page}{131}, on arrive à l'intéressant résultat que voici:

\Theorem{V.III.3}{Si les conditions énoncées \Pgref{page}{132} sont vérifiées, la \Pg{135} fonction~$F(x)$ ne saurait admettre d'autres points singuliers que $1$,~$\infty$ et~$0$ {\upshape[}l'origine étant en général point singulier pour toute branche de~$F(x)$ autre que la branche principale{\upshape]}.}

\par\addvspace{6pt plus 2pt}

Pour que ce résultat soit applicable, il suffit d'ailleurs que les conditions dont il s'agit soient vérifiées pour~$\varphi(n_0 +z)$, $n_0$~étant un entier positif quelconque.

\Paragraph{64.} Nous indiquerons en quelques mots une généralisation du résultat qui précède. En conservant les deux premières conditions du \no\Sref{63}, convenons de remplacer la troisième par la suivante qui est plus générale:

\Theorem{V.III.4}{Quelque grand que soit~$\psi_0$ et quelque petit que soit~$\eps$, on aura, à partir d'une certaine valeur de~$\rho$,
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta + \eps)\rho}
    \qquad\textit{pour}\qquad -\psi_0\leqq \psi\leqq \psi_0,
\]
$\vartheta$~désignant un nombre positif inférieur à~$\pi$.}

\par\addvspace{6pt plus 2pt}

A chaque valeur donnée~$\psi$ on pourra évidemment faire correspondre un nombre réel~$K(\psi)$, inférieur à~$\vartheta$ et tel que, $\rho$~tendant vers l'infini, le produit
\[
\Pow{e}{-[K(\psi) + \eps]\rho}\, \varphi(\rho\,\Pow{e}{i\psi})
\]
tende vers zéro ou non, suivant que $\eps >0$ ou~$\eps <0$. En raisonnant comme au numéro précédent, on en conclut que l'expression~$I(x,\psi)$ représente une fonction holomorphe de~$x$ dans le domaine
\[
\log r\cos\psi - \theta\sin\psi + K(\psi) < 0,\qquad r > 0,
\EqnTag{V}{III}{6}
\]
et que cette fonction donne le prolongement de~$I(x)$; le théorème de la \Pgref{page}{131} nous permet donc d'énoncer le résultat suivant, qui révèle un rapport intéressant entre les points singuliers de~$F(x)$ et les propriétés asymptotiques de~$\varphi(z)$:

\Theorem{V.III.5}{Si les conditions énoncées ci-dessus sont vérifiées, les seuls points singuliers que puisse présenter~$F(x)$ à distance finie, en dehors de l'origine, sont les points $x \equiv r\,\Pow{e}{i\theta}$ qui restent extérieurs au domaine~\Eref{V}{III}{6} quel que soit~$\psi$.}

\par\addvspace{6pt plus 2pt}

Comme~$K(\psi)<\vartheta$, les points en question vérifieront à plus forte \Pg{136} raison la condition $\log r\cos\psi-\theta\sin\psi+\vartheta>0$, quel que soit $\psi$, d'où cette autre conclusion:

\Theorem{V.III.6}{Sous les conditions admises ci-dessus, les points singuliers de la fonction~$F(x)$, autres que l'origine et le point à l'infini, sont tous compris à l'intérieur de la courbe fermée
\[
r = \Pow{e}{\pm\sqrt{\Pow{\vartheta}{2} - \Pow{\theta}{2}}}
\]
\Example{28}enveloppe des spirales $\log r\cos\psi - \theta\sin\psi + \vartheta = 0$ correspondant aux différentes valeurs de l'angle~$\psi$.}

\par\addvspace{6pt plus 2pt}

Pour $\vartheta=0$, la courbe en question se réduit au seul point~$x = 1$, de sorte que l'on retrouve le théorème du \no\Sref{63}.

\Paragraph{65.} Reprenons les hypothèses du \no\Sref{63} et les notations du \no\Sref{62}; on aura à l'intérieur du cercle~$\Abs{x} =1$
\[
\overline{F}(x)
  = \smfrac{1}{2}\varphi(0) + \overline{H}(x)
    + \int_0^{\infty} \Pow{x}{\tau}\, \varphi(\tau)\, d\tau,
\]
et d'autre part, en désignant, comme à la \Pgref{page}{126}, par~$\overline{F}_1(x)$ la branche de la fonction~$F(x)$ qu'on obtient en prolongeant~$\overline{F}(x)$ le long d'un chemin faisant le tour du point~$x = 1$ dans le sens \textit{\Example{73}rétrograde}, il résulte des considérations des \Pgref{pages}{133}--\Go{fr-p-134}{134} qu'on aura dans le même cercle
\[
\overline{F}_1(x) = \smfrac{1}{2}\varphi(0) + \overline{H}(x)
  + \int_{\Gamma'} \Pow{x}{z}\, \varphi(z)\, dz,
\]
le contour~$\Gamma'$ étant composé: \primo~du segment $\Segment{0}{R}$ de l'axe réel; \secundo~de la circonférence~$C_R$ de centre~$0$ et de rayon~$R$ (parcourue dans le sens direct); \tertio~du segment $\Segment{R}{\infty}$ de l'axe réel. Quant au nombre~$R$, on doit le choisir assez grand pour que la branche principale de~$\phi(z)$ soit holomorphe pour $0 \leqq \psi\leqq2\pi$, $\rho\geqq R$, ce qui est possible en vertu des hypothèses du \no\Sref{63}.

Les égalités précédentes mettent en évidence certains cas généraux où l'on pourra trouver pour la différence~$\overline{F}_1(x)-\overline{F}(x)$ une expression valable dans tout le plan.

\smallskip

($\alpha$).~\textit{La branche principale de~$\varphi(z)$ est uniforme à l'infini}.~---~Le nombre~$R$ étant déterminé comme il a été dit, $\varphi(z)$~sera \Pg{137} uniforme et holomorphe en dehors de~$C_R$ et sur cette circonférence, d'où l'on déduit
\[
\overline{F}_1(x) - \overline{F}(x) = \int_{C_R}\Pow{x}{z}\, \varphi(z)\, dz.
\]

Or, d'après le théorème de Laurent, la fonction~$\varphi(z)$  sera représentée pour $\Abs{z} \geqq R$ par un développement de la forme
\[
\varphi(z) = \sum^{+\infty}_{-\infty} A_\nu \Pow{z}{\nu},
\]
qui reste uniformément convergent sur~$C_R$, et en le substituant dans l'égalité précédente, on aura
\[
\overline{F}_1(x) - \overline{F}(x)
  = 2\pi i\sum^{\infty}_1 \frac{A_{-\nu}}{(\nu-1)!}\, \Pow{(\log x)}{\nu-1}.
\]

Le second membre est une fonction entière de~$\log x$. On peut ainsi étudier la fonction~$F(x)$ dans tout le plan.

($\beta$).~\textit{La fonction~$\varphi(z)$ est uniforme dans tout le plan et ne présente qu'un nombre fini de points singuliers.}~---~Dans ce cas, on retrouve un résultat établi au \no\Sref{59}:
\[
\overline{F}_1(x) - \overline{F}(x)
  = 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z}.
\]

($\gamma$).~$\varphi(z) = \log R(z)$, $R(z)$~\textit{étant une fonction rationnelle.}~---~Soient $a_1$,~$a_2$, $\dotsc,~a_n$ les affixes des \emph{zéros} et des pôles de la fonction~$R(z)$, situés à distance finie, et soient $\mu_1,~\mu_2, \dotsc,~\mu_n$ leurs ordres respectifs [$\mu_\nu$~étant un entier positif ou négatif suivant que le point~$a_{\nu}$ est pour~$R(z)$ un \emph{zéro} ou un pôle]. Par une déformation continue, on pourra ramener le contour~$\Gamma'$ défini plus haut à une suite de \Example{46}lacets, partant de l'origine et renfermant chacun un seul point~$a$, plus le segment $\Segment{0}{+\infty}$ de l'axe réel. On trouve ainsi, par un calcul facile que nous devons laisser au lecteur,
\[
\overline{F}_1(x) - \overline{F}(x)
  = -\frac{2\pi i}{\log x}\sum^n \mu_\nu\, \Pow{x}{a_\nu},
\]
\Pg{138} égalité qui met en évidence le caractère des différentes branches de la fonction donnée.

\Paragraph{66.} En terminant, appliquons les considérations qui précèdent à un exemple assez important. Faisons~$\varphi(z) = \Pow{z}{-s}$ et supposons la partie réelle de~$s$ \textit{négative}; $\varphi(z)$~s'annulera à l'origine, et la fonction~$F(x)$ s'écrira
\[
F(x,s) \equiv \sum^{\infty}_1 \frac{\Pow{x}{\nu}}{\Pow{\nu}{s}}.
\]

Les conditions du \no\Sref{63} sont vérifiées, sauf que la fonction~$\varphi(z)$ n'est pas holomorphe à l'origine. Mais, comme elle y prend une valeur finie et déterminée, les résultats précédents seront encore valables, comme on le voit en appliquant la formule~\Eref{III}{I}{V} de la \Pgref{page}{61} avec~$m = 1$, et en tenant compte de la note de la \Pgref{page}{60}.

Dans le cas présent, l'intégrale~$I(x)$ se calcule sous forme finie:
\[
I(x) \equiv \int^{\infty}_0 \Pow{x}{\tau}\, \Pow{\tau}{-s}\, d\tau
  = \Gamma(1-s) \Pow{\Bigl(\log\smfrac{1}{x}\Bigr)}{s-1},
\]
et l'expression~$H(x)$ s'écrit:
\[
H(x) = -2\int^{\infty}_0 \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
de sorte que l'égalité~\Eref{V}{III}{1} nous donne
\[
F(x,s) = \Gamma(1-s) \Pow{\left(\log\smfrac{1}{x}\right)}{s-1}
  - 2\int^{\infty}_0 \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

On vérifie aisément sur cet exemple les résultats du \no\Sref{63}. En particulier, les seuls points singuliers de~$I(x)$ sont l'origine, le point à l'infini et le point ($r=1$, $\theta =0$). Donc aussi, d'après la \Pgref{page}{131}, $F(x,s)$~\textit{n'admet pas d'autres points singuliers que $1$,~$\infty$ et~$0$.} D'ailleurs l'origine est effectivement point singulier pour toute branche de~$F(x,s)$ autre que la branche principale.

D'autre part, on constate aisément que \textit{toute branche de~$F(x,s)$ tend vers zéro lorsqu'on s'éloigne indéfiniment de l'origine}, dans une direction déterminée quelconque (\textit{cf.}~le \no\Sref{55}).

La fonction~$H(x)$ étant holomorphe au point~$x = 1$, on peut la développer en série convergente suivant les puissances ascendantes \Pg{139} de~$\log x$. Les coefficients de ce développement, qui se présentent d'abord sous forme d'intégrales définies, peuvent s'exprimer simplement à l'aide de la fonction~$\zeta(s)$, en vertu de l'égalité~\Eref{IV}{III}{8} de la \Pgref{page}{104}. On trouve ainsi\footnotemark\footnotetext{Ce résultat peut se déduire aussi d'une formule générale très remarquable établie par M.~Mellin (\textit{Acta Soc.\ Scient.\ Fenn.},\ t.~XXIV, \no10, p.~39--42 et~t.~XXIX, \no4, p.~42--44).}
\[
F(x,s) = \Gamma(1-s) \Pow{\Bigl(\log\smfrac{1}{x}\Bigr)}{s-1}
    + \sum^{\infty}_0 \zeta(s-\nu)\, \frac{\Pow{(\log x)}{\nu}}{\nu!}.
\EqnTag{V}{III}{7}
\]

Quel est le domaine de convergence de ce développement? On pourrait évidemment le déduire des propriétés de la fonction~$\zeta(s)$, mais nous préférons nous servir de nos résultats généraux. Les points singuliers de~$H(x)$ sont l'origine et le point à l'infini, ainsi que le point~$x = 1$ lorsqu'on y arrive après avoir fait le tour de l'origine, c'est-à-dire avec un argument~$\theta$ qui est un multiple entier positif ou négatif de~$2\pi$. La plus petite valeur du module~$\Abs{\log x}$ correspondant à un point singulier de~$H(x)$ ou de~$\log x$, est donc précisément égale à~$2\pi$, et il en résulte que le développement~\Eref{V}{III}{7} reste convergent tant que $\Abs{\log x} < 2\pi$, condition qui est vérifiée dans le domaine limité par les deux courbes $r=\Pow{e}{\sqrt{4\Pow{\pi}{2}-\Pow{\theta}{2}} }$ et~$r=\Pow{e}{-\sqrt{4\Pow{\pi}{2}-\Pow{\theta}{2}}}$.

On aura un développement analogue de l'expression~$H(x)$, avec le même domaine de convergence, toutes les fois que sont vérifiées les conditions du \no\Sref{62}.

Nous avons supposé jusqu'ici la partie réelle de~$s$ négative, mais il est facile de lever cette restriction. En effet, en se servant d'un artifice bien connu dû à Riemann, on arrive à cette nouvelle expression de~$H(x)$:
\[
H(x) = \frac{2}{1 - \Pow{e}{-2\pi is}}
  \int_C \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
le contour~$C$ se composant, par exemple, des parties suivantes: \primo~le segment $\Segment{\infty}{k}$ de l'axe réel $(0 < k < 1)$; \secundo~la circonférence~$\Abs{t} = k$, parcourue dans le sens direct; \tertio~le segment $\Segment{k}{\infty}$, de l'axe réel. Cette expression est valable pour toutes les valeurs de~$s$, sauf les valeurs entières, et l'on en conclut que, sous les \Pg{140} mêmes conditions, la fonction~$H(x)$ est holomorphe dans le domaine $-2\pi<\theta<2\pi$, $r>0$. Donc, dans tous les cas, $1$,~$\infty$ et~$0$ seront les seuls points singuliers de~$F(x, s)$. D'autre part, l'expression ci-dessus peut évidemment se développer en série convergente suivant les puissances ascendantes de~$\log x$, et comme les coefficients de cette série sont des fonctions analytiques de~$s$ et qu'ils doivent coïncider avec les coefficients correspondants du développement~\Eref{V}{III}{7} lorsque la partie réelle de $s$~est négative, il en résulte que ce dernier développement reste valable pour toutes les valeurs de~$s$, sauf les valeurs entières et positives.

Substituons maintenant dans la formule~\Eref{V}{III}{7} $s = k + \eps$, $k$~étant un entier positif supérieur à l'unité. On déduit facilement des propriétés connues de~$\Gamma(x)$:
\[
\Gamma(1-s) \equiv \Gamma(1-k-\eps)
  = -\smfrac{R}{\eps} + A_0 + A_1\eps + \dotsb,
\]
avec
\[
R  = \frac{\Pow{(-1)}{k-1}}{(k-1)!},\qquad
A_0= \frac{\Pow{(-1)}{k-1}}{(k-1)!}
       \left(1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{k-1} - C\right),
\]
$C$~étant la constante d'Euler, et d'autre part on a, d'après la \Pgref{page}{104},
\[
\zeta\bigl[s-(k-1)\bigr] \equiv \zeta(1+\eps)
  = \smfrac{1}{\eps} + C + \dotsb.
\]

En faisant tendre~$\eps$ vers zéro, on trouvera donc pour la fonction~\Eref{V}{II}{14} (\Pgref{p.}{128}) ce nouveau développement\footnotemark\footnotetext{Ce développement peut se déduire aussi des résultats obtenus par Kummer (\textit{Journal de Crelle}, t.~21; \emph{voir} en particulier p.~340).}
\begin{align*}
  \sum^{\infty}_{\nu=1} \frac{\Pow{x}{\nu}}{\Pow{\nu}{k}}
  &= \frac{\Pow{(\log x)}{k-1}}{(k-1)!}\,
      \left(1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{k-1}
            - \log\log\smfrac{1}{x}\right)  \\
  &\quad + \sideset{}{'}\sum^{\infty}_{\nu=0}
      \zeta(k-\nu)\, \frac{\Pow{(\log x)}{\nu}}{\nu!},
\end{align*}
où l'accent affectant la dernière somme signifie que la valeur $\nu = k - 1$ est exclue. Les coefficients de ce développement, qui converge pour $\Abs{\log x} < 2\pi$, se simplifient d'ailleurs, grâce aux relations~\Eref{II}{II}{6} (\Pgref{p.}{33}) et~\Eref{IV}{III}{9} (\Pgref{p.}{105}).

\Pg{141} A la fonction~$F(x,s)$ se rattachent d'autres fonctions intéressantes, par exemple
\[
\sum^{\infty}_1 \sin(\log\nu)\, \Pow{x}{\nu}\quad\text{et}\quad
\sum^{\infty}_1 (\log\nu)\Pow{x}{\nu},
\]
dont la première a été considérée par M.~Hadamard dans sa Thèse. Notre méthode permettrait de même d'étudier complètement la fonction plus générale
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Pow{(w + \nu)}{s}}.
\]

Mais nous devons laisser au lecteur à développer ces applications et bien d'autres qui se déduisent facilement de nos considérations générales.

{\centering\medskip\small FIN.\par}
\clearpage

\setcounter{footnote}{0}\PaperStart{7}{Table des matières}
\HEAD{\Pg{143}Table des matières.}
\TocLine{1.4em}{}{\Go{\Here-1}{Préface}}{\Go{\Here-p-V}{V}}
\TocLine{1.4em}{}{\Go{\Here-p-VII}{Index}}{\Go{\Here-p-VII}{VII}}
\TocH{2}{Chapitre~I.}{Principes et théorèmes fondamentaux}{1}{1}
\TocH{3}{Chapitre~II.}{Applications diverses du calcul des résidus}{20}{20}
\TocE{II-1}{I.}{Fonctions symétriques des racines d'une équation.\ --- Développement des fonctions implicites}{20}
\TocE{II-2}{II.}{Quelques applications aux fonctions méromorphes}{30}
\TocE{II-3}{III.}{Calcul de quelques intégrales définies}{43}
\TocH{4}{Chapitre~III.}{Formules sommatoires tirées du calcul des résidus}{52}{52}
\TocE{III-1}{I.}{Recherches de Cauchy.\ --- Transformations diverses des formules générales}{52}
\TocNote{III-n}{Notes historiques}{68}
\TocE{III-2}{II.}{Quelques applications des formules précédentes}{69}
\TocE{III-3}{III.}{La formule sommatoire d'Euler et autres formules analogues}{75}
\TocH{5}{Chapitre~IV.}{Les fonctions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}{87}{87}
\TocE{IV-1}{I.}{Expressions diverses de~$\log\Gamma(x)$ et de ses dérivées sous forme d'intégrales définies}{87}
\TocE{IV-2}{II.}{Développements asymptotiques de~$\log\Gamma(x)$}{96}
\TocE{IV-3}{III.}{Les fonctions $\zeta(s)$ et~$\zeta(s, w)$}{102}
\TocH{6}{Chapitre~V.}{Applications au prolongement analytique et à l'étude asymptotique des fonctions définies par un développement de Taylor}{108}{108}
\TocE{V-1}{I.}{Deux théorèmes généraux}{108}
\TocE{V-2}{II.}{Applications diverses}{119}
\TocE{V-3}{III.}{Nouvelle méthode de prolongement analytique}{129}
\par\medskip{\centering\small Fin de la table des matières.\par}

\clearpage\endgroup
\begingroup\EnterEnglish
\bookmark[dest=\DestPrefix en-1,level=0]{English: AI translation}
\setcounter{footnote}{0}\setcounter{footnote}{0}\PaperStart{1}{Title, preface, index}
\TitleOfPrint{Collection of Monographs on the Theory of Functions}{published under the direction of Mr.~Émile Borel}{The Calculus of Residues}{and Its Applications to the Theory of Functions}{by}{Ernst Lindelöf}{Professor at the University of Helsingfors}{Paris}{Gauthier-Villars, printer and bookseller\par to the Bureau des Longitudes and the École Polytechnique\par Quai des Grands-Augustins, 55\par 1905}

\HEAD{\Pg{V}Preface.}
The progress made in recent years in the theory of \Example{32}analytic functions has shown how fruitful and effective the ingenious methods created by Cauchy still are, and first among them comes the \Example{7}calculus of \Example{68}residues. It is therefore not without interest to return now to this classical calculus and to study systematically the role it plays in the theory of functions proper. This is what we have tried to do in this short book, with a view to making the modern parts of analysis somewhat more accessible.

In the first chapter we briefly review the general principles and theorems we will use, while trying to bring a little variety to a subject that has been set out so many times. Having studied Cauchy's work in detail, including some little-circulated memoirs that Mr.~Mittag-Leffler generously made available to us, we have made a point of noting the dates and bringing out the reach of his discoveries, which seemed to us all the more necessary because one often meets, in the literature, with rather inexact statements about them.

The second chapter contains various applications of the calculus of residues, most of them due to Cauchy. The narrow limits imposed on this work, however, have allowed us to give only a very imperfect idea of the use Cauchy himself made of his calculus. Among his applications that could not \Pg{VI} find a place in this chapter, we must mention above all the method he used to obtain series analogous to Fourier's, a method of which a very fine account can be found in volume~II of Mr.~Picard's \textit{Traité d'Analyse}.

The third chapter is devoted to \Example{42}summation formulas. The calculus of residues, applied systematically, makes it possible to trace all these formulas, with their many consequences, to a single simple and natural principle, and thus helps bring greater order and unity to this very interesting part of analysis.

As an application of these formulas, in the fourth chapter we derive from them a large part of the expressions and \Example{21}expansions found, at different times and by different methods, for the \textit{\Example{34}gamma} function and for \Example{41}Riemann's function. This chapter also contains some new results concerning \Example{74}Stirling's series.

Finally, in the last chapter we give an overview of some modern results on the \Example{64}analytic continuation and asymptotic study of functions defined by a \Example{23}Taylor expansion, dwelling especially on certain general theorems that are rich in applications and seem to be definitive. Here again we have had to be rather brief and to leave aside a good many interesting questions, but we hope all the same that our account will not be without use to those who want to go deeper into the subject.

We wish to express here our warm thanks to Mr.~Émile Borel, who invited us to write this book and later, in reviewing the proofs, was kind enough to help us with his valuable advice.

\DateLine{Helsingfors, November~13, 1904.}
\HEAD{\Pg{VII}Index.}
\ShortLine{2}{Chapter~I.}{Fundamental principles and theorems}{1}
\ShortLine{3}{Chapter~II.}{Various applications of the calculus of residues}{20}
\ShortLine{4}{Chapter~III.}{Summation formulas derived from the calculus of residues}{52}
\ShortLine{5}{Chapter~IV.}{The functions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}{87}
\ShortLine{6}{Chapter~V.}{Applications to the analytic continuation and asymptotic study of functions defined by Taylor's expansion}{108}
\vskip 4pt\ShortLine{7}{Table of contents}{}{143}

\setcounter{footnote}{0}\PaperStart{2}{Chapter I. Fundamental principles and theorems}
\PartTitle{\Pg{1}Chapter~I.}{Fundamental principles and theorems}
\Paragraph{1.} Let $u(x,y)$ and $v(x, y)$ be two real-valued functions of the real variables $x$, $y$, continuous and \Example{40}single-valued in a connected \Example{26}domain $T$, as are their first derivatives, and satisfying the relations
\[
\frac{\partial u}{\partial x} =  \frac{\partial v}{\partial y}, \qquad
\frac{\partial u}{\partial y} = -\frac{\partial v}{\partial x},
\EqnTag{I}{I}{1}
\]
at every point of that domain. We say that the expression
\[
f(z) \equiv u(x,y) + i\,v(x, y)
\EqnTag{I}{I}{2}
\]
represents an \textit{analytic function of the complex variable} $z \equiv x+iy$ that is \textit{\Example{35}holomorphic} in the domain~$T$.

Let $\Delta u$ and $\Delta v$ denote the increments of $u(x,y)$ and $v(x,y)$ as we go from a point $x,y$ of $T$ to a neighboring point $x + \Delta x$, $y + \Delta y$, and set $h = \sqrt{\Delta \Pow{x}{2}+\Delta\Pow{y}{2}}$; using relations~\Eref{I}{I}{1}, we readily find
\[
\Delta u + i\,\Delta v =
\left(\frac{\partial u}{\partial x} +i\frac{\partial v}{\partial x}\right)
(\Delta x + i\Delta y) + h\,(h),
\]
\Pg{2} or, setting $\Delta z = \Delta x + i\Delta y$, so that $\Abs{\Delta z} = h$,
\[
f(z + \Delta z) - f(z)
  = \left (\frac{\partial u}{\partial x} +
          i\frac{\partial v}{\partial x}\right)\Delta z
  + \Delta z\, (\Delta z),
\]
where ($h$) and ($\Delta z$) tend to zero with $h$ and $\Delta z$. This last \Example{27}equality tells us that \textit{the function~$f(z)$ has, at every point of the domain~$T$, a} \textsc{unique} \textit{derivative}
\[
f'(z) = \frac{\partial u}{\partial x}
     + i\frac{\partial v}{\partial x},
\]
\textit{which remains continuous in}~$T$.

Conversely, given any function of~$z$ that is continuous and single-valued in~$T$ and has at each point of that domain a unique derivative that remains continuous there, we see at once that it can be put in the form~\Eref{I}{I}{2}, with $u(x, y)$~and $v(x,y)$ having the properties stated at the beginning: it is therefore an analytic function of $z$, holomorphic in the domain~$T$.

This second definition makes it clear that if $f(z)$~and~$\varphi(z)$ are analytic functions, holomorphic in a given domain, then so are their sum, difference, and product, and also their quotient if the denominator does not vanish in the domain.

\Paragraph{2.} It seems convenient to us to base the fundamental properties of analytic functions on the following theorem:

\Theorem{I.I.1}{Every analytic function~$f(z)$ that is single-valued and holomorphic in a \Example{77}simply connected domain~$T$ is the derivative of another function~$F(z)$ with the same properties. This \Example{37}primitive function~$F(z)$ is determined up to an additive constant.}

\par\addvspace{6pt plus 2pt}

If we set $F(z) = U(x, y) + i\,V(x,y)$, the given condition $F'(z)=f(z)$, or $dF(z)=f(z)\,dz$, implies the following two:
\[
\left\{
\begin{aligned}
dU &= u\, dx - v\, dy,\\
dV &= v\, dx + u\, dy.
\end{aligned}
\right.
\EqnTag{I}{I}{3}
\]

It remains, then, to prove that in the domain~$T$ there is a continuous and single-valued primitive function for a \textit{\Example{24}total \Pg{3} differential}
\[
M(x,y)\, dx + N(x,y)\, dy,
\EqnTag{I}{I}{4}
\]
where the expressions $M(x,y)$ and~$N(x,y)$ are themselves continuous and single-valued in~$T$, as are their first derivatives, and at every point of this domain satisfy the \textit{\Example{11}condition of integrability}
\[
\frac{\partial M(x,y)}{\partial y} =
\frac{\partial N(x,y)}{\partial x}.
\]

First we see that if there are two primitive functions with the stated properties, their difference must reduce to a constant. For the derivatives of this difference vanish at each point of~$T$, so it will keep a constant value along any line segment inside~$T$ parallel to either coordinate axis. Now any two points chosen in~$T$ can always be joined by a line made up of such segments.

Having fixed a point $x_0, y_0$ inside~$T$, imagine that, to reach another point $x, y$ in the same domain, we go from $x_0,y_0$ parallel to the~$x$-axis as far as the point $x,y_0$, then parallel to the~$y$-axis as far as the point in question $x,y$. This \Example{47}broken line will lie entirely in~$T$ if we suppose that the point $x,y$ lies inside a certain portion of that domain, which we will denote by~$T_0$.

If, then, we assume that there is a continuous and single-valued function whose total differential equals~\Eref{I}{I}{4} and which reduces at the point $x_0,y_0$ to a given constant~$A$, then its value at any point $x,y$ of the domain~$T_0$ will obviously be given by the expression
\[
F_0(x,y)\equiv A + \int_{x_0}^x M(x,y_0)\, dx
                 + \int_{y_0}^y N(x,y)\,   dy,
\]
found by adding to the initial value~$A$ the increments of the primitive function along each of the two line segments joining the points $x_0,y_0$ and $x,y$.

Conversely, once we have formed the expression above, we see at once that in the domain~$T_0$ it defines a continuous and single-valued primitive function of the differential~\Eref{I}{I}{4}. Indeed, this \Pg{4} is obvious as far as single-valuedness and continuity are concerned, and on differentiating we find at once
\[
\frac{\partial F_0(x,y)}{\partial y} = N(x,y),
\]
and then, using the condition of integrability,
\[
\frac{\partial F_0(x,y)}{\partial x}
  = M(x, y_0) + \int^{y}_{y_0} \frac{\partial N}{\partial x}\, dy
  = M(x, y_0) + \int^{y}_{y_0} \frac{\partial M}{\partial y}\, dy
  = M(x,y).
\]

The domain~$T_0$, where the expression $F_0(x,y)$ is defined, is formed by making certain \Example{14}cuts in~$T$ parallel to the~$y$-axis (in the figure below, where $P_0$~denotes the point $x_0,y_0$ and $T_0$~is the hatched region, these are the cuts $AA'$, $BB'$ and~$CC'$). Since the domain~$T$ is simply connected by hypothesis, each of these cuts will separate off a portion where the primitive function has not yet been defined.

\Figure{1}{016}

Inside~$T_0$, let us now choose a point $x_1, y_1$ distinct from $x_0, y_0$ (in the figure it is the point~$P_1$), and form the expression
\[
F_1(x,y)\equiv F_0(x_1,y_1) + \int^{x}_{x_1} M(x,y_1)\, dx
                            + \int^{y}_{y_1} N(x,y)\, dy,
\]
analogous to $F_0(x, y)$ and taking the same value as that expression at the point $x_1, y_1$. Reasoning as above, we prove that $F_1(x, y)$ represents a continuous and single-valued primitive function of the differential~\Eref{I}{I}{4} in a certain portion~$T_1$ of the domain~$T$; this portion will share with~$T_0$ a region~$T_{0,1}$ containing the point $x_1, y_1$.

I claim that $F_1 (x, y) = F_0 (x, y)$ at every point of the region~$T_{0,1}$. \Pg{5} For, as we said above, the difference between the expressions $F_1$ and~$F_0$ will have a constant value in this region, and since they take the same value at the point $x_1, y_1$, that constant value is $0$.

Now, if the point $x_1, y_1$ has been suitably chosen, the domain~$T_1$ will also contain certain regions outside~$T_0$ and separated from it by one of the cuts (in the figure, this is the region between $CC'$ and~$DD'$). The expression $F_1(x, y)$ then serves to \textit{continue} the primitive function beyond the limits of the domain $T_0$, where it was originally defined.

By continuing this procedure we can extend the domain of existence of the primitive function step by step and, by choosing the points $x_0, y_0$; $x_1, y_1$;~$\dotsc$ suitably, we can even, in general, represent this function throughout the domain~$T$ by a finite number of expressions $F_0(x,y)$, $F_1(x,y)$,~$\dotsc$. This is no longer so when the \Example{13}contour of~$T$ has singularities of a certain kind, but that hardly matters, since in what follows we will stay essentially inside this domain.

Returning now to conditions~\Eref{I}{I}{3}, we can say that they define in the domain~$T$ continuous and single-valued functions $U(x,y)$, $V(x,y)$, determined up to additive constants, and that consequently the expression
\[
F(z)\equiv U(x,y) + i\,V(x,y)
\]
does indeed give us a primitive function of~$f(z)$, single-valued and holomorphic in the given domain and containing an arbitrary constant.

\Paragraph{3.} Take any two points, $z_0\equiv x_0 + iy_0$ and $z\equiv x + iy$, inside the domain~$T$, and join them by a continuous path~$S$ with no point in common with the contour of~$T$; then choose on this path a \Example{79}sequence of points, $z_1,~z_2, \dotsc,~z_n$, in order from~$z_0$ to~$z$. We call \textit{the \Example{43}definite integral of the function~$f(z)$, taken along the path~$S$ from~$z_0$ to~$z$}, and denote by
\[
\int^{z}_{z_0(S)} f(z)\, dz,
\]
\Pg{6} the limit to which the sum
\[
\sum^{n}_0 f(z_\nu)(z_{\nu+1} - z_\nu),\qquad (z_{n+1}=z),
\]
tends as~$n$ \Example{17}increases indefinitely while the distance between any two consecutive points~$z_\nu$ tends to zero.

Now, setting $z_\nu = x_\nu + iy_\nu$, $u_\nu = u(x_\nu, y_\nu)$, $v_\nu = v(x_\nu, y_\nu)$, we can write the sum in question as
\[
    \sum^{n}_{0}\bigl[u_\nu (x_{\nu+1} - x_\nu)
                    - v_\nu (y_{\nu+1} - y_\nu)\bigr]
+ i \sum^{n}_{0}\bigl[v_\nu (x_{\nu+1} - x_\nu)
                    + u_\nu (y_{\nu+1} - y_\nu)\bigr],
\]
and as~$n$ increases indefinitely this expression tends to the limit
\[
   \int^{x,y}_{x_0,y_0(S)} (u\,dx - v\,dy)
+i \int^{x,y}_{x_0,y_0(S)} (v\,dx + u\,dy),
\]
which, by virtue of the equalities~\Eref{I}{I}{3}, in turn reduces to
\[
U(x,y) - U(x_0,y_0) + i\, \bigl[V(x,y) - V(x_0,y_0)\bigr],
\]
that is, to $F(z)-F(z_0)$. All these conclusions follow immediately from the notion of a line integral if we assume that the path~$S$ consists of a finite number of arcs of continuous curves with a continuous tangent, an assumption that fully meets the needs of the theory of functions.

We have thus found
\[
\int^{z}_{z_0(S)}f(z)\,dz = F(z) - F(z_0),
\EqnTag{I}{I}{5}
\]
and this equality contains two results of the utmost importance: since the \Example{50}right-hand side depends only on the limits $z_0$ and~$z$ of the integral, it follows first that:

\Theorem{I.I.2}{The integral $\dint f(z)\,dz$, taken between fixed limits, does not change in value no matter how the \Example{9}path of integration is varied, provided that the path remains throughout inside a domain in which the function~$f(z)$ is holomorphic.} \Pg{7}

\par\addvspace{6pt plus 2pt}

On the other hand, if the endpoints $z_0$ and~$z$ of the path~$S$ approach one another until they coincide, the right-hand side of equality~\Eref{I}{I}{5} will tend to zero, hence this further conclusion:

\Theorem{I.I.3}{The integral $\dint f(z)\,dz$ \Example{76}vanishes whenever the path of integration is a closed contour lying in a simply connected domain in which the function~$f(z)$ is holomorphic\footnotemark\footnotetext{This theorem is usually linked to the formula
\[
\iint_T \left(\frac{\partial N}{\partial x}
            - \frac{\partial M}{\partial y}\right)\, dx\,dy
  = \int_C (M\,dx + N\,dy),
\]
where the functions $M(x,y)$ and~$N(x,y)$ and their first derivatives are continuous and single-valued in the domain~$T$ and on its contour~$C$.

\par\addvspace{6pt plus 2pt}

In his \textit{Mémoire sur les intégrales définies} of~1814 (\textit{Œuvres complètes}, series~I, vol.~I), Cauchy used this formula when the domain is a rectangle or can be reduced to one by a \Example{81}one-to-one transformation of the coordinates. Kronecker adopted the same method in a note published in the \textit{Monatsberichte der Akademie der Wissenschaften zu Berlin},~1880, p.~688, and it is developed in chapter~III of his lectures on definite integrals, published by Mr.~Netto.

On the other hand, in the \textit{Mémoire sur les rapports qui existent entre le calcul des résidus et le calcul des limites}, which Cauchy had presented to the Academy of Turin on November~27, 1831, and of which a fairly substantial extract was published in the \textit{Bulletin de Férussac}, vol.~XVI,~1831, pp.~116--128, we find a proof of the theorem above that is based on the same principles and is \textit{completely general}.

Finally, in a note dated August~3, 1846, entitled \textit{Sur les intégrales qui s'étendent à tous les points d'une courbe fermée} (\textit{Œuvres}, series~I, vol.~X, p.~70), Cauchy considerably generalized the results he had obtained earlier.}.}

Now suppose that the function~$f(z)$ is single-valued and holomorphic in a multiply connected domain~$T$, and let $C$, $C'$ be closed contours inside~$T$ that can be deformed continuously into one another without ever leaving that domain. I say that we will have
\[
\int_C f(z)\,dz = \int_{C'} f(z)\,dz.
\]

Indeed, if $C$~and~$C'$ intersect, the portions of these contours between two successive points of intersection give the same value for the integral $\dint f(z)\, dz$, by virtue of the theorem \Pg{8} on \Pgref{page}{6}, which gives the equality above. If the curves $C$ and~$C'$ lie one inside the other and we join them by a cut, its two \Example{4}edges together with those curves form the entire contour of a simply connected domain in which~$f(z)$ is holomorphic. The integral $\dint f(z)\,dz$ taken over this contour is therefore equal to \textit{zero}, and since the portions of the integral corresponding to the two edges of the cut cancel, we get the desired equality. Thus:

\Theorem{I.I.4}{If the function~$f(z)$ is single-valued and holomorphic in a given domain~$T$ of arbitrary connectivity, the integral $\dint f(z)\,dz$ taken over a closed contour in~$T$ stays unchanged as that contour is deformed continuously, provided it remains inside~$T$ throughout.}

\par\addvspace{6pt plus 2pt}

\Paragraph{4.} Let~$f(z)$ be an analytic function, holomorphic in a simply connected domain~$T$; let $C$~be a \Example{15}closed curve lying in~$T$ that does not intersect itself, $x$~a point inside~$C$, and~$c$ a circle centered at~$x$ and lying inside~$C$. The theorem above gives us
\[
\int_C \frac{f(z)}{z-x}\, dz = \int_c \frac{f(z)}{z-x}\, dz,
\]
with both contours $C$ and~$c$ traversed in the \Example{72}positive sense. Now if we set $z-x = r\,\Pow{e}{i\varphi}$, where $r$~is the radius of the circle~$c$, the latter integral takes the form
\[
i\int_0^{2\pi} f(x + r\,\Pow{e}{i\varphi})\, d\varphi,
\]
from which we conclude that it tends to $2\pi i\,f(x)$ as~$r$ vanishes. On the other hand, since it is independent of~$r$, again by virtue of the same theorem, its value is exactly $2\pi i\,f(x)$. The equality above therefore gives us the fundamental formula
\[
f(x) = \frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\, dz,
\EqnTag{I}{I}{6}
\]
which holds for every point~$x$ inside~$C$.

\Pg{9} From this we conclude first, by the very definition of the derivative, that the function~$f(x)$ has derivatives of every order in its \Example{25}domain of holomorphy and that, inside~$C$, we have

\[
\Pow{f}{(\nu)}(x)
  = \frac{\nu!}{2\pi i} \int_C \frac{f(z)\, dz}{\Pow{(z-x)}{\nu+1}}.
\EqnTag{I}{I}{7}
\]

Now take any point~$a$ inside~$C$ and distinct from~$x$, and write
\[
\frac{1}{z-x} \equiv \frac{1}{z-a - (x-a)}
  = \sum_{0}^{n-1}
    \frac{\Pow{(x-a)}{\nu}}{\Pow{(z-a)}{\nu+1}}
    + \Pow{\left(\frac{x-a}{z-a}\right)}{n} \frac{1}{z-x}.
\]

Formula~\Eref{I}{I}{6} then becomes, on using equality~\Eref{I}{I}{7},
\[
f(x) = \sum_{0}^{n-1}
  \frac{\Pow{f}{(\nu)}(a)}{\nu!} \Pow{(x-a)}{\nu}
  + \frac{1}{2\pi i} \int_C
    \Pow{\left(\frac{x-a}{z-a}\right)}{n} \frac{f(z)}{z-x}\,dz.
\EqnTag{I}{I}{8}
\]

Let $M$ be the maximum of~$\Abs{f(z)}$ on~$C$, $S$~the total length of this contour, $R$~the shortest distance from the point~$a$ to~$C$, and $R'$~a positive number less than~$R$, and suppose $\Abs{x-a}\leqq R'$. The \Example{51}absolute value of the last term of the equality above will be less than
\[
\frac{MS}{2\pi(R - R')} \Pow{\left(\frac{R'}{R}\right)}{n},
\]
and since this quantity vanishes as~$n$ increases indefinitely, we reach the conclusion that, for $\Abs{x-a}\leqq R'$, \emph{Taylor's expansion} represents the function~$f(x)$:
\[
f(x) = \sum_{0}^{\infty} \frac{\Pow{f}{(\nu)}(a)\Sic{1}}{\nu!}
  \Pow{(x-a)}{\nu}.
\]

Since $R'$ was any number less than~$R$ and~$C$ any contour contained in~$T$, this equality continues to hold in the circle centered at~$a$ and internally tangent to the contour of~$T$\footnotemark\footnotetext{Cauchy first proved this theorem in his \textit{Mémoire sur la Mécanique céleste et sur un nouveau calcul appelé Calcul des limites}, which he presented to the Academy of Turin on October~11, 1831, and of which a summary appeared that same year in the \textit{Bulletin de Férussac}, vol.~XV, pp.~260--269. The most important part of this work, which marks one of the greatest advances ever made in analysis, is reproduced in volume~II of the \textit{Exercices d'Analyse} (1841).

As for formulas \Eref{I}{I}{6} and~\Eref{I}{I}{7}, Cauchy had long since derived them from the calculus of residues in the particular case where the contour~$C$ reduces to a circle of radius \emph{one}. \emph{See}, for example, \textit{Bulletin de la Société Philomathique}, 1822; \textit{Annales de Gergonne}, vol.~XVII, p.~114; and an article from the first year (1826) of the \textit{Exercices de Mathématiques} (\textit{Œuvres}, series~II, vol.~VI, pp.~270--271).

Moreover, these formulas had already been noticed by other authors, notably Frullani and Poisson, who had arrived at them \emph{by starting from Taylor's series}. But in this connection we must above all mention Parseval, an author little known in our time, but one whose truly remarkable works---\emph{Méthode générale pour sommer, par le moyen des intégrales définies, la suite donnée par Lagrange, and Mémoire sur les séries et sur l'intégration complète d'une équation aux différences partielles linéaires du second ordre, à coefficients constants} (\textit{Mémoires présentés par divers savants}, series~I, vol.~I, 1806)---had a great influence on analysts at the beginning of the last century, and especially on Cauchy (\emph{see}, for example, \textit{Œuvres}, series~II, vol.~VI, p.~275).

The foregoing remarks may serve to supplement or correct, on various points, the interesting articles that Mr.~Stäckel has just published on the history of the theory of functions (\textit{Bibliotheca Mathematica}, series~III, vol.~I, pp.~109--128, and vol.~II, pp.~111--121).}.

\Paragraph[\Pg{10}]{5.} Let us turn to \emph{Laurent's theorem}. We suppose the function~$f(z)$ to be single-valued and holomorphic in the interior and on the contour of the \Example{16}annulus between two concentric circles, $C$ and~$c$, with center~$a$. Let us take an arbitrary point~$x$ in this annulus and join $C$~and~$c$ by a cut that does not pass through that point. We then have a simply connected domain in which $f(z)$~is holomorphic, including on the contour, so we can apply formula~\Eref{I}{I}{6}, taking the integral over the entire contour of this domain. Now, since~$f(z)$ is single-valued in the annulus under consideration, the integrals along the two edges of the cut cancel, so that we find
\[
f(x)=
\frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\, dz -
\frac{1}{2\pi i}\int_c \frac{f(z)}{z-x}\, dz,
\]
with both contours $C$ and~$c$ traversed in the positive sense.

Reasoning as above, we first find that \emph{for every point~$x$ inside the circle~$C$},
\[
\frac{1}{2\pi i}\int_C \frac{f(z)}{z-x}\,dz
  = \sum^{\infty}_0 A_\nu \Pow{(x-a)}{\nu},
\]
\Pg{11} with
\[
A_\nu = \frac{1}{2\pi i}\int_L \frac{f(z)\, dz}{\Pow{(z-a)}{\nu+1}}.
\]

By virtue of the theorem on \Pgref{page}{8}, for the contour of integration in this last integral we may take either of the \Example{10}circles $C$ and~$c$, or any closed curve~$L$ that lies inside~$C$, encloses~$c$, and does not intersect itself.

On the other hand, by writing
\[
-\frac{1}{z-x} \equiv \frac{1}{x-a-(z-a)}
  = \sum^n_1 \frac{\Pow{(z-a)}{\nu-1}}{\Pow{(x-a)}{\nu}}
    + \Pow{\left( \frac{z-a}{x-a} \right)}{n} \frac{1}{x-z},
\]
and observing that, if $\Abs{x-a}$ is greater than the radius of the circle~$c$, the integral
\[
\frac{1}{2\pi i}\int_c
  \Pow{\left( \frac{z-a}{x-a} \right)}{n} \frac{f(z)\, dz}{x-z}
\]
vanishes for $n = \infty$, we find the expansion
\[
-\frac{1}{2\pi i}\int_c\frac{f(z)}{z-x}\, dz
  = \sum^{\infty}_1 \frac{B_\nu}{\Pow{(x-a)}{\nu}},
\]
where
\[
B_\nu = \frac{1}{2\pi i}\int_L f(z)\Pow{(z-a)}{\nu-1}\,dz.
\EqnTag{I}{I}{9}
\]
This expansion remains valid \emph{for every point~$x$ outside the circle~$c$}.

Thus, in the annulus between $C$ and~$c$, we have
\[
f(x) = \sum^{\infty}_0 A_\nu \Pow{(x-a)}{\nu}
     + \sum^{\infty}_1 \frac{B_\nu}{\Pow{(x-a)}{\nu}},
\EqnTag{I}{I}{10}
\]
an equality that is precisely Laurent's theorem.

\Paragraph{6.} Suppose, in particular, that the function~$f(z)$ is single-valued and holomorphic at every point in the circle~$C$ except the center~$a$. The preceding reasoning still holds, however small we take the radius of the circle~$c$, and the values of the coefficients $A_\nu$, $B_\nu$ will always be the same. The function~$f(x)$ is therefore represented by expansion~\Eref{I}{I}{10} for every point~$x$ inside~$C$ other than the point~$a$.

\Pg{12} As for the behavior of the function~$f(x)$ in the \Example{83}neighborhood of the point~$a$, two cases are possible \textit{a priori}: either there is an integer~$n$ such that, in the circle~$C$, the absolute value of the product $\Pow{(x-a)}{n}f(x)$ remains less than some finite number~$M$, or there is no such integer.

Consider the first case, and suppose that~$n$ is precisely the least integer satisfying the stated condition. Setting $\nu = n + k$ and taking a circle with center $a$ and radius $r$ as the contour of integration, we deduce from equality~\Eref{I}{I}{9} that
\[
\Abs{B_{n+k}} < M\, \Pow{r}{k},
\]
and since $M\,\Pow{r}{k}$ vanishes with~$r$ for $k\geqq 1$, while the values of the coefficients~$B$ do not depend on~$r$, it follows that $B_{n+1} = B_{n+2} = \dotsb = 0$. Thus expansion~\Eref{I}{I}{10} contains only \textit{a finite number of terms with negative powers}\footnotemark\footnotetext{Cf.~\textit{Œuvres de Cauchy}, series~I, vol.~XI, 1851, p.~384.}:
\[
f(x) = \frac{B_n}{\Pow{(x-a)}{n}\vphantom{\Pow{(x-a)}{n-1}}} +
       \frac{B_{n-1}}{\Pow{(x-a)}{n-1}}+ \dotsb +
       \frac{B_1}{x-a}
     + \sum^{\infty}_0 A_{\nu}\Pow{(x-a)}{\nu}.
\]
Moreover, we have $B_n\neq 0$, for otherwise the product $\Pow{(x-a)}{n-1}f(x)$ would remain finite in the neighborhood of the point~$a$, contrary to the hypothesis.---In this case we say that the point~$a$ is \textit{a \Example{62}pole of order}~$n$ of the function~$f(x)$.

Conversely, if~$a$ is a pole of~$f(x)$, there is obviously an integer~$n$ with the property stated above. So if there is no such integer, the \Example{55}fractional part of expansion~\Eref{I}{I}{10} will contain infinitely many terms, and conversely. The point~$a$ is then called an \textit{\Example{60}essential \Example{59}singular point} of the given function.

The coefficient~$B_1$ of the first negative power in expansion~\Eref{I}{I}{10} is called \textit{the residue of the function~$f(x)$ at the singular point $x = a$}\footnotemark\footnotetext{Cauchy seems first to have used this term in a memoir presented to the Academy of Sciences on December~28, 1825 (see p.~XIII of Fourier's analysis of the Academy's work for the year 1825), and then in the \textit{Exercices de Mathématiques}. But the notion of residue is essentially the same as that of a \textit{singular integral}, which Cauchy introduced in his memoir of 1814 and which is set out with great precision in his \textit{Leçons sur le Calcul infinitésimal} of 1823 (\textit{Œuvres}, series~II, vol.~IV, 34th~lecture).

Cauchy returned many times to the fundamental notions of the calculus of residues, seeking to make them as precise and as simple as possible. \textit{See}, in particular, \textit{Œuvres}, series~I, vol.~XI, 1851, pp.~306--314; vol.~XII, 1855, pp.~300--301 and 1857, pp.~433--444.}. By~\Eref{I}{I}{9}, we have
\[
B_1 =\frac{1}{2\pi i} \int_L f(z)\, dz.
\]
\Pg{13} $L$ being a simple closed contour inside~$C$ and enclosing the point~$a$. If $a$~is a \Example{61}simple pole, we also have this other definition:

\[
B_1 = \lim_{x=a}(x-a)f(x).
\]

Note also that the residue~$B_1$ vanishes if~$f(z)$ is the derivative of a function that remains single-valued in the neighborhood of the point~$a$, as follows at once from equality~\Eref{I}{I}{5}, \Pgref{page}{6}.

\Paragraph{7.} Suppose now that the function~$f(x)$ is holomorphic and single-valued in the region of the plane outside a certain circle~$c$ centered at the origin. Then, \textit{for every point of this region}, we have
\[
f(x) = \sum^{\infty}_0 A_\nu \Pow{x}{\nu}
     + \sum^{\infty}_1 \frac{B_\nu}{\Pow{x}{\nu}},
\EqnTag{I}{I}{11}
\]
with
\[
A_{\nu} = \frac{1}{2\pi i}\int_L \frac{f(z)}{\Pow{z}{\nu+1}}\, dz, \qquad
B_{\nu} = \frac{1}{2\pi i}\int_L f(z) \Pow{z}{\nu-1}\, dz,
\]
where $L$ is a simple closed contour enclosing the circle~$c$. Indeed, by virtue of Laurent's theorem, this equality holds in the annulus between~$c$ and a concentric circle~$C$ that encloses the contour~$L$ and can be as large as we please.

Here again we must distinguish two cases:

Suppose first that there is an integer~$n$ such that the absolute value $\Abs{\Pow{z}{-n}f(z)}$ remains below a \Example{48}finite bound however large~$\Abs{z}$ may be, and take $n$ to be the smallest integer satisfying this condition. By reasoning like that in \no\Sref{6}, we conclude that $A_{n+1}=A_{n+2}=\dotsb =0$, $A_{n}\neq 0$, so that~$\Pow{x}{n}$ is \Pg{14} the highest power of~$x$ that appears in expansion~\Eref{I}{I}{11}. In this case we agree to say that \textit{the \Example{57}point at infinity is a pole of order~$n$ of~$f(x)$}. If, in particular, $\Abs{f(z)}$ remains below a finite bound from a certain value of~$\Abs{z}$ on, expansion~\Eref{I}{I}{11} will contain no positive power of~$x$; then \textit{the function~$f(x)$ is holomorphic at infinity}.

If, on the other hand, there is no integer~$n$ satisfying the stated condition, expansion~\Eref{I}{I}{11} will contain infinitely many terms with positive powers, and the point at infinity is called an \textit{essential singular point} of~$f(x)$.

By the \textit{residue of the function~$f(x)$ at the point~$\infty$} we mean the expression

\[
-B_1 = \frac{1}{2\pi i}\int_L f(z)\, dz,
\]
with the integral taken along the contour~$L$ in the \textit{negative} sense relative to the origin or, what amounts to the same thing, in the positive sense relative to the point~$\infty$. Note that \textit{this residue is zero if the product $z\,f(z)$ \Example{80}tends uniformly to zero as~$\smfrac{1}{z}$ tends to zero}, that is, if the inequality $\Abs{z\,f(z)} < \eps$, however small we choose~$\eps$, holds as soon as~$\Abs{z}$ exceeds a certain finite bound. Indeed, if we take as the contour~$L$ a circle centered at the origin with radius greater than this same bound, we find $\Abs{B_1} < \eps$, from which it follows that $B_1 = 0$.

\Paragraph{8.} Let~$f(z)$ be an analytic function that is single-valued in a given simply connected domain and has only a finite number of singular points there, $a_1$,~$a_2$, $\dots,~a_n$, and is also holomorphic on the contour~$C$ of that domain. Let us surround the points~$a$ with small closed curves, $c_1, c_2, \dots, c_n$, each outside the others but all inside~$C$, and join each of these curves to~$C$ by a cut. Reasoning as in \no\Sref{5} gives us
\[
\frac{1}{2\pi i} \int_C f(z)\, dz
  = \sum_1^n \frac{1}{2\pi i} \int_{c_\nu} f(z)\, dz,
\]
with all the contours traversed in the positive sense. Now the right-hand \Pg{15} side is equal to the sum of the residues of the function~$f(z)$ at its singular points inside the contour~$C$, and, denoting this sum, with Cauchy, by $\residuesum_C\bigl(f(z)\bigr)$, we can therefore write the preceding equality in the form
\[
\frac{1}{2\pi i} \int_C f(z)\, dz = \residuesum_C \bigl(f(z)\bigr).
\EqnTag{I}{I}{12}
\]
This is the formula on which the whole calculus of residues rests\footnotemark\footnotetext{In this general form, formula~\Eref{I}{I}{12} was established by Cauchy in his memoir of November~27, 1831, and published the same year in the \textit{Bulletin de Férussac} (cf.~the note on \Pgref{p.}{7}).}.

When the function~$f(z)$ is single-valued and holomorphic in the region outside the contour~$C$, the left-hand side of~\Eref{I}{I}{12} is equal to the residue of this function at the point~$\infty$ taken with a \textit{minus} sign, hence the following proposition:

\Theorem{I.I.5}{The sum of all the residues of an analytic function that is single-valued throughout the plane and has only a finite number of singular points is equal to zero.}

\par\addvspace{6pt plus 2pt}

Take, in particular, a function~$f(z)$ that is holomorphic throughout the plane and whose absolute value remains less than a certain finite quantity, whatever~$z$ may be, and consider the expression
\[
F(z) \equiv \frac{f(z)}{(z-x)(z-y)}\ \raisebox{0.3ex}{,},
\]
where $x$ and~$y$ are two distinct points chosen at random. Since $z\,F(z)$ tends uniformly to zero as~$\smfrac{1}{z}$ tends to zero, the residue of~$F(z)$ at infinity is zero by the remark on \Pgref{page}{14}. By virtue of the proposition above, the same is therefore true of the sum of the residues of~$F(z)$ at the points $x$ and~$y$, and since this sum is $\smfrac{f(x)-f(y)}{x-y}$, it follows that $f(x)=f(y)$. Thus \textit{the function~$f(z)$ reduces to a constant}\footnotemark\footnotetext{Cf.~\bsc{Cauchy}, \textit{Œuvres complètes}, series~I, vol.~VIII.\ 1844, pp.~366--375. In this note Cauchy also proves that a function~$f(z)$ holomorphic throughout the plane and satisfying $\Abs{\fnfrac{f(z)}{\Pow{z}{n}}} < M$ from a certain value of~$\Abs{z}$ on reduces to a polynomial of degree~$\leqq n$. Later (\textit{Ibid}.,\ vol.~XI, 1851, pp.~376--380), he derived from formula~\Eref{I}{I}{13} in the text the general expression for a single-valued function with only a finite number of singular points, and showed, in particular, that any function with no singularities other than poles reduces to a rational fraction.}.

\Pg{16} Returning to the hypotheses and notation adopted at the beginning of this numbered paragraph, let us now apply formula~\Eref{I}{I}{12} to the function
\[
\frac{f(z)}{z-x}\ \raisebox{0.3ex}{,},
\]
where $x$ is any point inside the contour~$C$ other than the points $a_1$,~$a_2$, $\dotsc,~a_n$. The residue of this function at the point~$x$ is equal to~$f(x)$. To find the residue at~$a_\nu$, write
\[
f(z) = G_\nu \left(\frac{1}{z - a_\nu}\right) + H_\nu(z - a_\nu),
\]
where $G_\nu$ denotes the fractional part and~$H_\nu$ the \Example{54}integral part of the expansion of~$f(z)$ in powers of~$z-a_\nu$. Since~$H_\nu$ is holomorphic at the point~$a_\nu$, we see first that at this point $\smfrac{f(z)}{z-x}$ has the same residue as the expression
\[
\Phi (z) \equiv \frac{1}{z-x} G_\nu \left(\frac{1}{z - a_\nu}\right).
\]
Now this expression has no singular points other than $z = x$ and~$z = a_\nu$, and since $z\,\Phi(z)$ tends uniformly to zero with~$\smfrac{1}{z}$, its residue at infinity is zero. By virtue of the proposition proved on \Pgref{page}{15}, the residue we seek is therefore equal to the residue of~$\Phi(z)$ at the point~$x$ taken with the \textit{minus} sign, that is, to $-G_\nu \left(\smfrac{1}{x - a_\nu}\right)$, and so formula~\Eref{I}{I}{12} gives us
\[
f(x) = \sum^n_1 G_\nu \left( \frac{1}{x - a_\nu} \right)
     + \frac{1}{2\pi i} \int_C \frac{f(z)}{z-x}\, dz,
\EqnTag{I}{I}{13}
\]
another fundamental formula of the calculus of residues, which Cauchy used continually in his research.

\Paragraph{9.} We must recall the fundamental principle of \Pg{17} analytic continuation, which we will use constantly in this work.

\Theorem{I.I.6}{If the functions $f_1(x)$ and~$f_2(x)$ are holomorphic in a connected region~$T$, and if the equality $f_1(x)=f_2(x)$ holds on an arbitrarily small curve segment~$\gamma$ inside~$T$, it holds at every point of that region\footnotemark\footnotetext{In a note by Cauchy dated February~17, 1845 (\textit{Œuvres}, series~I, vol.~IX, p.~39), we find the principle in question stated in these terms:

\par\addvspace{6pt plus 2pt}

\Theorem{I.I.7}{Suppose that two functions of~$x$ are always equal to each other for values of~$x$ very close to a given value. If we now let~$x$ vary by imperceptible steps, these two functions will still be equal as long as both remain continuous functions of~$x$ \emph{(that is, \emph{holomorphic}, in current terminology)}.}

\par\addvspace{6pt plus 2pt}

Cauchy had been led to this result, which he also states for functions of several variables, by generalizing a proposition established by Cellérier in a \textit{Note relative à la théorie des imaginaires}, which seems never to have been published (cf.~Cauchy's report, \textit{Œuvres}, series~I, vol.~VIII, 1844, pp.~160--162).

Cauchy, however, made no applications of his principle, and the credit for first bringing out the importance and fruitfulness of the notion of analytic continuation goes to Riemann and Weierstrass.}.}

Taking a point~$a$ on the segment~$\gamma$ as center, draw a circle~$C$ whose radius is the shortest distance from that point to the contour of the region~$T$. Inside this circle, Taylor's expansions represent the functions $f_1(x)$ and~$f_2(x)$ as follows:
\[
f_1(x) = \sum \Pow{A}{(1)}_\nu \Pow{(x-a)}{\nu}, \quad
f_2(x) = \sum \Pow{A}{(2)}_\nu \Pow{(x-a)}{\nu}.
\]
I say that these expansions are identical, that is, that $\Pow{A}{(1)}_\nu = \Pow{A}{(2)}_\nu$ for each index~$\nu$.

For suppose otherwise, and let~$n$ be the smallest integer for which the preceding equality fails. Writing $\Pow{A}{(1)}_\nu - \Pow{A}{(2)}_\nu = A_\nu$ for brevity, we would have
\[
f_1(x) - f_2(x)
  = \Pow{(x-a)}{n} \bigl[A_n + A_{n+1}(x-a) + \dots\bigr] \quad (A_n \neq 0),
\]
and could therefore find a positive number~$r$ small enough that this difference would not vanish at any point of the domain $0<\Abs{x-a}<r$. Now this is impossible, since the domain in question contains a portion of the segment~$\gamma$. \Pg{18}

We therefore have $f_1(x) = f_2(x)$ at every point of the circle~$C$. Now take an arbitrary point~$b$ inside~$C$: the same reasoning proves that this equality continues to hold in the circle centered at~$b$ and internally tangent to the contour of~$T$, and by continuing in this way we can obviously establish it for any point of the region~$T$.

\Paragraph{10.} In closing this chapter, we will prove a general theorem due to Weierstrass\footnote{ \textit{Monatsberichte der Akademie der Wissenschaften zu Berlin}, 1880.} that plays a very important role in the theory of functions:

\Theorem{I.I.8}{Let $u_1(x),~u_2(x),~\dotsc$ be an infinite sequence of analytic functions, holomorphic in a connected region~$T$ and on its contour~$C$, and suppose that the series
\[
F(x) = u_1(x) + u_2(x) + \dotsb + u_{\nu}(x) + \dotsb
\EqnTag{I}{I}{14}
\]
\Example{82}converges uniformly on~$C$\footnote{ This condition implies that, once we have fixed an arbitrarily small positive number~$\eps$, we can find an integer~$n$ such that
\[
\Abs{\sum^{n+p}_n u_{\nu}(x)} < \eps
\]
for every point of the contour~$C$ and every positive integer~$p$. Now we know, from a well-known property of analytic functions, that the greatest value the left-hand side of this inequality takes on the contour~$C$ is greater than its value at any point inside that contour. It follows that if the series~\Eref{I}{I}{14} is uniformly convergent on the contour~$C$, it is also uniformly convergent throughout the domain~$T$, including the contour.}; the sum~$F(x)$ of this series will represent an analytic function holomorphic in the domain~$T$, and the derivative of any order of this function is found by differentiating each term of the series to that same order and adding the results.}

\par\addvspace{6pt plus 2pt}

Formula~\Eref{I}{I}{6} gives us, for every point~$x$ inside~$C$ and for each index~$\nu$,
\[
u_{\nu}(x) = \frac{1}{2\pi i}\int_C\frac{u_{\nu}(z)}{z-x}\, dz,
\]
and since the integral of a uniformly convergent series is \Pg{19} equal to the sum of the integrals of each of its terms, we infer at once that series~\Eref{I}{I}{14} converges at the point~$x$ and that its sum is given by the equality
\[
F(x) = \frac{1}{2\pi i}\int_C\frac{F(z)}{z-x}\, dz,
\EqnTag{I}{I}{15}
\]
whose right-hand side does indeed represent an analytic function of the variable~$x$ that is holomorphic in the domain~$T$.

The second part of the theorem is proved in the same way, starting from formula~\Eref{I}{I}{7}, which gives us, for every point~$x$ inside~$C$,
\[
\Pow{u}{(n)}_{\nu}(x)
  = \frac{n!}{2\pi i} \int_C \frac{u_{\nu}(z)\, dz}{\Pow{(z-x)}{n+1}}.
\]
For from this we deduce the equality
\[
\sum^{\infty}_{\nu=1} \Pow{u}{(n)}_{\nu}(x)
  = \frac{n!}{2\pi i} \int_C \frac{F(z)\,dz}{\Pow{(z-x)}{n+1}},
\]
whose right-hand side, by~\Eref{I}{I}{15}, is indeed equal to~$\Pow{F}{(n)}(x)$.

One also readily sees that the series on the left-hand side of this last equality is uniformly convergent in any region lying inside the domain~$T$ and having no point in common with its contour.

\setcounter{footnote}{0}\PaperStart{3}{Chapter II. Various applications of the calculus of residues}
\PartTitle{\Pg{20}Chapter~II.}{Various applications of the calculus of residues}
\Sect{II-1}{I.}{Symmetric functions of the roots of an equation. Expansion of implicit functions.}{I. Symmetric functions of the roots of an equation. Expansion of implicit functions}

\Paragraph{11.} Let~$f(x)$ be an analytic function that is single-valued and has no singularities other than poles in a given domain~$T$, and is holomorphic and nonzero on the contour~$C$ of that domain.

The number of poles inside~$T$ is necessarily finite, for otherwise they would have at least one limit point belonging to~$T$, and that point would be a singular point of~$f(x)$ of a kind other than a pole. We will denote the poles in question by $b_1,~b_2, \dotsc,~b_\nu$, and their orders by $\beta_1,~\beta_2, \dotsc,~\beta_\nu$.

Similarly, we see that unless the function~$f(x)$ is identically zero, it can have only a finite number of zeros in~$T$, $a_1,~a_2, \dotsc,~a_\mu$; let $\alpha_1,~\alpha_2, \dotsc,~\alpha_\mu$ be their orders.

Consider the quotient~$\smfrac{f'(x)}{f(x)}$. It is obviously a holomorphic function at every point of~$T$ other than the points $a$ and~$b$. In the neighborhood of the point~$a_k$, we have\footnote{ We denote by~$\mathfrak{P}(t)$ a power series that converges in a certain neighborhood of the value $t=0$ and is, moreover, not the same in the various equalities above.}
\[
f(x) = A\Pow{(x-a_k)}{\alpha_k}\, \bigl[1 + (x-a_k)\mathfrak{P}(x-a_k)\bigr],
\]
where $A$~is a nonzero constant; it follows that
\[
\frac{f'(x)}{f(x)} = \frac{\alpha_k}{x-a_k} + \mathfrak{P}(x-a_k).
\]
\Pg{21} A similar calculation gives us, in the neighborhood of the point~$b_k$,
\[
\frac{f'(x)}{f(x)} = -\frac{\beta_k}{x-b_k} + \mathfrak{P}(x-b_k).
\]

Now let~$F(x)$ be any function holomorphic in~$T$ and on~$C$. By the equalities above, the residues of the expression $F(x)\smfrac{f'(x)}{f(x)}$ at the points $a_k$ and~$b_k$ are equal to $\alpha_k F(a_k)$ and $-\beta_k F(b_k)$, respectively, and formula~\Eref{I}{I}{12}, \Pgref{page}{15}, therefore lets us write the following result:
\[
  \sum_1^{\mu} \alpha_k F(a_k)
- \sum_1^{\nu} \beta_k  F(b_k)
= \frac{1}{2\pi i} \int_C F(x)\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{1}
\]

If, in particular, the function $f(x)$ is holomorphic in the domain~$T$ and has only simple zeros there, $x_1,~x_2, \dotsc,~x_m$, we have
\[
F(x_1) + F(x_2) + \dotsb + F(x_m)
= \frac{1}{2\pi i} \int_C F(x)\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{2}
\]
The formula will still hold, moreover, when~$f(x)$ has multiple zeros, if we agree, as we will from now on, to write each zero in the sequence $x_1,~x_2, \dotsc,~x_m$ as many times as its order indicates\footnote{Cauchy gave formula~\Eref{II}{I}{2} for the case where the contour~$C$ is a rectangle or can be reduced to one by a one-to-one transformation of the coordinates, in the \textit{Journal de l'École Polytechnique}, issue~XIX, 1823, p.~580. \textit{See} also \textit{Œuvres de Cauchy}, series~II, vol.~VI, 1826, pp.~401--421. But Cauchy's ideas on this subject seem to go back to a memoir entitled \textit{Sur la résolution des équations par le moyen des intégrales définies}, which he had presented to the Academy on November~22, 1819, but which was not published.}.

\Paragraph{12.} For $F(x) = 1$, formula~\Eref{II}{I}{1} reads
\[
\sum_1^\mu \alpha_k - \sum_1^{\nu} \beta_k
  = \frac{1}{2\pi i} \int_C \frac{f'(x)}{f(x)}\, dx.
\]
Let $R$ and~$\Phi$ be the absolute value and the \Example{2}argument of the function~$f(x)$, so \Pg{22} that $f(x) = R\,\Pow{e}{i \Phi}$; we then have
\[
\frac{f'(x)}{f(x)}\, dx = \frac{df(x)}{f(x)}
                        = \frac{dR}{R} + i\, d\Phi
                        = d\log R + i\, d\Phi,
\]
and consequently
\[
  \frac{1}{2\pi i} \int_C \frac{f'(x)}{f(x)}\, dx
= \frac{1}{2\pi i} \int_C d\log R + \frac{1}{2\pi} \int_C d\Phi.
\]
Now the first term in this sum is zero, since the function~$\log R$ is single-valued on~$C$, and the second term is equal to $\smfrac{\Delta\Phi}{2\pi}$, where $\Delta\Phi$ denotes the total increment of the argument~$\Phi$ as the point~$x$ traverses the contour~$C$ in the positive sense. We thus arrive at the following theorem, which plays an important role in analysis and can, moreover, be proved by elementary means:

\Theorem{II.I.1}{If a function~$f(x)$ is single-valued and has no singularities other than poles in a given domain~$T$, and is holomorphic and nonzero on its contour~$C$, the increment in the argument of this function as the point~$x$ traverses the contour~$C$ in the positive sense is equal to the product of~$2\pi$ and the difference between the number of its zeros and the number of its poles in~$T$, each zero and pole being counted as many times as its order indicates.}

\par\addvspace{6pt plus 2pt}

From this we deduce another theorem, which is also of great use in various problems in analysis:

\Theorem{II.I.2}{Let $f(x)$ and~$\varphi(x)$ be two functions, single-valued and holomorphic in a domain~$T$ and on its contour~$C$, and suppose further that~$f(x)$ does not vanish on~$C$; if the inequality
\[
\Abs{\frac{\varphi(x)}{f(x)}} < 1
\]
holds at every point of the contour~$C$, the functions $f(x)$~and $f(x) + \varphi(x)$ have the same number of zeros in the domain~$T$.}

\par\addvspace{6pt plus 2pt}

Indeed, let us write
\[
f(x) + \varphi(x) = f(x)\psi(x),
\]
\Pg{23} hence
\[
\psi(x) = 1 + \frac{\varphi(x)}{f(x)}.
\]
As the point~$x$ traverses the contour~$C$, the point whose \Example{1}affix is equal to~$\psi(x)$ traces a closed curve that, by virtue of the inequality above, lies inside the circle through the origin with center at the point $x = 1$. When the point~$x$ has returned to its starting point, the argument of~$\psi(x)$ will therefore resume its initial value and, consequently, the total increment in the argument of $f(x) + \varphi(x)$ will be the same as for the function~$f(x)$, from which the stated proposition follows.

\Paragraph{13.} Let us now prove this theorem:

\Theorem{II.I.3}{The zeros of an analytic function $f(x,t)$ of the variable~$x$, which depends on a parameter~$t$ and is continuous in both variables $x$ and~$t$, are themselves continuous functions of the parameter~$t$.}

\par\addvspace{6pt plus 2pt}

Let $t_0$ be a particular value of the parameter~$t$, $x_0$~a zero of $f(x, t_0)$, and $m$~the order of that zero [we assume that $f(x, t_0)$ is holomorphic in the neighborhood of the point~$x_0$]. We have to prove that, for values~$t$ close to~$t_0$, the function $f(x, t)$ has exactly $m$~zeros tending to~$x_0$ as~$t$ tends to~$t_0$.

With the point~$x_0$ as center, draw a circle of radius~$\eps$ small enough that the function $f(x, t_0)$ is holomorphic and nonzero for $0 < \Abs{x-x_0} \leqq \eps$. On this circle the absolute value $\Abs{f(x, t_0)}$ has a positive minimum, which we will denote by~$\eta$. Let us also choose a positive number~$\delta$ such that, for $\Abs{x-x_0} = \eps$, $\Abs{t-t_0} < \delta$, we have
\[
\Abs{f(x,t) - f(x,t_0)} < \eta
\]
and hence
\[
\Abs{\frac{f(x,t) -f(x,t_0)}{f(x, t_0)}} < 1,
\]
which is possible by virtue of the continuity of $f(x,t)$.

The proposition proved at the end of \no\Sref{12} now shows that, for $\Abs{t - t_0} < \delta$, the function $f(x, t)$ has as many zeros in the circle $\Abs{x - x_0} < \eps$ as the function $f(x, t_0)$, that is, \Pg{24} exactly $m$~zeros. And since this remains true however small~$\eps$ may be, provided we take the number~$\delta$ small enough at the same time, we see that these $m$~zeros do indeed tend to~$x_0$ as~$t$ tends to~$t_0$, as we claimed.

\Paragraph{14.} We can make this result considerably more precise when the function $f(x,t)$ is analytic in both variables $x$~and $t$. Simplifying the preceding notation a little, suppose that this function is holomorphic as long as the variables remain within the circles $\Abs{x} < r$, $\Abs{t} < \rho$\footnotemark\footnotetext{ According to Cauchy, this means that the function $f(x,t)$ remains continuous and has, with respect to each of the variables, a \emph{unique} derivative that is also continuous, for all values $x$, $t$ within the indicated circles. For a given value~$t$ of absolute value less than~$\rho$, $f(x, t)$ is therefore an analytic function of~$x$, holomorphic for $\Abs{x} <r$, and \emph{vice versa}. If $G$~and~$\Gamma$ are closed contours taken inside the circles $\Abs{x} =r$, $\Abs{t} =\rho$, we find, by applying formula~\Eref{I}{I}{6}, \Pgref{page}{8}, twice in succession,
\[
f(x,t) = \frac{1}{\Pow{(2\pi i)}{2}} \int_G \int_{\Gamma}
             \frac{f(\xi,\tau)\, d\xi\, d\tau}{(\xi- x)(\tau- t)},
\]
where $x$ and~$t$ are inside the contours $G$ and~$\Gamma$, respectively. From this equality we conclude that, in its domain of holomorphy, the function $f(x,t)$ has derivatives of every order and can be expanded in Taylor's series.}, and that the origin is a zero of order $m$ of $f(x,0)$.

Reasoning as above, we see first that we can find two positive numbers, $r'(< r)$ and $\rho'(<\rho)$, such that we have
\[
\Abs{f(x,0)} \geqq \eta\quad (>0) \quad \text{for}
\quad \Abs{x} =r'
\]
and also
\[
\Abs{\frac{f(x,t) - f(x,0)}{f(x,0)}} < 1 \quad\text{for}\quad
\Abs{x} = r',\quad \Abs{t} \leqq \rho'.
\EqnTag{II}{I}{3}
\]

It follows that, for $\Abs{t} \leqq \rho'$, the function $f(x,t)$ does not vanish on the circle $\Abs{x} = r'$ and has inside that circle $m$~zeros, $x_1,~x_2, \dotsc,~x_m$, which are continuous functions of~$t$ and vanish when~$t$ does.

Now let $F(x, t)$ be any analytic function of the variables $x$, $t$ that remains holomorphic for $\Abs{x} \leqq r'$, $\Abs{t} \leqq \rho'$. We \Pg{25} shall prove that \textit{the sum}
\[
F(t) \equiv F(x_1, t) + F(x_2, t) + \dotsb + F(x_m, t)
\]
\textit{is a holomorphic function of~$t$ in the circle} $\Abs{t} <\rho'$.

For a given value~$t$ of absolute value $\leqq \rho'$, $f(x,t)$ and $F(x,t)$ represent analytic functions of~$x$ that are holomorphic for $\Abs{x} \leqq r'$; moreover, $f(x,t)$ does not vanish on the circle $\Abs{x} = r'$. By formula~\Eref{II}{I}{2}, we therefore have the equality
\[
F(t) = \frac{1}{2\pi i} \int_G
           \Phi(x,t)\, dx \quad\text{for}\quad \Abs{t} \leqq \rho',
\EqnTag{II}{I}{4}
\]
where $G$ denotes the circle $\Abs{x} = r'$ and $\Phi(x,t)$ the expression
\[
\Phi(x,t) = F(x,t) \frac{f'_x(x,t)}{f(x,t)}.
\]

On the other hand, if~$x$ is the affix of any point of~$G$, this last expression defines an analytic function of~$t$ that is holomorphic for $\Abs{t} \leqq \rho'$, since under these conditions the denominator $f(x,t)$ is nonzero. By formula~\Eref{I}{I}{8}, \Pgref{page}{9}, we therefore have, for $\Abs{t} < \rho'$, with $\Gamma$~denoting the circle $\Abs{\tau} = \rho'$,
\[
\Phi(x,t) = \sum^{n-1}_0 \Pow{D}{(\nu)}_t \Phi(x,0) \frac{\Pow{t}{\nu}}{\nu!}
    + \frac{1}{2\pi i} \int_{\Gamma}
      \Pow{\left(\frac{t}{\tau}\right)}{n} \frac{\Phi(x,\tau)}{\tau-t}\, d\tau.
\EqnTag{II}{I}{5}
\]

Since the zeros $x_1,~x_2, \dotsc,~x_m$ of $f(x,t)$ coincide at the origin for $t = 0$, the derivatives $\Pow{D}{(\nu)}_t\Phi(x,0)$ are holomorphic functions of~$x$ for $0 < \Abs{x} \leqq r'$.

Substituting expression~\Eref{II}{I}{5} in equality~\Eref{II}{I}{4}, we find\footnote{ Notice that, under our hypotheses, the function $\Phi(x,t)$ is continuous for $\Abs{x} = r'$, $\Abs{t} = \rho'$, so there is no difficulty in carrying out the integrations in the last term of formula~\Eref{II}{I}{6}.}
\[
F(t) = \sum^{n-1}_0 A_\nu \Pow{t}{\nu}
     + \frac{1}{\Pow{(2\pi i)}{2}} \int_G \int_{\Gamma}
       \Pow{\left(\frac{t}{\tau}\right)}{n} \frac{\Phi(x,\tau)}{\tau-t}\,dx\, d\tau,
\EqnTag{II}{I}{6}
\]
where $A_{\nu}$ denotes \textit{the residue of $\smfrac{1}{\nu!}\Pow{D}{(\nu)}_t \Phi(x,0)$ at the origin}:
\[
A_{\nu} = \frac{1}{2\pi i}\int_G \frac{1}{\nu!} \Pow{D}{(\nu)}_t \Phi(x,0)\, dx.
\]
\Pg{26} Now the absolute value of the last term of~\Eref{II}{I}{6} is less than the quantity
\[
\frac{r'\rho'M}{\rho'- \Abs{t}}\, \Pow{\Abs{\frac{t}{\rho'}}}{n},
\EqnTag{II}{I}{7}
\]
where $M$ is the maximum of $\Abs{\Phi(x,\tau)}$ for $\Abs{x} = r'$, $\Abs{\tau} = \rho'$. This quantity vanishes for $n = \infty$, since we are assuming $\Abs{t} < \rho'$. We see, then, that \textit{the expression $F(t)$ is represented throughout the circle $\Abs{t} <\rho'$ by the expansion}
\[
F(t) = \sum^{\infty}_0 A_{\nu}\Pow{t}{\nu}.
\EqnTag{II}{I}{8}
\]
We have thus proved the proposition we set out to prove and at the same time found an \Example{49}upper bound~\Eref{II}{I}{7} for the error we make by stopping expansion~\Eref{II}{I}{8} after a given term.

Setting $F(x, t)\equiv \Pow{x}{k}$, where $k$~is a positive integer, we conclude from the proposition above that the sums
\[
S_k \equiv \Pow{x}{k}_1 + \Pow{x}{k}_2 + \dotsb + \Pow{x}{k}_m
\]
are analytic functions of~$t$, holomorphic for $\Abs{t} <\rho'$ and vanishing for $t = 0$. The same will therefore be true of the coefficients of the various powers of~$x$ in the expansion of the product
\[
(x-x_1) (x-x_2)\dotsm (x-x_m),
\]
since these coefficients are polynomials in $S_1,~S_2, \dotsc,~S_m$, and so we arrive at the following fundamental theorem:

\Theorem{II.I.4}{Let $f(x,t)$ be an analytic function of the two variables $x$, $t$, holomorphic as long as the absolute values of these variables remain below certain bounds. If the origin is a zero of order~$m$ of $f(x, 0)$, the equation
\[
f(x, t) = 0
\]
has exactly $m$~roots that tend to zero with~$t$. These roots satisfy an equation of degree~$m$,
\[
\Pow{x}{m} + f_1(t)\Pow{x}{m-1} + f_2(t)\Pow{x}{m-2} + \dotsb + f_m(t) = 0,
\]
\Pg{27} whose coefficients are analytic functions of~$t$, holomorphic in the neighborhood of the origin and zero for $t=0$\footnotemark\footnotetext{The main results of \nos\Sref{12}--\Sref{15} were established by Cauchy in his memoirs of~1831 (cf.~\textit{Bulletin de Férussac}, 1831, and \textit{Exercices d'Analyse}, vol.~II).

\par\addvspace{6pt plus 2pt}

Around 1860 Weierstrass rediscovered the theorem above---in a more general form, and with further developments---but did not publish his results until~1886, in the \textit{Abhandlungen aus der Functionenlehre}. Mr.~Poincaré, for his part, arrived independently at the same theorem in his thesis, \textit{Sur les propriétés des fonctions définies par les équations aux différences partielles}, 1879. \textit{See} also É.~\bsc{Picard}, \textit{Traité d'Analyse}, vol.~II, p.~243.

Cauchy also returned several times to the theory of \Example{36}implicit functions, with the aim of simplifying its principles. \textit{See}, for example, \textit{Œuvres}, series~I, vol.~IV, 1837, pp.~48--60, and vol.~V, 1840, pp.~180--198. The second of these notes contains (pp.~193--198) a proof that in some respects resembles Weierstrass's.}.}

\Paragraph{15.} Let us apply the preceding results to the case where
\[
f(x,t) = x - t\varpi(x), \quad F(x,t) = F(x),
\]
with the functions $\varpi(x)$ and~$F(x)$ holomorphic for $\Abs{x}<r$. Condition~\Eref{II}{I}{3} reads
\[
\Abs{\frac{t\varpi(x)}{x}} < 1\quad \text{for}\quad
  \Abs{x} = r'(<r), \qquad \Abs{t} \leqq \rho'.
\]
With the numbers $r'$ and~$\rho'$ satisfying these conditions, and since we now have $m = 1$, we can conclude from the results of \no\Sref{14} that, for $\Abs{t}\leqq\rho'$, the equation
\[
x - t\varpi(x) = 0
\]
has just one root,~$\overline{x}$, inside the circle $\Abs{x}=r'$. This root is a holomorphic function of~$t$ for $\Abs{t} < \rho'$ and vanishes for $t = 0$.

On the other hand, expanding the expression
\[
\Phi(x,t) \equiv F(x) \frac{1 - t\varpi'(x)}{x - t\varpi(x)}
\]
in powers of~$t$, we find that the coefficient of~$\Pow{t}{\nu}$ can be written
\[
F(x) \left\{ \frac{\Pow{[\varpi(x)]}{\nu}}{\Pow{x}{\nu+1}}
            -\frac{\Pow{[\varpi(x)]}{\nu-1}\varpi'(x)}{\Pow{x}{\nu}}\right\}
    \equiv -\frac{1}{\nu} F(x) D_x
           \left\{ \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu} \right\},
\]
or again
\[
-\frac{1}{\nu} D_x
    \left\{ F(x) \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu} \right\}
  + \frac{1}{\nu} F'(x) \Pow{\left[ \frac{\varpi(x)}{x} \right]}{\nu}.
\]
\Pg{28} We know that the coefficient of~$\Pow{t}{\nu}$ in the expansion of the function~$F(\overline{x})$ is equal to the residue of this expression at the origin. Now the residue of the first term is zero, since this term is the derivative of a single-valued function (\textit{see} \Pgref{p.}{13}); and, by equality~\Eref{I}{I}{7}, \Pgref{page}{9}, the residue of the second term is equal to the derivative
\[
\frac{1}{\nu!} \Pow{D}{(\nu-1)}_x
  \Bigl\{F'(x) \Pow{[\varpi(x)]}{\nu} \Bigr\},
\]
evaluated at $x=0$. Altogether, then, for $\Abs{t}<\rho'$ we have
\[
F(\overline{x})
  = F(0) + \sum^{\infty}_1 \Pow{D}{(\nu-1)}_x
      \Bigl\{F'(x) \Pow{[\varpi(x)]}{\nu}\Bigr\}_{x=0}\,
      \frac{\Pow{t}{\nu}}{\nu!},
\]
and in particular, for $F(x)=x$,
\[
\overline{x}
  = \sum^{\infty}_1 \Pow{D}{(\nu-1)}_x
      \Bigl\{\Pow{[\varpi(x)]}{\nu}\Bigr\}_{x=0}\,
      \frac{\Pow{t}{\nu}}{\nu!}.
\]
These are the celebrated expansions that Lagrange established.

\Paragraph{16.} To close this section, we will deduce an interesting result from formula~\Eref{II}{I}{1} by setting $F(x) = \log x$.

Let us take a circle~$C$ centered at the origin and of radius~$r$, and denote by $a_1,~a_2, \dotsc,~a_m$ the zeros and by $b_1,~b_2, \dotsc,~b_n$ the poles of the function~$f(x)$ inside this circle, each zero or pole appearing in these sequences as many times as its order indicates. For simplicity, let us also suppose $f(0)= 1$.

Since the origin is a \Example{58}critical point for~$\log x$, we will exclude it from our domain by drawing a small circle,~$c$, leaving the points $a$ and~$b$ outside; then, still avoiding those points, we will make a cut,~$L$, running from a point of~$c$ to the point $x = r$ on~$C$. We thus get a simply connected domain,~$T$, whose contour,~$S$, consists of the circles $C$ and~$c$ and the two edges of the cut~$L$, and in which the function~$\log x$ is single-valued and holomorphic. To make everything definite, let us also agree to choose, among the different \Example{5}branches of~$\log x$, the one that takes the real value~$\log r$ at the point $x = r$ on the \textit{upper} edge of the cut.

With that understood, if we set $F(x) = \log x$ and take~$S$ as the contour \Pg{29} of integration, formula~\Eref{II}{I}{1} gives us
\[
\log\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}
  = \frac{1}{2\pi i} \int_S \log x\frac{f'(x)}{f(x)}\, dx.
\EqnTag{II}{I}{9}
\]
Let us integrate \Example{45}by parts, starting from the point $x = r$ (on the upper edge of the cut~$L$); we have
\[
\int^x_r \log x \frac{f'(x)}{f(x)}\, dx
  = \log x\log f(x) - \log r\log f(r) - \int^x_r \frac{\log f(x)}{x}\, dx.
\]
When the point~$x$, after traversing the contour~$S$ in the positive sense, returns to the point $x = r$, $\log x$~resumes its initial value~$\log r$. As for the function $\log f(x)$, which can be written in the form $\log R + i\Phi$, where $R$ and~$\Phi$ are the absolute value and the argument of~$f(x)$, it follows from the theorem on \Pgref{page}{22} that under the same circumstances it will take the value $\log f(r) + 2\pi i(m-n)$, so that, on dividing by~$2\pi i$, the preceding equality becomes
\[
\frac{1}{2\pi i} \int_S \log x \frac{f'(x)}{f(x)}\, dx
  = (m-n) \log r - \frac{1}{2\pi i} \int_S \frac{\log f(x)}{x}\, dx.
\]

If we agree to choose for $\log f(x)$ the branch that vanishes at the origin, the function $\smfrac{\log f(x)}{x}$ will be holomorphic in the circle~$c$ and will take the same value at corresponding points on opposite edges of the cut~$L$. It follows that
\[
  \int_S\frac{\log f(x)}{x}\, dx
= \int_C\frac{\log f(x)}{x}\, dx
\equiv i\int^{2\pi}_0 \log f(r\,\Pow{e}{i\varphi})\, d\varphi,
\]
since the integral taken over~$c$ vanishes and the integrals along the two edges of $L$ cancel; equality~\Eref{II}{I}{9} therefore becomes
\[
\log\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}
  = (m-n)\log r - \frac{1}{2\pi} \int_0^{2\pi} \log f(r\,\Pow{e}{i\varphi})\, d\varphi,
\]
or, on equating the \Example{56}real parts of the two sides,
\[
\log\Abs{\frac{a_1 a_2 \dotsm a_m}{b_1 b_2 \dotsm b_n}}
  = (m-n)\log r - \frac{1}{2\pi} \int_0^{2\pi}
        \log \Abs{f(r\,\Pow{e}{i\varphi})} d\varphi.
\]
This result is the important theorem discovered by \Pg{30} Mr.~Jensen\footnote{\textit{Acta mathematica}, vol.~XXII. Mr.~Goursat was the first to connect this theorem with the calculus of residues (\textit{Bulletin des Sciences mathématiques}, October 1902). \textit{See} also a recent note by Mr.~Mittag-Leffler (\textit{Bulletin de la Société mathématique de France}, vol.~XXXII).}, a theorem that plays, in particular, a fundamental role in the theory of \Example{33}entire functions.

\Sect{II-2}{II.}{Some applications to meromorphic functions.}{II. Some applications to meromorphic functions}

\Paragraph{17.} Let~$f(z)$ be a \textit{\Example{38}meromorphic} function, that is, an analytic function that is single-valued throughout the plane and has no singularities at finite distance other than poles, and draw, with the origin as center, an infinite sequence of circles
\[
c_1,\quad c_2, \quad \dotsc,\quad c_{\nu}, \quad \dotsc,
\]
which pass through no pole of~$f(z)$ and whose radii
\[
r_1,\quad r_2, \quad \dotsc,\quad r_{\nu}, \quad \dotsc,
\]
increase indefinitely. Then, for each index~$\nu$, setting $z_\nu = r_\nu \Pow{e}{i\psi}$ for short, we have
\[
\residuesum_{c_\nu} \bigl(f(z)\bigr)
  = \frac{1}{2\pi i} \int_{c_\nu} f(z)\, dz
  = \frac{1}{2\pi}   \int^{2\pi}_{0} z_\nu f(z_\nu)\, d\psi.
\EqnTag{II}{II}{1}
\]

It may happen that this expression tends to a finite and definite limit as~$\nu$ increases indefinitely. If so, this limit will be called \textit{the \Example{69}integral residue of the function}~$f(z)$ (relative to the sequence $c_1,~c_2,~\dotsc$)\footnotemark\footnotetext{\textit{Cf.~Œuvres de Cauchy}, series~II, vol.~VII, 1827, pp.~291--323. In this remarkably precise article, Cauchy also gives a more general definition of the \textit{integral residue}, considering (p.~294), in place of the circles~$c_\nu$, any closed contour whose shape changes continually in such a way that its various points recede from the origin to infinity. He thus uses the geometric representation of complex numbers in all its generality, which is not without interest, given the date of that publication.}{} and denoted by $\residuesum\bigl(f(z)\bigr)$. We therefore have, by definition,
\[
\residuesum\bigl(f(z)\bigr) = \residuesum_{c_1}
  + \left(\residuesum_{c_2} - \residuesum_{c_1}\right)
  + \left(\residuesum_{c_3} - \residuesum_{c_2}\right) + \dotsb.
\EqnTag{II}{II}{2}
\]

\Pg{31} We can now readily deduce the following proposition from equality~\Eref{II}{II}{1}:

\Theorem{II.II.1}{If the condition
\[
\lim_{\nu=\infty} z_\nu f(z_\nu) = A
\EqnTag{II}{II}{3}
\]
holds uniformly for $0 \leqq \psi \leqq 2\pi$, the integral residue of the function~$f(z)$ is equal to~$A$.}

\par\addvspace{6pt plus 2pt}

Indeed, equality~\Eref{II}{II}{1} gives us
\[
\residuesum_{c_\nu} \bigl(f(z)\bigr) - A
  = \frac{1}{2\pi} \int_0^{2\pi} \bigl[z_\nu f(z_\nu) - A\bigr]\, d\psi,
\EqnTag{II}{II}{4}
\]
while by virtue of our hypothesis, however small~$\eps$ may be, we have $\Abs{z_\nu f(z_\nu) - A} < \eps$ as soon as~$\nu$ exceeds a certain bound. From that same point on we therefore also have
\[
\Abs{\,\residuesum_{c_\nu} \bigl(f(z)\bigr) - A} < \eps,
\]
which proves the stated proposition. This proposition still holds in the more general case in which the following conditions are satisfied:

\smallskip

\primo~\textit{$\Abs{z_\nu f(z_\nu)} < M$ for every index~$\nu$, where $M$~is a constant.}

\secundo~\textit{Condition~\Eref{II}{II}{3} holds uniformly on every portion of the interval $0 \leqq \psi \leqq 2\pi$ that contains none of the particular values $\psi_1,~\psi_2, \dotsc,~\psi_n$.}

\smallskip

Indeed, let $\eps$ and~$\eta$ denote two arbitrarily small positive numbers, and remove from the interval $0 \leqq \psi \leqq 2\pi$ the segments
\[
\psi_k - \eta < \psi < \psi_k + \eta \qquad (k = 1, 2, \dotsc, n),
\]
whose total length is at most~$2n\eta$. On the rest of the interval we have $\Abs{z_\nu f(z_\nu) - A} < \eps$ as soon as~$\nu$ exceeds a certain value~$\nu_0$. Hence the absolute value of the right-hand side of equality~\Eref{II}{II}{4} is less than the quantity
\[
\eps + 2n\eta\, \frac{M + \Abs{A}}{2\pi}
\]
as soon as $\nu > \nu_0$, and consequently tends to zero as~$\nu$ increases indefinitely.

\Pg{32} By a similar argument, we prove this other proposition, which we will also have occasion to use:

\Theorem{II.II.2}{If the absolute value of the product $z_\nu f(z_\nu)$ remains below a fixed quantity whatever~$\nu$ may be, and if the conditions
\[
\begin{aligned}
  \lim_{\nu=\infty} z_\nu f(z_\nu) &= A\qquad \mathrm{for} \\
  \lim_{\nu=\infty} z_\nu f(z_\nu) &= B\qquad \mathrm{for}
\end{aligned}
\qquad
\begin{aligned}
  \psi_0 +       \eps &< \psi < \psi_0 +  \pi - \eps, \\[1ex]
  \psi_0 + \pi + \eps &< \psi < \psi_0 + 2\pi - \eps
\end{aligned}
\]
hold uniformly on the indicated intervals, however small~$\eps$ may be, the integral residue of the function~$f(z)$ is equal to $\smfrac{1}{2}(A+B)$.}

\par\addvspace{6pt plus 2pt}

\Paragraph{18.} As a first application, let us find the values of the \textit{\Example{52}Bernoulli numbers}, that is, the numbers $B_1,~B_2,~\dotsc$ that appear in the expansion
\[
\frac{1}{\Pow{e}{z}-1} = \frac{1}{z} - \frac{1}{2}
  + \sum^{\infty}_1 \Pow{(-1)}{\nu-1} \frac{B_\nu}{(2\nu)!}\, \Pow{z}{2\nu-1}.
\EqnTag{II}{II}{5}
\]

The coefficient $\Pow{(-1)}{k-1}\smfrac{B_k}{(2k)!}$ represents the residue at the origin of the function
\[
f(z) \equiv \frac{1}{\Pow{z}{2k}}\, \frac{1}{\Pow{e}{z}-1}.
\]
The other poles of this meromorphic function are $\pm 2\pi i\nu$ ($\nu=1,~2,~\dotsc$), and the corresponding residues are $\Pow{(-1)}{k}\Pow{(2\pi\nu)}{-2k}$. Now, taking $r_\nu = (2\nu-1)\pi$, we readily see that the absolute value of expression~\Eref{II}{II}{5} remains less than a finite quantity on the circles~$c_{\nu}$\footnotemark\footnotetext{With each pole of the function $\varphi(z)\equiv\fnfrac{1}{\Pow{e}{z}-1}$ as center, draw a circle of arbitrarily small but fixed radius, and denote by~$T$ the region outside these circles. I say that $\Abs{\varphi(z)}$ is less than a finite number~$M$ at every point of~$T$. Indeed, let~$a$ be a positive number and set $z=\tau +it$; we obviously have $\Abs{\varphi(z)} < \fnfrac{1}{\Pow{e}{a}-1}$ for $\tau>a$, and $\Abs{\varphi(z)}<\fnfrac{1}{1-\Pow{e}{-a}}$ for $\tau<-a$. On the other hand, taking the periodicity of~$\varphi(z)$ into account, we find that $\Abs{\varphi(z)}$ has a finite maximum in the portion of~$T$ contained in the \Example{3}strip $-a\leqq\tau\leqq a$. We take for $M$ the largest of these three bounds.

When the number~$x$ is subject to the condition $0 \leqq x \leqq 1$, we prove in the same way that the absolute value of the function $\fnfrac{\Pow{e}{xz}}{\Pow{e}{z}-1}$ remains below a finite bound~$M'$ in the domain~$T$. Indeed, this absolute value is less than $\fnfrac{1}{1-\Pow{e}{-a}}$ for $\tau< -a$, less than~$\Pow{e}{a}\,M$ in the portion of~$T$ in the strip $-a\leqq\tau\leqq a$, and, finally, less than $\fnfrac{1}{1-\Pow{e}{-a}}$ for $\tau > a$, as follows from the identity
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}-1} = \frac{\Pow{e}{-z(1-x)}}{1-\Pow{e}{-z}}.
\]
We can therefore take $M'= \Pow{e}{a} M$.

Similar remarks apply to each of the functions
\[
\fsec z,\quad \cosec z,\quad \tang z,\quad \cot z,\quad
\frac{\Pow{e}{xz}}{\Pow{e}{z}+1}\quad (0 \leqq x \leqq 1),\dotsc,
\]
in the regions formed by excluding their poles with small circles.}, and it follows that the product $z_\nu f(z_\nu)$ tends \Pg{33} uniformly to zero for $0 \leqq \psi \leqq 2\pi$ as $\nu$~increases indefinitely. By \no\Sref{17}, the integral residue of the function~$f(z)$ is therefore zero, so the coefficient considered above is equal in magnitude and opposite in sign to the sum of the residues of~$f(z)$ at the poles $\pm 2\pi i\nu$, from which we deduce
\[
B_k = \frac{2(2k)!}{\Pow{(2\pi)}{2k}} \sum^{\infty}_1 \frac{1}{\Pow{\nu}{2k}}.
\EqnTag{II}{II}{6}
\]

By an entirely similar argument we find, for the \textit{\Example{53}Euler numbers} appearing in the equality
\[
\fsec z = \sum^{\infty}_0
  \frac{E_\nu}{(2\nu)!}\, \Pow{z}{2\nu}\qquad (E_0 = 1),
\EqnTag{II}{II}{7}
\]
the expression
\[
E_k = 2(2k)!\, \Pow{\left(\frac{2}{\pi}\right)}{2k+1}
        \sum^{\infty}_{\nu=0} \frac{\Pow{(-1)}{\nu}}{\Pow{(2\nu+1)}{2k+1}}
        \quad (k = 0, 1, \dotsc).
\EqnTag{II}{II}{8}
\]

Let us now find the coefficients $\varphi_\nu(x)$ of the expansion
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}-1}
  = \frac{1}{z} + \sum^{\infty}_1 \frac{\varphi_\nu(x)}{\nu!}\, \Pow{z}{\nu-1}.
\EqnTag{II}{II}{9}
\]
Multiplying~\Eref{II}{II}{5} by the series that defines~$\Pow{e}{xz}$, we get
\[
\varphi_\nu(x)
  = \Pow{x}{\nu} - \frac{\nu}{2} \Pow{x}{\nu-1}
          + C_\nu^{(2)} B_1 \Pow{x}{\nu-2}
          - C_\nu^{(4)} B_2 \Pow{x}{\nu-4}
          + C_\nu^{(6)} B_3 \Pow{x}{\nu-6} - \dotsb,
\]
\Pg{34} where the letters~$C$ denote the binomial coefficients. But we will find another expression for these polynomials by observing that~$\smfrac{\varphi_n(x)}{n!}$ represents the residue at the origin of the function
\[
f(z) \equiv \frac{1}{\Pow{z}{n}}\, \frac{\Pow{e}{xz}}{\Pow{e}{z}-1}.
\EqnTag{II}{II}{10}
\]

First let $n > 1$, and suppose that the variable~$x$ is real and lies in the interval $0 \leqq x \leqq 1$. By the remark above, the product $z_\nu f(z_\nu)$ will tend uniformly to zero for $0\leqq\psi\leqq 2\pi$ as $\nu$~increases indefinitely, still taking $r_\nu = (2\nu -1)\pi$. The integral residue of the function~$f(z)$ is therefore equal to zero, and after a few easy simplifications we deduce, for $k = 1,~2,~\dotsc$,
\[
\left\{
\begin{aligned}
\varphi_{2k}(x)
&= \phantom{1+{}}
   \Pow{(-1)}{k+1}\, 2(2k)!\,   \sum^{\infty}_{\nu=1}
       \dfrac{\cos2\nu\pi x}{\Pow{(2\nu\pi)}{2k}}
   \equiv \overline{\varphi}_{2k}(x), \\
\varphi_{2k+1}(x)
&= \Pow{(-1)}{k+1}\, 2(2k+1)!\, \sum^{\infty}_{\nu=1}
       \dfrac{\sin2\nu\pi x}{\Pow{(2\nu\pi)}{2k+1}}
   \equiv \overline{\varphi}_{2k+1}(x),
\end{aligned}
\right.
\EqnTag{II}{II}{11}
\]
formulas valid as long as $0\leqq x\leqq 1$. For later applications, we will denote by $\overline{\varphi}_{2k}(x)$, $\overline{\varphi}_{2k+1}(x)$ the periodic functions of period~$1$ appearing on the right-hand sides of these formulas.

When $n=1$, the integral residue of the function~\Eref{II}{II}{10} is still equal to zero, provided that~$x$ stays in the interval $0<x<1$, \textit{with the endpoints excluded}. This follows from the results on \Pgref{page}{31} if we note, on the one hand, that the absolute value of the product
\[
zf(z)\equiv\frac{\Pow{e}{xz}}{\Pow{e}{z}-1}
\EqnTag{II}{II}{12}
\]
remains below a finite bound on the circles~$c_\nu$, according to the note on \Pgref{page}{32}, and, on the other hand, that this product tends uniformly to zero as $z$~recedes from the origin to infinity while remaining inside one of the angles
\[
-\frac{\pi}{2} + \eps < \psi <  \frac{\pi}{2}-\eps,\quad
 \frac{\pi}{2} + \eps < \psi < \frac{3\pi}{2}-\eps,
\]
where $\eps$ is a positive number as small as one pleases.

\Pg{35} Then, for $0<x<1$, we have
\[
\varphi_1(x) \equiv x - \frac{1}{2}
             = -\sum^{\infty}_1 \frac{\sin 2\nu\pi x}{\nu \pi}.
\EqnTag{II}{II}{13}
\]
We will denote by~$\overline{\varphi}_1(x)$ the periodic function
\[
\overline\varphi_1(x) = -\sum^{\infty}_1 \frac{\sin2\nu\pi x}{\nu \pi},
\EqnTag{II}{II}{14}
\]
which coincides with $x - \nu - \smfrac{1}{2}$ for $\nu< x <\nu+1$.

For any positive integer~$m$ and for $0< x < 1$, we have
\[
\sum^{\infty}_m \frac{\sin 2\nu\pi x}{\nu\pi}
  = -\frac{1}{2\pi i} \int_{c_m} \frac{\Pow{e}{xz}}{\Pow{e}{z}-1}\, \frac{dz}{z}.
\EqnTag{II}{II}{15}
\]
Since, according to the note on \Pgref{page}{32}, the absolute value of expression~\Eref{II}{II}{12} remains less than the finite quantity~$M'$ on the circles~$c_{\nu}$, and since, moreover, the sum~\Eref{II}{II}{15} has period~$1$ and vanishes at integer values of~$x$, we can conclude that \textit{the absolute value of the sum~\Eref{II}{II}{15} remains less than the quantity~$M'$ for all real values of~$x$, whatever the positive integer~$m$ may be}. On the other hand, we can deduce from equality~\Eref{II}{II}{15} the well-known fact that \textit{series~\Eref{II}{II}{14} converges uniformly in the interval $\eps\leqq x\leqq 1-\eps$, however small the positive number~$\eps$ may be}.

We use the name \textit{Bernoulli \Example{63}polynomials} for the polynomials~$P$ defined by the equalities
\begin{align*}
P_{2k}(x)   &= \varphi_{2k}(x) + \Pow{(-1)}{k}B_k, \\
P_{2k+1}(x) &= \varphi_{2k+1}(x).
\end{align*}

Following the notation adopted above, we will denote by $\overline{P}_{2k}(x)$, $\overline{P}_{2k+1}(x)$ the periodic functions of period~$1$ that coincide with these polynomials, respectively, on the interval $0\leqq x\leqq 1$.

Since we will often have to deal with the polynomials $\varphi$ and~$P$ in the rest of this work, we will point out here a few of their important properties that follow at once from our formulas.

\Pg{36} Comparing equality~\Eref{II}{II}{9} with the one we get by differentiating it with respect to~$x$, we find the relations
\[
\varphi'_{\nu+1}(x) = (\nu+1) \varphi_\nu(x)\quad (\nu=1, 2, \dotsc),
\EqnTag{II}{II}{16}
\]
which we could also deduce from formulas~\Eref{II}{II}{11}. From the latter we conclude at once that
\[
\varphi_{2k}(1-x)   =  \varphi_{2k}(x),\qquad
\varphi_{2k+1}(1-x) = -\varphi_{2k+1}(x),
\]
then that
\[
\varphi_{2k+1}(0) = \varphi_{2k+1}\left(\smfrac{1}{2}\right)
                  = \varphi_{2k+1}(1) = 0,
\]
and, taking equality~\Eref{II}{II}{6} into account, that
\[
\varphi_{2k}(0) = \varphi_{2k}(1) = \Pow{(-1)}{k+1}B_k,\qquad
\varphi_{2k}\left(\smfrac{1}{2}\right) = \Pow{(-1)}{k} B'_k,
\EqnTag{II}{II}{17}
\]
where

\[
B'_k = \frac{2(2k)!}{\Pow{(2\pi)}{2k}}
           \sum^{\infty}_{\nu=1} \frac{\Pow{(-1)}{\nu+1}}{\Pow{\nu}{2k}}
     = \left(1 - \frac{1}{\Pow{2}{2k-1}}\right)B_k.
\]

Since the greatest absolute value of $\overline\varphi_{2k}(x)$ is equal to~$B_k$, by~\Eref{II}{II}{11}, we see that \textit{the polynomial~$P_{2k}(x)$ vanishes for $x = 0$ and for $x= 1$, and in the interval between these values keeps a constant sign, namely that of~$\Pow{(-1)}{k}$}. Let us also note the equality
\[
\int^1_0 P_{2k}(x)\, dx = \Pow{(-1)}{k} B_k,
\EqnTag{II}{II}{18}
\]
which we can verify at once by integrating the first of formulas~\Eref{II}{II}{11}.

Let us also consider, with Hermite\footnote{\textit{Journal de Crelle}, vol.~116, p.~144.}, the polynomials~$\chi(x)$ that appear in the expansion
\[
\frac{\Pow{e}{xz}}{\Pow{e}{z}  +1}
  = \sum^{\infty}_0 \frac{\chi_\nu(x)}{\nu!}\, \Pow{z}{\nu}
        \qquad \left[\chi_0(x) \equiv \smfrac{1}{2}\right].
\EqnTag{II}{II}{19}
\]

\Pg{37} An argument similar to the preceding one leads to the equalities
\begin{flalign*}
\EqnTag{II}{II}{20}
&\left\{
\begin{aligned}
\chi_{2k}(x)
&= \phantom{{}+1^{+1}} \Pow{(-1)}{k}\, 2(2k)!\,
   \sum^{\infty}_{\nu=0} \frac{\sin(2\nu+1)\pi x}{\Pow{[(2\nu +1)\pi]}{2k+1}}
   \equiv \overline\chi_{2k}(x) \\[1ex]
\chi_{2k+1} (x)
&= \Pow{(-1)}{k+1}\, 2(2k+1)!\,
   \sum^{\infty}_{\nu=0} \frac{\cos(2\nu+1)\pi x}{\Pow{[(2\nu +1)\pi]}{2k+2}}
   \equiv \overline\chi_{2k+1}(x)
\end{aligned}
\quad
\begin{aligned}
  & (k=1, 2, \dotsc),\vphantom{\Bigg|} \\[1ex]
  & (k=0, 1, \dotsc),\vphantom{\Bigg|}
\end{aligned}
\right.
\end{flalign*}
which hold for $0\leq x \leq 1$. The expressions on the right-hand sides, which we will denote by $\overline\chi_{2k}(x)$, $\overline\chi_{2k+1}(x)$, have period~$2$ and change sign when the variable~$x$ is increased by half a period, that is, by one.

Similarly, we will denote by~$\overline{\chi}_{0}(x)$ the periodic function

\[
\overline{\chi}_{0} (x)
  = 2\sum^{\infty}_{0} \frac{\sin(2\nu+1)\pi x}{(2\nu +1)\pi},
\EqnTag{II}{II}{21}
\]
whose value is equal to~$\smfrac{1}{2}$ for $2\nu < x < 2\nu+1$ and to~$-\smfrac{1}{2}$ for $2\nu+1 < x < 2\nu+2$, where $\nu$~is any integer. As for the convergence of the series on the right-hand side of equality~\Eref{II}{II}{21}, we can repeat word for word what was said about series~\Eref{II}{II}{14}.

From equalities \Eref{II}{II}{19} and~\Eref{II}{II}{20} we deduce the relations
\begin{gather*}
\chi'_{\nu+1}(x) = (\nu + 1) \chi_\nu(x)\qquad (\nu=0, 1, 2, \dotsc), \\
\chi_{2k}(1-x)   =  \chi_{2k}(x),\qquad
\chi_{2k+1}(1-x) = -\chi_{2k+1}(x), \\
\chi_{2k}(0) = \chi_{2k}(1) = 0,\qquad
\chi_{2k+1}\left(\smfrac{1}{2}\right) = 0,
\EqnTag{II}{II}{22}
\end{gather*}
and finally, taking equality~\Eref{II}{II}{8} into account,
\[
\chi_{2k}\left(\smfrac{1}{2}\right) = \frac{\Pow{(-1)}{k}}{2} \frac{E_k}{\Pow{4}{k}}.
\EqnTag{II}{II}{23}
\]

\Paragraph{19.} Using the considerations in \no\Sref{17}, we can in certain cases decompose a meromorphic function into rational fractions\footnote{Cf.~\textit{Œuvres de Cauchy}, series~II, vol.~VII, 1827, pp.~324--344, and series~I, vol.~VIII, 1844, pp.~378--385.}.

Suppose, for example, that we can choose the \Pg{38} circles~$c_\nu$ so that, with $z_\nu = r_\nu \Pow{e}{i\psi}$ as before, the absolute value $\Abs{f(z_\nu)}$ remains below a finite bound whatever $\psi$ and~$\nu$ may be, and that, on the other hand, the equality
\[
\lim_{\nu=\infty} f(z_\nu) = A
\]
holds uniformly on the interval $0\leqq \psi\leqq 2\pi$ or, more generally, on every portion of that interval that contains none of the particular values $\psi_1,~\psi_2, \dotsc,~\psi_n$. Then, whatever~$x$ may be, the same will hold for the equality
\[
\lim_{\nu=\infty} z_\nu\, \frac{f(z_\nu)}{z_\nu - x} = A,
\]
and we deduce from the theorem on \Pgref{page}{31} that
\[
\residuesum \left(\frac{f(z)}{z-x}\right) = A.
\]

Now the residue of $\smfrac{f(z)}{z-x}$ at the point $z = x$ is equal to~$f(x)$, so we can write the preceding result in the form
\[
f(x) = A + \residuesum \frac{\bigl(f(z)\bigr)}{x-z},
\EqnTag{II}{II}{24}
\]
where the sum $\residuesum$ now includes only the residues of~$\smfrac{f(z)}{x-z}$ at the poles of~$f(z)$\footnotemark\footnotetext{Following Cauchy's example, we will from now on use the notations $\residuesum \varphi(z)\bigl(f(z)\bigr)$ and $\residuesum \smfrac{\varphi(z)}{\bigl(f(z)\bigr)}$ for the sums of the residues of the expressions $\varphi(z)f(z)$ and $\smfrac{\varphi(z)}{f(z)}$ at the singular points of the functions $f(z)$ and~$\smash[t]{\smfrac{1}{f(z)}}$, respectively.}.

If we suppose that the conditions
\[
\begin{alignedat}{3}
  \lim_{\nu=\infty} f(z_\nu) &= A        &&\text{for}
  &&\phantom{\pi+{}}\psi_0 + \eps < \psi < \psi_0 +  \pi - \eps \\
  \lim_{\nu=\infty} f(z_\nu) &= B \qquad &&\text{for}\qquad
  &&          \psi_0 + \pi + \eps < \psi < \psi_0 + 2\pi - \eps
\end{alignedat}
\]
hold uniformly on the indicated intervals, however small~$\eps$ may be, and if $\Abs{f(z)}$ also remains below a finite bound on the circles~$c_\nu$, we find, by the same reasoning as \Pg{39} above, using the last theorem of \no\Sref{17},
\[
f(x) = \smfrac{1}{2}(A+B) + \residuesum \frac{\bigl(f(z)\bigr)}{x-z}.
\EqnTag{II}{II}{25}
\]

Consider also the case where~$f(z)$ is an \textit{odd} function such that the quotient $\smfrac{f(z_\nu)}{z_\nu}$ tends uniformly to zero for $0\leqq \psi\leqq 2\pi$ as $\nu$~increases indefinitely. I say that the integral residue of $\smfrac{f(z)}{z-x}$ is zero, so that we can apply formula~\Eref{II}{II}{24} with $A = 0$. Indeed, we have
\[
\residuesum_{c_\nu}\left(\frac{f(z)}{z-x}\right)
  = \frac{1}{2\pi} \int^{2\pi}_0 \frac{z_\nu f(z_\nu)}{z_\nu - x}\, d\psi
  = \frac{x}{\pi}  \int^{\pi}_0  \frac{z_\nu f(z_\nu)}
                                      {\Pow{z}{2}_\nu - \Pow{x}{2}}\, d\psi,
\]
and under the stated condition this last expression obviously has a limit of~$0$ as $\nu$~tends to infinity.

If~$f(z)$ has only simple poles, $a_1,~a_2, \dotsc,~a_\nu,~\dotsc$, we have
\[
\residuesum \frac{\bigl(f(z)\bigr)}{x-z}
  = \sum^{\infty}_1 \frac{A_\nu}{x - a_\nu},
\]
where $A_\nu$ is the residue of~$f(z)$ at the pole~$a_\nu$. But it is important to note that the terms in this series must be collected into groups as indicated by equality~\Eref{II}{II}{2}, that is, by placing in the same group the terms arising from the poles between two consecutive circles in the sequence $c_1,~c_2,~\dotsc$.

\Paragraph{20.} Let us apply the preceding considerations to the function
\[
f(z) = \pi\cot\pi z \equiv \frac{D_z \sin \pi z}{\sin\pi z}.
\]

The function $\sin\pi z$ has simple zeros at the points $z = 0$,~$\pm1, \pm 2,~\dotsc$, so by \no\Sref{11} these same points will be simple poles of~$f(z)$ with residue~$1$. Moreover, the function~$f(z)$ is odd, and by the note on \Pgref{page}{32}, its absolute value will remain below a finite bound on the circles~$c_\nu$ if we take $r_\nu = \nu - \smfrac{1}{2}$.

We can therefore apply formula~\Eref{II}{II}{24} with $A = 0$, and \Pg{40} we thus find the familiar formula
\[
\pi \cot \pi x
  = \frac{1}{x} + \sum^{\infty}_{\nu = 1}
        \left(\frac{1}{x - \nu} + \frac{1}{x + \nu}\right)
  = \frac{1}{x} + 2x \sum^{\infty}_1 \frac{1}{\Pow{x}{2} - \Pow{\nu}{2}}.
\]

Next, let
\[
f(z) = \frac{\Pow{e}{az}}{\Pow{e}{z} -1}\qquad (0<a<1).
\]

Taking $r_\nu = (2\nu-1)\pi$, we know from \Pgref{page}{34} that the absolute value $\Abs{f(z_{\nu})}$ remains below a finite bound on the circles~$c_\nu$, and that the equality $\lim\limits_{\nu=\infty} f(z_{\nu}) = 0$ holds uniformly for
\begin{align*}
-\smfrac{\pi}{2} + \eps &< \psi < \smfrac{\pi}{2}  - \eps \\
\intertext{and for}
 \smfrac{\pi}{2} + \eps &< \psi < \smfrac{3\pi}{2} - \eps,
\end{align*}
however small~$\eps$ may be. We therefore have equality~\Eref{II}{II}{24} with $A= 0$, which gives
\[
\frac{\Pow{e}{ax}}{\Pow{e}{x} - 1}
  = \lim_{n=\infty}\sum^{+n}_{-n} \frac{\Pow{e}{2\pi i\nu a}}{x - 2\pi i\nu}
    \quad (0<a<1).
\]

If $a = 0$, we have
\[
\lim_{\nu=\infty} f(z_{\nu}) = -1\qquad \text{for}\qquad
\smfrac{\pi}{2} + \eps < \psi < \smfrac{3\pi}{2} - \eps,
\]
the other conditions being the same as above. In this case we must therefore apply equality~\Eref{II}{II}{25} with $A = 0$, $B =-1$, and we thus find
\[
\frac{1}{\Pow{e}{x} - 1}
  = -\frac{1}{2} + \frac{1}{x}
  + 2x\sum^{\infty}_1 \frac{1}{\Pow{x}{2} + 4\Pow{\pi}{2}\Pow{\nu}{2}}.
\]

As a final application, let us set out, still following Cauchy, to decompose the entire function
\[
F(z) = \sin z - az\cos z,
\]
where $a$~denotes a constant, into a product of \Example{31}primary factors.

To this end, let us write~$F(z)$ in the form
\[
F(z) = -az\cos z \left(1 - \frac{\tang z}{az}\right),
\]
\Pg{41} and draw, with the origin as center, circles~$c_\nu$ of radii $\nu\pi$ ($\nu = 1,~2,~\dotsc$). As soon as $\nu$~exceeds a certain value~$\nu_0$, we have (\textit{Cf}.~the note on \Pgref{page}{32})
\[
\Abs{\frac{\tang z}{az}} < 1\quad \text{on}\quad c_\nu,
\]
and it follows, by the theorem on \Pgref{page}{22}, that the function~$F(z)$ has as many zeros inside the circle~$c_\nu$ as the function $z\cos z$, that is, $2\nu + 1$ zeros. Thus, besides the origin, which is a simple zero if we suppose $a\neq 1$, $F(z)$ has infinitely many other zeros, occurring in pairs of equal magnitude and opposite sign, which we will denote by $\pm\lambda_1,~\pm\lambda_2, \dotsc,~\pm\lambda_\nu,~\dotsc$. Moreover, for $\nu > \nu_0$, the zeros~$\pm\lambda_{\nu}$ will lie between the circles $c_{\nu-1}$ and~$c_{\nu}$.

With that settled, let us form the \Example{20}logarithmic derivative of~$F(z)$:
\[
\frac{F'(z)}{F(z)} = \frac{(1-a)\cos z + az\sin z}{\sin z - az\cos z}
  = \frac{\vphantom{\bigg|}\smfrac{1-a}{az} + \tang z}
         {\vphantom{\bigg|}\smfrac{\tang z}{az} - 1}.
\]

This last expression shows that the absolute value of $\smfrac{F'(z)}{F(z)}$ remains less than a finite quantity on the circles~$c_{\nu}$, at least for $\nu>\nu_0$, and since the quotient is also an odd function of~$z$, the results established in \no\Sref{19} let us write
\[
\frac{F'(x)}{F(x)}
  = \frac{1}{x} + \sum^{\infty}_{1}
        \left(\frac{1}{x - \lambda_\nu} + \frac{1}{x + \lambda_\nu}\right).
\]

Integrating this equality and noting that $F'(0) = 1-a$, we deduce the expression we sought:
\[
\sin x - ax\cos x
  = (1-a)x \prod^{\infty}_1 \left(
    1 - \frac{\Pow{x}{2}}{\Pow{\lambda}{2}_\nu}
  \right).
\]

\Paragraph{21.} If the preceding considerations do not apply to the given function~$f(z)$, it will sometimes be possible to find a rational or meromorphic function~$\chi(z)$ that reduces to one for $z = 1$ and is such that the conditions stated in \no\Sref{19} are satisfied \Pg{42} by the product $f(z)\chi\left(\smfrac{z}{x}\right)$, whatever~$x$ may be\footnotemark\footnotetext{Cauchy made this remark (\textit{Œuvres}, series~I, vol.~VIII, pp.~114, 381), though he made little use of it. On the subject we are dealing with here, \textit{see} \bsc{Hermite}, \textit{Cours d'Analyse}, 4th~edition, 10th~lecture; \bsc{Picard}, \textit{Traité d'Analyse}, vol.~II, chapter~VI; \bsc{Borel}, \textit{Leçons sur les fonctions méromorphes}, chapter~IV.}. The integral residue of the expression
\[
\frac{f(z)\,\chi\!\left(\smfrac{z}{x}\right)}{z-x}
\EqnTag{II}{II}{26}
\]
will then have a finite value that in general depends on~$x$, say $\varphi(x)$, and since the residue of this expression at the point $z=x$ is equal to~$f(x)$, we deduce
\[
f(x) = \varphi(x) + \residuesum
         \frac{\Bigl(f(z)\,\chi\bigl(\smfrac{z}{x}\bigr)\Bigr)}{x-z}.
\EqnTag{II}{II}{27}
\]

Suppose, for example, that we can choose the circles~$c_\nu$ so that the equality
\[
\lim_{\nu=\infty} \frac{f(z_\nu)}{\Pow{z}{p}_\nu} = 0,
\]
where $p$ denotes a positive integer, holds uniformly for
\[
0\leqq \psi\leqq 2\pi.
\]

In this case we need only take $\chi(z) = \Pow{z}{-p}$, for expression~\Eref{II}{II}{26} then becomes
\[
\frac{f(z)}{\Pow{z}{p}}\, \frac{\Pow{x}{p}}{z-x},
\]
and by virtue of our hypothesis its integral residue is therefore zero, whatever~$x$ may be. Hence equality~\Eref{II}{II}{27} gives us
\[
f(x) = \residuesum \frac{\Pow{x}{p}}{x-z} \left(\frac{f(z)}{\Pow{z}{p}}\right).
\]

Suppose in particular that the poles $a_1,~a_2,~\dotsc$ of~$f(z)$ are all simple and distinct from the origin, and let~$A_\nu$ be the residue at the pole~$a_\nu$. In this case, the residue of the expression
\[
\frac{\Pow{x}{p}}{x-z}\, \frac{f(z)}{\Pow{z}{p}}
  \equiv f(z) \left(\frac{1}{x-z} + \frac{1}{z} + \frac{x}{\Pow{z}{2}}
      + \dotsb + \frac{\Pow{x}{p-1}}{\Pow{z}{p}}\right)
\]
\Pg{43} at the pole~$a_\nu$ is equal to
\[
\frac{A_\nu}{x - a_\nu} \Pow{\left(\frac{x}{a_\nu}\right)}{p}
\equiv A_\nu \left(\frac{1}{x - a_\nu} + \frac{1}{a_\nu}
                 + \frac{x}{\Pow{a}{2}_\nu} + \dotsb
                 + \frac{\Pow{x}{p-1}}{\Pow{a}{p}_\nu}\right),
\]
while its residue at the origin is, by equality~\Eref{I}{I}{7}, \Pgref{page}{9},
\[
f(0) + f'(0)x + \dotsb + \Pow{f}{(p-1)}(0)\frac{\Pow{x}{p-1}}{(p-1)!},
\]
so that the function~$f(x)$ is represented by the expression
\[
f(x) = f(0) + f'(0)x + \dotsb + \Pow{f}{(p-1)}(0)\frac{\Pow{x}{p-1}}{(p-1)!}
     + \sum^{\infty}_1 \frac{A_\nu}{x - a_\nu}
       \Pow{\left(\frac{x}{a_\nu}\right)}{p}.
\]

In this last sum, we must again group the terms as we explained above.

\Sect{II-3}{III.}{Evaluation of some definite integrals.}{III. Evaluation of some definite integrals}

\Paragraph{22.} The calculus of residues is the natural source of definite integrals, and Cauchy drew from it general methods that gave him all the integrals previously found and a multitude of new ones\footnotemark\footnotetext{Besides the memoir of~1814 already cited, see in particular the \textit{Journal de l'École Polytechnique}, issue~XIX, 1823, pp.~571--592; \textit{Œuvres de Cauchy}, series~II, vol.~VI, 1826, pp.~256--285; and, above all, the work entitled \textit{Mémoire sur les intégrales définies, prises entre des limites imaginaires} (1825), of which Mr.~Stäckel has just published a German translation.}. We must confine ourselves here to recalling briefly the most important of these methods, illustrating them with a few characteristic examples.

We begin by deriving from the familiar formula
\[
\int^{\infty}_0 \Pow{e}{-\Pow{z}{2}}\, dz = \smfrac{\sqrt{\pi}}{2}
\EqnTag{II}{III}{1}
\]
a few results that we will use later.

Set $z = \rho\,\Pow{e}{i\psi}$, and consider the integral $\dint \Pow{e}{-\Pow{z}{2}}\,dz$ taken over the contour of the sector formed by the positive real axis, the ray \Pg{44} of argument $\psi=\smfrac{\pi}{4}$, and the arc~$S$ of the circle $\Abs{z} = R$ between these two straight lines. The value of this integral is zero, however large~$R$ may be, since the function~$\Pow{e}{-\Pow{z}{2}}$ is holomorphic everywhere. Now I say that \textit{the integral taken along the arc~$S$ vanishes as $R$~increases indefinitely}. Indeed, the absolute value of this integral is less than
\[
\int^{\fnfrac{\pi}{4}}_0  \Pow{e}{-\Pow{R}{2}\cos 2\psi}R\,d\psi
  \equiv \frac{1}{2} \int^{\fnfrac{\pi}{2}}_0 \Pow{e}{-\Pow{R}{2}\cos\psi}R\,d\psi,
\]
and if we denote by~$a$ a positive number less than~$\smfrac{\pi}{2}$, we have
\[
\int^a_0  \Pow{e}{-\Pow{R}{2}\cos\psi}R\,d\psi
  < \Pow{e}{-\Pow{R}{2}\cos a} \int^a_0 R\,d\psi
  = aR\,\Pow{e}{-\Pow{R}{2}\cos a},
\]
an expression that obviously vanishes for $R = \infty$, and, on the other hand,
\[
\int^{\fnfrac{\pi}{2}}_a \Pow{e}{-\Pow{R}{2}\cos\psi}R\, d\psi
  < \frac{1}{\sin a} \int^{\fnfrac{\pi}{2}}_a \Pow{e}{-\Pow{R}{2}\cos\psi}R\sin\psi\,d\psi
  = \frac{1}{R\sin a} (1 - \Pow{e}{-\Pow{R}{2}\cos a}),
\]
from which the stated proposition follows.

Consequently the integral~\Eref{II}{III}{1}, taken along the positive real axis, has the same value as when we take the \Example{66}ray of argument~$\smash[b]{\smfrac{\pi}{4}}$ as the path of integration. In this latter case we set $z=\Powfr{e}{\fnfrac{\pi i}{4}}\rho$, so that $\Pow{z}{2} = i\Pow{\rho}{2}$, and thus have
\[
\int^{\infty}_0 \Pow{e}{-i\Pow{\rho}{2}}\, d\rho
  = \Powfr{e}{-\fnfrac{\pi i}{4}}\, \smfrac{\sqrt{\pi}}{2},
\EqnTag{II}{III}{2}
\]
or, separating the real and imaginary parts,
\[
  \int^{\infty}_0 \cos(\Pow{\rho}{2})\,d\rho
= \int^{\infty}_0 \sin(\Pow{\rho}{2})\,d\rho
= \smfrac{1}{2} \sqrt{\smfrac{\pi}{2}}.
\]

From equality~\Eref{II}{III}{2} we deduce, on replacing~$\rho$ by $a\left(t + \smfrac{b}{\Pow{a}{2}}\right)$,
\[
\int^{+\infty}_{-\infty} \Pow{e}{-i\Pow{a}{2} \Pow{t}{2} - 2ibt}\,dt
  = \smfrac{\sqrt{\pi}}{a}
    \Powfr{e}{-\fnfrac{\pi i}{4} + i\fnfrac{b^2}{a^2}},
\]
and by adding to this equality the one we get by changing~$b$ \Pg{45} to~$-b$, we obtain a formula that will be useful to us:
\[
\int^{\infty}_0 \Pow{e}{-i \Pow{a}{2} \Pow{t}{2}}\cos 2bt\,dt
  = \smfrac{\sqrt{\pi}}{2a} \Powfr{e}{-\fnfrac{\pi i}{4}
  + i\fnfrac{b^2}{a^2}}.
\EqnTag{II}{III}{3}
\]

\Paragraph{23.} We come now to a method as simple as it is fruitful, one that Cauchy used continually from his earliest investigations on this subject. Suppose that the function~$f(z)$ is single-valued and has only finitely many singular points in the \Example{19}half-plane~$P_1$ above the real axis, while being holomorphic on that axis, and let~$R$ be a positive number large enough for all the singular points in question to lie inside the circle drawn with the origin as center and with radius~$R$. Denoting by~$C_R$ the arc of this circle lying in the half-plane~$P_1$, we then have, by the fundamental theorem of the calculus of residues,
\[
\int^{+R}_{-R} f(z)\,dz + \int_{C_R} f(z)\,dz
  = 2\pi i\, \residuesum_{P_1}\bigl(f(z)\bigr).
\]
In cases where the condition
\[
\lim_{R=\infty}\int_{C_R} f(z)\,dz = 0,
\EqnTag{II}{III}{4}
\]
is satisfied, we conclude, by letting~$R$ tend to infinity, that
\[
\int^{+\infty}_{-\infty} f(z)\,dz
  = 2\pi i\, \residuesum_{P_1}\bigl(f(z)\bigr).
\EqnTag{II}{III}{5}
\]

Likewise, under analogous conditions, we would find
\[
\int^{+\infty}_{-\infty} f(z)\,dz
= -2\pi i\, \residuesum_{P_2}\bigl(f(z)\bigr),
\EqnTagX{II.III.5pr}{(5')}
\]
where $P_2$~denotes the half-plane below the real axis.

Condition~\Eref{II}{III}{4} is certainly satisfied if the equality
\[
\lim_{R=\infty} R\, f(R\, \Pow{e}{i\psi}) = 0
\EqnTag{II}{III}{6}
\]
holds uniformly for $0\leqq \psi\leqq \pi$. It follows in particular that formula~\Eref{II}{III}{5} applies whenever~$f(z)$ is a \Example{39}rational function, holomorphic on the real axis and having the point \Pg{46} at infinity as a zero of the second order (or of higher order), or the product of such a function and an expression of the form
\[
[\Pow{(z-z_1)}{\alpha_1}\, \Pow{(z-z_2)}{\alpha_2}\, \dotsm]\,
\Bigl\{\Pow{[\log(z-z_1)]}{\beta_1}\,
       \Pow{[\log(z-z_2)]}{\beta_2}\, \dotsm\Bigr\},
\EqnTag{II}{III}{7}
\]
where $z_1,~z_2,~\dotsc$ are the affixes of points lying below the real axis, and where the real part of the sum $\alpha_1 + \alpha_2 + \dotsb$ is less than one (or even equal to one if the real part of the sum $\beta_1 + \beta_2 + \dotsb$ is negative).

But hypothesis~\Eref{II}{III}{4} is also satisfied if we have
\[
\lim_{R=\infty} \int^{\pi}_0 R\Abs{f(R\, \Pow{e}{i\psi})}\, d\psi = 0,
\EqnTag{II}{III}{8}
\]
a condition obviously more general than~\Eref{II}{III}{6}. In particular, it follows that formula~\Eref{II}{III}{5} applies for
\[
f(z) = \Pow{e}{iaz}\,\varphi(z),
\]
if we suppose the constant~$a$ positive and the equality $\lim\limits_{R=\infty}\varphi(R\,\Pow{e}{i\psi})=0$ to hold uniformly for $0\leqq\psi\leqq\pi$, with $\varphi(z)$~otherwise having, in the half-plane~$P_1$ and on the real axis, the properties indicated at the beginning of this numbered paragraph.

Indeed, if we let~$\eps(R)$ denote the maximum of $\Abs{\varphi(R\,\Pow{e}{i\psi})}$ for $0\leqq\psi\leqq\pi$, we have
\[
\int^{\pi}_0 R\Abs{f(R\, \Pow{e}{i\psi})}\, d\psi
< \eps(R) \int^{\pi}_0 R\, \Pow{e}{-aR\sin\psi}\,d\psi.
\]

Now the integral on the right-hand side, which can be written
\[
2\int^{\fnfrac{\pi}{2}}_0 R \Pow{e}{-aR\sin\psi}\, d\psi,
\]
remains below a finite bound whatever~$R$ may be. For if we let~$b$ be a positive number less than~$\smfrac{\pi}{2}$, we have
\[
\int^{\fnfrac{\pi}{2}}_b R\, \Pow{e}{-aR\sin\psi}\, d\psi
< \left(\smfrac{\pi}{2} - b\right) R\,\Pow{e}{-aR\sin b},
\]
\Pg{47} an expression that vanishes for $R = \infty$; on the other hand,
\[
\int^b_0 R\, \Pow{e}{-aR\sin \psi}\, d\psi
< \frac{1}{\cos b} \int^b_0 \Pow{e}{-aR\sin\psi}\, R\cos\psi\, d\psi
= \frac{1}{a\cos b} (1 - \Pow{e}{-aR\sin b}).
\]

Since, moreover, $\eps(R)$ vanishes for $R = \infty$ by hypothesis, we see that condition~\Eref{II}{III}{8} is indeed satisfied and that formula~\Eref{II}{III}{5} consequently applies under the hypothesis considered.

For example, we may choose for~$\varphi(z)$ a rational function, holomorphic on the real axis and having the point at infinity as a zero of the first order (or of higher order), or the product of such a function and an expression of the form~\Eref{II}{III}{7}, with the points $z_1,~z_2,~\dotsc$ lying in the half-plane~$P_2$ and the real part of $\alpha_1 + \alpha_2 + \dotsb$ less than one (or even equal to one if the real part of the sum $\beta_1 + \beta_2 + \dotsb$ is negative).

Taking~$r$ to be a constant with positive real part, we find, for example,
\[
\int^{+\infty}_{-\infty} \frac{\Pow{e}{iaz}}{z - ir}\, dz
  = 2\pi i\, \Pow{e}{-ar},\qquad
\int^{+\infty}_{-\infty} \frac{\Pow{e}{iaz}}{z+ir}\, dz = 0;
\]
then, by adding and subtracting these two equalities, we deduce Laplace's formulas
\[
  \int^{\infty}_0 \frac{z\sin az}{\Pow{z}{2} + \Pow{r}{2}}\, dz
= \int^{\infty}_0 \frac{r\cos az}{\Pow{z}{2} + \Pow{r}{2}}\, dz
= \frac{\pi}{2}\Pow{e}{-ar}.
\]

\Paragraph{24.} Here is another general method that Cauchy\footnote{ \textit{See} in particular \textit{Œuvres}, series~I, vol.~I, 1825, pp.~235--285.} and Hermite\footnote{\textit{Cours d'Analyse}, 13th~lecture.} used extensively, and to which we will have occasion to return in the next chapter. Putting $z = \tau + it$, let us assume that the function~$f(z)$ is single-valued and has only finitely many singular points in the domain~$B_1$, defined by the inequalities $a < \tau < b$, $t>0$, and that it is holomorphic on the contour of this domain. Let us assume further that the condition
\[
\lim_{t=\infty} f(\tau + it) = H_1, \qquad (H_1 = \text{const}.),
\EqnTag{II}{III}{9}
\]
is satisfied uniformly for $a\leqq\tau\leqq b$.

\Pg{48} Let us take a positive number~$\delta$ large enough that all the singular points of~$f(z)$ in~$B_1$ lie inside the rectangle cut off from this domain by the straight line $t = \delta$. Integrating the function~$f(z)$ around the perimeter of this rectangle, we have the equality
\[
\left\{
\begin{aligned}
\int^b_a f(\tau)\, d\tau
&= i\int^{\delta}_0 \bigl[f(a+it)-f(b +it)\bigr]\, dt \\
&\quad +\int^b_a f(\tau + i\delta)\, d\tau
       + 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr);
\end{aligned}
\right.
\EqnTag{II}{III}{10}
\]
from it, taking hypothesis~\Eref{II}{III}{9} into account, we deduce
\[
\left\{
\begin{aligned}
\int^b_a f(\tau)\, d\tau
&= i\int^{\infty}_0 \bigl[f(a+it)-f(b +it)\bigr]\, dt \\
&\quad + (b-a)H_1 + 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr).
\end{aligned}
\right.
\EqnTag{II}{III}{11}
\]

If the function~$f(z)$ has period $b-a$, the first term on the right-hand side of this formula will vanish.

If we assume that conditions analogous to the preceding ones hold in the domain~$B_2$, the reflection of~$B_1$ across the real axis, we find a formula analogous to~\Eref{II}{III}{11}, which we need not write out here.

Let us apply this method to the case in which
\[
f(z) = \frac{z}{u - \Pow{e}{-iz}},\qquad a = -\pi,\qquad b = \pi,
\]
where~$u$ is a real and positive quantity. The function~$f(z)$ has poles at the points
\[
z = i \log u + 2\pi\nu\qquad (\nu = 0, \pm 1, \pm 2,\dotsc).
\]
Thus, if $u>1$, the pole $i \log u$ will lie inside~$B_1$, whereas this domain will contain no pole of~$f(z)$ when~$u<1$. It follows that the last term of expression~\Eref{II}{III}{11} is equal to $\smfrac{2\pi i\log u}{u}$ in the first case and to zero in the second.

On the other hand, we find
\[
f(a+it) - f(b+it) = - \smfrac{2\pi}{u + \Pow{e}{t}},
\]
from which an elementary calculation gives the first term of \Pg{49} expression~\Eref{II}{III}{11} the value
\[
-\smfrac{2\pi i}{u} \log(1+u).
\]
Since, moreover, $H_1=0$, we can conclude from formula~\Eref{II}{III}{11} that the integral
\[
\int^{+\pi}_{-\pi} \frac{z\, dz}{u - \Pow{e}{-iz}}
\]
is equal to $\smfrac{2\pi i}{u} \log\Bigl(\smfrac{u}{1+u}\Bigr)$ or to $\smfrac{2\pi i}{u} \log\Bigl(\smfrac{1}{1+u}\Bigr)$, according as $u > 1$ or $u < 1$. By separating the real and imaginary parts, we deduce that the integral
\[
\int^{\pi}_0 \frac{z\sin z\,dz}{\Pow{u}{2} - 2u\cos z + 1}
\]
has the value $\smfrac{\pi}{u}\log\smfrac{1+u}{u}$ if $u > 1$, and the value $\smfrac{\pi}{u}\log(1+u)$ if $u < 1$.

Let us use the same method to calculate the value of one more integral,
\[
\int^1_0 \log(\sin \pi z)\, dz,
\EqnTag{II}{III}{12}
\]
which will be useful later. To do so, we apply formula~\Eref{II}{III}{10} with $a = 0$, $b= 1$, $f(z)=\log(\sin\pi z)$. Indeed, it is easy to see that this formula still applies when the function~$f(z)$ becomes infinite at the points $a$ and~$b$, provided its order of infinity there is less than one, as it is here. An elementary analysis gives

\[
f(a + it) -f(b+it)
  \equiv \log\left[\frac{\sin\pi it}{\sin\pi(1+it)}\right]
   = +\pi i,
\]
from which it follows that
\[
i\int^{\delta}_0 \bigl[f(a+it) - f(b+it)\bigr]\, dt = -\pi\delta;
\]
on the other hand, from the equality $\sin\pi z = \smfrac{1}{2i}(\Pow{e}{\pi iz} - \Pow{e}{-\pi iz})$ we deduce
\[
\sin\pi(\tau + it) = \smfrac{i}{2} \Pow{e}{\pi t - \pi i\tau}
  \bigl[1 + \eps(t)\bigr]\footnotemark,
\postdisplaypenalty=10000 \]
\NoteAfterDisplay{To avoid constant repetition, from now on we will use~$\eps(t),~\eps(\delta),~\dotsc$ indiscriminately for any function tending to zero as $t,~\delta,~\dotsc$ tend to infinity.}\noindent\ignorespaces \Pg{50} from which we get
\[
f(\tau + i\delta)
  = \smfrac{\pi i}{2} - \log 2 + \pi\delta - \pi i\tau + \eps(\delta)
\]
and hence

\[
\int^b_a f(\tau+i\delta)\, d\tau = \pi\delta - \log 2 + \eps(\delta).
\]

Since, moreover, under our present assumption the last term of formula~\Eref{II}{III}{10} is zero, we can let~$\delta$ tend to infinity and conclude that \textit{the value of the integral~\Eref{II}{III}{12} is equal to~$-\log2$}.

\Paragraph{25.} Let us calculate one more integral,
\[
\int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz,
\]
where~$a$ is a constant whose real part is positive and less than \textit{one}, and~$\varphi(z)$ is a rational function that vanishes at infinity and is holomorphic at the origin and on the positive real axis.

With the origin as center, let us draw a circle~$c$ of radius~$\eps$ and another circle~$C$ of radius~$R$, so that all the poles of~$\varphi(z)$ lie between them, and let~$S$ denote the closed contour made up of these circles and the two edges of a cut along the positive real axis. We have
\[
\int_S \Pow{z}{a-1} \varphi (z)\, dz
  = 2\pi i\, \residuesum \Pow{z}{a-1}\bigl(\varphi(z)\bigr),
\]
where the sum $\residuesum$ extends over all the poles of~$\varphi(z)$.

Now let~$\eps$ tend to zero and~$R$ to infinity. The parts of the integral above taken along the circles $c$ and~$C$ will tend to zero by virtue of our hypotheses. Since, moreover, $\Pow{z}{a-1} = \Pow{e}{(a-1)\log z}$ and $\log z$ increases by $2\pi i$ when we pass from a point on the upper edge to the corresponding point on the lower edge of the cut, the left-hand side of the preceding equality becomes
\[
(1 - \Pow{e}{2\pi ia}) \int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz,
\]
\Pg{51} and hence we find the following expression for the given integral:
\[
\int^{\infty}_0 \Pow{z}{a-1}\varphi(z)\, dz
= \frac{2\pi i}{1 - \Pow{e}{2\pi ia}}\, \residuesum \Pow{z}{a-1}\bigl(\varphi(z)\bigr).
\EqnTag{II}{III}{13}
\]

For $\varphi(z) = \smfrac{1}{1+z}$, we get the formula due to Euler:
\[
\int^{\infty}_0 \frac{\Pow{z}{a-1}}{1 + z}\, dz
= \frac{2\pi i}{1 - \Pow{e}{2\pi ia}} \Pow{e}{\pi i(a-1)}
= \frac{\pi}{\sin \pi a}.
\]

Differentiating equality~\Eref{II}{III}{13} $n$~times with respect to the constant~$a$, we find the value of the integral
\[
\int^{\infty}_0 \Pow{z}{a-1} \Pow{(\log z)}{n} \varphi(z)\, dz.
\]

On the other hand, if~$\varphi(z)$ has a zero of order $\geqq 2$ at infinity, the preceding results will hold for $a = 1 + \eps$ whenever $0 <\eps< 1$, and by letting~$\eps$ tend to zero we deduce the formulas
\[
\int^{\infty}_0 \varphi(z)\, dz
= \lim_{\eps = 0} \left\{\frac{2\pi i}{1 - \Pow{e}{2\pi i\eps}}\,
                  \residuesum \Pow{z}{\eps} \bigl(\varphi(z)\bigr)\right\}
\]
and
\[
\int^{\infty}_0 \varphi(z)\Pow{(\log z)}{n}\, dz
= \lim_{\eps = 0} \Pow{D}{(n)}_{\eps}
                  \left\{\frac{2\pi i}{1 - \Pow{e}{2\pi i\eps}}\,
                  \residuesum \Pow{z}{\eps} \bigl(\varphi(z)\bigr)\right\}.
\]

We would find, for example,
\[
\int^{\infty}_0 \frac{\Pow{(\log z)}{2}}{1+\Pow{z}{2}}\, dz
  = \lim_{\eps=0} \Pow{D}{(2)}_{\eps}
    \Biggl(\frac{\pi}{2\cos\smfrac{\pi\eps}{2}}\Biggr)
  =\frac{\Pow{\pi}{3}}{8}.
\]

\setcounter{footnote}{0}\PaperStart{4}{Chapter III. Summation formulas derived from the calculus of residues}
\PartTitle{\Pg{52}Chapter~III.}{Summation formulas derived from the calculus of residues}
\Sect{III-1}{I.}{Cauchy's investigations. Various transformations of the general formulas.}{I. Cauchy's investigations. Various transformations of the general formulas}

\Paragraph{26.} The calculus of residues lets us express, by a definite integral, the sum of the values that an analytic function~$f(z)$ takes at successive integer values of the variable $z$. Indeed, we saw (\Pgref{p.}{39}) that the function $\pi\cot \pi z$ has every integer~$\nu$ as a simple pole of residue \textit{one}, and it follows that the value~$f(\nu)$ is equal to the residue of the expression $\pi\cot \pi z\,f(z)$ at the point $z=\nu$, provided that~$f(z)$ is holomorphic there. Let us therefore draw a simple closed contour~$C$ enclosing the points $m,~m+1, \dotsc,~n$, but leaving outside every other point whose affix is an integer. Suppose that the function~$f(z)$ is single-valued inside this contour and has only finitely many singular points there, distinct from the points $m,~m + 1, \dotsc,~n$, and that it is holomorphic on~$C$. Under these conditions, the general residue theorem gives, in the notation explained on \Pgref{page}{38},
\[
\frac{1}{2\pi i} \int_C \pi \cot \pi z\, f(z)\,dz
= \sum^n_m f(\nu) + \residuesum_C \pi \cot \pi z\bigl(f(z)\bigr),
\EqnTag{III}{I}{1}
\]
so that
\[
\sum^n_m f(\nu)
  = \frac{1}{2\pi i} \int_C \pi \cot \pi z f(z)\,dz
    - \residuesum_C \pi \cot \pi z\bigl(f(z)\bigr).
\EqnTag{III}{I}{2}
\]

If, in particular, the function~$f(z)$ is holomorphic inside~$C$, the last term of this equality will vanish.

\Pg{53} Observing that the residue of the function $\smfrac{\pi}{\sin\pi z}$ at the pole $z = \nu$ is equal to~$\Pow{(-1)}{\nu}$, we arrive in the same way at the formula
\[
\sum^{n}_m \Pow{(-1)}{\nu} f(\nu)
  = \frac{1}{2\pi i} \int_C \frac{\pi}{\sin\pi z} f(z)\,dz
    - \residuesum_C \frac{\pi}{\sin \pi z}\bigl(f(z)\bigr),
\EqnTag{III}{I}{3}
\]
with the same hypotheses as above.

The formulas we have just written make it easy to sum certain special series with infinitely many terms\footnotemark\footnotetext{ Cf.~\textit{Œuvres de Cauchy}, series~II, vol.~VII, 1827, pp.~345--362.}.

Let $f(z)$, for example, be a rational or meromorphic function such that the integral residue of the expression $\pi \cot \pi z\,f(z)$ vanishes (\textit{see} \no\Sref{17}). If we take the contour~$C$ to be a circle centered at the origin and let its radius increase indefinitely through suitably chosen values, the integral~\Eref{III}{I}{1} will tend to zero, so that equality~\Eref{III}{I}{2} becomes
\[
\sum^{+\infty}_{-\infty} f(\nu) = -\residuesum\pi\cot \pi z\bigl(f(z)\bigr).
\EqnTag{III}{I}{4}
\]

If the integral residue of the expression $\smfrac{\pi}{\sin \pi z} f(z)$ reduces to zero, we likewise deduce from equality~\Eref{III}{I}{3} the formula
\[
\sum^{+\infty}_{-\infty}\Pow{(-1)}{\nu}f(\nu)
  = -\residuesum \frac{\pi}{\sin \pi z}\bigl(f(z)\bigr).
\EqnTag{III}{I}{5}
\]

It is understood, of course, that the series in equalities \Eref{III}{I}{4} and~\Eref{III}{I}{5} converge and that their terms are grouped as indicated by equality~\Eref{II}{II}{2}, \Pgref{page}{30}.

Since the absolute values $ \Abs{\cot \pi z}$ and $\Abs{\smfrac{1}{\sin \pi z}}$ remain below a finite bound on the circles $\Abs{z} = \nu - \tfrac{1}{2}$, $\nu = 1,~2,~\dotsc$ (\textit{see} the note on \Pgref{page}{32}), we can conclude from the results established in \no\Sref{17} that the conditions stated above are satisfied whenever~$f(z)$ is a rational function with the point at infinity \Pg{54} as a zero of order $\geqq 2$. Moreover, in this case the series \Eref{III}{I}{4} and~\Eref{III}{I}{5} are absolutely convergent.

If~$f(z)$ is a rational function with $z =\infty$ as a simple zero, we can write it in the form $f(z) = \smfrac{A}{z} + \varphi(z)$, where $A$~is a constant and~$\varphi(z)$ is a rational function with $z =\infty$ as a zero of order $\geqq 2$. The integral residues of the expressions $\smfrac{\cot\pi z}{z}$ and~$\smfrac{1}{z\sin\pi z}$ reduce to zero, since their terms cancel in pairs. By what we have just said, the same will be true of the integral residues of the expressions $\pi \cot\pi z f(z)$ and $\smfrac{\pi}{\sin\pi z} f(z)$, and so formulas \Eref{III}{I}{4} and~\Eref{III}{I}{5} will still apply, though in the series~\Eref{III}{I}{4} we must group the terms corresponding to values of the index~$\nu$ that are equal in magnitude and opposite in sign.

Equality~\Eref{III}{I}{4} gives us, for example, on setting $f(z)=\smfrac{1}{\Pow{(x+z)}{2}}$,
\[
\sum_{-\infty}^{+\infty} \frac{1}{\Pow{(x+\nu)}{2}} = \frac{\Pow{\pi}{2}}{\Pow{\sin}{2} \pi x},
\]
and for $f(z)=\smfrac{1}{a + b\Pow{z}{2}}$,
\[
\sum_{1}^{\infty} \frac{1}{a + b\Pow{\nu}{2}}\Sic{2}
  = - \frac{1}{2a} - \frac{1}{2}\, \residuesum \frac{\pi \cot\pi z}{(a+b\Pow{z}{2})}
  = - \frac{1}{2a} + \frac{\pi}{2\sqrt{ab}}
        \frac{\Powfr{e}{\pi\sqrt{\fnfrac{a}{b}}} + \Powfr{e}{-\pi\sqrt{\fnfrac{a}{b}}}}
             {\Powfr{e}{\pi\sqrt{\fnfrac{a}{b}}} - \Powfr{e}{-\pi\sqrt{\fnfrac{a}{b}}}}.
\]

Formula~\Eref{III}{I}{5} still holds if we set $f(z) = \varphi(z) \sin az$ or $f(z) = \varphi(z) \cos az$, where~$\varphi(z)$ is a rational function vanishing at infinity and $a$~is a real constant between $-\pi$ and~$\pi$. Indeed, replacing the trigonometric functions by exponentials, we readily see (\textit{Cf}.~the note on \Pgref{p.}{32}) that the expressions
\[
\Abs{\frac{\sin az}{\sin\pi z}}\quad \text{and}\quad
\Abs{\frac{\cos az}{\sin\pi z}\vphantom{\frac{\sin az}{\sin\pi z}}}
\]
remain below a finite bound on the circles
\[
\Abs{z} = \nu - \smfrac{1}{2}\qquad (\nu = 1, 2, \dotsc)
\]
and, on the other hand, that these same expressions tend uniformly \Pg{55} to zero when the point $z\equiv \rho\,\Pow{e}{i\psi}$ tends to infinity while remaining inside either of the angles $\eps < \psi < \pi-\eps$, $\pi+\eps < \psi < 2\pi-\eps$, where~$\eps$ is a positive number as small as one pleases. Since by hypothesis the absolute value $\Abs{z\varphi(z)}$ remains less than a finite quantity from a certain value of $\Abs{z}$ onward, these same remarks apply when either of the expressions
\[
\frac{\pi}{\sin\pi z}\, \varphi(z) \sin az
\quad \text{and} \quad
\frac{\pi}{\sin\pi z}\, \varphi(z) \cos az
\]
is multiplied by the factor~$z$. By \no\Sref{17}, the integral residues of these expressions therefore reduce to zero, which justifies our assertion. Under the stated conditions we will therefore have
\begin{align*}
  \sum_{1}^{\infty} \Pow{(-1)}{\nu}
    \bigl[\varphi(\nu) - \varphi(-\nu)\bigr] \sin\nu a
  &= -\pi\, \residuesum \frac{\sin az}{\sin\pi z} \bigl(\varphi(z)\bigr), \\
  \varphi(0) +
  \sum_{1}^{\infty} \Pow{(-1)}{\nu}
    \bigl[\varphi(\nu) + \varphi(-\nu)\bigr] \cos\nu a
  &= -\pi\, \residuesum \frac{\cos az}{\sin\pi z} \bigl(\varphi(z)\bigr).
\end{align*}

For $\varphi(z) = \smfrac{1}{x-z}$, for example, we find
\begin{align*}
  \sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\nu \sin\nu a}{\Pow{x}{2} - \Pow{\nu}{2}}
  &= \frac{\pi}{2} \frac{\sin ax}{\sin\pi x}, \\
  \sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\cos\nu a}{\Pow{x}{2} - \Pow{\nu}{2}}
  &= -\frac{1}{2\Pow{x}{2}} + \frac{\pi}{2x} \frac{\cos ax}{\sin\pi x}.
\end{align*}

In some cases, formulas \Eref{III}{I}{4}~and \Eref{III}{I}{5} let us transform a given series into another that converges more rapidly. Thus, by setting $f(z) = \smfrac{z}{\Pow{e}{\pi az} - \Pow{e}{-\pi az}}$ in~\Eref{III}{I}{5}, with $a$~an arbitrary real constant, Cauchy deduces the equality
\[
\sum_{1}^{\infty} \Pow{(-1)}{\nu} \frac{\nu}{\Pow{e}{\pi a\nu} - \Pow{e}{-\pi a\nu}}
  = - \frac{1}{4\pi a}
    - \frac{1}{\Pow{a}{2}} \sum_{1}^{\infty} \Pow{(-1)}{\nu}
          \frac{\nu}{\Powfr{e}{\fnfrac{\pi\nu}{a}} - \Powfr{e}{-\fnfrac{\pi\nu}{a}}}.
\]

For small numerical values of~$a$, the right-hand side obviously converges very rapidly, while the left-hand side converges slowly.

\Paragraph{27.} We will now transform the general formulas \Pg{56} established at the beginning of this chapter, starting with formula~\Eref{III}{I}{2}. To simplify matters, we will first assume that the function~$f(z)$ is holomorphic inside the contour~$C$, so that the right-hand side of this formula reduces to its first term.

Let $\alpha$ and~$\beta$ be the points where~$C$ meets the real axis,

\[
m - 1 < \alpha < m,\quad  n < \beta < n + 1,
\EqnTag{III}{I}{6}
\]
and let~$\alpha\gamma'\beta$ denote the upper part of this contour and~$\alpha\gamma''\beta$ the lower part. Guided by the observation that $\smfrac{1}{i} \cot\pi z$ tends to~$-1$ in the direction of the positive imaginary axis and to~$+ 1$ in the opposite direction, we will substitute, on the right-hand side of formula~\Eref{III}{I}{2},
\[
\frac{1}{i} \cot\pi z = -1 - \frac{2}{\Pow{e}{-2\pi iz} - 1}\qquad
    \text{on the arc $\alpha\gamma' \beta$}\phantom{'.}
\]
and
\[
\frac{1}{i} \cot\pi z = \phantom{-} 1 + \frac{2}{\Pow{e}{2\pi iz} - 1}\phantom{{}^-}\qquad
    \text{on the arc $\alpha\gamma''\beta$}.
\]

With these substitutions, the expression in question becomes
\[
    \frac{1}{2} \int_{\alpha\gamma''\beta} f(z)\, dz
  - \frac{1}{2} \int_{\beta\gamma'\alpha}  f(z)\, dz
  + \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}
  - \int_{\beta\gamma'\alpha}  \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}.
\]

Now, setting $z = \tau + it$, we have
\[
  \int_{\alpha\gamma''\beta} f(z)\, dz
  = - \int_{\beta\gamma'\alpha} f(z)\, dz
  = \int_{\alpha}^{\beta} f(\tau)\, d\tau,
\EqnTag{III}{I}{7}
\]
since we are assuming that the function~$f(z)$ is holomorphic inside~$C$; formula~\Eref{III}{I}{2} will therefore take the following form:
\[
    \sum_{m}^{n} f(\nu) = \int_{\alpha}^{\beta} f(\tau)\, d\tau
  + \int_{\alpha\gamma'\beta}  \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
  + \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}.
\EqnTag{III}{I}{8}
\]

In particular, let us take the contour~$C$ to be a rectangle symmetric about the real axis, with vertical sides through the points $z = \alpha$ and~$z = \beta$. If we denote the height of this rectangle by~$2\delta$, formula~\Eref{III}{I}{8} becomes
\[
  \sum_{m}^{n} f(\nu) = \int_{\alpha}^{\beta} f(\tau)\, d\tau
  + I(\alpha, \delta) - I(\beta, \delta) + R(\delta),
\EqnTag{III}{I}{9}
\]
\Pg{57} where, for brevity, we set
\begin{align*}
I(\tau,\delta)
&= \int^{\tau + i\delta}_{\tau} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
 + \int^{\tau - i\delta}_{\tau} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}, \\[1ex]
R(\delta)
&= \int^{\beta}_{\alpha}
    \frac{f(\tau + i\delta)\, d\tau}{\Pow{e}{-2\pi i\tau + 2\pi\delta} - 1}
 + \int^{\beta}_{\alpha}
    \frac{f(\tau - i\delta)\, d\tau}{\Pow{e}{ 2\pi i\tau + 2\pi\delta} - 1}.
\end{align*}

Formula~\Eref{III}{I}{9} simplifies when the following conditions hold:

\smallskip

\primo~\textit{The function~$f(z)$ is holomorphic for $\alpha \leqq \tau \leqq \beta$, whatever~$t$ may be};

\secundo~\textit{The equality}
\[
\lim_{t=\pm\infty} \Pow{e}{-2\pi\Abs{t}}f(\tau +it) = 0
\EqnTag{III}{I}{A}
\]
\textit{holds uniformly for} $\alpha \leqq \tau \leqq \beta$.

\smallskip

Indeed, under these conditions formula~\Eref{III}{I}{9} still holds no matter how large~$\delta$ may be, and as $\delta$~increases indefinitely, $R(\delta)$~will tend to zero, so that we get
\[
\sum^n_m f(\nu)
= \int^{\beta}_{\alpha} f(\tau)\, d\tau
+ \lim_{\delta=\infty} \bigl[I(\alpha,\delta) - I(\beta,\delta)\bigr].
\EqnTag{III}{I}{I}
\]

Let us restrict the hypotheses further by assuming that:

\smallskip

\primo~\textit{The function~$f(z)$ is holomorphic for $\tau \geqq \alpha$, whatever}~$t$ \textit{may be};

\secundo~\textit{Condition~\Eref{III}{I}{A} holds uniformly for $\alpha \leqq \tau \leqq \beta$, however large we take}~$\beta$;

\tertio~\textit{The function~$f(z)$ is subject to the condition}
\[
\lim_{\tau=\infty} \int^{+\infty}_{-\infty}
  \Pow{e}{-2\pi\Abs{t}}\, \Abs{f(\tau +it)}\, dt = 0.
\EqnTag{III}{I}{B}
\]

Formula~\Eref{III}{I}{I} will still hold no matter how large~$n$ may be, and since, on setting $\beta = n + \smfrac{1}{2}$ and $z = \beta + it$, we have
\[
\Abs{I(\beta,\delta)}
< \int^{+\delta}_{-\delta}
    \frac{\Abs{f(\beta + it)}}{\Pow{e}{2\pi\Abs{t}} + 1}\, dt
< \int^{+\delta}_{-\delta}
    \Pow{e}{-2\pi\Abs{t}}\, \Abs{f(\beta + it)}\, dt,
\]
\Pg{58} we see that the integral $I(\beta,\infty)$ makes sense and tends to zero as~$n$ or~$\beta$ increases indefinitely, so that the formula in question becomes
\[
  \sum_{m}^{\infty} f(\nu)
  = \int_{\alpha}^{\infty} f(\tau)\, d\tau
    + \int_{\alpha}^{\alpha + i\infty} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
    + \int_{\alpha}^{\alpha - i\infty} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1},
\EqnTag{III}{I}{II}
\]
if the series on the left-hand side converges, and, if it diverges,
\[
\left\{
\begin{aligned}
\lim_{n=\infty} &\biggl[\, \sum_{m}^{n} f(\nu)
  - \int_{\alpha}^{n + \frac{1}{2}} f(\tau)\, d\tau\biggr] \\
&\quad= \int_{\alpha}^{\alpha + i\infty} \frac{f(z)\, dz}{\Pow{e}{-2\pi iz} - 1}
+ \int_{\alpha}^{\alpha - i\infty} \frac{f(z)\, dz}{\Pow{e}{ 2\pi iz} - 1}.
\end{aligned}
\right.
\EqnTagX{III.I.IIa}{(II)_a}
\]

\Paragraph{28.} We will now introduce some notation that we will use continually in the rest of this book. Still writing $z = \tau +it$, we set
\[
\frac{1}{\Pow{e}{-2\pi iz} - 1} = \Psi(\tau, t) + iX(\tau, t),
\EqnTag{III}{I}{10}
\]
from which we get
\[
\left\{
\begin{aligned}
  \Psi(\tau,t)
  &= \frac{\cos 2\pi\tau - \Pow{e}{-2\pi t}}
          {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}}, \\[1ex]
  X(\tau,t)
  &= \frac{\sin 2\pi\tau}
          {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}},
\end{aligned}
\right.
\EqnTag{III}{I}{11}
\]
and we also set
\[
\left\{
\begin{aligned}
  p(\tau,t) &= \smfrac{1}{2}\, \bigl[f(\tau+it) + f(\tau-it)\bigr], \\[1ex]
  q(\tau,t) &= \smfrac{1}{2i}  \bigl[f(\tau+it) - f(\tau-it)\bigr],
\end{aligned}
\right.
\EqnTag{III}{I}{12}
\]
so that $p(\tau, t)$ and~$iq(\tau, t)$ represent the real and imaginary parts, respectively, of the function~$f(\tau+it)$ when it is real for $t = 0$.

With this notation, the first term of the expression~$I(\tau, \delta)$ can be written
\[
i\int_{0}^{\delta} \bigl[p(\tau, t) + iq(\tau, t)\bigr]
  \bigl[ \Psi(\tau, t) + iX(\tau, t) \bigr]\, dt,
\]
\Pg{59} and since the second term is found from the first by changing $i$ to~$-i$, it follows that
\[
I(\tau,\delta) = -2\int^{\delta}_0 Q(\tau,t)\, dt,
\]
where
\[
Q(\tau,t) = p(\tau,t)\, X(\tau,t) + q(\tau,t)\, \Psi(\tau,t).
\EqnTag{III}{I}{13}
\]

We can therefore write equalities \Eref{III}{I}{I} and~\Eref{III}{I}{II} in the form
\begin{align*}
\sum^n_m f(\nu)
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
    - 2\int^{\infty}_0 \bigl[Q(\alpha,t) - Q(\beta,t)\bigr]\, dt,
\EqnTagX{III.I.Ipr}{(I')}
 \\[1ex]
\sum^{\infty}_m f(\nu)
&= \int^{\infty}_{\alpha} f(\tau)\, d\tau
    - 2\int^{\infty}_0 Q(\alpha,t)\, dt.
\EqnTagX{III.I.IIpr}{(II')}
\end{align*}

When
\[
\alpha = m-\smfrac{1}{2}\qquad \text{or}\qquad \beta = n+\smfrac{1}{2},
\]
these formulas simplify by virtue of the equality
\[
Q\left(\nu + \smfrac{1}{2}, t\right)
  = -\frac{q(\nu + \frac{1}{2}, t)}{\Pow{e}{2\pi t} + 1},
\EqnTag{III}{I}{14}
\]
which holds for every integer~$\nu$.

\Paragraph{29.} The formulas we have just established require that the numbers $\alpha$ and~$\beta$ lie strictly between the limits~\Eref{III}{I}{6}, and they must be modified if either limit is reached.

First let~$\alpha$ tend to~$m-1$, and let us see how this changes formula~\Eref{III}{I}{9}. To simplify the calculation, we will go back for a moment to equality~\Eref{III}{I}{8}, choosing the contour of integration as shown in the figure below, where the arcs $c'$ and~$c''$ are parts of a circle centered at~$m-1$ with radius~$\eps$, and where
\begin{gather*}
\alpha = m-1+\eps,\qquad a' = m-1+i\eps,\qquad b' = m-1+i\delta, \\
a'' = m-1-i\eps,\qquad b'' = m-1-i\delta.
\end{gather*}

With the contour~$C$ so chosen, we must first substitute~$m-1$ for~$\alpha$ in the term~$R(\delta)$ of equality~\Eref{III}{I}{9}. We must also take the two \Pg{60} integrals in the expression $I(\alpha, \delta)$ along the path~$\alpha a'b'$ (made up of the arc $c'$~and the line segment~$a'b'$) and the symmetric path~$\alpha a''b''$, respectively.

\Figure{2}{072}

Setting $z = m-1+it$ and using notation~\Eref{III}{I}{12}, we can write the sum of the integrals along the segments $a'b'$ and~$a''b''$ as
\[
i\int^{\delta}_{\eps} \frac{f(m-1+it) - f(m-1-it)}{\Pow{e}{2\pi t} - 1}\, dt
  = -2\int^{\delta}_{\eps} \frac{q(m-1,t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]

On the arc~$c'$ we have
\[
\frac{f(z)}{\Pow{e}{-2\pi iz} - 1}
  = -\frac{1}{2\pi i} \frac{f(z)}{z-(m-1)} + \varphi(z),
\]
where the absolute value of~$\varphi(z)$ remains below a finite bound as~$\eps$ decreases to zero. It follows that the integral taken along this arc, which, on setting $z-(m-1) = \eps\,\Pow{e}{i\psi}$, can be written
\[
-\frac{1}{2\pi} \int^{\fnfrac{\pi}{2}}_0 f(m - 1 + \eps\,\Pow{e}{i\psi})\, d\psi
+ i\eps \int^{\fnfrac{\pi}{2}}_0 \varphi(z)\, \Pow{e}{i\psi}\, d\psi,
\]
tends to~$-\smfrac{1}{4} f(m-1)$ when~$\eps$ vanishes. The very same argument shows that this holds for the integral taken along the arc~$c''$ as well. Thus the sum of these two integrals has limit~$-\smfrac{1}{2} f(m-1)$\footnotemark\footnotetext{For later applications, it is important to note that this result rests only on the assumption that the function~$f(z)$ takes a finite and definite value at the point $z = m-1$ (whether or not it is holomorphic there), in such a way that the difference $f(z) - f(m-1)$ tends uniformly to zero with~$\eps$ for $-\smfrac{\pi}{2}\leqq\psi\leqq\smfrac{\pi}{2}$.}.

Thus, if we choose the contour of integration as described and then let~$\eps$ tend to zero, we see that \Pg{61} equality~\Eref{III}{I}{9} still holds for $\alpha = m-1$, provided we put
\[
I(m-1,\delta) = -\frac{1}{2}f(m-1)
    - 2\int^{\delta}_0 \frac{q(m-1, t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]
By modifying the contour as shown by the dotted line in the figure and then letting the radius of the \Example{18}semicircle vanish, we likewise conclude that the equality in question still holds for $\alpha = m$, if we put
\[
I(m,\delta) = \frac{1}{2}f(m)
    - 2\int^{\delta}_0 \frac{q(m, t)}{\Pow{e}{2\pi t} - 1}\, dt.
\]

Similar remarks apply to the expression $I(\beta,\delta)$ when the number~$\beta$ tends to either of the limits between which it lies.

The preceding results let us modify the formulas established in \nos\Sref{27} and~\Sref{28} in various ways.

Thus, setting $\alpha = m$, $\beta = n$, $\delta = \infty$ in equality~\Eref{III}{I}{9}, we deduce the formula
\[
\left\{
\begin{aligned}
\sum^n_m f(\nu) &= \frac{1}{2}\bigl[f(m) + f(n)\bigr] \\
&\quad
  + \int^n_m f(\tau)\, d\tau
  - 2\int^{\infty}_0 \frac{q(m,t) - q(n,t)}{\Pow{e}{2\pi t} - 1}\, dt,
\end{aligned}
\right.
\EqnTag{III}{I}{III}
\]
which still holds when the first two conditions on \Pgref{page}{57} are satisfied for $\alpha= m$, $\beta = n$.

If the last three conditions on \Pgref{page}{57} are met for $\alpha = m$, we can let~$n$ increase indefinitely in the preceding formula, and then we find
\[
\sum^{\infty}_m f(\nu) = \frac{1}{2} f(m) + \int^{\infty}_m f(\tau)\, d\tau
  - 2\int^{\infty}_0 \frac{q(m, t)\, dt}{\Pow{e}{2\pi t} - 1}.
\EqnTag{III}{I}{IV}
\]

If those conditions hold for $\alpha = m-1$, we also have
\[
\sum^{\infty}_m f(\nu)
  = -\frac{1}{2} f(m-1) + \int^{\infty}_{m-1} f(\tau)\, d\tau
      - 2\int^{\infty}_0 \frac{q(m-1,t)}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{III}{I}{V}
\]
\Pg{62} a formula that still holds when $f(z)$~has at the point $z = m-1$ the property described in the note on \Pgref{page}{60}.

If the series on the left-hand side of the last two formulas were \Example{75}divergent, we would have to replace those formulas by others analogous to~\Eqr{III.I.IIa}{(II)$_a$}.

\Paragraph{30.} Let us apply formula~\Eref{III}{I}{9} to the function~$f(x+z)$, setting $m = n = 0$, and let~$\alpha$ tend to~$0$, $\beta$ to~$1$, and~$\delta$ to~$\infty$. We may do this if we assume that the first two conditions on \Pgref{page}{57} hold for $x_1\leqq\tau\leqq x_1 + 1$, where~$x_1$ denotes the real part of~$x$. Taking into account the results established in \no\Sref{29}, we find
\begin{align*}
f(x) = -\frac{1}{2} \bigl[f(x+1) - f(x)\bigr]
&+ \int_0^1 f(x + \tau)\, d\tau \\
&+ 2\int_0^\infty \frac{q(x+1,t) - q(x,t)}{\Pow{e}{2\pi t} - 1}\, dt.
\end{align*}

Since, moreover, $\dint_0^1 f(x+\tau)\,d\tau = \int_x^{x+1} f(x)\,dx$, it follows that the function
\[
\Phi(x) = -\frac{1}{2}f(x) + \int^x f(x)\, dx
        + 2\int_0^\infty \frac{q(x,t)\, dt}{\Pow{e}{2\pi t} - 1}
\EqnTag{III}{I}{VI}
\]
(assuming, of course, that the last integral makes sense, which does not necessarily follow from the conditions on \Pgref{page}{57}, and choosing the lower limit of the first integral appropriately) has the property
\[
\Phi(x+1) - \Phi(x) = f(x).
\]

In other words, $\Phi(x)$~is what used to be called \textit{the \Example{44}finite integral of the function}~$f(x)$ and denoted by~$\sum f(x)$.

\Paragraph{31.} Here is another transformation of formula~\Eref{III}{I}{8} that will be useful later. Substituting in it
\[
\left\{
\begin{alignedat}{5}
\frac{1}{\Pow{e}{-2\pi iz} - 1} &= \Pow{e}{ 2\pi iz} &&+ \Pow{e}{ 4\pi iz} &&+ \dotsb
&&+ \Pow{e}{ 2\mu\pi iz} &&+ \frac{\Pow{e}{ 2\mu\pi iz}}{\Pow{e}{-2\pi iz} - 1}, \\[1ex]
\frac{1}{\Pow{e}{ 2\pi iz} - 1} &= \Pow{e}{-2\pi iz} &&+ \Pow{e}{-4\pi iz} &&+ \dotsb
&&+ \Pow{e}{-2\mu\pi iz} &&+ \frac{\Pow{e}{-2\mu\pi iz}}{\Pow{e}{ 2\pi iz} - 1},
\end{alignedat}
\right.
\EqnTag{III}{I}{15}
\]
\Pg{63} and noting that, for each index~$\nu$, we have
\[
  \int_{\alpha\gamma'\beta}  \Pow{e}{ 2\nu\pi iz}\, f(z)\, dz
+ \int_{\alpha\gamma''\beta} \Pow{e}{-2\nu\pi iz}\, f(z)\, dz
= 2\int^{\beta}_{\alpha} f(\tau)\cos 2\nu\pi\tau\, d\tau,
\]
since by hypothesis the function~$f(z)$ is holomorphic inside the contour $C$, we first find
\[
\left\{
\begin{aligned}
\sum^n_m f(\nu)
& = \int^{\beta}_{\alpha} f(\tau)\, d\tau
  + 2\sum^{\mu}_1 \int^{\beta}_{\alpha} f(\tau)\cos 2\nu\pi\tau\, d\tau \\
&\quad + \int_{\alpha\gamma'\beta}
    \frac{\Pow{e}{ 2\mu\pi iz}\, f(z)}{\Pow{e}{-2\pi iz} - 1}\, dz
  + \int_{\alpha\gamma''\beta}
    \frac{\Pow{e}{-2\mu\pi iz}\, f(z)}{\Pow{e}{ 2\pi iz} - 1}\, dz.
\end{aligned}
\right.
 \EqnTag{III}{I}{16}
\]

Now suppose the condition
\[
\lim_{t=\pm\infty} \Pow{e}{-2(\mu+1)\pi\Abs{t}}\, f(\tau + it) = 0
\]
holds uniformly for $\alpha\leqq\tau\leqq\beta$ and the function~$f(z)$ is holomorphic in the corresponding strip.

If we take the same rectangle as on \Pgref{page}{56} for the contour~$C$ and let~$\delta$ increase indefinitely, we then find that the parts of the last two integrals above taken along the horizontal sides of this rectangle tend to zero, so that formula~\Eref{III}{I}{16} simplifies.

Suppose, in particular, that the conditions just stated are met for $0 \leqq \tau \leqq n$; in equality~\Eref{III}{I}{16} replace $n$~by~$n-1$ and~$m$ by one, let~$\alpha$ tend to~$0$, $\beta$ to~$n$, and~$\delta$ to~$\infty$, and add the term~$f(0)$ to both sides. Following closely the method described in \no\Sref{29}, we find the formula that we will soon use:
\[
\left\{
\begin{aligned}
\sum^{n-1}_0 f(\nu)
&= \frac{1}{2}\bigl[f(0) - f(n)\bigr] + \int^n_0 f(\tau)\, d\tau \\
&\quad
  + 2\sum^{\mu}_1 \int^n_0 f(\tau)\, \cos 2\nu\pi\tau\, d\tau \\
&\quad
  + 2\int^{\infty}_0\bigl[q(n,t) - q(0,t)\bigr]\,
                   \frac{\Pow{e}{-2\mu\pi t}}{\Pow{e}{2\pi t} - 1}\, dt.
\end{aligned}
\right.
\EqnTag{III}{I}{VII}
\]

\Paragraph{32.} We established the formulas in \nos\Sref{27}--\Sref{31} by assuming \Pg{64} that the function~$f(z)$ is holomorphic at every point of the region bounded by the contour of integration. But it is easy to see how these formulas are modified if~$f(z)$, while remaining single-valued in this region, has finitely many singular points there.

For definiteness, let us suppose that the function~$f(z)$ has this property in the strip~$B$, defined by the inequalities $\alpha < \tau < \beta$, and see how formula~\Eref{III}{I}{I} changes. To reach a simple and precise result, we will assume that none of the singular points of~$f(z)$ in~$B$ lies on the real axis.

Let us then return to formula~\Eref{III}{I}{2}, choosing the contour~$C$ as on \Pgref{page}{56}, but taking~$\delta$ large enough that the singular points in question all lie inside this contour.

Under the present assumption, we must first take into account the last term of formula~\Eref{III}{I}{2}, which is written $-\residuesum_B \pi\cot\pi z\bigl(f(z)\bigr)$. This is the first change to the argument given in \no\Sref{27}; we must also now replace equalities~\Eref{III}{I}{7} with the following:
\begin{align*}
\int_{\alpha \gamma' \beta}  f(z)\, dz
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
   - 2\pi i\, \residuesum_{B_1}\bigl(f(z)\bigr), \\[1ex]
\int_{\alpha \gamma'' \beta} f(z)\, dz
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau
   + 2\pi i\, \residuesum_{B_2}\bigl(f(z)\bigr),
\end{align*}
where $B_1$ and~$B_2$ denote the upper and lower halves of the strip~$B$, respectively. The rest of our argument is unchanged, and we therefore reach the conclusion that \textit{under the assumption made above, we must subtract from the right-hand side of formula~\Eref{III}{I}{I} the expression}
\[
\residuesum_B \pi\cot\pi z\bigl(f(z)\bigr)
+ \pi i\, \biggl\{\residuesum_{B_1}\bigl(f(z)\bigr)
                - \residuesum_{B_2}\bigl(f(z)\bigr)\biggr\},
\]
which, with the substitutions indicated at the beginning of \no\Sref{27}, can also be written in the form
\[
2\pi i\, \biggl\{
    \residuesum_{B_2} \frac{\bigl(f(z)\bigr)}{\Pow{e}{ 2\pi iz} - 1}
  - \residuesum_{B_1} \frac{\bigl(f(z)\bigr)}{\Pow{e}{-2\pi iz} - 1}
  \biggr\}.
\]

The other formulas will undergo analogous changes.

\Paragraph[\Pg{65}]{33.} Here is one last transformation of formula~\Eref{III}{I}{2} that can be made at once and that we will use later. Suppose once again that the function~$f(z)$ is holomorphic on~$C$ and inside this contour. The same is then true of its primitive function~$F(z)$, and by integration by parts we can therefore write the formula in question in the form
\[
\sum^n_m f(\nu) = \frac{1}{2\pi i} \int_C
    \Pow{\left(\frac{\pi}{\sin \pi z}\right)}{2} F(z)\, dz.
\]

Suppose, in particular, that the last three conditions on \Pgref{page}{57} are satisfied for the function~$F(z)$, and let us choose the contour~$C$ as in \no\Sref{27}. Noting that the absolute value of~$\sin\pi z$ behaves asymptotically like the expression~$\smfrac{1}{2}\Pow{e}{\pi \Abs{t}}$ on every straight line parallel to the imaginary axis, we see that we may let first~$\delta$ and then~$n$ tend to infinity in the equality above, and we thus get the formula
\[
\sum^{\infty}_m f(\nu)
= -\frac{1}{2\pi i} \int^{\alpha + i\infty}_{\alpha - i\infty}
    \Pow{\left(\frac{\pi}{\sin \pi z}\right)}{2} F(z)\, dz,
\EqnTag{III}{I}{VIII}
\]
where~$\alpha$ is any number between $m-1$~and~$m$.

\Paragraph{34.} Let us turn to formula~\Eref{III}{I}{3} and briefly indicate a few transformations of it, analogous to those we applied above to formula~\Eref{III}{I}{2}.

Suppose that \textit{the function~$f(z)$ is holomorphic in the strip $\alpha\leqq \tau \leqq \beta$} and that \textit{the equality}
\[
\lim_{t=\pm\infty} \Pow{e}{-\pi\Abs{t}}\, f(\tau + it) = 0
\EqnTagX{III.I.A1}{(A_1)}
\]
\textit{holds uniformly for $\alpha\leqq \tau \leqq \beta$}.

If we choose the contour~$C$ as in \no\Sref{27}, formula~\Eref{III}{I}{3} now applies whatever~$\delta$ may be, and for $\delta =\infty$ it becomes
\[
\left\{
\begin{aligned}
&\sum^n_m \Pow{(-1)}{\nu} f(\nu) \\
&\quad
  = \frac{1}{2\pi i}\, \lim_{\delta=\infty} \left[\,
    \int^{\beta + i\delta}_{\beta - i\delta}  \frac{\pi}{\sin\pi z}\, f(z)\, dz
  - \int^{\alpha + i\delta}_{\alpha - i\delta}\frac{\pi}{\sin\pi z}\, f(z)\, dz
  \right].
\end{aligned}
\right.
\EqnTag{III}{I}{IX}
\]

\Pg{66} If we set
\[
\frac{1}{2i\, \sin\pi z} \equiv \frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
  = - \bigl[\Psi_1(\tau,t) + iX_1(\tau,t)\bigr],
\]
so that
\[
\left\{
\begin{aligned}
\Psi_1(\tau,t)
&= \frac{\cos\pi\tau(\Pow{e}{\pi t} - \Pow{e}{-\pi t})}
        {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}}, \\[1ex]
X_1(\tau,t)
&= \frac{\sin\pi\tau(\Pow{e}{\pi t} + \Pow{e}{-\pi t})}
        {\Pow{e}{2\pi t} - 2\cos 2\pi\tau + \Pow{e}{-2\pi t}},
\end{aligned}
\right.
\EqnTag{III}{I}{17}
\]
and if, on the other hand, still using notation~\Eref{III}{I}{12}, \Pgref{page}{58}, we set
\[
Q_1(\tau,t) = p(\tau,t)\, X_1(\tau,t) + q(\tau,t)\, \Psi_1(\tau,t),
\EqnTag{III}{I}{18}
\]
we can write~\Eref{III}{I}{IX} in the form
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
  = 2\int^{\infty}_0 \bigl[Q_1(\beta,t) - Q_1(\alpha,t)\bigr]\, dt.
\EqnTagX{III.I.IXpr}{(IX')}
\]

Let us restrict the hypotheses further by assuming that \textit{the conditions stated above hold no matter how large~$\beta$ may be}, and that \textit{the function~$f(z)$ is subject to the condition}
\[
\lim_{\tau = \infty} \int^{+\infty}_{-\infty}
  \Pow{e}{-\pi\Abs{t}}\, \Abs{f(\tau +it)}\, dt = 0.
\EqnTagX{III.I.B1}{(B_1)}
\]
We can then let~$n$ increase indefinitely in the formulas above and so find
\[
\sum^{\infty}_m \Pow{(-1)}{\nu} f(\nu)
  = -\int^{\alpha + i\infty}_{\alpha - i\infty}
     \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
  = -2\int^{\infty}_0 Q_1(\alpha,t)\, dt.
\EqnTag{III}{I}{X}
\]

When~$\alpha = m-\smfrac{1}{2}$ or~$\beta = n + \smfrac{1}{2}$, the preceding formulas take a simpler form because of the relation
\[
Q_1\left(\nu + \smfrac{1}{2},t\right)\Sic{3}
  = \Pow{(-1)}{\nu}\, \frac{p\left(\nu + \smfrac{1}{2},t\right)}
                    {\Pow{e}{\pi t} + \Pow{e}{-\pi t}}.
\EqnTag{III}{I}{19}
\]
We get other modifications of these formulas by letting $\alpha$ or~$\beta$ coincide with one of the limits~\Eref{III}{I}{6}. Thus formula~\Eref{III}{I}{IX} \Pg{67} becomes, for $\alpha = m$, $\beta = n$,
\[
\left\{
\begin{aligned}
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
&= \Pow{(-1)}{m} \frac{f(m)}{2} + \Pow{(-1)}{n} \frac{f(n)}{2} \\
&\quad -2 \int^{\infty}_0
    \frac{\Pow{(-1)}{m} q(m,t) - \Pow{(-1)}{n} q(n, t)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}\, dt,
\end{aligned}
\right.
\EqnTag{III}{I}{XI}
\]
and formula~\Eref{III}{I}{X}, for $m = 1$, $\alpha = 0$, becomes
\[
\sum^{\infty}_1 \Pow{(-1)}{\nu+1} f(\nu)
= \smfrac{1}{2}f(0)
  + 2\int^{\infty}_0 \frac{q(0,t)\, dt}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}.
\EqnTag{III}{I}{XII}
\]

Using the notation of \no\Sref{27}, we can write formula~\Eref{III}{I}{3} as follows:
\[
\sum^{n}_m \Pow{(-1)}{\nu} f(\nu)
= \int_{\alpha\gamma''\beta} \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
- \int_{\alpha\gamma' \beta} \frac{f(z)\, dz}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}},
\]
where the function~$f(z)$ is still assumed to be holomorphic inside the contour~$C$. Let us substitute into the two integrals, respectively,
\begin{align*}
\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
&= \phantom{-}
    \sum^{\mu-1}_0 \Pow{e}{-(2\nu+1)\pi iz}
        + \frac{\Pow{e}{-2\mu\pi iz}}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}, \\
\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}
&= -\sum^{\mu-1}_0 \Pow{e}{ (2\nu+1)\pi iz}
        + \frac{\Pow{e}{ 2\mu\pi iz}}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}};
\end{align*}
we get a formula that will be useful later:
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu) = 2\sum^{\mu-1}_0 \int^{\beta}_{\alpha}
    f(\tau)\, \cos(2\nu+1)\pi\tau\, d\tau + R_\mu,
\EqnTag{III}{I}{20}
\]
with
\[
R_\mu
= \int_{\alpha\gamma''\beta} \frac{\Pow{e}{-2\mu\pi iz}\, f(z)}
                                  {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, dz
- \int_{\alpha\gamma' \beta} \frac{\Pow{e}{ 2\mu\pi iz}\, f(z)}
                                  {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, dz.
\]

If the function~$f(z)$, while single-valued and satisfying the other conditions indicated above, has finitely many singular points in the strip~$B$, defined by the inequality $\alpha<\tau<\beta$, distinct from the points $m,~m + 1, \dotsc,~n$, then we must \Pg{68} subtract the term $\residuesum_B\smfrac{\pi}{\sin\pi z}\bigl(f(z)\bigr)$ from the right-hand side of the preceding formulas, as equality~\Eref{III}{I}{3} shows.

\Paragraph{35.} \AtKey{\Here-s-III-n}{\small\textit{Historical notes.}---The history of the summation formulas we have just established is most interesting and shows clearly how hard it was for general ideas to make their way into analysis. We will set down here the information we have been able to gather on this subject, without claiming to be exhaustive.

It was formula~\Eref{III}{I}{VI}, \Pgref{page}{62}, that first drew the attention of mathematicians. It was given in~1820 by \bsc{Plana}, in a memoir entitled \textit{Sur une nouvelle expression analytique des nombres bernoulliens, propre à exprimer en termes finis la formule générale pour la sommation des suites} (\textit{Memorie della Accademia di Torino}, vol.~XXV, pp.~403--418). As the title of his memoir indicates, Plana had established this formula, \textit{as remarkable for its simplicity as for its generality}, by starting from Euler's summation formula, and thus by a purely formal calculation.

Three years later, \bsc{Abel} in his turn arrived at this \textit{very remarkable} formula by following exactly the same path as Plana. \textit{See} the note \textit{Solution de quelques problèmes à l'aide d'intégrales définies} (\textit{Œuvres complètes d'Abel}, Sylow-Lie edition, vol.~I, pp.~11--27), which also contains (p.~27) formula~\Eref{III}{I}{XII} of \no\Sref{34}. In a second note, from~1825, \textit{L'intégrale finie $\sum\limits^n \varphi(x)$ exprimée par une intégrale définie simple} (\textit{ibid}.,\ pp.~34--39), Abel gave various generalizations and a new proof of formula~\Eref{III}{I}{VI}, but this proof is no more rigorous than the first.

Only the theory of functions of a complex variable could provide a foundation for the formulas we are considering. And indeed it was \bsc{Cauchy} who, without knowing the work of Plana and Abel, first gave a perfectly exact proof of formulas \Eref{III}{I}{I} and~\Eref{III}{I}{III} in his \textit{Mémoire sur les développements des fonctions en séries périodiques}, read to the Academy on February~27, 1826 (\textit{Mémoires de l'Institut}, vol.~VI, pp.~603--612), a memoir we will have occasion to discuss later. Cauchy's proof, based on the theory of singular integrals, is from one point of view the simplest that can be given and immediately yields these formulas in their general form. Yet Cauchy established them only for the case in which the sum on the left-hand side reduces to a single term.

There was therefore still a gap to fill, and this is what \bsc{Schaar} did in a work entitled \textit{Mémoires sur les intégrales eulériennes et sur la convergence d'une certaine classe de séries} (\textit{Mémoires couronnés et Mémoires des savants étrangers publiés par l'Académie de Belgique}, vol.~XXII, 1848, pp.~3--25), a work that deserved better than to be forgotten.

\Pg{69} The same is true of \bsc{Genocchi}'s memoir \textit{Sulla formula sommatoria di Eulero e sulla teorica de' residui quadratici} (\textit{Annali di Scienze matematiche e fisiche}, vol.~III, 1852, pp.~406--436), which contains important applications we will discuss later, and of a second memoir by the same author, \textit{Intorno ad alcune formule sommatorie} (\textit{ibid}.,\ vol.~VI, 1855, pp.~70--114), which states precisely the conditions under which Cauchy's and Schaar's formulas apply.

Let us also cite two memoirs of lesser importance, but on the same subject, by \bsc{Tortolini}: \textit{Sopra gli integrali a differenze finite espressi per integrali definiti} (\textit{Annali di Scienze mat.\ e fis}.,\ vol.~IV, 1853), and by \bsc{Mainardi}: \textit{Intorno ad una equazione di Poisson} (\textit{ibid}.).

From then on, the formulas in question seem to have gone almost unnoticed by mathematicians until~1889, when \bsc{Kronecker} returned to the subject in his memoir \textit{Bemerkungen über die Darstellung von Reihen durch Integrale} (\textit{Journal de Crelle}, vol.~105, pp.~345--354), taking Abel's memoirs as his starting point and knowing neither Cauchy's memoir nor those of Schaar and Genocchi.

For his part, Mr.~\bsc{Petersen} gave a proof and various applications of Abel's formula in his \textit{Vorlesungen über Funktionstheorie} (Copenhagen,~1898). Other applications of the summation formulas were given by \bsc{Hermite} and by Messrs.~\bsc{Mellin}, \bsc{Jensen}, and~H.~\bsc{Weber}, in memoirs that we will cite later.

Having in our turn rediscovered the formulas given above, we worked out many of their consequences in a memoir entitled \textit{Quelques applications d'une formule sommatoire générale} (\textit{Acta Societatis Scientiarum Fennicæ}, vol.~XXXI, \no3, 1902), an extract from which was published in volume~XXVII of the \textit{Acta Mathematica}, and on which we have drawn heavily in this book.\par}

\Sect{III-2}{II.}{Some applications of the preceding formulas.}{II. Some applications of the preceding formulas}

\Paragraph{36.} As a first application, let us set $f(z)=\log z$ in formula~\Eref{III}{I}{III}. By the second of equalities~\Eref{III}{I}{12}, it follows that
\[
q(\tau,t) = \arc\tang \frac{t}{\tau}.
\]
Taking $m = 1$, we thus find
\begin{align*}
\log(1\cdot2\dotsm\dotsm n)
= \left(n+\smfrac{1}{2}\right)\log n -n +1
&- 2\int^{\infty}_0 \arc\tang t\,\frac{dt}{\Pow{e}{2\pi t } - 1} \\
&+ 2\int^{\infty}_0 \arc\tang \frac{t}{n}\, \frac{dt}{\Pow{e}{2\pi t } - 1}.
\end{align*}

\Pg{70} On the other hand, Stirling's formula gives
\[
\log(1\cdot2\dotsm\dotsm n)
= \left(n+\smfrac{1}{2}\right)\log n - n + \log\sqrt{2\pi} + \eps(n),
\EqnTag{III}{II}{1}
\]
where~$\eps(n)$~tends to zero as~$n$ increases indefinitely; since the last term of our previous equality has the same property, we deduce
\[
1 - 2\int^{\infty}_0 \arc\tang t\, \frac{dt}{\Pow{e}{2\pi t} - 1}
  = \log\sqrt{2\pi}.
\EqnTag{III}{II}{2}
\]

Next let $f(z)=\smfrac{1}{z}$, so that $q(\tau,t)=-\smfrac{t}{\Pow{\tau}{2}+\Pow{t}{2}}$, and let us again apply formula~\Eref{III}{I}{III}. On letting~$n$ tend to infinity, we have
\[
\lim_{n=\infty} \biggl(\sum^n_m \frac{1}{\nu} - \log n\biggr)
  = \smfrac{1}{2m} - \log m
    + 2\int^{\infty}_0 \frac{t}{\Pow{m}{2} +\Pow{t}{2}}\, \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

For $m = 1$, the left-hand side is, by definition, equal to \textit{\Example{12}Euler's constant}; denoting it by~$C$, we therefore have
\[
C = \smfrac{1}{2}
    + 2\int^{\infty}_0 \frac{t}{1 + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{III}{II}{3}
\]
an expression due to Poisson\footnotemark\footnotetext{\textit{Mémoires de l'Institut de France}, year~1811, second part, p.~223.}. On the other hand, by adding the sum $1 + \smfrac{1}{2} + \dotsb +\smfrac{1}{m-1}$ to both sides of the earlier equality, we deduce a formula convenient for computing~$C$:
\[
C = 1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{m-1} + \smfrac{1}{2m} - \log m
    + 2\int^{\infty}_0 \frac{t}{\Pow{m}{2} + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

The preceding applications had already been given by Plana and Abel in the memoirs cited on \Pgref{page}{68}.

\Paragraph{37.} Now let us set $f(z) = \Pow{e}{-xz}$ in our formulas, so that
\[
p(\tau,t)= \Pow{e}{-x\tau}\, \cos xt, \quad
q(\tau,t)=-\Pow{e}{-x\tau}\, \sin xt.
\]
We may do this provided~$x$ is \textit{real and positive}, for the conditions on \Pgref{page}{57} then hold whatever $\alpha$ and~$\beta$ may be.

\Pg{71} Let us first apply formula~\Eref{III}{I}{V}, \Pgref{page}{61}, with $m = 1$; this gives
\[
\frac{1}{\Pow{e}{x}-1} = - \smfrac{1}{2} + \smfrac{1}{x}
  + 2\int^{\infty}_0 \frac{\sin xt}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{III}{II}{4}
\]
an equality due to Legendre. By expanding the last term in powers of~$x$ and comparing the result with equality~\Eref{II}{II}{5}, \Pgref{page}{32}, we deduce the following expression for the Bernoulli numbers:
\[
B_k = 4k \int^{\infty}_0 \frac{\Pow{t}{2k-1}\, dt}{\Pow{e}{2\pi t} - 1}
= \frac{2k(2k-1)}{\pi} \int^{\infty}_0
    \Pow{t}{2k-2}\, \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt.
\EqnTag{III}{II}{5}
\]
Euler had already given it in a different form. It was precisely from this expression that Plana and Abel established their summation formula.

Formula~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, gives us, on setting $m = 1$, $0 <\alpha < 1$, and multiplying both sides by~$\Pow{e}{\alpha x}$,
\[
\frac{\Pow{e}{\alpha x}}{\Pow{e}{x} - 1} = \smfrac{1}{x}
  + 2\int^{\infty}_0 \Psi(\alpha,t)\, \sin xt\, dt
  - 2\int^{\infty}_0    X(\alpha,t)\, \cos xt\, dt.
\]

Replacing $\alpha$ and~$x$ in this equality by~$x$ and~$z$, respectively, and then expanding the right-hand side in \Example{65}ascending powers of~$z$, we deduce, by comparison with equality~\Eref{II}{II}{9}, \Pgref{page}{33}, the following expressions for the polynomials~$\varphi_\nu(x)$\footnotemark\footnotetext{If in formulas~\Eref{III}{II}{6} we substitute for the expressions~$\Psi(x, t)$ and~$X(x, t)$ their expansions
\[
\Psi(x,t) = \sum^{\infty}_1 \Pow{e}{-2\nu\pi t}\, \cos 2\nu\pi x,\qquad
   X(x,t) = \sum^{\infty}_1 \Pow{e}{-2\nu\pi t}\, \sin 2\nu\pi x,
\]
which follow at once from equality~\Eref{III}{I}{10}, \Pgref{page}{58}, we recover formulas \Eref{II}{II}{11} and~\Eref{II}{II}{13} of \no\Sref{18}.}:
\[
\EqnTag{III}{II}{6}
\left\{
\begin{aligned}
\varphi_{2k}(x)
&= \Pow{(-1)}{k+1} 4k \int^{\infty}_0 \Pow{t}{2k-1}\, \Psi(x,t)\, dt \\
\varphi_{2k+1}(x)
&= \Pow{(-1)}{k+1} (4k+2) \int^{\infty}_0 \Pow{t}{2k}\,  X(x,t)\, dt
\end{aligned}
\qquad
\begin{aligned}
&(k=1, 2, \dotsc),   \vphantom{\Bigg|} \\
&(k=0, 1, 2, \dotsc).\vphantom{\Bigg|}
\end{aligned}
\right.
\]

It is easy to see that these expressions represent analytic functions of~$x$ that are holomorphic in the strip between the imaginary axis and the line parallel to it through the point $x = 1$. Since we have proved equalities~\Eref{III}{II}{6} for $0<x<1$, it \Pg{72} follows, by the fundamental principle of analytic continuation, that they hold at every point of this strip.

On the other hand, since the right-hand sides of equalities~\Eref{III}{II}{6} are periodic functions of~$x$ with period~$1$, we can say that for real values of~$x$ they agree with the functions denoted above by $\overline{\varphi}_{2k}(x)$ and $\overline{\varphi}_{2k+1}(x)$ (\textit{see} \Pgref{p.}{34}).

Let us turn to the formulas of \no\Sref{34}. Setting $m = 1$, $\alpha =\smfrac{1}{2}$ in formula~\Eref{III}{I}{X}, multiplying both sides by~$\Powfr{e}{\fnfrac{x}{2}}$, and replacing~$x$ by~$2iz$, we deduce
\[
\fsec z = 2 \int_0^\infty
              \frac{\Pow{e}{2zt} + \Pow{e}{-2zt}}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\]
Let us expand the right-hand side in powers of~$z$ and compare the result with equality~\Eref{II}{II}{7}, \Pgref{page}{33}; this gives\footnotemark\footnotetext{This expression is due to \bsc{Catalan} (\textit{Mémoires de la Société des Sciences de Liége}, series~II, vol.~XII, p.~110).}
\[
E_k = \Pow{4}{k+1} \int_0^\infty \frac{\Pow{t}{2k}\, dt}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}.
\EqnTag{III}{II}{7}
\]

For any value of~$\alpha$ between $0$ and~$1$, the same formula~\Eref{III}{I}{X} gives us, on multiplying by~$\Pow{e}{\alpha x}$,
\[
\frac{\Pow{e}{\alpha x}}{\Pow{e}{x} + 1}
  = 2 \int_0^\infty    X_{1}(\alpha,t)\, \cos xt\, dt
  - 2 \int_0^\infty \Psi_{1}(\alpha,t)\, \sin xt\, dt.
\]
Comparing this equality with equality~\Eref{II}{II}{19}, \Pgref{page}{36}, leads to the following expressions for the polynomials~$\chi_\nu(x)$:
\[
\left\{
\begin{aligned}
  \chi_{2k}(x)   &= \Pow{(-1)}{k}   2 \int_0^\infty \Pow{t}{2k}\,   X_1(x,t)\, dt \\
  \chi_{2k+1}(x) &= \Pow{(-1)}{k+1} 2 \int_0^\infty \Pow{t}{2k+1}\, \Psi_1(x,t)\, dt
  \end{aligned}
  \right.
  \qquad (k=0, 1, 2, \dotsc).
\EqnTag{III}{II}{8}
\]

Equalities~\Eref{III}{II}{8} hold in the same strip as equalities~\Eref{III}{II}{6}, and for real values of~$x$ their right-hand sides agree with the periodic functions $\overline{\chi}_{2k}(x)$ and $\overline{\chi}_{2k+1}(x)$, defined on \Pgref{page}{37}. They also make it clear that, in \Pg{73} the interval $0<x<1$, the polynomial~$\chi_{2k}(x)$ keeps a constant sign, namely that of~$\Pow{(-1)}{k}$, and that~$\chi_{2k+1}(x)$ has no zero there other than $x =\smfrac{1}{2}$\footnotemark\footnotetext{Formulas~\Eref{III}{II}{6} are generally attributed to Raabe and formulas~\Eref{III}{II}{8} to Hermite. But in fact these formulas are found in Cauchy's memoir of~1814 (\textit{Œuvres}, series~I, vol.~I, pp.~458--460) and, according to Cauchy, can be deduced from various results found by Euler.}.

\Paragraph{38.} To close these applications, of which we could easily give more, we will show how our general formulas yield the properties of the sums
\[
\sum_{\nu=0}^{n-1} \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{\nu}{2}},
\EqnTag{III}{II}{9}
\]
which Gauss was the first to introduce into analysis. The numbers $n$ and~$p$ are relatively prime positive integers, one even and the other odd\footnote{ If $n$ and~$p$ are both odd, the sum~\Eref{III}{II}{9} is obviously equal to~$1$.}.

To do this, let us go back to the results established in \no\Sref{31}; setting $f(z) = \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{z}{2}}\!\!$, we have the two equalities
\begin{gather*}
  q(\tau,t) = \smfrac{i}{2}\,
    \Powfr{e}{ \fnfrac{ p\pi i}{n}(\Pow{\tau}{2} - \Pow{t}{2}) }
    \biggl(\Powfr{e}{ \fnfrac{2p\pi}{n}\tau t}
         - \Powfr{e}{-\fnfrac{2p\pi}{n}\tau t}\biggr)\,, \\
  \Abs{f(\tau + it)} = \Powfr{e}{-\fnfrac{2p\pi}{n}\tau t}.
\end{gather*}
The latter equality shows that the expression
\[
\Pow{e}{-2p\pi \Abs{t}}\, f(\tau + it)
\]
tends uniformly to zero for $0\leqq\tau\leqq n-\eps$, however small~$\eps$ may be, as~$t$ tends to~$\pm\infty$, and, on the other hand, that the absolute value of this expression remains less than or equal to one for $0\leqq\tau\leqq n$, whatever~$t$ may be. It follows that, if in equality~\Eref{III}{I}{16}, \Pgref{page}{63}, we set $\mu = p-1$, $\alpha = 0$, $\beta = n$, the integrals taken along the horizontal sides of the contour~$C$ will vanish as $\delta$~increases indefinitely, so that we can apply formula~\Eref{III}{I}{VII} with \Pg{74} $\mu=p-1$. Since, moreover, $q(0, t) = 0$ and~$f(0)-f(n)=0$, we thus find for the sum~\Eref{III}{II}{9} the expression
\[
\int_0^n F_0(\tau)\, d\tau
  + 2 \sum_1^{p-1} \int_0^n F_\nu(\tau)\, d\tau
  + i \int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2}}
    \left(\frac{\Pow{e}{2\pi t} - \Pow{e}{-(4p-2)\pi t}}{\Pow{e}{2\pi t} - 1}\right)\, dt,
\EqnTag{III}{II}{10}
\]
where $F_\nu(z) = \Powfr{e}{\fnfrac{p\pi i}{n}\, \Pow{z}{2}}\, \cos 2\nu\pi z$. Let us write
\[
\int_0^n F_\nu(\tau)\, d\tau
  = \int_0^\infty F_\nu(\tau)\, d\tau
  - \int_n^\infty F_\nu(\tau)\, d\tau.
\]
By equality~\Eref{II}{III}{3}, \Pgref{page}{45}, we have, for $\nu=0,~1, \dotsc,~p-1$,
\[
\int_0^\infty F_\nu(\tau)\, d\tau
  = \smfrac{1}{2}\sqrt{\smfrac{n}{p}}\,
      \Powfr{e}{\fnfrac{\pi i}{4} - \fnfrac{n\pi i}{p}\Pow{\nu}{2}}.
\]
On the other hand, we readily conclude from the inequality
\[
\Abs{F_\nu(\tau + it)} < \Powfr{e}{-\fnfrac{2\pi t}{n}(p\tau - \nu n)}
  \qquad (t>0),
\EqnTag{III}{II}{11}
\]
which is checked at once, that we may write
\[
\int_n^\infty F_\nu(\tau)\, d\tau = i\int_0^\infty F_\nu(n+it)\, dt
  \equiv \frac{i}{2} \int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2} - 2p\pi t}
  (\Pow{e}{2\nu\pi t} + \Pow{e}{-2\nu\pi t})\, dt.
\]
Indeed, Cauchy's fundamental theorem gives us, if~$n'$ and~$\delta$ are positive numbers with~$n'>n$,
\[
\int_n^{n'} F_\nu(\tau)\, d\tau
  = i\int_0^\delta F_\nu(n+it)\, dt
    +  \int_n^{n'} F_\nu(\tau+i\delta)\, d\tau
    - i\int_0^\delta F_\nu(n'+it)\, dt;
\]
since $p\tau - \nu n>0$ for $\tau \geqq n$ when~$\nu$ has any of the values $0,~1, \dotsc,~p-1$, it follows from inequality~\Eref{III}{II}{11} that, when we let first~$\delta$ and then~$n'$ tend to infinity, the last two terms on the right-hand side will vanish in turn, giving just the equality we wanted.

Consequently the sum of the first two terms of expression~\Eref{III}{II}{10} can be put in the form
\[
\Powfr{e}{\fnfrac{\pi i}{4}} \sqrt{\frac{n}{p}}\, \Biggl(
  \smfrac{1}{2} + \sum_{\nu=1}^{p-1} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}}
  \Biggr)
  + i\int_0^\infty \Powfr{e}{-\fnfrac{p\pi i}{n}\Pow{t}{2}} \biggl(
    \frac{\Pow{e}{-(4p-2)\pi t} - 1}{\Pow{e}{2\pi t} - 1}\biggr)\, dt,
\]
\Pg{75} so that the expression itself becomes
\[
\Powfr{e}{\fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}}\, \Biggl(
  \smfrac{1}{2} + \sum^{p-1}_{\nu=1} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}}
  \Biggr)
  + i\int^{\infty}_0 \Powfr{e}{-\fnfrac{p\pi i}{n}\Pow{t}{2}}\, dt.
\]
Now, by equality~\Eref{II}{III}{2}, \Pgref{page}{44}, we have
\[
i\int^{\infty}_0 \Powfr{e}{-\fnfrac{p\pi i}{n} \Pow{t}{2}}\, dt
  = \smfrac{i}{2}\, \Powfr{e}{-\fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}}
  = \smfrac{1}{2}\, \Powfr{e}{ \fnfrac{\pi i}{4}} \sqrt{\smfrac{n}{p}},
\]
and so we arrive at this remarkable relation
\[
\sum^{n-1}_{\nu=0} \Powfr{e}{\fnfrac{p\pi i}{n}\Pow{\nu}{2}}
  = \Powfr{e}{\fnfrac{\pi i}{4}}\sqrt{\smfrac{n}{p}}\,
      \sum^{p-1}_{\nu=0} \Powfr{e}{-\fnfrac{n\pi i}{p}\Pow{\nu}{2}},
\]
which is due to Schaar\footnote{ \textit{Mém.\ cour.\ et autres Mém.\ publiés par l'Académie de Belgique}, vols.~XXIV and~XXV. In the first of the memoirs cited on \Pgref{page}{69}, Genocchi had deduced Schaar's relation and other, more general relations of the same kind from the summation formulas, but his reasoning is not rigorous. \textit{See} also a memoir by Mr.~\bsc{Landsberg}: \textit{Zur Theorie der Gauss'schen Summen und der linearen Transformationen der Thetafunctionen} (\textit{Journal de Crelle}, vol.~111, 1893).}, and from which we immediately deduce, for $p = 2$, Gauss's result:
\[
\sum^{n-1}_{\nu=0} \Powfr{e}{\fnfrac{2\pi i}{n}\Pow{\nu}{2}}
  = \frac{1 - \Pow{i}{n}}{1-i}\sqrt{n},
\]
with $n$~a positive odd integer\footnotemark\footnotetext{Kronecker was the first to establish this formula rigorously by means of the calculus of residues (\textit{Journal de Crelle}, vol.~105, p.~267). \textit{See} also a memoir by Mr.~H.~\bsc{Weber}: \textit{Ueber Abel's Summation endlicher Differenzenreihen (Acta Mathematica}, vol.~XXVII).}.

\Sect{III-3}{III.}{Euler's summation formula and other analogous formulas.}{III. Euler's summation formula and other analogous formulas}

\Paragraph{39.} The preceding applications have already shown the usefulness of the summation formulas established above, and the following chapters will bring out still further their importance for the continuation and asymptotic study of functions. For \Pg{76} numerical calculations, however, it is better to transform these formulas by expanding the definite integrals they contain as series. It is true that most of the series we get this way are divergent, so we cannot carry the approximation on indefinitely. On the other hand, they often have this interesting property, which is precisely what matters most for computation: their successive terms, and their \Example{70}remainder too, begin by decreasing rapidly. It follows that we can often reach great accuracy by computing only a few terms.

We get the series in question by expanding the expressions $p(\tau,t)$ and~$q(\tau,t)$ in the general formulas in ascending powers of~$t$. In general, by Taylor's theorem, if the function~$F(t)$ (real or imaginary) is continuous along with its first $\mu$~derivatives, we have
\[
F(t) = F(0) + F'(0)\frac{t}{1!} +
  \dotsb + \Pow{F}{(\mu-1)}(0) \frac{\Pow{t}{\mu-1}}{(\mu-1)!} + R_\mu,
\]
with
\[
R_\mu = \frac{\Pow{t}{\mu}}{(\mu-1)!}
     \int^1_0 \Pow{(1-u)}{\mu-1} \Pow{F}{(\mu)}(ut)\, du.
\]
Now from equalities~\Eref{III}{I}{12}, \Pgref{page}{58}, when $\nu$~is \textit{even}, we deduce
\[
\Pow{D}{(\nu)}_t p(\tau,0) = \Powfr{(-1)}{\fnfrac{\nu}{2}}\, \Pow{f}{(\nu)}(\tau),\qquad
\Pow{D}{(\nu)}_t q(\tau,0) = 0,
\]
and for $\nu$~\textit{odd},
\[
\Pow{D}{(\nu)}_t p(\tau,0) = 0,\qquad
\Pow{D}{(\nu)}_t q(\tau,0) = \Powfr{(-1)}{\fnfrac{\nu-1}{2}}\, \Pow{f}{(\nu)}(\tau).
\]
Consequently, applying the equality above to the expressions $p(\tau, t)$ and~$q(\tau, t)$ with $\mu= 2k$ or~$\mu= 2k+1$, we find
\begin{align*}
p(\tau,t)
&= f(\tau) - f''(\tau)\, \frac{\Pow{t}{2}}{2!} + \dotsb
    + \Pow{(-1)}{k-1}\,\Pow{f}{(2k-2)}(\tau)\, \frac{\Pow{t}{2k-2}}{(2k-2)!}
    + p_{2k}(\tau,t), \\
q(\tau,t)
&= f'(\tau)t - f'''(\tau)\, \frac{\Pow{t}{3}}{3!} + \dotsb
    + \Pow{(-1)}{k-1}\, \Pow{f}{(2k-1)}(\tau)\, \frac{\Pow{t}{2k-1}}{(2k-1)!}
    + q_{2k+1}(\tau,t),
\end{align*}
where $p_{2k}(\tau,t)$ and~$q_{2k+1}(\tau,t)$ denote, respectively, the expressions
\[
\frac{\Pow{(-1)}{k}}{2}\, \frac{\Pow{t}{2k}}{(2k-1)!}
  \int^1_0 \Pow{(1-u)}{2k-1}\bigl[\Pow{f}{(2k)}(\tau+iut)
                                + \Pow{f}{(2k)}(\tau-iut)\bigr]\, du,
\]
\Pg{77} and
\[
\frac{\Pow{(-1)}{k}}{2}\, \frac{\Pow{t}{2k+1}}{(2k)!}
  \int^1_0 \Pow{(1-u)}{2k} \bigl[\Pow{f}{(2k+1)}(\tau+iut)
                               + \Pow{f}{(2k+1)}(\tau-iut)\bigr]\, du.
\]

Now substituting the expansions we have just written for $p(\tau, t)$ and~$q(\tau, t)$, we find successively: by equality~\Eref{III}{II}{5}, \Pgref{page}{71},
\begin{align*}
2\int^{\infty}_0 \frac{q(\tau,t)\, dt}{\Pow{e}{2\pi t} - 1}
&= \frac{B_1}{2}\, f'(\tau) - \frac{B_2}{4}\, \frac{f'''(\tau)}{3!} + \dotsb \\
&\quad + \Pow{(-1)}{k-1} \frac{B_k}{2k}\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!}
  + 2\int^{\infty}_0 \frac{q_{2k+1}(\tau,t)}{\Pow{e}{2\pi t} - 1}\, dt;
\end{align*}
by equality~\Eref{III}{I}{13}, \Pgref{page}{59}, and equalities~\Eref{III}{II}{6}, \Pgref{page}{71},
\begin{align*}
2\int^{\infty}_0 Q(\tau, t)\, dt
&= -\overline{\varphi}_1(\tau)\, f(\tau)
   + \frac{\overline{\varphi}_2(\tau)}{2}\, \frac{f'(\tau)}{1!}
   - \dotsb
   + \frac{\overline{\varphi}_{2k}(\tau)}{2k}\,
     \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!} \\
&\quad + 2\int^{\infty}_0 \bigl[
    p_{2k}(\tau,t)\, X(\tau,t) + q_{2k+1}(\tau,t)\, \Psi(\tau,t)\bigr]\, dt,
\end{align*}
a formula which, for $\tau = \nu+\smfrac{1}{2}$, by virtue of equalities~\Eref{III}{I}{14}, \Pgref{page}{59}, and~\Eref{II}{II}{17}, \Pgref{page}{36}, reduces to the following:
\begin{align*}
2\int^{\infty}_0 \frac{q(\tau,t)\, dt}{\Pow{e}{2\pi t} + 1}
&= \frac{B'_1}{2}\, f'(\tau)
 - \frac{B'_2}{4}\, \frac{f'''(\tau)}{3!} + \dotsb \\
&\quad
 + \Pow{(-1)}{k-1} \frac{B'_k}{2k}\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!}
 + 2\int^{\infty}_0 \frac{q_{2k+1}(\tau,t)}{\Pow{e}{2\pi t} + 1}\, dt;
\end{align*}
by equalities~\Eref{III}{I}{18}, \Pgref{page}{66}, and~\Eref{III}{II}{8}, \Pgref{page}{72},
\begin{align*}
2\int^{\infty}_0 Q_1(\tau,t)\, dt
&= \overline{\chi}_0(\tau)\, f(\tau)
  -\overline{\chi}_1(\tau)\, \frac{f'(\tau)}{1!}
  + \dotsb
  -\overline{\chi}_{2k-1}(\tau)\, \frac{\Pow{f}{(2k-1)}(\tau)}{(2k-1)!} \\
&\quad + 2\int^{\infty}_0 \bigl[
    p_{2k}(\tau, t)\, X_1(\tau,t) + q_{2k+1}(\tau,t)\, \Psi_1(\tau,t)\bigr]\, dt;
\end{align*}
and finally, by equality~\Eref{III}{II}{7}, \Pgref{page}{72},
\begin{align*}
2\int^{\infty}_0 \frac{p(\tau, t)\, dt}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}
&= \frac{1}{2} \left[
     E_0\,f(\tau) - \frac{E_1}{4}\, \frac{f''(\tau)}{2!} + \dotsb \right. \\
&\qquad\
   \left. + \Pow{(-1)}{k-1}\, \frac{E_{k-1}}{\Pow{4}{k-1}}\,
                      \frac{\Pow{f}{(2k-2)}(\tau)}{(2k-2)!} \right]
   + 2\int^{\infty}_0 \frac{p_{2k}(\tau,t)}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\end{align*}

\Paragraph{40.} Substituting the expansions above in the formulas established in the first section of this chapter, we deduce \Pg{78} several familiar summation formulas. Thus formulas~\Eref{III}{I}{III}, \Pgref{page}{61}, and~\Eqr{III.I.Ipr}{(I${}'$)}, \Pgref{page}{59}, give, respectively,
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \smfrac{1}{2} \bigl[f(m)+f(n)\bigr] + \int^n_m f(\tau)\, d\tau \\
&\quad
  + \sum^k_{\nu=1} \Pow{(-1)}{\nu-1} \frac{B_\nu}{2\nu}\,
    \dfrac{\Pow{f}{(2\nu-1)}(n) - \Pow{f}{(2\nu-1)}(m)}{(2\nu-1)!} + R,
\qquad
\end{aligned}
\right.
\EqnTag{III}{III}{1}
\end{flalign*}
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \int^{\beta}_{\alpha} f(\tau)\, d\tau \\
&\quad
  + \sum^{2k}_1 \frac{\Pow{(-1)}{\nu}}{\nu}\
    \frac{\overline{\varphi}_\nu(\beta)\,  \Pow{f}{(\nu-1)}(\beta)
         -\overline{\varphi}_\nu(\alpha)\, \Pow{f}{(\nu-1)}(\alpha)}{(\nu-1)!}
  + R;
\end{aligned}
\right.
\EqnTag{III}{III}{2}
\end{flalign*}
and on setting $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$ (\textit{see} \Pgref{p.}{36}), we get
\begin{flalign*}
\left\{
\begin{aligned}
\sum^n_m f(\nu)
&= \int^{n+\frac{1}{2}}_{m-\frac{1}{2}} f(\tau)\, d\tau \\
&\quad
  + \sum^k_1 \Pow{(-1)}{\nu}\, \frac{B'_\nu}{2\nu}\,
    \frac{\Pow{f}{(2\nu-1)}(n + \fnfrac{1}{2})
        - \Pow{f}{(2\nu-1)}(m - \fnfrac{1}{2})}{(2\nu-1)!} + R.
\end{aligned}
\right.
\EqnTag{III}{III}{3}
\end{flalign*}
Formula~\Eqr{III.I.IXpr}{(IX${}'$)}, \Pgref{page}{66}, gives us
\[
\sum^n_m \Pow{(-1)}{\nu} f(\nu)
= \sum^{2k-1}_0 \Pow{(-1)}{\nu}\,
      \frac{\overline{\chi}_\nu(\beta)\,  \Pow{f}{(\nu)}(\beta)
           -\overline{\chi}_\nu(\alpha)\, \Pow{f}{(\nu)}(\alpha)}{\nu!} + R,
\EqnTag{III}{III}{4}
\]
and in particular, for $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$,
\[
\left\{
\begin{aligned}
&\sum^n_m \Pow{(-1)}{\nu} f(\nu) \\
&\quad
  = \frac{1}{2} \sum^{k-1}_0 \Pow{(-1)}{\nu}\, \frac{E_\nu}{\Pow{4}{\nu}}\,
      \frac{\Pow{(-1)}{n}\, \Pow{f}{(2\nu)}(n + \frac{1}{2})
          + \Pow{(-1)}{m}\, \Pow{f}{(2\nu)}(m - \frac{1}{2})}{(2\nu)!} + R.
\end{aligned}
\right.
\EqnTag{III}{III}{5}
\]
Finally, by letting~$\alpha$ tend to~$m$ and~$\beta$ to~$n$ in~\Eref{III}{III}{4}, or by using formula~\Eref{III}{I}{XI}, \Pgref{page}{67}, we find
\[
\EqnTag{III}{III}{6}
\left\{
\begin{aligned}
\sum^n_m &\Pow{(-1)}{\nu}
f(\nu) = \smfrac{1}{2} \bigl[\Pow{(-1)}{m} f(m) + \Pow{(-1)}{n} f(n)\bigr] \\
& + \sum^k_1 \Pow{(-1)}{\nu-1}\, \frac{(\Pow{2}{2\nu} - 1)\,B_\nu}{2\nu}\,
  \frac{\Pow{(-1)}{n}\, \Pow{f}{(2\nu-1)}(n) - \Pow{(-1)}{m}\, \Pow{f}{(2\nu-1)}(m)}
       {(2\nu - 1)!}
  + R.
\end{aligned}
\right.
\]

\Pg{79} Still other formulas could be deduced from equality~\Eref{III}{I}{20}, \Pgref{page}{67}, and from equalities \Eref{III}{I}{16} and~\Eref{III}{I}{VII}, \Pgref{page}{63}\footnotemark\footnotetext{The formula obtained from~\Eref{III}{I}{VII} by expanding its last term as a series was noted by Kronecker (\textit{Sitzungsberichte der Akademie zu Berlin}, 1885, p.~862).}.

Equality~\Eref{III}{III}{1} is the famous summation formula discovered by Euler and Maclaurin\footnotemark\footnotetext{Applications of formula~\Eref{III}{I}{III} to Euler's formula were pointed out in succession by Schaar, Genocchi, and~Petersen in their works cited in \no\Sref{35}. See also pp.~17--23 of our memoir.}; formula~\Eref{III}{III}{6} was given by Boole, formula~\Eref{III}{III}{2} by Sonin and Hermite\footnotemark\footnotetext{\textit{Journal de Crelle}, vol.~116, pp.~133--156.}, and formula~\Eref{III}{III}{4} by Hermite\footnotemark\footnotetext{\textit{Ibid}.,\ p.~145.}.

The results of \no\Sref{39} give the exact expression for the remainder~$R$ in the preceding formulas at once and make it easy to calculate an upper bound for it.

Suppose, for example, that for every real value of~$t$ we have
\[
\Abs{\Pow{f}{(\mu)}(\tau+it)} < M_\mu(\tau),
\]
where~$M_{\mu}(\tau)$ is a positive quantity that will in general depend on~$\tau$ and~$\mu$; it follows that
\begin{align*}
\Abs{p_{2k}(\tau,t)}   &< M_{2k}(\tau)\,   \frac{\Pow{t}{2k}}{(2k)!}, \\
\Abs{q_{2k+1}(\tau,t)} &< M_{2k+1}(\tau)\, \frac{\Pow{t}{2k+1}}{(2k+1)!}.
\end{align*}
Using equalities~\Eref{III}{II}{5}, \Pgref{page}{71}, and~\Eref{III}{II}{7}, \Pgref{page}{72}, we deduce for the remainder in Euler's formula~\Eref{III}{III}{1} the inequality
\[
\Abs{R} < \frac{B_{k+1}}{(2k+2)!}\,
                  \bigl[M_{2k+1}(m) + M_{2k+1}(n)\bigr],
\]
and for the remainder in formula~\Eref{III}{III}{5},
\[
\Abs{R} < \frac{1}{2(2k)!}\;\frac{E_k}{\Pow{4}{k}}\,
  \Bigl[M_{2k}\bigl(m - \smfrac{1}{2}\bigr)
      + M_{2k}\bigl(n + \smfrac{1}{2}\bigr)\Bigr].
\]

If the function~$f(z)$ has singular points inside the strip $\alpha <\tau < \beta$, the formulas above must be modified as described in \nos\Sref{32} and~\Sref{34}.

\Paragraph[\Pg{80}]{41.} The expressions found above for the remainder in Euler's formula and in analogous formulas differ from those found in the elementary treatments of these formulas. But we will see that these latter expressions, too, fit quite naturally with our general results.

To this end, let us return to formula~\Eref{III}{I}{16}, \Pgref{page}{63}, and let the number~$\mu$ in it increase indefinitely. The last two terms will obviously tend to \textit{zero}, so that we get
\[
\sum^n_m f(\nu) = \int^{\beta}_{\alpha}f(\tau)\, d\tau
  + 2\sum^{\infty}_1 \int^{\beta}_{\alpha} f(\tau)\, \cos 2\nu\pi\tau\, d\tau.
\EqnTag{III}{III}{7}
\]

By integration by parts we also have
\begin{align*}
&2\int^{\beta}_{\alpha} f(\tau)\, \cos 2\nu\pi\tau\, d\tau \\
& \quad
  = f(\beta)\,  \frac{\sin 2\nu\pi\beta}{\nu\pi}
  - f(\alpha)\, \frac{\sin 2\nu\pi\alpha}{\nu\pi}
  - \int^{\beta}_{\alpha} f'(\tau)\, \frac{\sin 2\nu\pi\tau}{\nu\pi}\, d\tau,
\end{align*}
and using equality~\Eref{II}{II}{14}, \Pgref{page}{35}, we can therefore write equation~\Eref{III}{III}{7} in the form
\[
\EqnTag{III}{III}{8}
\sum^n_m f(\nu) = \int^{\beta}_{\alpha} f(\tau)\, d\tau
+ \overline{\varphi}_1(\alpha)\, f(\alpha)
- \overline{\varphi}_1(\beta)\,  f(\beta)
+ \int^{\beta}_{\alpha} \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau.
 \]

But this last conclusion calls for some care, since we tacitly assumed that the expression
\[
  \int^{\beta}_{\alpha}f'(\tau)\, \overline{\varphi}_1(\tau)\, d\tau
+ \int^{\beta}_{\alpha}f'(\tau) \sum^k_1\frac{\sin 2\nu\pi\tau}{\nu\pi}\, d\tau
\EqnTag{III}{III}{9}
\]
vanishes for $k = \infty$. This is by no means obvious, since the series defining~$\overline{\varphi}_1(\tau)$ does not converge uniformly between the limits of integration. Our conclusion is nevertheless correct, for it follows from the remarks on \Pgref{page}{35} that the absolute value of the sum
\[
\overline{\varphi}_1(\tau) + \sum^k_1\frac{\sin 2\nu\pi\tau}{\nu\pi}
\]
remains less than a finite quantity~$M$ for every value of~$k$ and \Pg{81} every point~$\tau$ of the interval $\alpha\leqq \tau \leqq \beta$. It also follows that if we remove from this interval, on each side of each of the points $m,~m + 1, \dotsc,~n$, a segment of length~$\eps$ as small as one pleases, we can choose the integer~$k$ large enough that, in the rest of the interval, the sum in question is numerically less than any number~$\eta$ fixed in advance. Under these conditions, the absolute value of expression~\Eref{III}{III}{9} is therefore less than the product of $\eta(\beta -\alpha) + 2\eps M(n-m+1)$ and the maximum of $\Abs{f'(\tau)}$ on the interval $\alpha\leqq \tau \leqq \beta$, from which we conclude that the expression does indeed vanish for $k = \infty$.

With the relations [see equality~\Eref{II}{II}{16} on \Pgref{page}{36}]
\[
\overline{\varphi}'_{\nu+1}(\tau)
  = (\nu+1)\overline{\varphi}_\nu(\tau)\qquad (\nu=1, 2,\dotsc),
\]
successive integrations by parts give
\begin{align*}
\int^{\beta}_{\alpha} \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau
&= \smfrac{1}{2!} \bigl[\overline{\varphi}_2(\beta)  f'(\beta)
                       -\overline{\varphi}_2(\alpha) f'(\alpha)\bigr]
  - \int^{\beta}_{\alpha} \overline{\varphi}_2(\tau)\,
      \frac{f''(\tau)}{2!}\, d\tau, \\[1ex]
\int^{\beta}_{\alpha} \overline{\varphi}_2(\tau)\, \frac{f''(\tau)}{2!}\, d\tau
&= \smfrac{1}{3!} \bigl[\overline{\varphi}_3(\beta)\,  f''(\beta)
                     -\overline{\varphi}_3(\alpha)\, f''(\alpha)\bigr]
  - \int^{\beta}_{\alpha} \overline{\varphi}_3(\tau)\,
      \frac{f'''(\tau)}{3!}\, d\tau,
\end{align*}
and so on; we can therefore deduce from equality~\Eref{III}{III}{8} the following equality:
\[
\EqnTag{III}{III}{10}
\sum^n_m f(\nu) = \int^{\beta}_{\alpha}\, f(\tau)\, d\tau
  + \sum^{2k}_1 \frac{\Pow{(-1)}{\nu}}{\nu}\
      \frac{\overline{\varphi}_\nu(\beta)\,  \Pow{f}{(\nu-1)}(\beta)
           -\overline{\varphi}_\nu(\alpha)\, \Pow{f}{(\nu-1)}(\alpha)}{(\nu-1)!}
  + R,
\]
where
\[
R = -\frac{1}{(2k)!} \int^{\beta}_{\alpha}
      \overline{\varphi}_{2k}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau.
\]
This is formula~\Eref{III}{III}{2} with a new expression for the remainder.

Now let~$\alpha$ tend to~$m$ and~$\beta$ to~$n$. The expressions $\overline{\varphi}_1(\alpha)$ and~$\overline{\varphi}_1(\beta)$ will tend to~$\smfrac{1}{2}$ and to~$-\smfrac{1}{2}$, respectively, so that equality~\Eref{III}{III}{8} becomes
\[
\sum^n_m f(\nu)
  = \int^n_m f(\tau)\, d\tau
  + \smfrac{1}{2} \bigl[f(m) + f(n)\bigr]
  + \int^n_m \overline{\varphi}_1(\tau)\, f'(\tau)\, d\tau.
\EqnTag{III}{III}{11}
\]
On the other hand, by virtue of the properties of the functions~$\overline{\varphi}_\nu(\tau)$ proved on \Pgref{page}{36}, equality~\Eref{III}{III}{10} will reduce to Euler's formula with \Pg{82} this new expression for the remainder, due to Poisson:
\[
R = -\frac{1}{(2k)!} \int^n_m
       \overline{\varphi}_{2k}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau.
\]
Integrating by parts, we first get
\[
R = \frac{1}{(2k+1)!}\int^n_m
      \overline{\varphi}_{2k+1}(\tau)\, \Pow{f}{(2k+1)}(\tau)\, d\tau,
\]
then, noting that $\overline{\varphi}_{2k+1}(\tau)=\smfrac{\overline{P}'_{2k+2}(\tau)}{2k+2}$,
\[
R = -\frac{1}{(2k+2)!} \int^n_m
       \overline{P}_{2k+2}(\tau)\, \Pow{f}{(2k+2)}(\tau)\, d\tau,
\EqnTag{III}{III}{12}
\]
an expression due to Jacobi.

For $\alpha=m-\smfrac{1}{2}$, $\beta=n+\smfrac{1}{2}$, equality~\Eref{III}{III}{10} gives us formula~\Eref{III}{III}{3} with the remainder
\[
R = \frac{1}{(2k+1)!} \int^{n + \frac{1}{2}}_{m - \frac{1}{2}}
      \overline{\varphi}_{2k+1}(\tau)\, \Pow{f}{(2k+1)}(\tau)\, d\tau.
\]

These transformations also apply to formula~\Eref{III}{I}{20}, \Pgref{page}{67}. Thus, letting~$\mu$ increase to infinity, we deduce from it
\[
\sum^n_m \Pow{(-1)}{\nu}\, f(\nu)
  = 2\sum^{\infty}_0 \int^{\beta}_{\alpha} f(\tau)\, \cos(2\nu + 1)\pi\tau\, d\tau,
\EqnTag{III}{III}{13}
\]
and then, integrating by parts and using equality~\Eref{II}{II}{21}, \Pgref{page}{37},
\[
\sum^n_m \Pow{(-1)}{\nu}\, f(\nu)
  = \overline{\chi}_0(\beta)f(\beta) - \overline{\chi}_0(\alpha)f(\alpha)
    - \int^{\beta}_{\alpha} \overline{\chi}_0(\tau)\, f'(\tau)\, d\tau.
\EqnTag{III}{III}{14}
\]
By transforming the last term of this equality using relations~\Eref{II}{II}{22}, \Pgref{page}{37}, we recover formula~\Eref{III}{III}{4} with
\[
R = \frac{1}{(2k-1)!} \int^{\beta}_{\alpha}
      \overline{\chi}_{2k-1}(\tau)\, \Pow{f}{(2k)}(\tau)\, d\tau,
\]
an expression due to Hermite. Letting~$\alpha$ tend to~$m$ and~$\beta$ to~$n$ \Pg{83} (\textit{see} \Pgref{p.}{37}), we deduce Boole's formula~\Eref{III}{III}{6} with the remainder
\[
R = -\frac{1}{(2k)!} \int^n_m
       \overline{\chi}_{2k}(\tau)\,\Pow{f}{(2k+1)}(\tau)\, d\tau,
\]
given by Mr.~Darboux\footnotemark\footnotetext{\textit{Sur les développements en série des fonctions d'une seule variable (Journal de Mathématiques}, 3rd~series, vol.~II, 1876).}. On the other hand, by setting $\alpha = m-\smfrac{1}{2}$, $\beta = n+\smfrac{1}{2}$, we recover formula~\Eref{III}{III}{5} with a new expression for the remainder.

The argument that gave us equalities \Eref{III}{III}{8} and~\Eref{III}{III}{14} requires that the function~$f(z)$ be holomorphic on the segment $\alpha\leqq \tau \leqq \beta$ of the real axis. This condition is also sufficient, for when it holds, we can take the height of the rectangle~$C$ that served as the contour of integration small enough that~$f(z)$ is holomorphic inside the rectangle and on its contour. It follows that equalities~\Eref{III}{I}{16}, \Pgref{page}{63}, and~\Eref{III}{I}{20}, \Pgref{page}{67}, and consequently equalities \Eref{III}{III}{8} and~\Eref{III}{III}{14} as well, are valid.

But once equalities \Eref{III}{III}{8} and~\Eref{III}{III}{14} have been established, we see at once that they still hold as long as~$f(\tau)$ and~$f'(\tau)$ are finite and continuous for $\alpha\leqq \tau \leqq \beta$\footnotemark\footnotetext{It follows from the argument on \Pgref{page}{80} that formulas \Eref{III}{III}{7} and~\Eref{III}{III}{13} also continue to hold under the stated condition.}. Indeed, by integrating we find (see \Pgref{page}{35}):
\[
\int^{\nu+1}_{\nu} \overline{\varphi}_1(\tau)\, f'(\tau )\, d\tau
  = \smfrac{1}{2} \bigl[f(\nu) + f(\nu + 1)\bigr]
    - \int^{\nu+1}_{\nu} f(\tau)\, d\tau.
\]
Now let $\nu = m,~m + 1, \dotsc,~n-1$ in turn and add the results: we get equality~\Eref{III}{III}{11}, and equalities \Eref{III}{III}{8} and~\Eref{III}{III}{14} are verified in the same way.

Now we have just seen that the summation formulas \Eref{III}{III}{1} to~\Eref{III}{III}{6}, with the expressions for the remainder~$R$ given above, follow from equalities \Eref{III}{III}{8} and~\Eref{III}{III}{14} by simple integrations. We can therefore assert that each of these formulas is valid as long as the function~$f(\tau)$ and its derivatives, up to the highest order that appears in it, are finite and continuous for $\alpha\leqq \tau \leqq \beta$. \Paragraph[\Pg{84}]{42.} Setting $m = n = 0$, $\alpha = -x$, $\beta = 1-x$, $f(z)=F(z+x)$ in formula~\Eref{III}{III}{7}, and assuming also that $0<x<1$, we deduce
\[
F(x) = \int^1_0 F(\tau)\, d\tau
  + 2\sum^{\infty}_1 \int^1_0 F(\tau)\, \cos 2\nu\pi(\tau-x)\, d\tau.
\EqnTag{III}{III}{15}
\]
This is \textit{Fourier's expansion}, which, by the remark made at the foot of \Pgref{page}{83}, is thus established on the assumption that $F(x)$ and~$F'(x)$ are finite and continuous for $0\leqq x\leqq 1$\footnotemark\footnotetext{When~$F(x)$ has a discontinuity at the point~$x$, the left-hand side of equality~\Eref{III}{III}{15} is to be replaced by $\lim\limits_{\eps=0}\fnfrac{1}{2}\bigl[F(x-\eps) + F(x+\eps)\bigr]$, as we can again readily conclude from the calculation indicated at the end of \no\Sref{41}.

Equality~\Eref{III}{III}{13} leads to another form of Fourier's expansion.}.

Let us also describe the method Cauchy used to establish this expansion in his memoir of~1826\footnotemark\footnotetext{Cauchy's reasoning in this very condensed memoir is rather tangled where the convergence of Fourier's expansion is concerned, and the criticisms Dirichlet made of it in his famous memoir, \textit{Sur la convergence des séries trigonométriques qui servent à représenter une fonction arbitraire entre des limites données} (\textit{Journal de Crelle}, vol.~4, 1829), are, beyond question, perfectly fair. Yet Cauchy's memoir contains all the elements of an exact proof, such as we present it here, and it is curious that Dirichlet did not notice.}, cited on \Pgref{page}{68}, a method that in a good many cases makes it very easy to compute the coefficients of the expansion. We will make the following assumptions:

\primo~\textit{$F(z)$ is an analytic function of the variable $z \equiv \tau +it$ that is holomorphic in the strip $0\leqq\tau\leqq 1$};

\secundo~\textit{The equality $\lim\limits_{t=\pm\infty} \Pow{e}{-2\pi\Abs{t}}\,F(\tau+it)=0$ holds uniformly for $0\leqq\tau\leqq 1$}.

With this understood, let us return to formula~\Eref{III}{I}{8}, \Pgref{page}{56}, choosing the contour~$C$ as described, making the same substitutions as we made above in formula~\Eref{III}{III}{7}, and also making substitutions~\Eref{III}{I}{15} on \Pgref{page}{62}. As we let~$\delta$ tend to infinity, the integrals taken along the horizontal sides of the contour~$C$ will vanish by virtue of condition~\secundo. On the other hand, the terms $\Pow{e}{2\nu\pi iz}$ and~$\Pow{e}{-2\nu\pi iz}$ that occur in expressions~\Eref{III}{I}{15} give rise to four integrals whose sum reduces to the \Pg{85} real part of the expression
\[
2i\int_0^\infty \Pow{e}{-2\nu\pi i\,(x-it)}\, \bigl[F(it) - F(1+it)\bigr]\, dt,
\]
or, setting $F(\tau\pm i t) = p(\tau,t)\pm i q(\tau,t)$ and
\[
\left\{
\begin{aligned}
A_\nu
&= \phantom{-}2\int_0^\infty \Pow{e}{-2\nu\pi t} \bigl[q(1,t)-q(0,t)\bigr]\, dt, \\[1ex]
B_\nu
&=           -2\int_0^\infty \Pow{e}{-2\nu\pi t} \bigl[p(1,t)-p(0,t)\bigr]\, dt,
\end{aligned}
\right.
\EqnTag{III}{III}{16}
\]
to
\[
A_\nu\, \cos 2\nu\pi x + B_\nu\, \sin 2\nu\pi x.
\]
All told, then, we find
\[
F(x) = A_0 + \sum_1^\mu (A_\nu\, \cos 2\nu\pi x
                       + B_\nu\, \sin 2\nu\pi x) + R_\mu,
\]
where $A_0 = \dint_0^1 F(\tau)\, d\tau$, and where the remainder~$R_\mu$ is equal to the real part of the expression
\[
2i\int_0^\infty \frac{\Pow{e}{-2\mu\pi t - 2\mu\pi ix}}
                     {\Pow{e}{2\pi t + 2\pi ix} - 1}\,
  \bigl[F(it) - F(1+it)\bigr]\, dt.
\]
Now $R_\mu$ obviously vanishes for $\mu=\infty$, so that we get\footnotemark\footnotetext{These results still hold if the function~$F(z)$, while satisfying the other conditions stated above, becomes infinite at~$z=0$ or at~$z=1$ to an order less than \textit{one}, as can easily be proved by an argument like that of \no\Sref{29}.}
\[
F(x) = A_0 + \sum_1^\infty (A_\nu\, \cos 2\nu\pi x
                          + B_\nu\, \sin 2\nu\pi x)\qquad (0<x<1).
\EqnTag{III}{III}{17}
\]

As a first example, take $F(z) = \log(\sin\pi z)$. Taking the note below into account, we see at once that the preceding results apply. Now in the present case $F(1 + it) - F(it) = -\pi i$ (\textit{see} \Pgref{p.}{49}), and hence
\[
p(1,t) - p(0,t) = 0,\qquad  q(1,t) - q(0,t) = -\pi.
\]
It follows from~\Eref{III}{III}{16} that $A_\nu = -\smfrac{1}{\nu}$, $B_\nu = 0$, and since we have, \Pg{86} moreover, by \Pgref{page}{50}, $A_0 = -\log 2$, equality~\Eref{III}{III}{17} becomes
\[
\log(\sin \pi x) = -\log 2 - \sum^{\infty}_1 \frac{\cos 2\nu\pi x}{\nu}.
\EqnTag{III}{III}{18}
\]

For a second example, let us take $F(z) = \log\Gamma(z)$. The preceding results still apply under this hypothesis, as follows from the properties of~$\Gamma(z)$ proved in \Go{en-5}{Chapter~IV}.

The equality $\Gamma(1+z) = z\Gamma (z)$ gives us
\[
F(1+it) - F(it) = \log it = \log t + \smfrac{\pi i}{2},
\]
so that
\[
p(1,t) - p(0,t) = \log t,\qquad q(1,t) - q(0,t) = \smfrac{\pi}{2},
\]
and hence
\[
A_\nu = \pi\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, dt = \smfrac{1}{2\nu},\qquad
B_\nu =  -2\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \log t\, dt.
\]

We find the value of~$B_\nu$ by differentiating the equality
\[
\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \Pow{t}{\eps}\, dt
  = \Gamma(1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}.
\]
with respect to~$\eps$, which gives
\[
\int^{\infty}_0 \Pow{e}{-2\nu\pi t}\, \Pow{t}{\eps}\,\log t\, dt
  = \Gamma'(1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}
  - \Gamma (1+\eps) \Pow{(2\nu\pi)}{-(1+\eps)}\, \log(2\nu\pi),
\]
and then letting~$\eps$ tend to zero. Since we have~$\Gamma(1)=1$ and $\Gamma'(1) = -C$, we thus find

\[
B_\nu = \frac{C + \log(2\nu\pi)}{\nu\pi}.
\]
We will also show later (\Pgref{p.}{90}) that $A_0=\log \sqrt{2\pi}$, and, taking into account result~\Eref{III}{III}{18} above and equality~\Eref{II}{II}{13}, \Pgref{page}{35}, we finally get Kummer's expansion:
\begin{align*}
\log\Gamma(x)
&= \log\sqrt{2\pi} - (C+\log 2\pi) \left(x-\smfrac{1}{2}\right) \\
&\quad
  - \smfrac{1}{2}\log(2\sin\pi x)
  + \smfrac{1}{\pi} \sum^{\infty}_1 \frac{\log\nu}{\nu}\, \sin 2\nu\pi x.
\end{align*}

\setcounter{footnote}{0}\PaperStart{5}{Chapter IV. The functions Γ(x), ζ(s), ζ(s,w)}
\PartTitle{\Pg{87}Chapter~IV.}{The functions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}
\Sect{IV-1}{I.}{Various expressions for~$\log\Gamma(x)$ and its derivatives in the form of definite integrals.}{I. Various expressions for log Γ(x) and its derivatives in the form of definite integrals}

\Paragraph{43.} To deduce these expressions from the general formulas established in the preceding chapter, we will use the equality
\[
\Pow{D}{(2)}_x\log\Gamma(x) = \sum^{\infty}_0 \frac{1}{\Pow{(x+\nu)}{2}}.
\EqnTag{IV}{I}{1}
\]

We must therefore substitute into our formulas
\[
f(z) = \frac{1}{\Pow{(x+z)}{2}},
\EqnTag{IV}{I}{2}
\]
from which it follows, by equalities~\Eref{III}{I}{12}, \Pgref{page}{58}, that
\[
p(\tau,t) =  \frac{\Pow{(x+\tau)}{2} - \Pow{t}{2}}
                  {\Pow{[\Pow{(x+\tau)}{2}+\Pow{t}{2}]}{2}},
\qquad
q(\tau,t) = -\frac{2(x+\tau)t}
                  {\Pow{[\Pow{(x+\tau)}{2} + \Pow{t}{2}]}{2}}.
\]

Suppose that \textit{the real part of the variable $x$ is positive}. The last three conditions stated on \Pgref{page}{57} will then hold in the half-plane~$\tau\geqq 0$, so that we can apply formula~\Eref{III}{I}{IV}, \Pgref{page}{61}, with~$m=0$. We thus find
\[
\Pow{D}{(2)}_x\log\Gamma(x) = \frac{1}{x} + \frac{1}{2\Pow{x}{2}}
  + 4x \int^{\infty}_0 \frac{t}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
                       \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
and then, by integrating and denoting the constant of integration by~$K$,

\[
D_x\log\Gamma(x)
  = K + \log x - \smfrac{1}{2x}
    - 2\int^{\infty}_0 \frac{t}{\Pow{x}{2} + \Pow{t}{2}}\,
                       \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
\Pg{88} and, by a second integration,
\[
\log\Gamma(x) = K' + Kx + \left(x - \smfrac{1}{2}\right)\log x - x + J(x),
\EqnTag{IV}{I}{3}
\]
where~$K'$ denotes a new constant and~$J(x)$ the expression
\[
J(x) = 2\int^{\infty}_0 \arc\tang\frac{t}{x}\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{IV}{I}{4}
\]
which can also be written, by integration by parts,
\[
J(x) = \frac{1}{\pi} \int^{\infty}_0 \frac{x}{\Pow{x}{2} + \Pow{t}{2}}\,
         \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt.
\EqnTagX{IV.I.4pr}{(4')}
\]

We find the values of the constants $K$ and~$K'$ at once by comparing~\Eref{IV}{I}{3} with equality~\Eref{III}{II}{1} on \Pgref{page}{70}. But if we do not want to use this last equality, we can still easily find $K$ and~$K'$ from the well-known properties of the function~$\Gamma(x)$ expressed by the equations
\[
\Gamma(x+1) = x\Gamma(x),\qquad \Gamma(x)\Gamma(1-x) = \frac{\pi}{\sin\pi x}.
\EqnTag{IV}{I}{5}
\]

Indeed, if we subtract equality~\Eref{IV}{I}{3} from the one we deduce from it by replacing $x$ by~$x+1$, we find, by virtue of the first property,
\[
(K-1) + \left(x + \smfrac{1}{2}\right)\log\left(1 + \smfrac{1}{x}\right)
  + J(x+1) - J(x) = 0.
\]
Now as $x$~increases indefinitely, the last two terms will vanish, while the second term will tend to~$1$. Hence~$K=0$.

By the second property, we have, for $x = \smfrac{1}{2} + iu$,
\[
\Gamma\left(\smfrac{1}{2} + iu\right)
\Gamma\left(\smfrac{1}{2} - iu\right)
  = \frac{2\pi \Pow{e}{-\pi u}}{1 + \Pow{e}{-2\pi u}},
\]
from which we deduce the equality

\[
\text{Real part of }
\log\Gamma\left(\smfrac{1}{2} + iu\right)
  = \log\sqrt{2\pi} - \smfrac{\pi u}{2} + \eps(u)\ \footnotemark,
\postdisplaypenalty=10000 \]
\NoteAfterDisplay{For the notation~$\eps(u)$, \textit{see} the note on \Pgref{page}{49}.}\noindent\ignorespaces which Stieltjes had already used for a similar question\footnotemark\footnotetext{\textit{Sur le développement de~$\log\Gamma(a)$} (\textit{Journal de Liouville}, vol.~V, 1889).}.

\Pg{89} On the other hand, let us set $x =\smfrac{1}{2}+iu$ in equality~\Eref{IV}{I}{3}. An elementary calculation gives
\[
\text{Real part of }\left(x-\smfrac{1}{2}\right) \log x
  = -u\arc\tang 2u
  = -\smfrac{\pi u}{2} + \smfrac{1}{2} + \eps(u);
\]
since, moreover, by equality~\Eqr{IV.I.4pr}{($4'$)}, $J\left(\smfrac{1}{2}+iu\right)$~vanishes for~$u = \infty$\ \footnotemark\footnotetext{Indeed, we have
\[
\Abs{\Pow{x}{2} + \Pow{t}{2}} \geqq \Abs{u}
\]
for every value of~$t$, and on the other hand
\[
\Abs{\Pow{x}{2} + \Pow{t}{2}} > \fnfrac{\Pow{u}{2}}{2}\qquad\text{for}\qquad
\Pow{t}{2} < \fnfrac{\Pow{u}{2}}{2},
\]
from which the stated proposition follows readily.}, we have
\[
\text{Real part of }\log \Gamma \left(\smfrac{1}{2} + iu\right)
  = K' - \smfrac{\pi u}{2}+\eps(u).
\]

Comparing this expression with the preceding one gives
\[
K' = \log\sqrt{2\pi},
\]
and so we finally have\footnote{ Formula~\Eref{IV}{I}{7} is due to \bsc{Poisson} (\textit{Mémoires de l'Institut}, year~1811, second part, p.~221).---\textit{See} also \bsc{Legendre}, \textit{Exercices de Calcul intégral}, 5th~part, p.~190. It was \bsc{Schaar} who first applied formula~\Eref{III}{I}{IV} to the study of the function~$\Gamma(x)$, in the memoir cited on \Pgref{page}{68}.}
\begin{gather*}
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x + J(x),
\EqnTag{IV}{I}{6} \\
D_x \log\Gamma(x) = \log x - \smfrac{1}{2x} + J'(x).
\EqnTag{IV}{I}{7}
\end{gather*}

We can write~\Eref{IV}{I}{6} in the asymptotic form
\[
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x +\eps(x),
\EqnTag{IV}{I}{8}
\]
and by replacing~$x$ with~$x+\xi$ we readily deduce
\[
\log\Gamma(x + \xi)
  = \log\sqrt{2\pi} + \left(x + \xi - \smfrac{1}{2}\right)\log x - x + \eps(x).
\EqnTag{IV}{I}{9}
\]

\Pg{90} Using~\Eref{IV}{I}{8}, we will calculate \textit{Raabe's integral}
\[
R(v) \equiv \int^{v+1}_{v} \log\Gamma(x)\, dx.
\]
Integrating the right-hand side of this equality~\Eref{IV}{I}{8}, we get
\[
R(v) = \log\sqrt{2\pi} + v\log v - v + \eps(v).
\]
But on the other hand we have
\[
R'(v) = \log\Gamma(v+1) - \log\Gamma(v) = \log v,
\]
from which it follows, on integrating and denoting a constant by~$K$, that
\[
R(v) = K + v\log v - v.
\]
Comparing these expressions gives $K=\log\sqrt{2\pi}$, $\eps(v)\equiv 0$, and hence
\[
\int^{v+1}_{v}\log\Gamma(x)\, dx = \log\sqrt{2\pi} + v\log v - v.
\]

For $v = 0$, this expression reduces to~$\log\sqrt{2\pi}$ (\textit{cf}.~\Pgref{p.}{86}).

\Paragraph{44.} To establish equality~\Eref{IV}{I}{6}, we had to assume that the real part of the variable~$x$ was positive, and indeed it is easy to see that the imaginary axis forms a \textit{cut} for the integral~$J(x)$, so that this integral represents distinct analytic functions to the right and to the left of that axis\footnotemark\footnotetext{\textit{Cf}.~two memoirs by Hermite published in volumes 91 and~92 of the \textit{Journal de Crelle}. The notion of a cut was, moreover, familiar to Cauchy, who had encountered examples of it as early as his first investigations of definite integrals. \textit{See}, for example, \textit{Œuvres}, series~II, vol.~VI, 1826, p.~271, where Cauchy proves that the integral
\[
\int^{\pi}_{-\pi}\frac{f(\Pow{e}{ip})\, dp}{1 - s\,\Pow{e}{-ip}}
\]
is equal to~$2\pi\,f(s)$ or to~$0$, according as $\Abs{s}<1$ or~$\Abs{s}>1$. General observations on this subject can be found in the \textit{Mémoire sur les fonctions continues} (\textit{Œuvres}, series~I, vol.~VIII, 1844, pp.~145--160) and in the \textit{Mémoire sur diverses propriétés remarquables et très générales des fonctions continues} (\textit{Ibid}.,\ vol.~IX, 1845, pp.~32--53).}. For definiteness, we will denote these functions by~$J_{+}(x)$ and~$J_{-}(x)$, respectively.

\Pg{91} Let us find the difference between the values these two functions take at a point~$x'$ on the positive imaginary axis. The expression
\[
\varphi(t,x) \equiv \frac{1}{\pi}\, \frac{x}{\Pow{x}{2} + \Pow{t}{2}}
  \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right),
\]
in the integral~$J(x)$ has the points~$t=\pm ix$ as poles of the first order. As the difference~$x-x'$ tends to \textit{zero}, its real part remaining positive, the pole~$t=-ix$ will come from below the real axis to coincide with the point~$-ix'$ on that axis, so that the integral~$J(x)$ will no longer make sense. But to get around this difficulty we need only deform the path of integration in~$J(x)$ to avoid the singular point in question, for example by replacing a small segment~$ac$ of the real axis containing the point~$-ix'$ with a semicircle~$ab_1c$ with its convex side up, as shown in the figure below. The value of the function~$J_{+}(x)$ at the point~$x'$ will then be represented by the integral $\dint \varphi(t,x')\,dt$ taken along the path~$0\,ab_1\,c\,\infty$, and by similar reasoning we can show that the value~$J_{-}(x')$ equals the same integral taken along the symmetric path~$0\,ab_2\,c\infty$. Thus the difference $J_{+}(x') - J_{-}(x')$ is expressed by the integral $\dint\varphi(t,x')\,dt$ taken along the closed contour~$ab_1\,cb_2\,a$. This integral equals the product of~$-2\pi i$ and the residue of~$\varphi(t,x')$ at the pole~$t=-ix'$, that is, $-\log(1 - \Pow{e}{2\pi ix'})$.

\Figure{3}{103}

Thus at every point of the positive imaginary axis we have
\[
J_{+}(x) = J_{-}(x) - \log(1 - \Pow{e}{2\pi ix}),
\]
and it follows, by the principle established in \no\Sref{9}, that the expression $J(x) - \log(1 - \Pow{e}{2\pi ix})$ gives the analytic continuation of the function~$J_{+}(x)$ beyond this straight line. In the same way we can prove that the continuation of~$ J_{+}(x)$ beyond the negative part of the \Pg{92} imaginary axis is given by the expression~$J(x) - \log(1 - \Pow{e}{-2\pi ix})$. We thus arrive finally at the conclusion that \textit{when the real part of the variable~$x$ is negative, formula~\Eref{IV}{I}{6} must be replaced by the following:}
\[
\log\Gamma(x) = \log\sqrt{2\pi}
              + \left(x - \smfrac{1}{2}\right)\log x - x + J(x)
              - \log(1 - \Pow{e}{\pm 2\pi ix}),
\EqnTag{IV}{I}{10}
\]
\textit{where, in the last term, we must choose the sign $+$~or the sign~$-$ according as the point~$x$ lies above or below the real axis}\footnote{ The argument of the variable~$x$ is assumed to lie between the limits $-\pi$ and~$\pi$.}.

But there is another, much more direct method for continuing the function~$ J_{+}(x)$. Indeed, it is enough to apply to the integral~$J(x)$ the well-known device of turning, through a suitable angle, the straight line that serves as the path of integration\footnotemark\footnotetext{It seems that Mr.~Mellin was the first to apply this idea to the integral~$J(x)$ (\textit{Acta Societatis Scientiarum Fennicæ}, vol.~XXXI, \no2, 1902, p.~45).}, a device we will make extensive use of again in the last chapter of this book.

Let~$J_{\psi}(x)$ denote the integral $\dint\varphi(t,x)\,dt$, taken from~$0$ to~$\infty$ along the ray~$D_\psi$ that makes the angle~$\psi$ with the positive real axis, and suppose also that $-\smfrac{\pi}{2} < \psi<\smfrac{\pi}{2}$. As the point~$t$ describes the ray~$D_\psi$, the only two singular points~$\pm it$ of the expression~$\varphi(t,x)$, considered as a function of~$x$, will remain on the straight line through the origin perpendicular to~$D_\psi$. In each of the half-planes on either side of this line, $J_\psi(x)$~will obviously represent a continuous function of~$x$ with a continuous derivative, and hence a holomorphic analytic function. From now on, by $J_\psi(x)$ we will mean the one of these functions defined in the half-plane containing the positive real axis, so that if we set $x=r\,\Pow{e}{i\theta}$, the angle~$\theta$ will lie between the limits
\[
\psi - \smfrac{\pi}{2} < \theta < \psi + \smfrac{\pi}{2}.
\EqnTag{IV}{I}{11}
\]

With this settled, I claim that~$J_\psi(x)$ \textit{gives the analytic continuation of~$J_{+}(x)$ in the domain~\Eref{IV}{I}{11}}. It is enough to show that the \Pg{93} two functions take the same values on the positive real axis. To that end I draw two circular arcs with the origin as center, one~$ab$ of radius~$\eps$, the other~$AB$ of radius~$R$, both lying between the positive real axis and the ray~$D_\psi$, as shown in \Go{en-fig-4}{Figure~4}.

For any positive value of the variable~$x$, the integral $\dint\varphi(t,x)\,dt$, taken along the contour of the quadrilateral~$aABba$ with its straight and curved sides, will obviously reduce to \textit{zero}, since $\varphi(t,x)$ is holomorphic throughout this domain, whatever $\eps$ and~$R$ may be.

\Figure{4}{105}

I now let~$\eps$ tend to \textit{zero} and~$R$ to infinity. Since the product~$t\varphi(t,x)$ tends uniformly to \textit{zero} on each of the arcs $ab$ and~$AB$, the integrals along these arcs will vanish in the limit. Hence the integral $\dint\varphi(t,x)\,dt$, taken along the positive real axis, will have the same value as when we take the ray~$D_\psi$ as the path of integration; that is, we will have $J_{+}(x) = J_\psi(x)$ for every positive value of~$x$. \hfill\CQFD

\Paragraph{45.} After this digression, which has given us a chance to recall two general methods frequently used in the theory of functions, we will return to expression~\Eref{IV}{I}{1} and apply to it formula~\Eqr{III.I.IIpr}{(II${}'$)} on \Pgref{page}{59}, with~$m = 0$, $\alpha = -\xi$ ($0 < \xi < 1$). If we also replace~$x$ by~$x + \xi$ and assume that the real part of the variable~$x$ is positive, we find
\[
\Pow{D}{(2)}_x \log\Gamma(x+\xi)
  = \frac{1}{x}
  + \int^{\infty}_0 \frac{2(\Pow{x}{2}
    - \Pow{t}{2})}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\, X(\xi,t)\, dt
  + \int^{\infty}_0 \frac{4xt}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
      \Psi(\xi,t)\, dt.
\]

Integrating, we deduce
\[
D_x \log\Gamma(x+\xi)
  = \log x - \int^{\infty}_0 \frac{2x}{\Pow{x}{2} + \Pow{t}{2}}\, X(\xi,t)\, dt
  - \int^{\infty}_0 \frac{2t}{\Pow{x}{2} + \Pow{t}{2}}\, \Psi(\xi,t)\, dt.
\]
Indeed, the constant of integration is zero, since the right-hand \Pg{94} side can be written as $\log x + \eps(x)$, and the asymptotic expression for the left-hand side, by~\Eref{IV}{I}{7}, has precisely this form.

Before carrying out the second integration, we will transform the integrals using the relations\footnotemark\footnotetext{These relations follow at once on observing that the quotient~\Eref{III}{I}{10} on \Pgref{page}{58} is the derivative of the expression $-\smfrac{1}{2\pi i}\log(\Pow{e}{2\pi iz} - 1)$, which, on setting $z = \tau + it$, can be put in the form $i[\,\overline{\Psi}(\tau,t) + i\overline{X}(\tau,t)]$.}:
\[
\Psi(\tau,t) = D_t \overline{\Psi}(\tau,t),\qquad
X(\tau,t)    = D_t \overline{X}(\tau,t),
\EqnTag{IV}{I}{12}
\]
where
\begin{align*}
  \overline{\Psi}(\tau,t)
  &=  \smfrac{1}{4\pi} \log(1 - 2\Pow{e}{-2\pi t}\, \cos 2\pi\tau + \Pow{e}{-4\pi t}), \\
  \overline{X}(\tau,t)
  &= -\smfrac{1}{2\pi} \arc\tang\left(
          \frac{\sin 2\pi\tau}{\Pow{e}{2\pi t} - \cos 2\pi\tau}
  \right).
\end{align*}
Integrating by parts and noting that
\[
\overline{\Psi}(\tau,\infty) = 0,\qquad
\overline{X}(\tau,\infty) = 0,\qquad
\overline{X}(\tau,0) = \smfrac{1}{2}\left(\tau - \smfrac{1}{2}\right),
\]
we find that~$D_x\log\Gamma(x+\xi)$ can be put in the form
\[
\log x + \frac{\xi-\smfrac{1}{2}}{x}
  - \int^{\infty}_0 \frac{4xt}{\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\, \overline{X}(\xi,t)\, dt
  + \int^{\infty}_0 \frac{2(\Pow{x}{2} - \Pow{t}{2})}
                         {\Pow{(\Pow{x}{2} + \Pow{t}{2})}{2}}\,
    \overline{\Psi}(\xi,t)\, dt.
\]

Integrating once more, we now have
\[
\log\Gamma(x+\xi) = \log\sqrt{2\pi}
  + \left(x + \xi - \smfrac{1}{2}\right)\log x - x + J(x,\xi),
\EqnTag{IV}{I}{13}
\]
with
\[
J(x,\xi) = \int^{\infty}_0 \frac{2t}{\Pow{x}{2} + \Pow{t}{2}}\,
             \overline{X}(\xi,t)\, dt
  - \int^{\infty}_0 \frac{2x}{\Pow{x}{2} + \Pow{t}{2}}\,
             \overline{\Psi}(\xi,t)\, dt.
\EqnTag{IV}{I}{14}
\]

The value~$\log\sqrt{2\pi}$ of the constant of integration is found by comparing with the asymptotic formula~\Eref{IV}{I}{9} and noting that~$J(x, \xi)$ vanishes for $x = \infty$. Expression~\Eref{IV}{I}{13} is due to Mr.~Landsberg, who found it by another route\footnotemark\footnotetext{\textit{Sur un nouveau développement de la fonction gamma (Mém.\ cour.\ et autres Mém.\ publiés par l'Académie de Belgique}, vol.~LV, 1897).}.

\Paragraph[\Pg{95}]{46.} Now let us apply formula~\Eref{III}{III}{8}, \Pgref{page}{80}, with $m = 0$, $\alpha=-\xi$ ($0<\xi<1$), replace $x$ by~$x + \xi$, and let~$n$ tend to infinity. Observing that $\overline{\varphi}_1(-\xi)=\smfrac{1}{2}-\xi$, we find
\[
\Pow{D}{(2)}_x \log\Gamma(x+\xi)
  = \smfrac{1}{x} - \frac{\xi - \fnfrac{1}{2}}{\Pow{x}{2}}
  - 2 \int^{\infty}_{-\xi}
    \frac{\overline{\varphi}_1(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{3}},
\EqnTag{IV}{I}{15}
\]
and then, by integrating and finding the constant as above,
\[
D_x\log\Gamma(x+\xi)
  = \log x + \frac{\xi - \fnfrac{1}{2}}{x}
  + \int^{\infty}_{-\xi}
    \frac{\overline{\varphi}_1(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{2}}.
\EqnTag{IV}{I}{16}
\]

I say that the last term is the derivative of the expression
\[
-\int^{\infty}_{-\xi} \frac{\overline{\varphi}_1(\tau)\, d\tau}
                           {x + \xi + \tau}.
\EqnTag{IV}{I}{17}
\]
This can be checked at once, assuming that the expression makes sense. Now it does, for the equality $\overline{\varphi}_1(\tau)\Sic{8} = \tau - \nu - \smfrac{1}{2}$, which holds for $\nu < \tau < \nu + 1$ (\textit{see} \Pgref{p.}{35}), gives us
\[
-\int^{\nu+1}_{\nu} \frac{\overline{\varphi}_1 (\tau)}{x + \tau}\, d\tau
  = \left(x + \nu + \smfrac{1}{2}\right)
      \log\left(1 + \smfrac{1}{x + \nu}\right) - 1,
\EqnTag{IV}{I}{18}
\]
and the expansion of the right-hand side in descending powers of~$x + \nu$ starts with a term in~$\Pow{(x + \nu)}{-2}$. We also conclude from this that expression~\Eref{IV}{I}{17} vanishes for~$x = \infty$.

Integrating equality~\Eref{IV}{I}{16} and taking the asymptotic formula~\Eref{IV}{I}{9} into account, we then find
\[
\log\Gamma(x+\xi)
  = \log\sqrt{2\pi} + \left(x+\xi-\smfrac{1}{2}\right)\log x - x
  - \int^{\infty}_{-\xi} \frac{\overline{\varphi}_1(\tau)\, d\tau}{x+\xi+\tau}.
\EqnTag{IV}{I}{19}
\]
Referring back to equality~\Eref{IV}{I}{13} above, we conclude that the integral~\Eref{IV}{I}{17} gives a new expression for~$J(x,\xi)$.

The remarks made on \Pgref{page}{83} show that equality~\Eref{IV}{I}{15} holds for every value of~$x$ for which the function~\Eref{IV}{I}{2} and its first derivative, after~$x$ has been replaced by~$x + \xi$ in both, are finite and continuous for real values of~$z$ greater than or equal to~$-\xi$. So this equality holds throughout the plane except on the \Pg{96} negative real axis, and by the preceding reasoning the same will be true of equalities \Eref{IV}{I}{16} and~\Eref{IV}{I}{19}\footnotemark\footnotetext{The expression~$J(x,\xi)$ can be put in other forms, which we will indicate in a few words. If in~\Eref{IV}{I}{17} we replace $\overline{\varphi}_1(\tau)$~by series~\Eref{II}{II}{14} (\Pgref{p.}{35}), we find, by an argument that does call for some care,
\[
J(x,\xi) = \sum^{\infty}_1 \int^{\infty}_{-\xi}
  \frac{\sin 2\nu\pi\tau}{\nu\pi}\, \frac{d\tau}{x+\xi+\tau},
\]
an expansion that is uniformly convergent in every finite region having no point in common with the negative real axis.

Replacing $\sin 2\nu\pi\tau$ in this expansion by exponentials and using the notation
\[
\text{Ei}(z) = \int^{z}_{\infty} \frac{\Pow{e}{-z}}{z}\, dz,
\]
after some easy simplifications we come to this new expression
\[
J(x,\xi) = \lim_{n=\infty} \sideset{}{'}\sum^{+n}_{-n}
  \Pow{e}{2\nu\pi i(x+\xi)}\, \frac{\text{Ei}(2\nu\pi ix)}{2\nu\pi i}\qquad
  (\nu \neq 0),
\]
which Mr.~Landsberg gave in the memoir cited on \Pgref{page}{94}.}.

For $\xi = 0$, equality~\Eref{IV}{I}{19} gives us back formula~\Eref{IV}{I}{6} with this new expression for~$J(x)$:
\[
J(x) = -\int^{\infty}_0 \frac{\overline{\varphi}_1(\tau)}{x+\tau}\, d\tau,
\EqnTag{IV}{I}{20}
\]
which Stieltjes used in his work on Stirling's formula (\textit{see} the memoir cited on \Pgref{page}{88}).

Equality~\Eref{IV}{I}{18} also lets us write
\[
J(x) = \sum^{\infty}_0 \left[\left(x + \nu + \smfrac{1}{2}\right)\,
     \log\frac{x + \nu + 1}{x + \nu} - 1\right],
\]
an expression due to Gudermann that gives the analytic continuation of the function~$J_{+}(x)$ throughout the plane.

\Sect{IV-2}{II.}{Asymptotic expansions of~$\log\Gamma(x)$.}{II. Asymptotic expansions of log Γ(x)}

\Paragraph{47.} The famous \Example{22}asymptotic expansion used to compute~$\log\Gamma(x)$ for large values of~$x$, and \Pg{97} generally called, by extension, \textit{Stirling's series}, follows from formula~\Eref{IV}{I}{6} when we expand the integral~$J(x)$ in descending powers of~$x$.

Using expression~\Eqr{IV.I.4pr}{($4'$)} and equality~\Eref{III}{II}{5}, \Pgref{page}{71}, we find
\[
J(x) = \frac{B_1}{1\cdot 2}\, \frac{1}{x}
     - \frac{B_2}{3\cdot 4}\, \frac{1}{\Pow{x}{3}} + \dotsb
     + \Pow{(-1)}{k-1}\frac{B_k}{(2k-1)2k}\, \frac{1}{\Pow{x}{2k-1}} + J_k(x),
\EqnTag{IV}{II}{1}
\]
with
\[
J_k(x) = \frac{\Pow{(-1)}{k}}{\Pow{x}{2k+1}}\, \frac{1}{\pi}
  \int^{\infty}_0 \frac{\Pow{t}{2k}}{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}\,
      \log\left(\frac{1}{1 - \Pow{e}{-2\pi t}}\right)\, dt.
\EqnTag{IV}{II}{2}
\]

We reach the same expansion by integrating expression~\Eref{IV}{I}{20} by parts, in calculations exactly analogous to those on \Pgref{page}{81}, but the remainder~$J_k(x)$ then takes the form
\[
J_k(x) = -\frac{1}{(2k+2)}
  \int^{\infty}_0 \frac{\overline{P}_{2k+2}(\tau)}{\Pow{(x+\tau)}{2k+2}}\, d\tau.
\EqnTag{IV}{II}{3}
\]

Now let us expand the remainder~$J(x,\xi)$ of formula~\Eref{IV}{I}{13} in descending powers of~$x$. To do so, let us first use expression~\Eref{IV}{I}{14}. Noting that equalities~\Eref{III}{II}{6} (\Pgref{p.}{71}) can, by virtue of relations~\Eref{IV}{I}{12} (\Pgref{p.}{94}), be written
\begin{align*}
  \varphi_{2k}(x)
  &= \Pow{(-1)}{k}\, (2k-1)2k \int^{\infty}_0 2\Pow{t}{2k-2}\, \overline{\Psi}(x,t)\, dt, \\[1ex]
  \varphi_{2k+1}(x)
  &= \Pow{(-1)}{k}\, 2k(2k+1) \int^{\infty}_0 2\Pow{t}{2k-1}\, \overline{X}(x,t)\, dt,
\end{align*}
we find at once
\[
J(x,\xi)
  = \frac{\varphi_2(\xi)}{1\cdot 2}\,    \frac{1}{x}
  - \frac{\varphi_3(\xi)}{2\cdot 3}\,    \frac{1}{\Pow{x}{2}} + \dotsb
  + \frac{\varphi_{2k}(\xi)}{(2k-1)2k}\, \frac{1}{\Pow{x}{2k-1}} + J_k(x,\xi),
\EqnTag{IV}{II}{4}
\]
with
\[
J_k(x,\xi)
  = \frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k-1}} \int^{\infty}_0
      \frac{2\Pow{t}{2k}}{\Pow{x}{2}
      + \Pow{t}{2}}\, \overline{\Psi}(\xi,t)\, dt
  + \frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k-2}} \int^{\infty}_0
      \frac{2\Pow{t}{2k-1}}{\Pow{x}{2}
      + \Pow{t}{2}}\, \overline{X}(\xi,t)\, dt.
\]

Integrating expression~\Eref{IV}{I}{17} by parts (\textit{see} \no\Sref{41}), we recover expansion~\Eref{IV}{II}{4} with this new expression for the remainder:
\[
J_k(x,\xi) = - \frac{1}{2k} \int^{\infty}_{-\xi}
  \frac{\overline{\varphi}_{2k}(\tau)\, d\tau}{\Pow{(x + \xi + \tau)}{2k}}.
\]

\Pg{98} The expansion of~$J(x,\xi)$ was given by Hermite and Sonin\footnotemark\footnotetext{\textit{Journal de Crelle}, volumes 115 and~116.}.

For $\xi =\frac{1}{2}$, replacing~$J(x,\xi)$ in formula~\Eref{IV}{I}{13} by expansion~\Eref{IV}{II}{4} and taking equalities~\Eref{II}{II}{17} (\Pgref{p.}{36}) into account, we deduce
\[
\log\Gamma\left(x + \smfrac{1}{2}\right)
  = \log\sqrt{2\pi} + x\log x - x
  + \sum^k_1 \Pow{(-1)}{\nu} \frac{B'_\nu}{(2\nu-1)2\nu}\,
             \frac{1}{\Pow{x}{2\nu-1}} + R_k,
\]
with
\[
R_k = \frac{\Pow{(-1)}{k+1}}{\pi}\, \frac{1}{\Pow{x}{2k-1}}
  \int^{\infty}_0 \frac{\Pow{t}{2k}}{\Pow{x}{2} + \Pow{t}{2}}\, \log(1 + \Pow{e}{-2\pi t})\, dt,
\]
or, alternatively,
\[
R_k = -\frac{1}{2k}\int^{\infty}_{-\fnfrac{1}{2}}\;
  \frac{\overline{\varphi}_{2k}(\tau)\, d\tau}
       {\Pow{\Bigl(x + \smfrac{1}{2} + \tau\Bigr)}{2k}}.
\]
This expansion is due to Gauss, apart from the expression for the remainder.

\Paragraph{48.} Let us now find an upper bound for the remainder $J_k(x)$ of Stirling's series, starting for this purpose with expression~\Eref{IV}{II}{3}. For brevity we will denote by~$T_\nu$ the general term of the series in question:
\[
T_\nu = \Pow{(-1)}{\nu-1}\, \frac{B_\nu}{(2\nu-1)2\nu}\, \frac{1}{\Pow{x}{2\nu-1}},
\]
so that the term immediately preceding~$J_k(x)$ is~$T_k$.

First suppose that~$x$ is \textit{real and positive}. Since the expression~$\overline{P}_{2k+2}(\tau)$ has the sign of $\Pow{(-1)}{k+1}$ (\textit{cf}.~\Pgref{p.}{36}), we see that~$J_k(x)$ \textit{has the same sign as the term}~$T_{k+1}$. Since, moreover,
\[
J_k (x) = T_{k+1} + J_{k+1}(x),
\]
and since $J_{k+1}(x)$ and~$T_{k+1}$ have opposite signs, we conclude that~$J_k(x)$ \textit{is numerically less than}~$T_{k+1}$.

Now let $x = r\,\Pow{e}{i\theta}$, with the argument~$\theta$ between $-\pi$ \Pg{99} and~$\pi$. We have
\[
\Pow{\Abs{x+\tau}}{2} = \Pow{r}{2} + 2r\tau\,\cos\theta + \Pow{\tau}{2}
  = \Pow{(r + \tau)}{2} - 4r\tau\, \Pow{\sin}{2}\smfrac{\theta}{2},
\]
and hence, for~$\tau>0$, noting that $4r\tau\leqq\Pow{(r+\tau)}{2}$,
\[
\Pow{\Abs{x+\tau}}{2}\geqq \Pow{(r+\tau)}{2}\, \Pow{\cos}{2}\smfrac{\theta}{2}.
\]

It follows from~\Eref{IV}{II}{3} that the absolute value of~$J_k(x)$ is less than
\[
\frac{\Pow{\left( \fsec\smfrac{\theta}{2} \right)}{2k+2}}{2k+2}
  \int^{\infty}_0 \frac{\Abs{\overline{P}_{2k+2}(\tau)}}
                       {\Pow{(r+\tau)}{2k+2}}\, d\tau
  \equiv \Pow{\left(\fsec\smfrac{\theta}{2}\right)}{2k+2}\, \Abs{J_k(r)};
\]
taking into account the result proved above, we thus arrive at the inequality due to Stieltjes:
\[
\Abs{J_k(r\, \Pow{e}{i\theta})}
  < \Pow{\left(\fsec\smfrac{\theta}{2}\right)}{2k+2}\, \Abs{T_{k+1}}\qquad
  (-\pi < \theta < \pi).
\EqnTag{IV}{II}{5}
\]

We can get more precise results by starting with expression~\Eref{IV}{II}{2}, as we will show as briefly as possible.

As $t$~increases from~$0$ to~$\infty$, the point with affix~$1+\smfrac{\Pow{t}{2}}{\Pow{x}{2}}$, starting from the point~$1$, describes a straight line making the angle~$-2\theta$ with the positive real axis. We conclude that
\[
\begin{aligned}
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}} &\geqq 1\phantom{\sin2\theta}\qquad\text{for} \\[1ex]
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}} &\geqq \Abs{\sin 2\theta}\qquad\text{for}
\end{aligned}
\qquad
\begin{aligned}
  \Abs{\theta} &\leqq \smfrac{\pi}{4},\vphantom{\bigg|} \\[1ex]
  \smfrac{\pi}{4} \leqq \Abs{\theta} &< \smfrac{\pi}{2},\vphantom{\bigg|}
\end{aligned}
\]
and consequently, using equality~\Eref{III}{II}{5} (\Pgref{p.}{71}),
\[
\left\{
\begin{aligned}
  &\Abs{J_k(r\,\Pow{e}{i\theta})} < \Abs{T_{k+1}}\;
      \qquad\text{for} \\[1ex]
  &\Abs{J_k(r\,\Pow{e}{i\theta})} < \Abs{\smfrac{T_{k+1}}{\sin 2\theta}}
      \qquad\text{for}
\end{aligned}
\qquad
\begin{aligned}
  \Abs{\theta} &\leqq \smfrac{\pi}{4}, \\[1ex]
  \smfrac{\pi}{4} \leqq \Abs{\theta} &< \smfrac{\pi}{2}.
\end{aligned}
\right.
\EqnTag{IV}{II}{6}
\]

To find a bound for~$J_k(x)$ when $\Abs{\theta} \geqq \smfrac{\pi}{2}$, we will use the equality
\[
J'_k(x) = 2\frac{\Pow{(-1)}{k+1}}{\Pow{x}{2k+2}}
    \int^{\infty}_0 \frac{\Pow{t}{2k+1}}{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}\,
                    \frac{dt}{\Pow{e}{2\pi t} - 1}.
\EqnTag{IV}{II}{7}
\]
\Pg{100} which we verify immediately by expanding in descending powers of~$x$ the expression for the derivative~$J'(x)$ in the last formula on \Pgref{page}{87}. If, in the integral above, we take as our path of integration the ray making an angle~$\psi$ with the positive real axis, with that angle between $-\smfrac{\pi}{2}$ and~$\smfrac{\pi}{2}$, this equality will hold in the half-plane $\psi - \smfrac{\pi}{2} < \theta < \psi + \smfrac{\pi}{2}$, as we can prove by the same reasoning as on \Pgref{page}{93}.

Now, setting~$t = u\,\Pow{e}{i\psi}$ and $x=r\,\Pow{e}{i\theta}$, we have, for~$u >0$,
\begin{align*}
  \Abs{\Pow{e}{2\pi t} - 1}
    &\geqq \Pow{e}{2\pi u\, \cos\psi} - 1, \\
  \Abs{1 + \smfrac{\Pow{t}{2}}{\Pow{x}{2}}}
    &\geqq \Abs{\sin 2(\theta-\psi)},
\end{align*}
from which it follows, by~\Eref{IV}{II}{7}, that
\[
\Abs{J'_k(x)} < \Abs{\frac{2}{\sin2(\theta-\psi)}\, \frac{1}{\Pow{x}{2k+2}}}
    \int^{\infty}_0 \frac{\Pow{u}{2k+1}\, du}{\Pow{e}{2\pi u\, \cos\psi} - 1}.
\]

Substituting $u\cos\psi =v$, we deduce by equality~\Eref{III}{II}{5} (\Pgref{p.}{71}) that
\[
\Abs{J'_k(x)} < K\, \frac{B_{k+1}}{2k+2}\,\Abs{\frac{1}{\Pow{x}{2k+2}}},
\]
with
\[
K = \Abs{\frac{1}{\sin 2(\theta -\psi)\, \Pow{(\cos\psi)}{2k+2}}},
\]
and hence, integrating~$J'_k(x)$ from infinity to the point~$x$ along the radius vector through that point,
\[
\Abs{J_k(r\,\Pow{e}{i\theta})} < K\, \Abs{T_{k+1}},
\EqnTag{IV}{II}{8}
\]
a result that still holds whenever the conditions $\Abs{\psi} < \smfrac{\pi}{2}$ and~$\Abs{\theta -\psi} < \smfrac{\pi}{2}$ are both satisfied.

If, for example, we set $\psi = \theta \mp\smfrac{\pi}{4}$ according as~$\theta \gtrless 0$, we have
\[
K = \Pow{\Bigl[\fsec \bigl(\Abs{\theta} - \smfrac{\pi}{4}\bigr)\Bigr]}{2k+2},
\]
and inequality~\Eref{IV}{II}{8} holds for $\Abs{\theta} < \smfrac{3}{4}\pi$. Combined with the first of inequalities~\Eref{IV}{II}{6}, it thus gives us a bound for~$\Abs{J_k}$ \Pg{101} that is sharper than Stieltjes's as long as $\Abs{\theta} < \smfrac{\pi}{2}$, and coincides with his bound for~$\Abs{\theta} = \smfrac{\pi}{2}$.

But to get the best result for a given argument~$\theta$, we must obviously choose the angle~$\psi$ to minimize the constant $K$, which gives the condition
\[
\tang\psi\, \tang 2(\theta - \psi) = -\smfrac{1}{k+1}.
\]

Take, for example, $\Abs{\theta} = \smfrac{\pi}{2}$; we find
\[
\Abs{\tang\psi} = \smfrac{1}{\sqrt{2k+3}},
\]
from which it follows that
\[
K = \sqrt{\smfrac{k+2}{2}}
    \Powfr{\left(1 + \smfrac{1}{2k+3}\right)}{\fnfrac{2k+3}{2}}.
\]
Since the second factor of this expression is less than~$\sqrt{e}$, we have, for~$\theta = \pm\smfrac{\pi}{2}$,
\[
\Abs{J_k(x)} < \sqrt{\smfrac{(k+2)e}{2}}\, \Abs{T_{k+1}},
\]
a much sharper bound than Stieltjes's, which is written~$\Pow{2}{k+1}\Abs{T_{k+1}}$.

The bound our method gives for~$\Abs{J_k}$ becomes less precise than Stieltjes's when~$\Abs{\theta}$ exceeds a certain value greater than~$\smfrac{\pi}{2}$. But we must note that as soon as $\Abs{\theta} > \smfrac{\pi}{2}$, equality~\Eref{IV}{I}{10} (\Pgref{p.}{92}) will in general give more precise results than either of these methods. For the integral~$J(x)$ will always be represented by expansion~\Eref{IV}{II}{1}, and since~$J_k(x) \equiv -J_k(-x)$ and the argument of~$-x$ lies between $-\smfrac{\pi}{2}$ and~$\smfrac{\pi}{2}$, we can apply to~$J_k(x)$ the results found above in the case where $\Abs{\theta} < \smfrac{\pi}{2}$. As for the last term of equality~\Eref{IV}{I}{10}, its absolute value is less than
\[
\Abs{\log(1 - \Pow{e}{-2\pi r\, \Abs{\sin\theta}})},
\]
a quantity that will in general be very small compared with the bound \Pg{102} we find for~$\Abs{J_k}$. This would no longer be so if the point~$x$ were very close to the negative real axis, but then we would obviously choose to compute the exact value of the term in question.

\Sect{IV-3}{III.}{The functions $\zeta(s)$ and~$\zeta(s, w)$.}{III. The functions ζ(s) and ζ(s, w)}

\Paragraph{49.} The function~$\zeta(s)$ is represented by the series
\[
\zeta(s) = 1 + \frac{1}{\Pow{2}{s}}
             + \frac{1}{\Pow{3}{s}} + \dotsb
             + \frac{1}{\Pow{n}{s}} + \dotsb,
\EqnTag{IV}{III}{1}
\]
as long as the real part of the complex variable
\[
s \equiv \xi + i\eta
\]
is greater than one. Under the same condition, we also have
\[
\zeta(s) = \frac{1}{\Gamma(s)} \int^{\infty}_0 \frac{\Pow{x}{s-1}\, dx}{\Pow{e}{x} - 1},
\EqnTag{IV}{III}{2}
\]
as is easily proved using the equality
\[
\frac{1}{\Pow{\nu}{s}}
  = \frac{1}{\Gamma(s)} \int^{\infty}_0 \Pow{e}{-\nu x}\, \Pow{x}{s-1}\, dx.
\]

It was from expression~\Eref{IV}{III}{2} that Riemann\footnotemark\footnotetext{\textit{Ueber die Anzahl der Primzahlen unter einer gegebenen Grenze},~1859.}, by an ingenious use of the calculus of residues, was able to continue~$\zeta(s)$ throughout the plane and discover the very interesting properties of this function. We will deduce these same properties from the summation formulas of the preceding chapter.

To this end, let $f(z) = \Pow{z}{-s}$, which gives
\begin{align*}
  p(\tau,t) &= \phantom{-}\Powfr{(\Pow{\tau}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \cos\left(s \arc\tang \smfrac{t}{\tau}\right), \\[1ex]
  q(\tau,t) &=           -\Powfr{(\Pow{\tau}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \sin\left(s \arc\tang \smfrac{t}{\tau}\right).
\end{align*}

The last three conditions on \Pgref{page}{57} are satisfied in the half-plane~$\tau> 0$; if we assume $\xi > 1$, so that the series~\Eref{IV}{III}{1} \Pg{103} converges, and set~$m = 1$, then by formula~\Eref{III}{I}{IV}, \Pgref{page}{61}, we find
\[
\zeta(s) = \frac{1}{2} + \frac{1}{s-1} +
    2\int^{\infty}_0 \Powfr{(1 + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
      \sin(s \arc\tang t)\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\EqnTag{IV}{III}{3}
\]
and by formula~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, for~$\alpha = \smfrac{1}{2}$, we find
\[
\zeta(s) = \frac{\Pow{2}{s-1}}{s-1}
  - 2\int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                           {-\fnfrac{s}{2}}\,
       \sin(s \arc\tang 2t)\,\frac{dt}{\Pow{e}{2\pi t} + 1}.
\EqnTag{IV}{III}{4}
\]

Another expression for~$\zeta(s)$ follows from formula~\Eref{III}{I}{VIII}, \Pgref{page}{65}. Setting $\alpha = \smfrac{1}{2}$, $z=\smfrac{1}{2} + it$, we find
\[
\zeta(s) = \frac{4\pi}{s-1}
  \int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                        {\fnfrac{1-s}{2}}\,
      \frac{\cos\bigl[(s-1) \arc\tang 2t\bigr]}
           {\Pow{(\Pow{e}{\pi t} + \Pow{e}{-\pi t})}{2}}\, dt.
\EqnTag{IV}{III}{5}
\]

The three expressions above were first given by Mr.~Jensen\footnotemark\footnotetext{\textit{L'Intermédiaire des Mathématiciens}, 1895, p.~346.}.

Starting from the relation
\[
\left(1 - \smfrac{1}{\Pow{2}{s-1}}\right)\, \zeta(s)
  = 1 - \frac{1}{\Pow{2}{s}}
      + \frac{1}{\Pow{3}{s}}
      - \frac{1}{\Pow{4}{s}} + \dotsb
\]
and applying formula~\Eref{III}{I}{X}, \Pgref{page}{66}, with~$m = 1$, $\alpha = \smfrac{1}{2}$, we would also find
\[
\zeta(s) = \frac{\Pow{2}{s}}{\Pow{2}{s-1} - 1}
    \int^{\infty}_0 \Powfr{\Bigl(\smfrac{1}{4} + \Pow{t}{2}\Bigr)}
                          {-\fnfrac{s}{2}}\,
      \frac{\cos(s \arc\tang 2t)}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}}\, dt.
\EqnTag{IV}{III}{6}
\]

It is easy to see that the definite integrals in the preceding expressions represent analytic functions, holomorphic for every finite value of~$s$; by the principle established in \no\Sref{9}, we can conclude that any one of these expressions gives the analytic continuation of~$\zeta(s)$ throughout the plane. It follows that~$\zeta(s)$ is a single-valued function whose only singular point at a finite distance is the simple pole $s = 1$ with residue~$1$.

\Pg{104} On the other hand, setting $s = 0$ in equality~\Eref{IV}{III}{3} gives
\[
\zeta(0) = -\smfrac{1}{2};
\]
next, subtracting~$\smfrac{1}{s-1}$ from both sides, then letting~$s$ tend to one, and using equality~\Eref{III}{II}{3}, \Pgref{page}{70}, we get
\[
\lim_{s=1} \left[\zeta(s) - \frac{1}{s-1}\right] = \smfrac{1}{2}
  + 2\int^{\infty}_0 \frac{t}{1 + \Pow{t}{2}}\,\frac{dt}{\Pow{e}{2\pi t} - 1} = C;
\]
and finally, differentiating with respect to~$s$, setting~$s = 0$, and using equality~\Eref{III}{II}{2}, \Pgref{page}{70}, we get
\[
\zeta'(0) = 2\int^{\infty}_0 \arc\tang t\, \frac{dt}{\Pow{e}{2\pi t}-1} - 1
  = -\log\sqrt{2\pi}.
\]

\Paragraph{50.} Now applying formula~\Eref{III}{I}{II}, \Pgref{page}{58}, with~$m = 1$, $0<\alpha <1$, we get
\[
\zeta(s) = \frac{\Pow{\alpha}{1-s}}{s-1}
  + \int^{\alpha + i\infty}_{\alpha} \frac{\Pow{z}{-s}\, dz}{\Pow{e}{-2\pi iz} - 1}
  + \int^{\alpha - i\infty}_{\alpha} \frac{\Pow{z}{-s}\, dz}{\Pow{e}{ 2\pi iz} - 1},
\EqnTag{IV}{III}{7}
\]
an expression that again represents~$\zeta(s)$ throughout the plane.

Let~$\alpha$ tend to \textit{zero} and, to avoid any difficulty, assume $\xi <-1$, so that the expressions under the integral signs remain finite at the origin. The first term of the expression above will vanish, and in the other two terms we will simply replace $\alpha$ by~$0$. Putting $z = \Powfr{e}{\fnfrac{\pi i}{2}}t$ in the first of these two terms and~$z=\Powfr{e}{-\fnfrac{\pi i}{2}}t$ in the second, we easily reduce equality~\Eref{IV}{III}{7} to
\[
\zeta(s) = 2\sin\smfrac{\pi s}{2}
    \int^{\infty}_0 \frac{\Pow{t}{-s}\, dt}{\Pow{e}{2\pi t} - 1}.
\EqnTag{IV}{III}{8}
\]

Since the right-hand side of this equality represents a holomorphic function for $\xi < 0$, the equality will continue to hold throughout that portion of the plane, despite the more restrictive hypothesis, $\xi < -1$, that we made in the course of the proof.

Equality~\Eref{IV}{III}{8} shows us that~$\zeta(s)$ has first-order zeros at the points $s=-2,~-4, \dotsc$, $-2n,~\dotsc$, and on the other hand, from \Pg{105} equality~\Eref{III}{II}{5}, \Pgref{page}{71}, we deduce
\[
\zeta[-(2n-1)] = \Pow{(-1)}{n}\, \frac{B_n}{2n};
\EqnTag{IV}{III}{9}
\]
finally, on substituting~$2\pi t = x$, equality~\Eref{IV}{III}{8} becomes
\[
\zeta(s) = 2\Pow{(2\pi)}{s-1}\, \sin\frac{\pi s}{2}
     \int^{\infty}_0 \frac{\Pow{x}{-s}\, dx}{\Pow{e}{x} - 1},
\EqnTag{IV}{III}{10}
\]
from which, by comparison with equality~\Eref{IV}{III}{2}, it follows that
\[
\zeta(s) = 2\Pow{(2\pi)}{s-1}\, \sin\frac{\pi s}{2}\, \Gamma(1-s)\,\zeta(1-s).
\EqnTag{IV}{III}{11}
\]
This is the \Example{29}functional equation established by Riemann, which plays a fundamental role in the theory of the function~$\zeta(s)$.

Euler's summation formula and the other formulas established in \nos\Sref{39}--\Sref{41} also lead to important results concerning the asymptotic study of the function~$\zeta(s)$ and the numerical computation of its zeros, but we cannot go into this interesting question at length here\footnotemark\footnotetext{On this question, \textit{see} \bsc{Mellin}, \textit{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\textit{Acta Soc.\ Sc.\ Fenn.,}\ vol.~XXIX, \no4, pp.~48--49); \bsc{Gramm}, \textit{Note sur les zéros de la fonction~$\zeta(s)$ de Riemann} (\textit{Acta Mathematica}, vol.~XXVII); \bsc{Wirtinger}, \textit{Einige Anwendungen der Euler-Maclaurin'schen Summenformel} (\textit{ibid}.,\ vol.~XXVI), and our memoir cited in \no\Sref{35}.}.

\Paragraph{51.} Let us now consider the function
\[
\zeta(s,w) = \frac{1}{\Pow{w}{s}}
           + \frac{1}{\Pow{(w+1)}{s}}
           + \frac{1}{\Pow{(w+2)}{s}} + \dotsb,
\]
which reduces to~$\zeta(s)$ for~$w = 1$. In our general formulas we must substitute
\[
f(z) = \Pow{(z+w)}{-s},
\]
which gives
\begin{align*}
  p(\tau,t)
  &= \phantom{-}
      \Powfr{\bigl[\Pow{(\tau + w)}{2} + \Pow{t}{2}\bigr]}{-\fnfrac{s}{2}}\,
     \cos\left(s \arc\tang\smfrac{t}{\tau + w}\right),
\\[1ex]
  q(\tau,t)
  &= -\Powfr{\bigl[\Pow{(\tau + w)}{2} + \Pow{t}{2}\bigr]}{-\fnfrac{s}{2}}\,
     \sin\left(s \arc\tang\smfrac{t}{\tau + w}\right).
\end{align*}

If we assume that the real part of $w$ is positive, formula~\Eref{III}{I}{IV}, \Pg{106} \Pgref{page}{61}, applies and gives us\footnotemark\footnotetext{This application of formula~\Eref{III}{I}{IV} was pointed out by Hermite (\textit{Annali di Matematica pura ed applicata}, 3\ieme{}~series, vol.~V, 1900).}
\[
\zeta(s,w) = \frac{\Pow{w}{1-s}}{s-1} + \frac{\Pow{w}{-s}}{2}
  + 2\int^{\infty}_0 \Powfr{(\Pow{w}{2} + \Pow{t}{2})}{-\fnfrac{s}{2}}\,
    \sin\left(s \arc\tang\smfrac{t}{w}\right)\, \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
an expression valid throughout the plane, which shows that~$\zeta(s,w)$ is a single-valued function whose only singularity at a finite distance is the pole~$s= 1$ with residue~$1$. On the other hand, we deduce from it, for~$s=0$,
\[
\zeta(0,w) = \smfrac{1}{2} - w;
\]
then, subtracting~$\smfrac{1}{s-1}$ and letting~$s$ tend to one,
\[
\lim_{s=1} \left[\zeta(s,w) - \smfrac{1}{s-1}\right]
  = -\log w + \smfrac{1}{2w}
    + 2\int^{\infty}_0 \frac{t}{\Pow{w}{2} + \Pow{t}{2}}\, \frac{dt}{\Pow{e}{2\pi t} - 1};
\]
and finally, differentiating with respect to~$s$ and then setting~$s = 0$,
\[
\zeta'_s(0,w) = \left(w - \smfrac{1}{2}\right) \log w - w
  + 2\int^{\infty}_0 \arc\tang\frac{t}{w}\, \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

By virtue of equalities \Eref{IV}{I}{7} and~\Eref{IV}{I}{6}, \Pgref{page}{89}, these last two expressions reduce respectively to
\[
-\frac{\Gamma'(w)}{\Gamma(w)}\qquad\text{and to}\qquad
\log\Gamma(w) - \log\sqrt{2\pi}.
\]

These properties of~$\zeta(s, w)$ were established by Mr.~Lerch, who took a different route. For~$w = 1$, they reduce to the properties of the function~$\zeta(s)$ noted in \no\Sref{49}.

Let us now apply formula~\Eqr{III.I.IIpr}{(II${}'$)}, \Pgref{page}{59}, with~$m = 0$, $-1 < \alpha < 0$, and assume that the real part of~$w$ is greater than~$-\alpha$, so that the function~$f(z)$ is holomorphic for~$\tau\geqq\alpha$. We then have
\[
\zeta(s,w) = \frac{\Pow{(w + \alpha)}{1-s}}{s-1}
  - 2 \int^{\infty}_0 \bigl[p(\alpha,t)\, X(\alpha,t)
                          + q(\alpha,t)\, \Psi(\alpha,t)\bigr]\, dt,
\]
an expression valid for all values of~$s$. When the quantity~$w$ is real and lies between $0$ and~$1$, we deduce from this, by \Pg{107} letting~$\alpha$ tend to~$-w$ and assuming, moreover, that the real part of $s$ is negative, so that the expression \Example{78}under the integral sign remains finite for~$t = 0$,
\[
\zeta(s,w) = 2\sin\smfrac{\pi s}{2}
  \int^{\infty}_0 \Pow{t}{-s}\,\Psi(w,t)\, dt
  + 2\cos\smfrac{\pi s}{2} \int^{\infty}_0 \Pow{t}{-s}\, X(w,t)\, dt.
\]

It is easy to see that the right-hand side of this equality defines a holomorphic function of~$s$ as long as the real part of that variable is less than~$1$, and that, for a given value~$s$ satisfying this condition, the same expression defines an analytic function of~$w$ that is holomorphic in the strip between the imaginary axis and the line parallel to it through the point~$w=1$. Thus, by the principle established in \no\Sref{9}, the equality in question holds as long as $s$ and~$w$ remain in the indicated domains.

Setting~$s$ equal to a negative integer,~$-\nu$, we use equalities~\Eref{III}{II}{6}, \Pgref{page}{71}, to deduce from the preceding formula
\[
\zeta(-\nu,w) = -\frac{\varphi_{\nu+1}(w)}{\nu+1}.
\]

On the other hand, assuming $0 < w < 1$ and substituting for the expressions $\Psi(w, t)$, $X(w, t)$ the expansions given in the note on \Pgref{page}{71}, we conclude that
\[
\zeta(s,w) = 2\Gamma(1-s) \left[
  \sin\smfrac{\pi s}{2}
    \sum^{\infty}_1 \frac{\cos 2\nu\pi w}{\Pow{(2\nu\pi)}{1-s}}
+ \cos\smfrac{\pi s}{2}
    \sum^{\infty}_1 \frac{\sin 2\nu\pi w}{\Pow{(2\nu\pi)}{1-s}}
\right],
\]
a result due to Mr.~Hurwitz\footnotemark\footnotetext{\textit{Zeitschrift für Mathematik und Physik}, vol.~XXVII, 1882.}. Setting~$w = 1$ brings us back to formula~\Eref{IV}{III}{11}.

\setcounter{footnote}{0}\PaperStart{6}{Chapter V. Applications to the analytic continuation and asymptotic study of functions defined by Taylor's expansion}
\PartTitle{\Pg{108}Chapter~V.}{Applications to the analytic continuation and asymptotic study of functions defined by Taylor's expansion}
\Sect{V-1}{I.}{Two general theorems.}{I. Two general theorems}

\Paragraph{52.} Given a Taylor series of the form
\[
F(x) = \varphi(0) +\varphi(1)x + \dotsb +\varphi(\nu)\, \Pow{x}{\nu} + \dotsb,
\EqnTag{V}{I}{1}
\]
where~$\varphi$ is an analytic function of its argument, we may set out to \textit{study the properties of the function~$F(x)$, knowing those of the function~$\varphi$}.

In this chapter we will give a brief account of certain general results on this question that are rich in consequences, adding a few new applications as well. The little space at our disposal will, however, oblige us to leave aside many interesting investigations, for which we will refer the reader to the original memoirs.

For the bibliography, see the fine little book by Mr.~\bsc{Hadamard}, \textit{La série de Taylor et son prolongement analytique} (\textit{Scientia}). We will confine ourselves here to citing, as having a direct bearing on the problem before us, the remarkable works of Mr.~\bsc{Mellin}\footnotemark\footnotetext{Here are the titles of Mr.~Mellin's memoirs on the subject before us:

\textit{Ueber die fundamentale Wichtigkeit des Satzes von Cauchy für die Theorien der Gamma- und der hypergeometrischen Functionen (Acta Societatis Scientiarum Fennicæ}, vol.~XX, \no12, 1895);

\textit{Zur Theorie zweier allgemeinen Klassen bestimmter Integrale} (\textit{ibid}.,\ vol.~XXII, \no2, 1896);

\textit{Ueber eine Verallgemeinerung der Riemann'schen Funktion~$\zeta(s)$} (\textit{ibid}.,\ vol.~XXIV, \no10, 1899);

\textit{Eine Formel für den Logarithmus transcendenter Funktionen von endlichem Geschlecht} (\textit{ibid}.,\ vol.~XXIX, \no4, 1900).

\textit{Die Dirichlet'schen Reihen, die Zahlentheoretischen Funktionen und die unendlichen Produkte von endlichem Geschlecht} (\textit{ibid}.,\ vol.~XXXI, \no2, 1902).

\textit{See} also \textit{Acta Mathematica}, volumes XXV and~XXVIII.}, the substantial memoir by Mr.~\bsc{Le~Roy}, \textit{Sur les séries divergentes et les fonctions définies par un \Pg{109} développement de Taylor}\footnotemark\footnotetext{\textit{Annales de la Faculté des Sciences de Toulouse}, 2nd~series, vol.~II, 1900.}, our memoir cited in \no\Sref{35}, and a recent note by Mr.~\bsc{Walter B. Ford}\footnotemark\footnotetext{\textit{Journal de Mathématiques}, 1903.}.

\Paragraph{53.} We begin by proving the following theorem, which Mr. Le~Roy established in a less general form, but which is closely connected with the results Mr. Mellin obtained earlier:

\textit{Let~$\varphi(z)$ be an analytic function of the variable $z \equiv \tau + it$ satisfying the following two conditions:}

\smallskip

\primo~\textit{$\varphi(z)$ is holomorphic in a certain half-plane $\tau\geqq \alpha$};

\secundo~\textit{There is a number~$\vartheta$ less than~$\pi$ such that, with $\eps$~denoting a positive number as small as one pleases, we have
\[
\Abs{\varphi(\alpha + \rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta+\eps)\rho}
  \qquad\text{for}\qquad -\smfrac{\pi}{2} \leqq\psi\leqq \smfrac{\pi}{2},
\]
as soon as~$\rho$ exceeds a certain finite bound\footnotemark\footnotetext{It follows from this hypothesis that the \Example{67}radius of convergence of the series~\Eref{V}{I}{1} is at least~$\Pow{e}{-\vartheta}$.}}.

\textit{Under these conditions, we can assert that the function~$F(x)$ of the variable~$x \equiv r\,\Pow{e}{i\theta}$, as defined by the series~\Eref{V}{I}{1}, is holomorphic at every point~$x$ inside the angle}
\[
\vartheta < \theta < 2\pi - \vartheta.
\EqnTag{V}{I}{2}
\]

\textit{In particular, if condition~\emph{\secundo} is satisfied for~$\vartheta=0$, the function~$F(x)$ will be holomorphic throughout the plane, except possibly on the segment $\Segment{1}{+\infty}$ of the real axis}.

\smallskip

To prove this theorem, we could use the \Pg{110} formulas established in \Go{en-4}{Chapter~III}, but we prefer to take up the question from the beginning, using a slightly modified method.

Let us first note that if the conditions above are satisfied for a given value of~$\alpha$, they will also be satisfied for any value~$\alpha$ greater than the first. We may therefore assume that~$\alpha$ is not an integer and write $m-1 < \alpha < m$, where $m$~is an integer.

With this settled, the general residue theorem gives us
\[
\sum^n_m \varphi(\nu)\, \Pow{x}{\nu} = \int_S \Phi(x,z)\, dz,
\EqnTag{V}{I}{3}
\]
where~$S$ denotes the contour made up of the half~$C_R$ of the circle $\Abs{z-\alpha} = R \equiv n + \smfrac{1}{2} - \alpha$ lying in the half-plane $\tau >\alpha$ and the diameter of~$C_R$, and where we set
\[
\Phi(x,z) = \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}.
\]

We will see that, for values of~$x$ lying on a certain segment $\Segment{-r_0}{0}$ of the negative real axis, the integral over the semicircle~$C_R$ vanishes as we let~$n$ and hence~$R$ tend to infinity. Indeed, setting
\[
z = \alpha + R\,\Pow{e}{i\psi},\qquad x = r\,\Pow{e}{i\pi} \equiv -r,
\]
we have
\[
\Phi(x,z) = \frac{\varphi(\alpha + R\,\Pow{e}{i\psi})}
                 {\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}\, \Pow{r}{z}.
\]
Now condition~\secundo{} gives, once~$R$ reaches a certain value,
\[
\Abs{\varphi(\alpha + R\,\Pow{e}{i\psi})\, \Pow{r}{z}}
  < \Pow{r}{\alpha} \Powfr{e}{-R\left(\log\fnfrac{1}{r}\cos\psi-\vartheta-\eps\right)},
\]
and on the other hand, on~$C_R$ we have (\textit{see} the note on \Pgref{page}{32})
\[
\Abs{\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}} < k'\qquad\text{for}\qquad
  \Abs{\psi} \leqq \smfrac{\pi}{2},
\]
and, if~$\psi_0$ denotes an angle between $0$ and~$\smfrac{\pi}{2}$,
\[
\Abs{\frac{1}{\Pow{e}{\pi iz} - \Pow{e}{-\pi iz}}}
  < k''\, \Pow{e}{-\pi\, \Abs{\sin\psi} R}\qquad\text{for}\qquad
  \psi_0 \leqq \Abs{\psi} \leqq \smfrac{\pi}{2},
\]
where $k'$ and~$k''$ are quantities independent of~$R$.

\Pg{111} In short, when~$r<1$, we have the following inequalities on~$C_R$:
\begin{align*}
&&&&  \Abs{\Phi(x,z)}
  &< k'\, \Pow{r}{\alpha}\,
       \Powfr{e}{-R\left(\log\fnfrac{1}{r}\,\cos\psi_0 - \vartheta - \eps\right)}
  && \quad \text{for} & \Abs{\psi} &\leqq\psi_{0}, &&&& \\[1ex]
&&&&  \Abs{\Phi(x,z)}
  &< k''\, \Pow{r}{\alpha}\,
       \Pow{e}{-R\left(\pi\sin\psi_0 - \vartheta - \eps\right)}
  && \quad \text{for} & \psi_0 \leqq \Abs{\psi} &\leqq \smfrac{\pi}{2}. &&&&.
\end{align*}

Let us now fix the angle~$\psi_0$ by the condition $\pi\sin\psi_0 = \vartheta'$, where $\vartheta<\vartheta'<\pi$, and then determine~$r_0$ so that $\log\smfrac{1}{r_0}\,\cos\psi_0 = \vartheta'$. As long as $r\leqq r_0$, we will have, at every point of~$C_R$,
\[
\Abs{\Phi(x,z)} < k\,\Pow{r}{\alpha}\, \Pow{e}{-(\vartheta' - \vartheta - \eps)R},
\]
where $k$~denotes the greater of the quantities $k'$ and~$k''$; consequently, as we let~$R$ tend to infinity, assuming $-r_0<x<0$, the integral $\dint\Phi(x,z)\,dz$ taken along~$C_R$ will indeed tend to zero, as we said it would, so that equality~\Eref{V}{I}{3} becomes
\[
\sum_{m}^{\infty} \varphi(\nu)\, \Pow{x}{\nu}
       = -\int_{\alpha-i\infty}^{\alpha+i\infty} \Phi(x,z)\, dz
  \equiv -\int_{\alpha-i\infty}^{\alpha+i\infty}
               \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz.
\EqnTag{V}{I}{4}
\]

\Paragraph{54.} We will now prove that the right-hand side of this formula defines a holomorphic function of~$x$ in the angle~\Eref{V}{I}{2}.

To this end, let
\[
z = \alpha+it\qquad \text{and}\qquad x = r\,\Pow{e}{i(\pi+\theta_1)},
\]
so that $\theta_1 \equiv \theta-\pi$ is the argument of the point $x$ measured from the \emph{negative} real axis. We then have
\[
\Abs{\Phi(x,z)} = \Pow{r}{\alpha}\, \Pow{e}{-\theta_1 t}
  \Abs{\frac{\varphi(\alpha+it)}
            {\Pow{e}{\pi i\alpha - \pi t} - \Pow{e}{-\pi i\alpha + \pi t}}},
\EqnTag{V}{I}{5}
\]
from which it follows, by virtue of hypothesis~\secundo{} (\textit{see} the note on \Pgref{page}{49}), that
\[
\Abs{\Phi(x,z)}
  < \Pow{r}{\alpha}\,\Pow{e}{-[\pi - \vartheta \pm \theta_1 + \eps(t)]\, \Abs{t}}.
\]
On the right-hand side of this inequality, we are to read $+\theta_1$ or~$-\theta_1$ according as~$t$ is positive or negative.

Now suppose that the point~$x$ lies inside the domain
\[
r>0,\quad \vartheta + \sigma < \theta < 2\pi - \vartheta - \sigma
    \quad (\text{whence}\quad \Abs{\theta_1} < \pi - \vartheta - \sigma),
\EqnTag{V}{I}{6}
\]
where~$\sigma$ is a positive quantity as small as one pleases, and \Pg{112} let~$\eta$ be a positive number less than~$\sigma$. As soon as~$\Abs{t}$ exceeds a certain value~$T$, we have $\pi-\vartheta\pm\theta_1+\eps(t)>\eta$, and hence
\[
\Abs{\Phi(x,z)} < \Pow{r}{\alpha}\, \Pow{e}{-\eta\Abs{t}}\qquad\text{for}\qquad
  \Abs{t} >T.
\EqnTag{V}{I}{7}
\]

From this inequality we can conclude that the right-hand side of~\Eref{V}{I}{4} defines a holomorphic function of~$x$ in the domain~\Eref{V}{I}{6}. To make this quite clear, let us write
\[
-\int^{\alpha+i\infty}_{\alpha-i\infty} \Phi(x,z)\, dz
  = -\sum^{+\infty}_{-\infty}
        \int^{\alpha+i(\nu+1)}_{\alpha+i\nu}\Phi(x,z)\, dz.
\]

Expanding $\Pow{x}{z} \equiv \Pow{e}{z\log x}$ as a series in the expression~$\Phi(x,z)$, we see first that each term on the right-hand side is an entire function of~$\log x$ and is therefore holomorphic in the domain~\Eref{V}{I}{6}. On the other hand, it follows from inequality~\Eref{V}{I}{7} that the series above is uniformly convergent in every finite portion of the domain in question. To reach the desired conclusion, then, we need only appeal to the theorem established in \no\Sref{10}, which at the same time shows us that the derivatives of the function under consideration are represented in the domain~\Eref{V}{I}{6} by the expressions obtained by differentiating under the integral sign\footnotemark\footnotetext{This method of proof, which lets us avoid calculations that are sometimes thorny and nearly always inelegant, had already been used by other authors, notably by Mr.~Mellin.}.

Since the preceding result still holds however small~$\sigma$ may be, we have proved that the right-hand side of equality~\Eref{V}{I}{4} defines a holomorphic function inside the angle~\Eref{V}{I}{2}; and since the equality in question holds on the segment $-r_0<x<0$ inside the angle~\Eref{V}{I}{2}, this function will give the analytic continuation of series~\Eref{V}{I}{4} by virtue of the principle established in \no\Sref{9}.

Now by equality~\Eref{V}{I}{4} we have, if $m$~is positive,
\[
F(x) = \sum^{m-1}_0 \varphi(\nu)\, \Pow{x}{\nu}
     - \int^{\alpha+i\infty}_{\alpha-i\infty}
           \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz
  \qquad(m-1 < \alpha < m),
\EqnTag{V}{I}{8}
\]
and if $m$~is negative, writing~$m=-k$,
\[
F(x) = -\sum^k_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
       -\int^{\alpha+i\infty}_{\alpha-i\infty}
            \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz
  \qquad\bigl[-(k+1) < \alpha < -k\bigr],
\EqnTag{V}{I}{9}
\]
\Pg{113} whereas, when~$m=0$, the series~\Eref{V}{I}{4} is just~$F(x)$. Thus in every case the function~$F(x)$ is holomorphic inside the angle~\Eref{V}{I}{2}, and so our theorem is proved\footnotemark\footnotetext{If $m$~is positive, we assume that $\varphi(z)$~takes finite values for $z = 0,~1, \dotsc,~m-1$.}.

\Paragraph{55.} The preceding considerations also lead to some interesting consequences for the asymptotic properties of~$F(x)$. Indeed, we deduce from them this important theorem:

\Theorem{V.I.1}{Under the conditions stated on \Pgref{page}{109}, the function defined by the series~\Eref{V}{I}{1}, which by the theorem of \no\Sref{53} is holomorphic in the domain~\Eref{V}{I}{2}, can be written in either of the following forms:
\begin{gather*}
  F(x) = \Pow{x}{\alpha}\, \eps(x)\qquad\text{if}\qquad \alpha > -1,
  \EqnTag{V}{I}{10} \\
  F(x) = -\sum^k_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
         + \Pow{x}{\alpha}\, \eps(x)
    \qquad\text{if}\qquad - (k+1) < \alpha \leqq -k,
    \EqnTag{V}{I}{11}
\end{gather*}
where~$\eps(x)$ denotes a function that tends uniformly to zero as~$x$ tends to infinity in the angle
\[
\vartheta + \sigma \leqq \theta \leqq 2\pi - \vartheta - \sigma,
\EqnTag{V}{I}{12}
\]
however small the positive quantity~$\sigma$ may be.}

\par\addvspace{6pt plus 2pt}

It follows immediately from relations \Eref{V}{I}{5} and~\Eref{V}{I}{7} that the absolute value of the product
\[
\Pow{x}{-\alpha}\int^{\alpha+i\infty}_{\alpha-i\infty} \Phi(x,z)\, dz
\EqnTag{V}{I}{13}
\]
remains below a finite bound in the domain~\Eref{V}{I}{12}, and by equalities \Eref{V}{I}{8} and~\Eref{V}{I}{9} we conclude that, when~$\alpha$ is not an integer, the function~$F(x)$ can be put in either of the forms \Eref{V}{I}{10} and~\Eref{V}{I}{11}, where \textit{the absolute value of~$\eps(x)$ remains less than a finite quantity in the domain~\Eref{V}{I}{12}}, if we exclude a neighborhood of the origin.

This less precise form of the theorem suffices in a good many investigations; important applications of it can be found in the memoirs of Mr.~Mellin cited above.

\Pg{114} If we want to prove that~$\eps(x)$ does indeed tend to zero with~$\smfrac{1}{x}$ in the domain~\Eref{V}{I}{12}, we need a more delicate argument. Let us first assume that \textit{the number~$\alpha$ is not an integer}. What we have to prove is that, once~$\eps$ is fixed as small as one pleases, we can find a quantity~$R$ such that the absolute value of expression~\Eref{V}{I}{13} remains less than~$\eps$ for
\[
\vartheta + \sigma \leqq \theta \leqq 2\pi - \vartheta - \sigma,\qquad r > R.
\EqnTag{V}{I}{14}
\]

By virtue of inequality~\Eref{V}{I}{7}, we can first choose the number~$t'$ so that
\[
\Pow{r}{-\alpha}\, \Abs{\,\int^{\alpha-it'}_{\alpha-i\infty} \Phi(x,z)\, dz
  + \int^{\alpha+i\infty}_{\alpha+it'} \Phi(x,z)\, dz} < \smfrac{\eps}{2}
\]
for every point of the domain~\Eref{V}{I}{12}. It remains, then, to show that we can choose $R$ so that, in the domain~\Eref{V}{I}{14},
\[
\Abs{\, \Pow{x}{-\alpha}\int^{\alpha+it'}_{\alpha-it'} \Phi(x,z)\, dz}
  < \smfrac{\eps}{2}.
\EqnTag{V}{I}{15}
\]

Setting $z = \alpha + it$, $x = r\,\Pow{e}{i\theta}$, we have
\[
\Pow{x}{-\alpha}\, \Phi(x,z)
  = \Pow{e}{-\theta t} \bigl[A(t) + iB(t)\bigr]\,
    \bigl[\cos(t\log r) + i\sin(t\log r)\bigr],
\EqnTag{V}{I}{16}
\]
where $A$, $B$ are real functions of~$t$ that are holomorphic for every real value of this variable.

Consider, for example, the integral
\[
\int^{t'}_{-t'} \Pow{e}{-\theta t}\, A(t)\sin(t\log r)\, dt.
\EqnTag{V}{I}{17}
\]
I say first that \textit{the number of alternating intervals of increase and decrease of the expression $\Abs{\Pow{e}{-\theta t}\, A(t)}$ between the limits $-t'$ and~$t'$ is less than a fixed number~$N$, whatever~$\theta$ may be}.

Indeed, the endpoints of these intervals that lie between $-t'$ and~$t'$ correspond either to zeros of the function~$A(t)$ or to zeros of the derivative of~$\Pow{e}{-\theta t}\, A(t)$, that is, to roots of the equation
\[
A'(t) - \theta A(t) = 0,
\]
\Pg{115} which in turn either satisfy both conditions $A(t) = 0$, $A'(t) = 0$ or correspond to the points where the curve~$y = \smfrac{A'(t)}{A(t)}$ meets the straight line~$y = \theta$. Moreover, between any two consecutive points of intersection there lies either a pole of the function~$\smfrac{A'(t)}{A(t)}$, that is, a zero of~$A(t)$, or a zero of its derivative, that is, a root of the equation
\[
A(t)\, A''(t) - \Pow{\bigl[A'(t)\bigr]}{2} = 0.
\]

Now the function~$A(t)$ is holomorphic at every point of the interval $-t' \leqq t \leqq t'$, so there can be only finitely many roots in that interval of each of the equations
\[
A(t)=0,\qquad A'(t)=0,\qquad A(t)\, A''(t) - \Pow{\bigl[A'(t)\bigr]}{2}=0,
\]
which proves the stated proposition.

With this established, let~$M$ be the maximum of~$\Abs{\Pow{e}{-\theta t}\, A(t)}$ for $-t'\leqq t\leqq t'$, $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$. I say that \textit{the part of integral~\Eref{V}{I}{17} corresponding to any of the intervals on which~$\Abs{\Pow{e}{-\theta t}\,A(t)}$ varies in the same direction throughout is numerically less than~$\smfrac{2M}{\log r}$}.

Let~$(a, b)$ be one of these intervals, and let $t_1,~t_2, \dotsc,~t_\mu$ be the successive multiples of the quantity~$\smfrac{\pi}{\log r}$ lying between $a$ and~$b$. The parts of integral~\Eref{V}{I}{17} corresponding to the subintervals
\[
(t_1,t_2),\quad (t_2,t_3), \quad \dotsc,\quad (t_{\mu-1},t_{\mu}),\quad (t_{\mu},b)
\]
alternate in sign, while their absolute values keep decreasing [assuming, to be definite, that $\Abs{\Pow{e}{-\theta t}\, A(t)}$ decreases from~$a$ to~$b$]. The sum of all these integrals is therefore numerically less than the first and has the same sign. Since, moreover, the parts of integral~\Eref{V}{I}{17} over the intervals $(a, t_1)$ and~$(t_1, t_2)$ have opposite signs, and each is numerically less than the quantity
\[
M\int^{\tfrac{\pi}{\log r}}_0 \sin (t\log r)\, dt = \frac{2M}{\log r},
\]
we do reach the desired conclusion.

\Pg{116} In short, integral~\Eref{V}{I}{17} will be numerically less than~$\smfrac{2MN}{\log r}$ for $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$, and will therefore tend uniformly to zero in this angle as $r$~increases indefinitely. Since the same conclusion applies to each of the three other integrals arising from expression~\Eref{V}{I}{16}, we can indeed determine the number~$R$ so that inequality~\Eref{V}{I}{15} holds under the indicated conditions, and our proof is thus complete when $\alpha$~is not an integer.

\Paragraph{56.} When \textit{the number~$\alpha$ is an integer}, expressions \Eref{V}{I}{8} and~\Eref{V}{I}{9} are no longer valid, so the proof must be modified. We will take the most interesting case, namely the one in which $\alpha = 0$ is the smallest value for which the conditions stated on \Pgref{page}{109} are satisfied.

Applying formula~\Eref{V}{I}{8} with $m = 1$ and letting~$\alpha$ tend to zero, we then find, by a calculation like the one in \no\Sref{29},
\[
F(x) = \smfrac{1}{2}\varphi(0)
  - \int^{i\infty}_{-i\infty} \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz,
\EqnTag{V}{I}{18}
\]
and this formula is valid at every point~$x$ inside the angle~\Eref{V}{I}{12}, as we can prove by arguing as in \nos\Sref{53}--\Sref{54}.

For greater symmetry, let us set $x = \Pow{e}{\pi i}x_1$, $(x_1 = r\,\Pow{e}{i\theta_1})$, and on the other hand $z=it$, $\varphi(\pm it) = p(t)\pm iq(t)$. The expression above then becomes
\[
F(x) = \smfrac{1}{2}\varphi(0)
  + \int^{\infty}_0 P(t,x_1)\, dt + \int^{\infty}_0 Q(t,x_1)\, dt,
\EqnTagX{V.I.18pr}{(18')}
\]
with
\begin{align*}
  P(t,x_1) &= -2p(t)\frac{\sin(t\log x_1)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}, \\[1ex]
  Q(t,x_1) &= -2q(t)\frac{\cos(t\log x_1)}{\Pow{e}{\pi t} - \Pow{e}{-\pi t}}.
\end{align*}

I say that \textit{the last term of expression~\Eqr{V.I.18pr}{\upshape($18'$)} tends uniformly to zero as~$x$ tends either to infinity or to zero, while remaining inside the angle~\Eref{V}{I}{12}}. Indeed, since
\[
\cos(t\log x_1)
  = \smfrac{1}{2}(\Pow{e}{\theta_1 t} + \Pow{e}{-\theta_1 t})\cos(t\log r)
  - \smfrac{i}{2}(\Pow{e}{\theta_1 t} - \Pow{e}{-\theta_1 t})\sin(t\log r),
\]
\Pg{117} we see first that we can choose the number~$t_0$ small enough to have, for example,
\[
\Abs{\int^{t_0}_0 Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\EqnTag{V}{I}{19}
\]
for every point~$x$ in the domain~\Eref{V}{I}{12}\footnotemark\footnotetext{Since the function~$\varphi(z)$ is, by hypothesis, holomorphic at the origin, the expression
\[
q(t) \equiv \fnfrac{1}{2i} \bigl[\varphi(it) - \varphi(-it)\bigr]
\]
has~$t$ as a factor, so that~$Q(t, x_1)$ is holomorphic for~$t = 0$.}. On the other hand, for the same values of~$x$ we have $\Abs{\theta_1}\leqq \pi - \vartheta - \sigma$, and it follows that the absolute value of the expression~$Q(t, x_1)$ decreases faster than a certain exponential~$\Pow{e}{-\eta t}$, where~$\eta >0$; consequently, we can choose a number~$T$ such that
\[
\Abs{\int^{\infty}_T Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\]
for every point~$x$ in the domain~\Eref{V}{I}{12}. Finally, arguing as in \no\Sref{55}, we see that there is a number~$R$ such that
\[
\Abs{\int^{T}_{t_0} Q(t, x_1)\, dt} < \smfrac{\eps}{3}
\]
for $\vartheta + \sigma\leqq \theta\leqq 2\pi - \vartheta - \sigma$, $\Abs{\log r} > R$. Under the same conditions, the absolute value of the last term of expression~\Eqr{V.I.18pr}{($18'$)} is therefore less than~$\eps$, which proves the proposition just stated.

With this settled, let~$x$ tend to the origin in equality~\Eqr{V.I.18pr}{($18'$)}, while remaining in the angle~\Eref{V}{I}{12}. Since $F(0) = \varphi(0)$, it follows from the proposition above that the integral
\[
\int^{\infty}_0 P(t, x_1)\, dt
\]
tends uniformly to the limit~$\smfrac{1}{2}\varphi(0)$. Now if we replace~$x$ by~$\smfrac{1}{x}$ or, what comes to the same thing, $x_1$ by~$\smfrac{1}{x_1}$, the integral in question simply changes sign. Consequently, it tends uniformly to the limit~$-\smfrac{1}{2}\varphi(0)$ as~$x$ tends to infinity in \Pg{118} the angle~\Eref{V}{I}{12}, and, using the proposition above once more, we see that \textit{when the conditions stated on \Pgref{page}{109} are satisfied for~$\alpha = 0$, the function~$F(x)$ tends uniformly to zero as~$x$ tends to infinity while remaining inside the angle}~\Eref{V}{I}{12}.

This result, moreover, still holds under more general conditions than those on \Pgref{page}{109}. Thus the function~$\varphi(z)$ need not be holomorphic at the origin; it is enough, for example, that it take a finite and definite value there and that, in addition, the integral
\[
\int^t_0 \frac{\Abs{q(t)}}{t}\, dt
\EqnTag{V}{I}{20}
\]
make sense. Indeed, by virtue of the first of these hypotheses, formula~\Eref{V}{I}{18} will still apply (\textit{see} the note on \Pgref{page}{60}), and by virtue of the second, it will be possible to satisfy inequality~\Eref{V}{I}{19}, the only one in which the behavior of~$\varphi(z)$ at the origin comes into play.

Similarly, we can easily prove that the result above still holds when $\varphi(z)$~has on the imaginary axis a finite number of singular points other than the origin, $z_1,~z_2,~\dotsc$, such that the product~$(z - z_\nu)\,\varphi(z)$ tends uniformly to zero with~$\Abs{z-z_\nu}$ and the integral
\[
\int^t_0 \Abs{\varphi(z_\nu + it)}\, dt
\]
has a finite value for real values of~$t$.

Suppose now that~$\varphi(z)$ has a pole~$z_0$ on the imaginary axis, distinct from the origin. Formula~\Eref{V}{I}{18} will still hold if we alter the path of integration in it, for example by replacing a small segment through the point~$z_0$ with a semicircle bulging to the \textit{left}, provided we at the same time subtract from the right-hand side the residue of the expression
\[
2\pi i\, \frac{\varphi(z)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
\]
at the pole~$z_0$. It is easy to prove that, after this modification, the integral in formula~\Eref{V}{I}{18} will still tend \Pg{119} uniformly to~$\smfrac{1}{2}\varphi(0)$ as~$x$ tends to infinity in the angle~\Eref{V}{I}{12}.

Now if~$z_0$ is a simple pole of~$\varphi(z)$, the corresponding residue of the expression above has the form~$A\Pow{x}{z_0}$, with A a constant. In this case, then, the absolute value of the function~$F(x)$ will remain less than a finite quantity in the domain~\Eref{V}{I}{12}, though it will not tend to any fixed limit as the point~$x$ \Example{71}recedes to infinity. If, on the other hand, $z_0$~is a pole of order~$m > 1$, it follows from the preceding remarks that the function~$F(x)$ grows without bound, on the order of~$\Pow{(\log x)}{m-1}$, as~$x$ tends to infinity while remaining in the angle~\Eref{V}{I}{12}.

The results we have just proved in this section for~$\alpha = 0$ extend at once to the case where $\alpha$~is any integer.

\Sect{V-2}{II.}{Various applications.}{II. Various applications}

\Paragraph{57.} We will first draw from the preceding theorems some interesting consequences for entire functions. Let~$\varphi(z) = \Pow{z}{-\sigma z}$, where $\sigma$~is a positive number~$<2$; this function is holomorphic for~$\tau\geqq 0$, except at the origin, but there $\varphi(z)$~takes a finite value, namely~$1$, and the condition concerning the integral~\Eref{V}{I}{20} is satisfied as well. On the other hand, setting $z = \rho\,\Pow{e}{i\psi}$, we have
\[
\Abs{\varphi(z)} = \Pow{e}{\sigma \rho(\psi\sin\psi - \log\rho\cos\psi)},
\]
and consequently, as soon as $\rho > 1$,
\[
\Abs{\varphi(z)}
  < \Powfr{e}{\fnfrac{\pi\sigma}{2}\rho}\qquad\text{for}\qquad
    -\smfrac{\pi}{2}\leqq \psi \leqq \smfrac{\pi}{2}.
\]

We can therefore apply the theorem of \no\Sref{55} with $\alpha = 0$, $\vartheta = \smfrac{\pi\sigma}{2}$, and conclude that the entire function
\[
\sum^{\infty}_0 \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}
\EqnTag{V}{II}{1}
\]
tends uniformly to zero as~$x$ tends to infinity while \Pg{120} remaining in the angle
\[
\smfrac{\pi\sigma}{2} + \eps\leqq \theta
                            \leqq 2\pi - \smfrac{\pi\sigma}{2} - \eps.
\EqnTag{V}{II}{2}
\]

Since this result holds however small the positive numbers $\sigma$ and~$\eps$ may be, we see that \textit{there are entire functions that tend uniformly to zero, as~$x$ increases indefinitely, in an angle that falls short of~$2\pi$ by as little as one pleases}.

This remark is due to Mr.~Mittag-Leffler, who was led to it in his investigations of the function\footnotemark\footnotetext{\textit{Comptes rendus}, March~2, 1903.}
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Gamma(1 + \nu\sigma)}\qquad (\sigma > 0),
\EqnTag{V}{II}{3}
\]
which we get from~$F(x)$ by setting $\varphi(z) = \smfrac{1}{\Gamma(1+\sigma z)}$. This function~$\varphi(z)$ is holomorphic throughout the plane, and Stirling's formula readily shows that the inequality
\[
\Abs{\varphi(\alpha + \rho\,\Pow{e}{i\psi})}
  < \Powfr{e}{\left(\fnfrac{\pi\sigma}{2} + \eps\right)\rho},
\]
where $\alpha$~denotes any real constant and~$\eps$ an arbitrarily small positive number, holds for $-\smfrac{\pi}{2}\leqq \psi \leqq \smfrac{\pi}{2}$ once~$\rho$ exceeds a certain finite bound. The theorem of \no\Sref{55} therefore allows us to assert not only that the function~\Eref{V}{II}{3} tends uniformly to zero with~$\smfrac{1}{x}$ in the angle~\Eref{V}{II}{2}, but also that, however large the positive integer~$k$ may be, we have the relation
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Gamma(1 + \nu\sigma)}
  = -\sum^k_1 \frac{\Pow{x}{-\nu}}{\Gamma(1 - \nu\sigma)}
    + \Pow{x}{-\alpha}\, \eps(x)\qquad (k < \alpha < k+1),
\]
where $\eps(x)$~has the same property. The right-hand side of this equality thus gives us the asymptotic expansion of the function~\Eref{V}{II}{3} in the angle $\smfrac{\pi\sigma}{2}<\theta <2\pi -\smfrac{\pi\sigma}{2}$.

Now let $\varphi(z) = \Pow{\bigl[\log (z+\beta)\bigr]}{-z}$; this function is \Pg{121} holomorphic for $\tau\geqq 0$ if we assume~$\beta>1$. On the other hand, an elementary calculation gives us
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})}
  = \Powfr{e}{\rho\left(\fnfrac{\psi\sin\psi + \eps(\rho)}{\log\rho}
       - \log\log\rho \centerdot \cos\psi\right)},
\]
from which it follows that, however small the positive number~$\eps$ may be, we have
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho}\qquad\text{for}\qquad
  -\smfrac{\pi}{2}\leqq \psi\leqq \smfrac{\pi}{2}
\]
as soon as $\rho$~exceeds a certain bound. In this case, then, the conditions stated on \Pgref{page}{109} are satisfied for~$\alpha=0$, $\vartheta=0$, and we thus reach this interesting conclusion: \textit{the entire function
\[
E_\beta(x)
  \equiv \sum^{\infty}_0 \Pow{\biggl[\frac{x}{\log(\nu +\beta)}\biggr]}{\nu}
    \qquad(\beta > 1)
\EqnTag{V}{II}{4}
\]
tends to zero as~$x$ tends to infinity along any ray other than the positive real axis}\footnotemark\footnotetext{\textit{Cf}.~a note by the author published in volume~XXVII of the \textit{Bulletin des Sciences mathématiques} (August~1903). Other functions of the same kind were pointed out by Messrs.~Malmquist and~Mittag-Leffler (\textit{Comptes rendus}, October~12, 1903).}.

When~$\beta > 2$, the conditions on \Pgref{page}{109} are satisfied for~$\vartheta=0$ and for a value of~$\alpha$ between $-2$ and~$-1$. We therefore have
\[
E_\beta(x) = -\frac{\log(\beta-1) + \eps(x)}{x},
\]
with $\eps(x)$~tending uniformly to zero with~$\smfrac{1}{x}$ in the angle
\[
\eps\leqq \theta\leqq 2\pi - \eps,
\]
however small~$\eps$ may be, and we conclude at once that, \textit{for $\beta > 2$, the arguments of the roots of the equation $E_\beta(x) = 0$ tend to zero as they recede from the origin to infinity}.

An ingenious remark due to Mr.~Mittag-Leffler can be made in connection with the function~\Eref{V}{II}{4}\footnotemark\footnotetext{\textit{Comptes rendus}, October~12, 1903. \textit{See} also a memoir by Mr.~Mittag-Leffler that has just appeared in volume~XXIX of \textit{Acta Mathematica}.}. It follows from what we have just seen that the expression
\[
\Pow{e}{-E_\beta(x)}
\]
\Pg{122} defines an entire function tending to zero along the positive real axis but to unity along every other ray. Letting~$\beta'$ denote a real number greater than unity and distinct from~$\beta$, we thus arrive at the curious conclusion that \textit{the entire function
\[
\Pow{e}{-E_\beta(x)} - \Pow{e}{-E_{\beta'}(x)}
\]
tends to zero as~$x$ tends to infinity along any ray}.

This apparent paradox is explained by the observation that the preceding function, although it converges to zero along any ray, does not converge \textit{uniformly} to that limit in any angle, however small, that contains the positive real axis. One can hardly imagine an example better suited to bringing out the importance of the notion of \textit{uniform convergence}.

\Paragraph{58.} Applying formula~\Eref{V}{I}{8}, \Pgref{page}{112}, with $m = 1$ to the function~\Eref{V}{II}{1}, we find
\[
\sum^{\infty}_0 \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}
  = 1 - \int^{\alpha+i\infty}_{\alpha-i\infty}
      \frac{\Pow{z}{-\sigma z}\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz\qquad (0 < \alpha < 1),
\]
an equality valid at every point~$x$ inside the angle
\[
\smfrac{\pi\sigma}{2} < \theta < 2\pi - \smfrac{\pi\sigma}{2}.
\EqnTag{V}{II}{5}
\]
This result still holds for $\sigma=0$, since the conditions on \Pgref{page}{109} are satisfied for $\varphi (z)\equiv 1$, $\vartheta=0$, and we therefore have
\[
\frac{1}{1-x}
  = 1 - \int^{\alpha+i\infty}_{\alpha-i\infty} \frac{\Pow{x}{z}\, dz}{\Pow{e}{2\pi iz} - 1}
\]
throughout the plane, except on the positive real axis. With this settled, we will prove the following proposition:

\Theorem{V.II.1}{As the parameter~$\sigma$ tends to zero through positive values, the entire function~\Eref{V}{II}{1} tends uniformly to~$\smfrac{1}{1-x}$ in every finite domain having no point in common with the segment $\Segment{1}{+\infty}$ of the real axis.}

\par\addvspace{6pt plus 2pt}

Since this obviously holds in every region inside the circle~$\Abs{x}=1$, \Pg{123} we need only prove the proposition for a domain~$X$ with no point in common with the part $\Segment{0}{+\infty}$ of the real axis. To this end, let us first fix a positive number~$\sigma_0$ such that the domain~$X$ lies inside the angle~\Eref{V}{II}{5} whenever~$\sigma\leqq\sigma_0$. Then for every point~$x$ of the domain~$X$, and for~$\sigma\leqq\sigma_0$, we have
\[
\sum^{\infty}_0
  \Pow{\left(\frac{x}{\Pow{\nu}{\sigma}}\right)}{\nu} - \frac{1}{1-x}
  = \int^{\alpha+i\infty}_{\alpha-i\infty}
        \frac{(1 - \Pow{z}{-\sigma z})\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}\, dz.
\EqnTag{V}{II}{6}
\]
Now, setting $z = \alpha + it$, we can conclude from the calculations in \no\Sref{54} that, for the values of~$x$ and~$\sigma$ under consideration and for values of~$t$ of sufficiently large absolute value, the absolute value of the expression under the integral sign remains less than a certain exponential~$\Pow{e}{-\eta\Abs{t}}$, where~$\eta > 0$. We can therefore find a positive number~$t'$ such that the parts of the integral above corresponding to values of~$t$ greater than~$t'$ or less than~$-t'$ give a sum that is numerically less than~$\eps$, say. On the other hand, since~$1 - \Pow{z}{-\sigma z}$ tends to zero with~$\sigma$, we can specify a positive number~$\sigma'_0\leqq \sigma_0$ such that the remaining part of the integral, where~$t$ varies between the limits $-t'$ and~$t'$, is less than~$\eps$ in absolute value as soon as $\sigma < \sigma'_0$. Thus the absolute value of the difference~\Eref{V}{II}{6} is less than~$2\eps$ for every point of the domain~$X$ as soon as $\sigma < \sigma'_0$, and so our proposition is proved.

Now take any Taylor series
\[
\sum^{\infty}_0 a_\nu \Pow{x}{\nu}
\EqnTag{V}{II}{7}
\]
with a finite, nonzero radius of convergence, and let~$A$ be its \textit{principal \Example{30}star of convergence}\footnotemark\footnotetext{On each radius vector, the domain~$A$ comprises the segment between the origin and the first singular point of the function~\Eref{V}{II}{7} that we come to as we follow that ray.}, in the terminology of Mr.~Mittag-Leffler. Relying on a fundamental theorem established by Mr.~Borel\footnotemark\footnotetext{\textit{Mémoire sur les séries divergentes}, pp.~63--64 and~133--134 (\textit{Annales de l'École Normale}, 1899) and \textit{Leçons sur les séries divergentes}.}, we deduce immediately from the preceding proposition the following interesting consequence:

\Theorem{V.II.2}{As~$\sigma$ tends to zero through positive values, the \Pg{124} entire function $\sum\limits^{\infty}_0 a_\nu \Pow{\left(\smfrac{x}{\Pow{\nu}{\sigma}}\right)}{\nu}$ converges uniformly to the function defined by the series $\smash{\sum\limits^{\infty}_0 a_\nu \Pow{x}{\nu}}$ in every finite region inside the star~$A$.}

\par\addvspace{6pt plus 2pt}

This, it seems to us, is the simplest example one can find of the limiting expressions that continue a Taylor series beyond its \Example{8}circle of convergence and with which Messrs.~Borel, Mittag-Leffler, Painlevé, and others have enriched analysis in recent years. In fact, this example is only a very special case of a general theorem we have proved elsewhere\footnotemark\footnotetext{\textit{Comptes rendus}, December~29, 1902, and \textit{Journal de Mathématiques}, vol.~IX, 1903.}.

\Paragraph{59.} Suppose now that the following hypotheses are satisfied:

\primo~\textit{The function~$\varphi(z)$ is single-valued and has only a finite number of singular points;}

\secundo~\textit{Once an arbitrarily small positive number~$\eps$ has been fixed, another positive number~$R$ can be found such that}
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})}
    < \Pow{e}{\eps\rho}\qquad\textit{for}\qquad \rho > R.
\]

The radius of convergence of the given series will be equal to one, and by the theorem on \Pgref{page}{109}, the function~$F(x)$ defined by this series will remain holomorphic as long as we avoid the segment $\Segment{1}{+\infty}$ of the real axis. This branch of the function~$F(x)$ will be called \emph{the \Example{6}principal branch} in what follows and denoted by~$\overline{F}(x)$.

But we will see that in the present case we can study the function~$F(x)$ for every value of~$x$. Indeed, let~$-n$ be a negative integer less than the real part of each singular point of~$\varphi(z)$. We can apply formula~\Eref{V}{I}{9} (\Pgref{p.}{112}) for~$k = n$, provided that we subtract from its right-hand side the expression
\[
\Phi(x) \equiv 2\pi i\, \residuesum \frac{\bigl(\varphi(z)\bigr)\,\Pow{x}{z}}
                                         {\Pow{e}{2\pi iz} - 1}.
\]
\Pg{125} the sum extending over all the singular points of~$\phi(z)$ lying \emph{at a finite distance}. Let us note in passing that \emph{$\Phi(x)$~is an entire function of~$\log x$}, as we see immediately by expressing the residues that occur in it as definite integrals and expanding $\Pow{x}{z} \equiv \Pow{e}{z\log x}$ in ascending powers of~$\log x$.

We thus find the following expression for~$F(x)$:

\[
F(x) = -\sum_1^n \frac{\phi(-\nu)}{\Pow{x}{\nu}} - \Phi(x)
       - \int_{\alpha-i\infty}^{\alpha+i\infty} \Phi(x,z)\, dz,
\EqnTag{V}{II}{8}
\]
where~$-(n + 1) < \alpha < -n$; this expression is valid throughout the plane, except on the part $\Segment{0}{+\infty}$ of the real axis.

I say that \emph{the last term of this expression vanishes as $n$~increases indefinitely if the point~$x$ lies on the segment $\Segment{-\infty}{-1}$ of the real axis}. Indeed, setting

\[
\alpha = -\left(n + \smfrac{1}{2}\right),  \quad
  z    = \alpha + it,  \quad
  x    = \Pow{e}{\pi i}\, r \qquad (r > 1),
\]
we have [\emph{see} equality~\Eref{V}{I}{5}, \Pgref{page}{111}]
\[
\Abs{\Phi(x,z)}
  = \Pow{r}\alpha\, \frac{\Abs{\phi(\alpha + it)}}{\Pow{e}{\pi t} + \Pow{e}{-\pi t}},
\]
and consequently, by virtue of hypothesis~\secundo{} above,
\[
\Abs{\Phi(x,z)} < \Pow{r}{\alpha}\,
                  \Pow{e}{-\pi\Abs{t} + \eps\sqrt{\Pow{\alpha}{2} + \Pow{t}{2}}},
\]
with $\eps$~tending to zero as~$\alpha$ tends to~$-\infty$. Since
\begin{align*}
  \sqrt{\Pow{\alpha}{2} + \Pow{t}{2}} < \sqrt{2} \Abs{\alpha}\qquad&\text{for}\qquad
  \Abs{t} < \Abs{\alpha} \\
\intertext{and}
  \sqrt{\Pow{\alpha}{2} + \Pow{t}{2}} < \sqrt{2} \Abs{t}\qquad&\text{for}\qquad
  \Abs{t} > \Abs{\alpha},
\end{align*}
the absolute value of the last term of expression~\Eref{V}{II}{8} is less than the sum
\[
2\Pow{r}{\alpha}\, \Pow{e}{\eps\sqrt{2}\Abs{\alpha}} \int_0^{\Abs{\alpha}} \Pow{e}{-\pi t}\, dt
  + 2 \Pow{r}{\alpha} \int_{\Abs{\alpha}}^\infty \Pow{e}{-\pi t + \eps\sqrt{2}t}\, dt,
\]
both of whose terms vanish for~$\alpha =-\infty$ whenever~$r>1$.

For~$n=\infty$, equality~\Eref{V}{II}{8} thus becomes
\[
F(x) = -\sum_1^\infty \frac{\phi(-\nu)}{\Pow{x}{\nu}} - \Phi(x).
\EqnTag{V}{II}{9}
\]
\Pg{126} assuming at first that the variable~$x$ is real and less than~$-1$. But since the expression on the right-hand side is holomorphic outside the circle~$\Abs{x}=1$, it will give us the continuation of the function~$F(x)$ throughout that region, by virtue of the principle established in \no\Sref{9}. Thus:

\Theorem{V.II.3}{Under the conditions stated on \Pgref{page}{124}, the function~$F(x)$ is holomorphic outside the circle~$\Abs{x}=1$ {\upshape(}except possibly at infinity{\upshape)}.}

\par\addvspace{6pt plus 2pt}

Let us make a cut along the real axis from $1$ to~$+\infty$. In the region outside the circle~$\Abs{x}=1$ and bounded by the two edges of this cut, the branch~$\overline{F}(x)$ will be represented by expression~\Eref{V}{II}{9}, in which the argument of~$x$ is between $0$ and~$2\pi$, and the difference between the value this branch takes at a point~$x$ on the upper edge of the cut and its value at the corresponding point on the lower edge will be equal to
\[
-\Phi(x) + \Phi(\Pow{e}{2\pi i}\, x)
  \equiv -2\pi i\, \Biggl[\,
    \residuesum \frac{\bigl(\varphi(z)\bigr)\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
  - \residuesum \frac{\bigl(\varphi(z)\bigr)\, \Pow{x}{z} \Pow{e}{2\pi iz}}{\Pow{e}{2\pi iz} - 1}
\Biggr]\,,
\]
an expression that reduces to
\[
2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z},
\EqnTag{V}{II}{10}
\]
where the sum~$\residuesum$ extends over the singular points of~$\varphi(z)$ that lie \textit{at a finite distance}.

The values of the expression

\[
\overline{F}_1(x) \equiv \overline{F}(x)
  + 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z},
\EqnTag{V}{II}{11}
\]
on the lower edge of the cut $\Segment{1}{+\infty}$ therefore agree with those of the principal branch~$\overline{F}(x)$ on the upper edge, and, again invoking the principle established in \no\Sref{9}, we conclude that~$\overline{F}_1(x)$ \textit{gives the continuation of~$\overline{F}(x)$ beyond the cut $\Segment{1}{+\infty}$ when we cross it from above to below}. If we cross the same cut from below to above, the continuation of~$\overline{F}(x)$ is given by the expression
\[
\overline{F}_2(x)
  \equiv \overline{F}(x)
    - 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\,\Pow{x}{z}.
\EqnTag{V}{II}{12}
\]

\Pg{127} Now expression~\Eref{V}{II}{10}, being an entire function of~$\log x$, has as its only singular points the origin and the point at infinity, and our discussion therefore leads to the following result:

\Theorem{V.II.4}{Under the conditions stated on \Pgref{page}{124}, the function~$F(x)$ has no singularities other than the points $1$,~$\infty$, and~$0$, the origin being in general a singular point of every branch of the function other than the principal branch. Outside the circle~$\Abs{x}=1$, this function is represented by expression~\Eref{V}{II}{9}, which, together with equalities \Eref{V}{II}{11} and~\Eref{V}{II}{12}, allows us to pursue its study for all values of~$x$\footnotemark\footnotetext{We have tacitly assumed that~$\varphi(z)$ does not become infinite for any integer value of~$z$. But it is easy to see how the preceding results must be modified if this condition is not met.}.}

\par\addvspace{6pt plus 2pt}

\Paragraph{60.} Let us first apply this result to the case where $\varphi(z)$~has no singular points at a finite distance. Then, by virtue of hypothesis~\secundo, $\varphi(z)$ \textit{is an entire function whose absolute value grows more slowly than}~$\Pow{e}{\eps\Abs{z}}$, however small~$\eps$ may be.

Equalities \Eref{V}{II}{11} and~\Eref{V}{II}{12} reduce to~$\overline{F}_1(x) = \overline{F}_2(x) = \overline{F}(x)$, and formula~\Eref{V}{II}{9} becomes
\[
F(x) = -\sum^{\infty}_1 \frac{\varphi(-\nu)}{\Pow{x}{\nu}}
  \qquad\text{for}\qquad \Abs{x} > 1,
\EqnTag{V}{II}{13}
\]
from which it follows that the function~$F(x)$ is single-valued throughout the plane, has~$x=1$ as its only singular point, and vanishes at infinity. Thus, by Laurent's theorem, $F(x)$~\textit{is an entire function of~$\smfrac{1}{x-1}$, with no constant term}\footnotemark\footnotetext{This important result was established almost simultaneously by Mr.~Le~Roy (\textit{see} p.~348 of the memoir cited above) and by Mr.~Wigert (\textit{Öfversigt af Svenska Vetenskapsakademiens Förhandlingar}, 1900). See also a memoir by Mr.~Leau (\textit{Journal de Mathématiques}, 1899).}.

If, in particular, $\varphi(z)$~is an \emph{even} function, equation~\Eref{V}{II}{13} becomes
\[
F(x) = -F\left(\smfrac{1}{x}\right) + \varphi(0).
\]

For $x = \Pow{e}{i\theta}$, this equality reads $F(\Pow{e}{i\theta}) + F(\Pow{e}{-i\theta})=\varphi(0)$; hence \Pg{128} \textit{the real part of $F(x)$ reduces to the constant value $\smfrac{1}{2}\,\varphi(0)$ on the circle} $\Abs{x} = 1$, if we assume that the function $\varphi(z)$ is \emph{real} for real values of $z$.

If $\varphi(z)$~is \textit{odd}, equality~\Eref{V}{II}{13} takes the form
\[
F(x) = F\left(\smfrac{1}{x}\right),
\]
and we conclude, in particular, that \textit{the imaginary part of~$F(x)$ vanishes on the circle}~$\Abs{x} = 1$.

\Paragraph{61.} Next let~$\varphi(z)$ be a \emph{rational function}, in which case the conditions stated on \Pgref{page}{124} are always satisfied, and let~$a$ be a pole of~$\varphi(z)$. If it is a simple pole, the corresponding part of the expression~$\Phi(x)$ has the form~$A\Pow{x}{a}$, where $A$~is a constant. If~$a$ is a pole of order~$m>1$, terms in $\Pow{x}{a}\,\log x,~\dotsc,~\Pow{x}{a}\Pow{(\log x)}{m-1}$ will appear. From equality~\Eref{V}{II}{9}, we conclude that if the poles of~$\varphi(z)$ all have negative real part, every branch of the function~$F(x)$ tends to \emph{zero} as~$x$ recedes to infinity in any direction.

In particular, let $\varphi(z) = \Pow{z}{-k}$, where $k$~is a positive integer, and consider the function
\[
F(x) = \sum^{\infty}_{\nu=1} \varphi(\nu)\, \Pow{x}{\nu}
     = \sum^{\infty}_{\nu=1} \frac{\Pow{x}{\nu}}{\Pow{\nu}{k}},
\EqnTag{V}{II}{14}
\]
which has been studied by Lambert,~Legendre, Abel, Kummer, and many others. We still have equality~\Eref{V}{II}{9} if we denote by~$\Phi(x)$ the residue of the expression
\[
\frac{1}{\Pow{z}{k}}\, \frac{2\pi i\, \Pow{x}{z}}{\Pow{e}{2\pi iz} - 1}
\]
at the origin. Now with the help of formula~\Eref{II}{II}{9} (\Pgref{p.}{33}), we easily find that this residue is equal to $\smfrac{\Pow{(2\pi i)}{k}}{k!}\,\varphi_k\left(\smfrac{\log x}{2\pi i}\right)$, so that the equality in question becomes
\[
F(x) = \Pow{(-1)}{k+1}\, \sum^{\infty}_1 \frac{1}{\Pow{\nu}{k}}\,\frac{1}{\Pow{x}{\nu}}
  - \frac{\Pow{(2\pi i)}{k}}{k!}\, \varphi_k\left(\frac{\log x}{2\pi i}\right)
    \qquad (\Abs{x} > 1),
\]
\Pg{129} a result due to Mr.~Jonquière\footnotemark\footnotetext{\textit{Bihang till Svenska Vetenskapsakademiens Handlingar}, vol.~XV, 1888.}. On the other hand, equality~\Eref{V}{II}{11} reads
\[
\overline{F}_1(x) = \overline{F}(x) + 2\pi i\, \frac{\Pow{(\log x)}{k-1}}{(k-1)!}.
\]

These relations allow us to study~$F(x)$ throughout the plane; for~$k = 1$, we recover the familiar properties of~$\log(1-x)$.

The results of \no\Sref{59} still apply in a good many cases where $\varphi(z)$~is a meromorphic function, but on this question we must confine ourselves to referring the reader to the memoirs of Mr.~Mellin, who has given many examples.

\Sect{V-3}{III.}{A new method of analytic continuation.}{III. A new method of analytic continuation}

\Paragraph{62.} We reach other general results of interest by using formula~\Eref{III}{I}{IV} on \Pgref{page}{61}\footnotemark\footnotetext{For this section, \textit{see} pages 24--36 of our memoir cited in~\no\Sref{35}.}.

To make them easier to state, we will begin with the following hypotheses:

\smallskip

\primo~\textit{The function~$\phi(z)$ is holomorphic at every point $z\equiv \tau + it$ in the half-plane~$\tau\geqq 0$};

\secundo~\textit{However small the positive number~$\eps$ may be, we have
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho}
    \qquad\textit{for}\qquad -\smfrac{\pi}{2}\leqq\psi\leqq \smfrac{\pi}{2},
\]
as soon as~$\rho$ exceeds a certain finite bound}.

\smallskip

Setting $f(z) = \phi(z)\,\Pow{x}{z}$, we conclude at once from the second hypothesis that, when~$x$ is real and positive, condition~\Eref{III}{I}{A} (\Pgref{p.}{57}) is satisfied uniformly for $0\leqq\tau\leqq n$, however large~$n$ may be, and a calculation identical to that on \Pgref{page}{125} shows that condition~\Eref{III}{I}{B} is satisfied if we assume $0<x<1$. For these values of~$x$ we can therefore apply formula~\Eref{III}{I}{IV} with $m = 0$, which gives
\[
F(x) = \smfrac{1}{2}\varphi(0) + H(x) + I(x),
\EqnTag{V}{III}{1}
\]
\Pg{130} where
\begin{align*}
  H(x) &= i \int^{\infty}_0
            \frac{\varphi(it)\, \Pow{x}{it} - \varphi(-it)\, \Pow{x}{-it}}{\Pow{e}{2\pi t} - 1}\, dt,
\EqnTag{V}{III}{2} \\[1ex]
  I(x) &=   \int^{\infty}_0 \varphi(\tau)\, \Pow{x}{\tau}\, d\tau.
\EqnTag{V}{III}{3}
\end{align*}

The study of the given function~$F(x)$ thus comes down to that of the functions $H(x)$ and~$I(x)$.

Writing $x=r\,\Pow{e}{i\theta}$, we have
\[
\Abs{\Pow{x}{it}}  = \Pow{e}{-\theta t}, \qquad
\Abs{\Pow{x}{-it}} = \Pow{e}{ \theta t};
\]
by virtue of hypothesis~\secundo, the absolute value of the expression under the integral sign in~\Eref{V}{III}{2} therefore grows more slowly than~$\Pow{e}{-(2\pi - \Abs{\theta} - \eps)t}$, however small~$\eps$ may be, and by arguing as on \Pgref{page}{112}, we deduce this first result:

\Theorem{V.III.1}{The expression~$H(x)$ defines an analytic function of the variable~$x \equiv r\,\Pow{e}{i\theta}$ that is holomorphic at every point of the domain
\[
-2\pi < \theta < 2\pi,\qquad r > 0.
\]
}

\par\addvspace{6pt plus 2pt}

As for the expression~$I(x)$, for now we will only note that it defines a holomorphic function inside the circle~$\Abs{x} = 1$, except at the origin. This follows at once from the inequality
\[
\Abs{\varphi(\tau)\, \Pow{x}{\tau}}
  < \Powfr{e}{-\tau\left(\log\fnfrac{1}{r} - \eps\right)},
\]
which, by virtue of hypothesis~\secundo, holds from some finite value of~$\tau$ onward, however small we take the positive number~$\eps$.

The function~$F(x)$ is holomorphic for~$\Abs{x}<1$, since by hypothesis~\secundo{} the radius of convergence of the given series is at least \emph{one}. We can therefore conclude from equality~\Eref{V}{III}{1} that~$H(x)$ is also holomorphic for~$\Abs{x}<1$, except at the origin, which is a \emph{critical point} for each of the functions $H(x)$ and~$I(x)$, that is, a singular point around which different branches of the function are permuted.

Now denote by~$\overline{H}(x)$ the branch of the function~$H(x)$ defined by integral~\Eref{V}{III}{2} in the domain $-\pi<\theta<\pi$, and likewise by~$\overline{I}(x)$ the branch of~$I(x)$ defined by integral~\Eref{V}{III}{3} \Pg{131} in the domain $-\pi<\theta<\pi$, $r<1$. Let~$\overline{H}_1(x)$, $\overline{I}_1(x)$, on the other hand, be the new branches of these same functions that we get by continuing~$\overline{H}(x)$, $\overline{I}(x)$ along a closed curve that goes around the origin in the positive sense and remains inside the circle~$\Abs{x} = 1$. Since the sum $H(x) + I(x)$ is single-valued in that same circle, by equality~\Eref{V}{III}{1}, we have
\[
\overline{H}_1(x) + \overline{I}_1(x) = \overline{H}(x) + \overline{I}(x),
\]
or
\[
\overline{H}_1(x) = \overline{H}(x) + \overline{I}(x) - \overline{I}_1(x),
\]
and it follows that in the domain where~$\overline{H}(x)$ was defined, the branch~$\overline{H}_1(x)$ can have no singularities other than those of the function~$I(x)$. This conclusion extends in turn to all the branches of~$H(x)$, and, after a moment's thought, we arrive at the following result, which strikes us as interesting:

\smallskip

\textit{Under the conditions stated on \Pgref{page}{129}, every branch of the function~$F(x)$ can be written in the form $\smfrac{1}{2}\varphi(0)+\overline{H}(x)$ plus or minus certain branches of the function~$I(x)$}.

\textit{The study of the function~$F(x)$ thus comes down essentially to that of the function~$I(x)$, and in particular the singularities of~$F(x)$ are all among those of the different branches of~$I(x)$}.

\smallskip

This proposition still holds if we replace condition~\secundo{} by the following, more general one:

\smallskip

\textit{However small~$\eps$ may be, we have
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta + \eps)\rho}
  \qquad\textit{for}\qquad -\smfrac{\pi}{2} \leqq \psi \leqq \smfrac{\pi}{2},
\]
as soon as~$\rho$ exceeds a certain bound, where~$\vartheta$ is a positive number less than~$\pi$}.

\smallskip

In this case integral~\Eref{V}{III}{2} defines a holomorphic function in the domain $\Abs{\theta} < 2\pi - \vartheta$, $r>0$.

Let us also note that the second part of the proposition above still holds when the given conditions are satisfied not for~$\varphi(z)$ but for~$\varphi(n_0+z)$, where $n_0$~is any positive integer, provided, however, that~$\varphi(z)$ is \Pg{132} also holomorphic on the segment $0\leqq \tau \leqq n_0$ of the real axis. We can verify this immediately by applying the preceding results to the series
\[
\sum^{\infty}_0 \varphi(n_0+\nu)\, \Pow{x}{\nu}.
\]

\Paragraph{63.} The preceding proposition lets us study the function $F(x)$ completely whenever we know how to evaluate the integral~$I(x)$ in closed form. We will give examples further on; but first we will describe a fairly general case in which we can pursue the study of the function~$I(x)$, and hence that of the function~$F(x)$, for all values of the variable~$x$. Let us make the following hypotheses:

\smallskip

\primo~\textit{The function~$\phi(z)$ is holomorphic in the half-plane~$\tau\geqq 0$}.

\secundo~\textit{Given an angle~$\psi_0$ as large as one pleases, we can find a positive number~$R$ such that, on setting $z=\rho\,\Pow{e}{i\psi}$, the function~$\varphi(z)$ is holomorphic for $-\psi_0\leqq \psi\leqq \psi_0$, $\rho\geqq R$ {\upshape(}except possibly at infinity{\upshape)}.}

\tertio~\textit{However large~$\psi_0$ and however small~$\eps$ may be, as soon as $\rho$ exceeds a certain bound}, we have
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{\eps\rho} \qquad\textit{for}\qquad
    -\psi_0\leqq \psi\leqq \psi_0.
\]

These conditions concern \textit{the principal branch} of~$\varphi(z)$, that is, the one that supplies the coefficients of the given series.

We will show that, \textit{under the conditions stated above, the function~$I(x)$ can have no singular points at a finite distance other than the origin and the point} ($r = 1$, $\theta = 0$).

\smallskip

Let~$I(x,\psi)$ denote the integral $\dint\varphi(z)\, \Pow{x}{z}\, dz$ taken from $0$ to~$\infty$ along the ray that makes an angle~$\psi$ with the positive real axis, where~$\psi$ is assumed to lie between $-\smash{\smfrac{\pi}{2}}$ and~$\smash{\smfrac{\pi}{2}}$. Setting $x = r\,\Pow{e}{i\theta}$, $z = \rho\,\Pow{e}{i\psi}$, we have
\[
\Abs{\Pow{x}{z}} = \Pow{e}{\rho(\log r \cos\psi - \theta\sin\psi)},
\]
and since~$\Abs{\varphi(z)}$ grows more slowly than~$\Pow{e}{\eps\rho}$ on the ray in question, by virtue of hypothesis~\tertio, we conclude, by arguing as on \Pgref{page}{112}, that~$I(x, \psi)$ represents an analytic function holomorphic in the domain $T(\psi)$ defined by the inequalities
\[
\log r\cos\psi - \theta\sin\psi<0, \qquad r>0.
\EqnTag{V}{III}{4}
\]

\Pg{133} I say that this function gives the continuation of the function~$I(x)$, which integral~\Eref{V}{III}{3} defines inside the circle~$\Abs{x} = 1$. To see this, we need only repeat the argument on \Pgref{page}{93} and observe that on the arc~$AB$, for real positive~$x$, we have
\[
\Abs{\Pow{x}{z}\, \varphi(z)} < \Pow{e}{-R(\cos\psi\log\fnfrac{1}{x} - \eps)},
\]
from which it follows that if we assume $0 < x < 1$, the integral over that arc vanishes as~$R$ increases indefinitely.

The domain~$T(\psi)$ comprises the points inside the spiral
\[
r = \Pow{e}{\theta\tang\psi}.
\EqnTag{V}{III}{5}
\]
For $\psi=0$, this spiral coincides with the circle $r = 1$. As~$\Abs{\psi}$ increases, the domain~$T(\psi)$ widens, and for $\psi = \smfrac{\pi}{2}$ it includes every point with argument~$\theta > 0$, and for~$\psi=-\smfrac{\pi}{2}$ the points for which~$\theta<0$, which gives the following result:

\Theorem{V.III.2}{The function~$I(x)$ remains holomorphic however we vary the point~$x$, provided it meets neither the origin nor any point on the segment $\Segment{1}{\infty}\Sic{10}$\ of the ray of argument~$\theta=0$.}

\par\addvspace{6pt plus 2pt}

When $\Abs{\psi}$~increases beyond~$\smfrac{\pi}{2}$, we must change the path of integration in the expression~$I(x,\psi)$ so as to avoid the singular points of the function~$\varphi(z)$. To be definite, let us take as this path the contour~$\Gamma$ made up of the following: \primo~the segment $\Segment{0}{R}$ of the real axis; \secundo~the arc of the circle~$\Abs{z} = R$ between the points $z = R$ and~$z = R\,\Pow{e}{i\psi}$; \tertio~the part of the ray of argument~$\psi$ extending from the point~$z = R\,\Pow{e}{i\psi}$ to infinity. We assume $R$~is chosen so that $\varphi(z)$~is holomorphic inside and on the contour of the region lying between the positive real axis and the ray of argument~$\psi$ and outside the circle~$\Abs{z} = R$.

Under these conditions, the expression
\[
I(x,\psi) \equiv \int_{\Gamma} \varphi(z)\, \Pow{x}{z}\, dz
\]
represents, for every given value of~$\psi$, an analytic function of~$x$ that is holomorphic in the domain~$T(\psi)$ defined by~\Eref{V}{III}{4}, \Pg{134} and this function always gives the continuation of the function~$I(x)$. Indeed, if the values $\psi'$ and~$\psi''$ are sufficiently close, the domains $T(\psi')$ and~$T(\psi'')$ have a portion in common, and at every point~$x$ inside that portion the expressions $I(x, \psi')$ and~$I(x, \psi'')$ take equal values, as we can prove by arguing as on \Pgref{page}{93}. Thus, by inserting between $0$ and~$\psi$ a sequence of sufficiently close values and comparing the corresponding expressions~$I(x, \psi)$ two at a time, we reach the stated result.

As for the domain~$T(\psi)$, its shape changes continually as~$\psi$ varies. Thus, when $\smfrac{\pi}{2}<\psi <\smfrac{3\pi}{2}$, so that~$\cos\psi<0$, this domain comprises the portion of the plane \textit{outside} the spiral~\Eref{V}{III}{5} and, in particular, for~$\psi =\pi$, the portion outside the circle~$\Abs{x} = 1$. For $\smash[b]{\psi = \smfrac{3\pi}{2}}$, $T(\psi)$~reduces to the domain $\theta <0$; for $\smfrac{3\pi}{2}<\psi<\smfrac{5\pi}{2}$, it is again the portion of the plane inside the spiral~\Eref{V}{III}{5}, which for~$\psi= 2\pi$ coincides with the circle~$\Abs{x} = 1$; and so on. For negative values of~$\psi$, things go much the same way.

This discussion, which a figure would make clearer, leads to the following conclusion: start, for example, from a point on the segment $\Segment{0}{1}$ of the ray of argument~$\theta = 0$, and let the variable~$x$ trace at a uniform rate a curve~$S$ that passes through neither the origin nor the point~$(r = 1,\theta = 0)$ and ends at any point~$x_1$ distinct from those two points; we can arrange for the angle~$\psi$ to vary continuously so that, as the point~$x$ traces the curve~$S$, it is at every instant inside the domain~$T(\psi)$ and the expression~$I(x, \psi)$ is consequently holomorphic at that point. Since $I(x, \,\psi)$~gives the continuation of~$I(x)$, as we saw above, it follows that the function~$I(x)$ is holomorphic at every point of~$S$ and in particular at the point~$x_1$; and since that point was arbitrary apart from the two points $x = 0$ and~$(r = 1, \theta = 0)$, we have thus proved the proposition stated at the beginning of this section.

Referring now to the proposition proved on \Pgref{page}{131}, we arrive at the following interesting result:

\Theorem{V.III.3}{If the conditions stated on \Pgref{page}{132} are satisfied, the \Pg{135} function~$F(x)$ can have no singular points other than $1$,~$\infty$, and~$0$ {\upshape[}the origin being in general a singular point for every branch of~$F(x)$ other than the principal branch{\upshape]}.}

\par\addvspace{6pt plus 2pt}

For this result to apply, it is enough, moreover, that the conditions in question be satisfied for~$\varphi(n_0 +z)$, where $n_0$~is any positive integer.

\Paragraph{64.} We will briefly describe a generalization of the preceding result. Keeping the first two conditions of \no\Sref{63}, let us agree to replace the third by the following, more general one:

\Theorem{V.III.4}{However large~$\psi_0$ and however small~$\eps$ may be, from a certain value of~$\rho$ onward we have
\[
\Abs{\varphi(\rho\,\Pow{e}{i\psi})} < \Pow{e}{(\vartheta + \eps)\rho}
    \qquad\textit{for}\qquad -\psi_0\leqq \psi\leqq \psi_0,
\]
where~$\vartheta$ denotes a positive number less than~$\pi$.}

\par\addvspace{6pt plus 2pt}

We can obviously associate with each given value~$\psi$ a real number~$K(\psi)$ less than~$\vartheta$ and such that, as~$\rho$ tends to infinity, the product
\[
\Pow{e}{-[K(\psi) + \eps]\rho}\, \varphi(\rho\,\Pow{e}{i\psi})
\]
tends to zero or fails to do so according as $\eps >0$ or~$\eps <0$. Arguing as in the preceding section, we conclude that the expression~$I(x,\psi)$ represents a holomorphic function of~$x$ in the domain
\[
\log r\cos\psi - \theta\sin\psi + K(\psi) < 0,\qquad r > 0,
\EqnTag{V}{III}{6}
\]
and that this function gives the continuation of~$I(x)$. The theorem on \Pgref{page}{131} therefore allows us to state the following result, which reveals an interesting relation between the singular points of~$F(x)$ and the asymptotic properties of~$\varphi(z)$:

\Theorem{V.III.5}{If the conditions stated above are satisfied, the only singular points that~$F(x)$ can have at a finite distance, apart from the origin, are the points $x \equiv r\,\Pow{e}{i\theta}$ that remain outside the domain~\Eref{V}{III}{6} whatever~$\psi$ may be.}

\par\addvspace{6pt plus 2pt}

Since~$K(\psi)<\vartheta$, the points in question will a fortiori satisfy \Pg{136} the condition $\log r\cos\psi-\theta\sin\psi+\vartheta>0$, whatever~$\psi$ may be, which gives this further conclusion:

\Theorem{V.III.6}{Under the conditions assumed above, the singular points of the function~$F(x)$, other than the origin and the point at infinity, are all inside the closed curve
\[
r = \Pow{e}{\pm\sqrt{\Pow{\vartheta}{2} - \Pow{\theta}{2}}},
\]
the \Example{28}envelope of the spirals $\log r\cos\psi - \theta\sin\psi + \vartheta = 0$ corresponding to the different values of the angle~$\psi$.}

\par\addvspace{6pt plus 2pt}

For $\vartheta=0$, the curve in question reduces to the single point~$x = 1$, so we recover the theorem of \no\Sref{63}.

\Paragraph{65.} Let us return to the hypotheses of \no\Sref{63} and the notation of \no\Sref{62}; inside the circle~$\Abs{x} =1$ we have
\[
\overline{F}(x)
  = \smfrac{1}{2}\varphi(0) + \overline{H}(x)
    + \int_0^{\infty} \Pow{x}{\tau}\, \varphi(\tau)\, d\tau.
\]
On the other hand, let~$\overline{F}_1(x)$ denote, as on \Pgref{page}{126}, the branch of the function~$F(x)$ that we get by continuing~$\overline{F}(x)$ along a path that goes around the point~$x = 1$ in the \textit{\Example{73}negative sense}. It follows from the considerations on \Pgref{pages}{133}--\Go{en-p-134}{134} that in the same circle we have
\[
\overline{F}_1(x) = \smfrac{1}{2}\varphi(0) + \overline{H}(x)
  + \int_{\Gamma'} \Pow{x}{z}\, \varphi(z)\, dz,
\]
where the contour~$\Gamma'$ is made up of the following: \primo~the segment $\Segment{0}{R}$ of the real axis; \secundo~the circle~$C_R$ with center~$0$ and radius~$R$ (traversed in the positive sense); \tertio~the segment $\Segment{R}{\infty}$ of the real axis. As for the number~$R$, we must choose it large enough for the principal branch of~$\phi(z)$ to be holomorphic for $0 \leqq \psi\leqq2\pi$, $\rho\geqq R$, which is possible by virtue of the hypotheses of \no\Sref{63}.

The preceding equalities bring out certain general cases in which we can find an expression for the difference~$\overline{F}_1(x)-\overline{F}(x)$ that is valid throughout the plane.

\smallskip

($\alpha$).~\textit{The principal branch of~$\varphi(z)$ is single-valued at infinity}.~---~With the number~$R$ chosen as just described, $\varphi(z)$~will be \Pg{137} single-valued and holomorphic outside~$C_R$ and on that circle, from which we deduce
\[
\overline{F}_1(x) - \overline{F}(x) = \int_{C_R}\Pow{x}{z}\, \varphi(z)\, dz.
\]

Now, by Laurent's theorem, the function~$\varphi(z)$ is represented for $\Abs{z} \geqq R$ by an expansion of the form
\[
\varphi(z) = \sum^{+\infty}_{-\infty} A_\nu \Pow{z}{\nu},
\]
that remains uniformly convergent on~$C_R$, and substituting it into the preceding equality gives
\[
\overline{F}_1(x) - \overline{F}(x)
  = 2\pi i\sum^{\infty}_1 \frac{A_{-\nu}}{(\nu-1)!}\, \Pow{(\log x)}{\nu-1}.
\]

The right-hand side is an entire function of~$\log x$. We can thus study the function~$F(x)$ throughout the plane.

($\beta$).~\textit{The function~$\varphi(z)$ is single-valued throughout the plane and has only a finite number of singular points.}~---~In this case we recover a result established in \no\Sref{59}:
\[
\overline{F}_1(x) - \overline{F}(x)
  = 2\pi i\, \residuesum\bigl(\varphi(z)\bigr)\, \Pow{x}{z}.
\]

($\gamma$).~$\varphi(z) = \log R(z)$, $R(z)$~\textit{being a rational function.}~---~Let $a_1$,~$a_2$, $\dotsc$,~$a_n$ be the affixes of the \emph{zeros} and poles of the function~$R(z)$ at a finite distance, and let $\mu_1$,~$\mu_2$, $\dotsc$,~$\mu_n$ be their respective orders [$\mu_\nu$~is a positive or negative integer according as the point~$a_{\nu}$ is a \emph{zero} or a pole of~$R(z)$]. By a continuous deformation, we can reduce the contour~$\Gamma'$ defined above to a sequence of \Example{46}loops, starting at the origin and each enclosing just one point~$a$, together with the segment $\Segment{0}{+\infty}$ of the real axis. An easy calculation, which we must leave to the reader, now gives
\[
\overline{F}_1(x) - \overline{F}(x)
  = -\frac{2\pi i}{\log x}\sum^n \mu_\nu\, \Pow{x}{a_\nu},
\]
\Pg{138} an equality that brings out the character of the different branches of the given function.

\Paragraph{66.} In closing, let us apply the preceding considerations to a fairly important example. Let~$\varphi(z) = \Pow{z}{-s}$ and suppose the real part of~$s$ is \textit{negative}; $\varphi(z)$~then vanishes at the origin, and the function~$F(x)$ can be written
\[
F(x,s) \equiv \sum^{\infty}_1 \frac{\Pow{x}{\nu}}{\Pow{\nu}{s}}.
\]

The conditions of \no\Sref{63} are satisfied, except that the function~$\varphi(z)$ is not holomorphic at the origin. But since it takes a finite and definite value there, the preceding results still hold, as we see by applying formula~\Eref{III}{I}{V} on \Pgref{page}{61} with~$m = 1$ and taking into account the note on \Pgref{page}{60}.

In the present case, the integral~$I(x)$ can be evaluated in closed form:
\[
I(x) \equiv \int^{\infty}_0 \Pow{x}{\tau}\, \Pow{\tau}{-s}\, d\tau
  = \Gamma(1-s) \Pow{\Bigl(\log\smfrac{1}{x}\Bigr)}{s-1}.
\]
The expression~$H(x)$ can be written
\[
H(x) = -2\int^{\infty}_0 \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
so equality~\Eref{V}{III}{1} gives us
\[
F(x,s) = \Gamma(1-s) \Pow{\left(\log\smfrac{1}{x}\right)}{s-1}
  - 2\int^{\infty}_0 \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1}.
\]

We can easily verify the results of \no\Sref{63} in this example. In particular, the only singular points of~$I(x)$ are the origin, the point at infinity, and the point ($r=1$, $\theta =0$). It follows as well, by \Pgref{page}{131}, that $F(x,s)$~\textit{has no singular points other than $1$,~$\infty$, and~$0$.} Moreover, the origin is indeed a singular point for every branch of~$F(x,s)$ other than the principal branch.

On the other hand, we readily see that \textit{every branch of~$F(x,s)$ tends to zero as we recede from the origin to infinity}, in any fixed direction (\textit{cf.}~\no\Sref{55}).

Since the function~$H(x)$ is holomorphic at the point~$x = 1$, we can expand it in a convergent series in ascending powers \Pg{139} of~$\log x$. The coefficients of this expansion, which first appear as definite integrals, can be expressed simply in terms of the function~$\zeta(s)$ by virtue of equality~\Eref{IV}{III}{8} on \Pgref{page}{104}. We thus find\footnotemark\footnotetext{This result can also be deduced from a very remarkable general formula established by Mr.~Mellin (\textit{Acta Soc.\ Scient.\ Fenn.},\ vol.~XXIV, \no10, pp.~39--42 and~vol.~XXIX, \no4, pp.~42--44).}
\[
F(x,s) = \Gamma(1-s) \Pow{\Bigl(\log\smfrac{1}{x}\Bigr)}{s-1}
    + \sum^{\infty}_0 \zeta(s-\nu)\, \frac{\Pow{(\log x)}{\nu}}{\nu!}.
\EqnTag{V}{III}{7}
\]

What is the domain of convergence of this expansion? We could obviously deduce it from the properties of the function~$\zeta(s)$, but we prefer to use our general results. The singular points of~$H(x)$ are the origin and the point at infinity, as well as the point~$x = 1$ when we reach it after going around the origin, that is, with an argument~$\theta$ that is a positive or negative integer multiple of~$2\pi$. The minimum of the absolute value~$\Abs{\log x}$ corresponding to a singular point of~$H(x)$ or of~$\log x$ is therefore exactly~$2\pi$, and so expansion~\Eref{V}{III}{7} remains convergent as long as $\Abs{\log x} < 2\pi$, a condition satisfied in the domain bounded by the two curves $r=\Pow{e}{\sqrt{4\Pow{\pi}{2}-\Pow{\theta}{2}} }$ and~$r=\Pow{e}{-\sqrt{4\Pow{\pi}{2}-\Pow{\theta}{2}}}$.

There is an analogous expansion for the expression~$H(x)$, with the same domain of convergence, whenever the conditions of \no\Sref{62} are satisfied.

Up to now we have assumed that the real part of~$s$ is negative, but it is easy to remove this restriction. Indeed, using a well-known device due to Riemann, we arrive at this new expression for~$H(x)$:
\[
H(x) = \frac{2}{1 - \Pow{e}{-2\pi is}}
  \int_C \Pow{t}{-s}\, \sin\left(t\log x - \smfrac{\pi s}{2}\right)\,
    \frac{dt}{\Pow{e}{2\pi t} - 1},
\]
where the contour~$C$ consists, for example, of the following parts: \primo~the segment $\Segment{\infty}{k}$ of the real axis $(0 < k < 1)$; \secundo~the circle~$\Abs{t} = k$, traversed in the positive sense; \tertio~the segment $\Segment{k}{\infty}$ of the real axis. This expression is valid for all values of~$s$ except integer values, and we conclude that, under the \Pg{140} same conditions, the function~$H(x)$ is holomorphic in the domain $-2\pi<\theta<2\pi$, $r>0$. Thus, in all cases, $1$,~$\infty$, and~$0$ will be the only singular points of~$F(x, s)$. On the other hand, the expression above can obviously be expanded in a convergent series in ascending powers of~$\log x$, and since the coefficients of this series are analytic functions of~$s$ and must coincide with the corresponding coefficients of expansion~\Eref{V}{III}{7} when the real part of $s$~is negative, it follows that this last expansion remains valid for all values of~$s$ except positive integers.

Let us now put $s = k + \eps$ in formula~\Eref{V}{III}{7}, where $k$~is a positive integer greater than one. From the familiar properties of~$\Gamma(x)$ we easily deduce
\[
\Gamma(1-s) \equiv \Gamma(1-k-\eps)
  = -\smfrac{R}{\eps} + A_0 + A_1\eps + \dotsb,
\]
with
\[
R  = \frac{\Pow{(-1)}{k-1}}{(k-1)!},\qquad
A_0= \frac{\Pow{(-1)}{k-1}}{(k-1)!}
       \left(1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{k-1} - C\right),
\]
where $C$~is Euler's constant; on the other hand, by \Pgref{page}{104}, we have
\[
\zeta\bigl[s-(k-1)\bigr] \equiv \zeta(1+\eps)
  = \smfrac{1}{\eps} + C + \dotsb.
\]

By letting~$\eps$ tend to zero, we thus find for the function~\Eref{V}{II}{14} (\Pgref{p.}{128}) the following new expansion\footnotemark\footnotetext{This expansion can also be deduced from Kummer's results (\textit{Journal de Crelle}, vol.~21; \emph{see} in particular p.~340).}:
\begin{align*}
  \sum^{\infty}_{\nu=1} \frac{\Pow{x}{\nu}}{\Pow{\nu}{k}}
  &= \frac{\Pow{(\log x)}{k-1}}{(k-1)!}\,
      \left(1 + \smfrac{1}{2} + \dotsb + \smfrac{1}{k-1}
            - \log\log\smfrac{1}{x}\right)  \\
  &\quad + \sideset{}{'}\sum^{\infty}_{\nu=0}
      \zeta(k-\nu)\, \frac{\Pow{(\log x)}{\nu}}{\nu!},
\end{align*}
where the prime on the last sum means that the value $\nu = k - 1$ is excluded. The coefficients of this expansion, which converges for $\Abs{\log x} < 2\pi$, can also be simplified using relations~\Eref{II}{II}{6} (\Pgref{p.}{33}) and~\Eref{IV}{III}{9} (\Pgref{p.}{105}).

\Pg{141} Other interesting functions are related to the function~$F(x,s)$, for example
\[
\sum^{\infty}_1 \sin(\log\nu)\, \Pow{x}{\nu}\quad\text{and}\quad
\sum^{\infty}_1 (\log\nu)\Pow{x}{\nu},
\]
the first of which Mr.~Hadamard considered in his thesis. Our method would likewise allow us to study in full the more general function
\[
\sum^{\infty}_0 \frac{\Pow{x}{\nu}}{\Pow{(w + \nu)}{s}}.
\]

But we must leave it to the reader to develop these applications and many others that follow easily from our general considerations.

{\centering\medskip\small THE END.\par}
\clearpage

\setcounter{footnote}{0}\PaperStart{7}{Table of contents}
\HEAD{\Pg{143}Table of contents.}
\TocLine{1.4em}{}{\Go{\Here-1}{Preface}}{\Go{\Here-p-V}{V}}
\TocLine{1.4em}{}{\Go{\Here-p-VII}{Index}}{\Go{\Here-p-VII}{VII}}
\TocH{2}{Chapter~I.}{Fundamental principles and theorems}{1}{1}
\TocH{3}{Chapter~II.}{Various applications of the calculus of residues}{20}{20}
\TocE{II-1}{I.}{Symmetric functions of the roots of an equation.\ --- Expansion of implicit functions}{20}
\TocE{II-2}{II.}{Some applications to meromorphic functions}{30}
\TocE{II-3}{III.}{Evaluation of some definite integrals}{43}
\TocH{4}{Chapter~III.}{Summation formulas derived from the calculus of residues}{52}{52}
\TocE{III-1}{I.}{Cauchy's investigations.\ --- Various transformations of the general formulas}{52}
\TocNote{III-n}{Historical notes}{68}
\TocE{III-2}{II.}{Some applications of the preceding formulas}{69}
\TocE{III-3}{III.}{Euler's summation formula and other analogous formulas}{75}
\TocH{5}{Chapter~IV.}{The functions $\Gamma(x)$, $\zeta(s)$, $\zeta(s,w)$}{87}{87}
\TocE{IV-1}{I.}{Various expressions for~$\log\Gamma(x)$ and its derivatives in the form of definite integrals}{87}
\TocE{IV-2}{II.}{Asymptotic expansions of~$\log\Gamma(x)$}{96}
\TocE{IV-3}{III.}{The functions $\zeta(s)$ and~$\zeta(s, w)$}{102}
\TocH{6}{Chapter~V.}{Applications to the analytic continuation and asymptotic study of functions defined by Taylor's expansion}{108}{108}
\TocE{V-1}{I.}{Two general theorems}{108}
\TocE{V-2}{II.}{Various applications}{119}
\TocE{V-3}{III.}{A new method of analytic continuation}{129}
\par\medskip{\centering\small End of the table of contents.\par}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{French–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{French--English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. Below the terms stand the works in English that use the word; the \Go{sources}{list of these works} follows the notation guide.\par
\medskip
\TermHeading
\TermRow{1}{affixe}{affix}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-4}{Goursat II}; the complex number that belongs to a point of the plane}
\TermRow{2}{argument}{argument}{\Go{ref-2}{Forsyth}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{3}{bande}{strip}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}; a part of the plane between two parallel lines}
\TermRow{4}{bord (d'une coupure)}{edge (of a cut)}{\Go{ref-8}{Harkness--Morley 1898}, \Go{ref-2}{Forsyth}}
\TermRow{5}{branche}{branch}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}}
\TermRow{6}{branche principale}{principal branch}{\Go{ref-2}{Forsyth}; the branch that belongs to the given series}
\TermRow{7}{calcul des résidus}{calculus of residues}{Cauchy's name for the method; the English books cited here say \emph{theory of residues}}
\TermRow{8}{cercle de convergence}{circle of convergence}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{9}{chemin d'intégration}{path of integration}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-4}{Goursat II}}
\TermRow{10}{circonférence; cercle}{circle}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}; the French has two words, for the curve and for its interior}
\TermRow{11}{condition d'intégrabilité}{condition of integrability}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{12}{constante d'Euler}{Euler's constant}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-4}{Goursat II}}
\TermRow{13}{contour}{contour}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-3}{Goursat I}}
\TermRow{14}{coupure}{cut}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-4}{Goursat II}}
\TermRow{15}{courbe fermée}{closed curve}{\Go{ref-4}{Goursat II}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{16}{couronne}{annulus}{\Go{ref-1}{Baker}, \Go{ref-5}{Whittaker--Watson}; the region between two concentric circles}
\TermRow{17}{croître indéfiniment}{to increase indefinitely}{\Go{ref-3}{Goursat I}}
\TermRow{18}{demi-cercle}{semicircle}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{19}{demi-plan}{half-plane}{\Go{ref-2}{Forsyth}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{20}{dérivée logarithmique}{logarithmic derivative}{\Go{ref-1}{Baker}, \Go{ref-4}{Goursat II}}
\TermRow{21}{développement}{expansion}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-3}{Goursat I}}
\TermRow{22}{développement asymptotique}{asymptotic expansion}{\Go{ref-5}{Whittaker--Watson}}
\TermRow{23}{développement de Taylor}{Taylor's expansion, series}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}; the source gives \emph{Taylor's series}}
\TermRow{24}{différentielle totale}{total differential}{\Go{ref-4}{Goursat II}, \Go{ref-3}{Goursat I}}
\TermRow{25}{domaine d'holomorphie}{domain of holomorphy}{in common use}
\TermRow{26}{domaine; région; aire}{domain; region}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}; \emph{aire} is \emph{region} where a part of the plane is meant}
\TermRow{27}{égalité; équation; formule}{equality; equation; formula}{the author's choice of word is kept}
\TermRow{28}{enveloppe}{envelope}{\Go{ref-3}{Goursat I}}
\TermRow{29}{équation fonctionnelle}{functional equation}{\Go{ref-6}{Hancock}, \Go{ref-8}{Harkness--Morley 1898}}
\TermRow{30}{étoile}{star}{Mittag-Leffler's name for the region of continuation along rays}
\TermRow{31}{facteurs primaires}{primary factors}{\Go{ref-2}{Forsyth}, \Go{ref-8}{Harkness--Morley 1898}}
\TermRow{32}{fonction analytique}{analytic function}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-4}{Goursat II}}
\TermRow{33}{fonction entière}{entire function}{holomorphic in the whole finite plane; older English books say \emph{integral function}}
\TermRow{34}{fonction $\Gamma(x)$; fonction gamma}{gamma function}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-8}{Harkness--Morley 1898}}
\TermRow{35}{fonction holomorphe}{holomorphic function}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}}
\TermRow{36}{fonction implicite}{implicit function}{\Go{ref-3}{Goursat I}, \Go{ref-4}{Goursat II}}
\TermRow{37}{fonction intégrale}{primitive function}{\Go{ref-4}{Goursat II}, \Go{ref-3}{Goursat I}; a function whose derivative or total differential is given, not an \emph{integral function}}
\TermRow{38}{fonction méromorphe}{meromorphic function}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}}
\TermRow{39}{fonction rationnelle}{rational function}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{40}{fonction uniforme}{single-valued function}{\Go{ref-1}{Baker}, \Go{ref-4}{Goursat II}; \emph{uniforme} said of a function; said of convergence it is \emph{uniform}}
\TermRow{41}{fonction $\zeta(s)$; fonction de Riemann}{zeta function; Riemann's function}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-6}{Hancock}}
\TermRow{42}{formule sommatoire}{summation formula}{in common use}
\TermRow{43}{intégrale définie}{definite integral}{\Go{ref-3}{Goursat I}, \Go{ref-4}{Goursat II}}
\TermRow{44}{intégrale finie}{finite integral}{the inverse of the difference $\Phi(x+1) - \Phi(x)$, p.~62}
\TermRow{45}{intégration par parties}{integration by parts}{\Go{ref-3}{Goursat I}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{46}{lacet}{loop}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}; a path from a point around a singular point and back}
\TermRow{47}{ligne brisée}{broken line}{\Go{ref-3}{Goursat I}, \Go{ref-2}{Forsyth}}
\TermRow{48}{limite (que l'on ne dépasse pas)}{bound}{\emph{limit} where a quantity tends to it}
\TermRow{49}{limite supérieure}{upper bound; upper limit}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}; \emph{upper limit} is that of an integral}
\TermRow{50}{membre (premier, second)}{side (left-hand, right-hand)}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{51}{module}{absolute value}{\Go{ref-4}{Goursat II}, \Go{ref-7}{Harkness--Morley 1893}; \emph{of modulus less than} is rendered by \emph{less in absolute value than}}
\TermRow{52}{nombres de Bernoulli}{Bernoulli numbers}{\Go{ref-6}{Hancock}}
\TermRow{53}{nombres d'Euler}{Euler numbers}{in common use}
\TermRow{54}{partie entière (d'un développement)}{integral part}{the terms with powers $\geqq 0$}
\TermRow{55}{partie fractionnaire (d'un développement)}{fractional part}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}; the terms with negative powers; today \emph{principal part}}
\TermRow{56}{partie réelle; partie imaginaire}{real part; imaginary part}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-2}{Forsyth}}
\TermRow{57}{point à l'infini}{point at infinity}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{58}{point critique}{critical point}{\Go{ref-4}{Goursat II}, \Go{ref-7}{Harkness--Morley 1893}; a singular point around which the branches are permuted}
\TermRow{59}{point singulier}{singular point}{\Go{ref-4}{Goursat II}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{60}{point singulier essentiel}{essential singular point}{\Go{ref-8}{Harkness--Morley 1898}, \Go{ref-6}{Hancock}}
\TermRow{61}{pôle simple}{simple pole}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-4}{Goursat II}}
\TermRow{62}{pôle, zéro d'ordre $n$}{pole, zero of order $n$}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{63}{polynomes de Bernoulli}{Bernoulli polynomials}{the name stands for $P_\nu(x)$, p.~35; today it belongs to the $\varphi_\nu(x)$ of p.~33}
\TermRow{64}{prolongement analytique}{analytic continuation}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-1}{Baker}}
\TermRow{65}{puissances ascendantes, descendantes}{ascending, descending powers}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{66}{rayon d'argument $\psi$}{ray of argument $\psi$}{\Go{ref-4}{Goursat II}, \Go{ref-8}{Harkness--Morley 1898}; \emph{rayon} is a \emph{ray} when it goes to infinity, a \emph{radius} in a circle}
\TermRow{67}{rayon de convergence}{radius of convergence}{\Go{ref-8}{Harkness--Morley 1898}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{68}{résidu}{residue}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-4}{Goursat II}}
\TermRow{69}{résidu intégral}{integral residue}{\Go{ref-2}{Forsyth}; the limit of the sum of the residues inside growing circles, p.~30; a term of Cauchy's. Forsyth says it of the sum of the residues of a doubly periodic function}
\TermRow{70}{reste}{remainder}{\Go{ref-3}{Goursat I}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{71}{s'éloigner indéfiniment}{to recede, to tend to infinity}{in common use}
\TermRow{72}{sens direct}{positive sense}{\Go{ref-4}{Goursat II}, \Go{ref-3}{Goursat I}; counterclockwise}
\TermRow{73}{sens rétrograde}{negative sense}{\Go{ref-8}{Harkness--Morley 1898}, \Go{ref-3}{Goursat I}; clockwise}
\TermRow{74}{série de Stirling}{Stirling's series}{\Go{ref-5}{Whittaker--Watson}}
\TermRow{75}{série divergente}{divergent series}{\Go{ref-3}{Goursat I}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{76}{s'évanouir; s'annuler}{to vanish}{\Go{ref-4}{Goursat II}, \Go{ref-2}{Forsyth}}
\TermRow{77}{simplement connexe; à connexion simple}{simply connected}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-2}{Forsyth}}
\TermRow{78}{sous le signe intégral}{under the integral sign}{\Go{ref-3}{Goursat I}, \Go{ref-4}{Goursat II}}
\TermRow{79}{suite}{sequence}{\Go{ref-4}{Goursat II}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{80}{tendre uniformément vers}{to tend uniformly to}{\Go{ref-2}{Forsyth}, \Go{ref-5}{Whittaker--Watson}}
\TermRow{81}{transformation bi-uniforme}{one-to-one transformation}{\Go{ref-7}{Harkness--Morley 1893}, \Go{ref-3}{Goursat I}}
\TermRow{82}{uniformément convergent}{uniformly convergent}{\Go{ref-5}{Whittaker--Watson}, \Go{ref-7}{Harkness--Morley 1893}}
\TermRow{83}{voisinage}{neighborhood}{\Go{ref-4}{Goursat II}, \Go{ref-6}{Hancock}}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both texts keep the notation of the book. The entries below explain the signs that recur, and those that are now written or read in another way. The links on the right open the printed page on which the sign is introduced or first used.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right, in the print on the left. References in the text keep the page numbers of the print and lead to them. The theorems have no heading and no number; as in the print they stand in italics. Capital Latin letters in formulas are upright in the print and italic here. The names of four functions are spelled in the French text as in the print and in the English text in the usual English way: \emph{séc}~\(z\), \emph{coséc}~\(z\), \emph{tang}~\(z\) and \emph{arc~tang}~\(x\) are \(\sec z\), \(\operatorname{cosec} z\), \(\tan z\) and \(\operatorname{arc}\tan x\). A small circle marks a \Go{misprints}{misprint}. In the English it appears only where the misprint is in a formula.\par
\Subhead{Numbers, references and general signs}
\Sym{14}{\textup{n\textsuperscript{o}~5}}{In the English text No.~5: the article with this number. The book is divided into 66 articles, numbered without a break through all chapters. The number stands in heavy type at the head of the article.}
\Sym{52}{\((1),\ (2),\ \dots\)}{The number of a formula. The count begins again in each section, and in Chapter~I, which has no sections, it runs through the chapter. A number alone means the formula of the same section; for another section the page is usually added. The links lead to the formula that is meant.}
\Sym{57}{\((\mathrm A),\ (\mathrm B);\ (\mathrm I),\ (\mathrm{II}),\ \dots\)}{In Chapter~III letters name the conditions on the function \(f(z)\), and Roman numbers the summation formulas that later sections apply.}
\Sym{57}{\(1^{\mathrm o},\ 2^{\mathrm o},\ 3^{\mathrm o}\)}{First, second, third: the items of a list. \emph{Condition}~\(2^{\mathrm o}\) is the second item of the list named.}
\Sym{1}{\(\equiv\)}{Equal by definition, or identically equal. It has nothing to do with congruences.}
\Sym{9}{\(\leqq\)}{Less than or equal to, now written \(\leq\).}
\Sym{2}{\(|x|\)}{The absolute value, in the French \emph{module}.}
\Sym{1}{the point \(x, y\)}{A point of the plane is given by its coordinates without brackets.}
\Sym{1}{\((h),\ (\Delta z)\)}{On pp.~1 and 2, a quantity that tends to zero with \(h\) or with \(\Delta z\). The brackets with a letter are the sign for the whole quantity.}
\Sym{49}{\(\varepsilon(t),\ \varepsilon(x),\ \dots\)}{From p.~49 on, any function that tends to zero when the variable in the brackets tends to infinity. The same sign can stand for different functions in one calculation. The letter \(\varepsilon\) alone is a small positive number.}
\Sym{20}{\(\mathfrak P(t)\)}{German P: a power series in \(t\) that converges near \(t = 0\). It is not the same series each time.}
\Sym{109}{\(1\,\rule[.5ex]{18pt}{.5pt}\,{+}\infty\)}{The segment or ray of the real axis between the two numbers named.}
\Subhead{Sums, limits, derivatives and integrals}
\Sym{6}{\(\displaystyle\sum_0^n\)}{Where the letter of summation is not written under the sign, it is the Greek letter of the general term, as a rule~\(\nu\).}
\Sym{96}{\(\displaystyle\sum\nolimits'\)}{The accent says that one term is left out, here the term \(\nu = 0\). On p.~140 it is the term \(\nu = k - 1\).}
\Sym{31}{\(\displaystyle\lim_{\nu = \infty}\)}{The limit as \(\nu\) tends to infinity, now written \(\nu \to \infty\). In the same way \(s = 1\) under the sign means that \(s\) tends to~1.}
\Sym{25}{\(D_t^{(\nu)}\Phi,\ f'_x\)}{The derivative of order~\(\nu\) with respect to~\(t\), and the partial derivative with respect to~\(x\).}
\Sym{5}{\(\displaystyle\int_{z_0(S)}^{z}\)}{The integral from \(z_0\) to \(z\) along the path~\(S\). A single letter below the sign, as in \(\int_C\), names the contour. It is described in the positive sense, counterclockwise, where nothing else is said.}
\Sym{62}{\(\sum f(x)\)}{Here not a sum, but the older sign for the \emph{finite integral} of \(f(x)\), a function \(\Phi(x)\) with \(\Phi(x+1) - \Phi(x) = f(x)\).}
\Sym{33}{\(C_\nu^{(2)},\ C_\nu^{(4)},\ \dots\)}{Binomial coefficients: \(C_\nu^{(2)}\) is \(\binom{\nu}{2}\).}
\Subhead{Residues}
\Sym{11}{\(A_\nu,\ B_\nu\)}{The coefficients of the positive and the negative powers in Laurent's expansion. \(B_1\) is the residue.}
\Sym{14}{\(-B_1\)}{The residue at the point \(\infty\). It has the minus sign because the integral is taken in the negative sense with respect to the origin.}
\Sym{15}{\(\residuesum_{C}\bigl(f(z)\bigr)\)}{Cauchy's sign for a sum of residues. With a letter at its foot it is the sum of the residues of \(f(z)\) inside the curve or in the region named: on p.~15 the contour~\(C\), on p.~30 the circles~\(c_\nu\), on p.~45 the half-planes \(P_1\) and~\(P_2\), on p.~64 the strip~\(B\).}
\Sym{30}{\(\residuesum\bigl(f(z)\bigr)\)}{Without a letter: the integral residue, the limit of the sum of the residues inside the circles \(c_1, c_2, \dots\), whose radii increase indefinitely. From p.~38 on the sign alone also stands for the sum over the singular points that the text names.}
\Sym{38}{\(\residuesum\,\varphi(z)\bigl(f(z)\bigr)\)}{The brackets around a factor show which poles count. The residues are those of the product \(\varphi(z) f(z)\), but only at the singular points of the factor in brackets, \(f(z)\). In \(\residuesum\,\frac{\varphi(z)}{(f(z))}\) they are taken at the singular points of~\(\frac{1}{f(z)}\).}
\Subhead{Numbers and polynomials of Bernoulli and Euler}
\Sym{32}{\(B_1,\ B_2,\ \dots\)}{The Bernoulli numbers in the older count, all positive: \(B_1 = \frac16\), \(B_2 = \frac1{30}\). In the count used today \(B_{2k}\) is the \((-1)^{k-1}B_k\) of the book. On p.~36 \(B'_k\) is another number, defined there.}
\Sym{33}{\(E_0,\ E_1,\ \dots\)}{The Euler numbers, the coefficients of \(\sec z\), all positive. In the count used today \(E_{2k}\) is the \((-1)^kE_k\) of the book.}
\Sym{33}{\(\varphi_\nu(x)\)}{The coefficients of the expansion~(9). They are what is now called the Bernoulli polynomials: \(\varphi_1(x) = x - \frac12\).}
\Sym{35}{\(P_{2k}(x),\ P_{2k+1}(x)\)}{The polynomials to which the book gives the name of Bernoulli. \(P_{2k}(x)\) differs from \(\varphi_{2k}(x)\) by a constant and vanishes at \(x = 0\) and \(x = 1\); \(P_{2k+1}(x) = \varphi_{2k+1}(x)\).}
\Sym{36}{\(\chi_\nu(x)\)}{The coefficients of the expansion~(19). They are half of what are now called the Euler polynomials.}
\Sym{34}{\(\overline\varphi_\nu(x),\ \overline P_\nu(x)\)}{The periodic functions of period~1 that agree with the polynomials between 0 and~1. The functions \(\overline\chi_\nu(x)\) of p.~37 have period~2 and change sign when 1 is added to~\(x\).}
\Subhead{The summation formulas of Chapter~III}
\Sym{47}{\(z = \tau + it\)}{The real and the imaginary part of~\(z\). In the later chapters \(\tau\) and \(t\) are the variables of integration.}
\Sym{58}{\(p(\tau, t),\ q(\tau, t)\)}{Defined by \(f(\tau \pm it) = p \pm iq\). They are the real and the imaginary part of \(f(\tau + it)\) when \(f\) is real on the real axis.}
\Sym{58}{\(\Psi(\tau, t),\ X(\tau, t)\)}{The two parts of \(\frac{1}{e^{-2\pi iz} - 1} = \Psi + iX\). In the same way \(\Psi_1\) and \(X_1\) (p.~66) belong to \(\frac{1}{2i \sin \pi z}\).}
\Sym{59}{\(Q(\tau, t)\)}{Short for \(pX + q\Psi\). \(Q_1\) (p.~66) is formed with \(X_1\) and~\(\Psi_1\).}
\Sym{94}{\(\overline\Psi(\tau, t),\ \overline X(\tau, t)\)}{Functions whose derivatives with respect to~\(t\) are \(\Psi\) and~\(X\). Here the bar does not mean a periodic function or a branch.}
\Subhead{The functions of Chapter~IV}
\Sym{70}{\(C\)}{Euler's constant, now mostly~\(\gamma\). In other places \(C\) is a circle or another contour.}
\Sym{24}{\(\Gamma\)}{Without an argument, a contour of integration, here and in Chapter~V from p.~133 on. \(\Gamma(x)\) is the gamma function.}
\Sym{88}{\(J(x)\)}{The integral that remains when the elementary terms are taken from \(\log\Gamma(x)\), formula~(6) on p.~89; now called Binet's function. \(J(x, \xi)\) on p.~94 belongs in the same way to \(\log\Gamma(x + \xi)\).}
\Sym{90}{\(J_+(x),\ J_-(x)\)}{The functions that \(J(x)\) represents on the right and on the left of the imaginary axis. \(J_\psi(x)\) on p.~92 is the integral along the ray of argument~\(\psi\).}
\Sym{97}{\(J_k(x),\ T_\nu\)}{\(J_k(x)\) is the remainder of Stirling's series after \(k\) terms, and \(T_\nu\) (p.~98) is its general term.}
\Sym{96}{\(\operatorname{Ei}(z)\)}{Here the integral of \(\frac{e^{-z}}{z}\) from \(\infty\) to~\(z\). This is \(-E_1(z)\) in the notation used today, not the function now written \(\operatorname{Ei}(z)\).}
\Sym{102}{\(s = \xi + i\eta\)}{The variable of \(\zeta(s)\). On other pages \(\xi\) and \(\eta\) have other meanings.}
\Sym{105}{\(\zeta(s, w)\)}{The sum of the \((w + \nu)^{-s}\) for \(\nu = 0, 1, 2, \dots\), now called the Hurwitz zeta function. \(\zeta(s, 1) = \zeta(s)\).}
\Subhead{Taylor series in Chapter~V}
\Sym{108}{\(F(x),\ \varphi(z)\)}{\(F(x)\) is the function to be studied, \(\varphi(0) + \varphi(1)x + \dots + \varphi(\nu)x^\nu + \dotsb\), and \(\varphi(z)\) an analytic function that gives its coefficients.}
\Sym{109}{\(\theta,\ \vartheta\)}{Two different letters: \(\theta\) is the argument of~\(x\), and \(\vartheta\) is a number less than~\(\pi\) that limits the growth of~\(\varphi(z)\).}
\Sym{109}{\(\rho,\ \psi;\ r,\ \theta\)}{Absolute value and argument: \(z = \alpha + \rho e^{i\psi}\) or \(\rho e^{i\psi}\), and \(x = re^{i\theta}\).}
\Sym{110}{\(\Phi(x, z)\)}{The function under the integral, \(\frac{\varphi(z)x^z}{e^{2\pi iz} - 1}\). \(\Phi(x)\) on p.~124 is \(2\pi i\) times a sum of its residues.}
\Sym{124}{\(\overline F(x),\ \overline F_1(x),\ \overline F_2(x)\)}{\(\overline F(x)\) is the principal branch. \(\overline F_1\) and \(\overline F_2\) (p.~126) are the branches reached when the cut from 1 to \(+\infty\) is crossed downwards and upwards.}
\Sym{130}{\(H(x),\ I(x)\)}{The two integrals into which \(F(x)\) is divided, formulas (2) and~(3). \(\overline H(x)\) and \(\overline I(x)\) are their branches for \(-\pi < \theta < \pi\). \(I(\tau, \delta)\) on p.~57 and \(I(x, \psi)\) on p.~132 are other integrals.}

\clearpage\Drop{sources}{0}{Works cited in the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Works cited in the glossary}
\noindent The numbers after each work lead back to the glossary entries that name it.\par\medskip
\GRef{1}{Henry Frederick Baker, \emph{Abel's Theorem and the Allied Theory, including the Theory of the Theta Functions}. Cambridge: University Press, 1897; and \emph{An Introduction to the Theory of Multiply Periodic Functions}. Cambridge: University Press, 1907.}{\Go{g-16}{16}, \Go{g-20}{20}, \Go{g-40}{40}, \Go{g-64}{64}}
\GRef{2}{Andrew Russell Forsyth, \emph{Theory of Functions of a Complex Variable}. Cambridge: University Press, 1893.}{\Go{g-2}{2}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-19}{19}, \Go{g-31}{31}, \Go{g-35}{35}, \Go{g-38}{38}, \Go{g-46}{46}, \Go{g-47}{47}, \Go{g-55}{55}, \Go{g-56}{56}, \Go{g-69}{69}, \Go{g-76}{76}, \Go{g-77}{77}, \Go{g-80}{80}}
\GRef{3}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~I, translated by Earle Raymond Hedrick. Boston: Ginn, 1904.}{\Go{g-11}{11}, \Go{g-13}{13}, \Go{g-17}{17}, \Go{g-21}{21}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-26}{26}, \Go{g-28}{28}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-43}{43}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-50}{50}, \Go{g-70}{70}, \Go{g-72}{72}, \Go{g-73}{73}, \Go{g-75}{75}, \Go{g-78}{78}, \Go{g-81}{81}}
\GRef{4}{Édouard Goursat, \emph{A Course in Mathematical Analysis}, vol.~II, part~I, translated by Earle Raymond Hedrick and Otto Dunkel. Boston: Ginn, 1916.}{\Go{g-1}{1}, \Go{g-3}{3}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-12}{12}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-20}{20}, \Go{g-24}{24}, \Go{g-32}{32}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-39}{39}, \Go{g-40}{40}, \Go{g-43}{43}, \Go{g-49}{49}, \Go{g-51}{51}, \Go{g-57}{57}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-61}{61}, \Go{g-62}{62}, \Go{g-66}{66}, \Go{g-68}{68}, \Go{g-72}{72}, \Go{g-76}{76}, \Go{g-78}{78}, \Go{g-79}{79}, \Go{g-83}{83}}
\GRef{5}{Edmund Taylor Whittaker and George Neville Watson, \emph{A Course of Modern Analysis}, third edition. Cambridge: University Press, 1920.}{\Go{g-2}{2}, \Go{g-3}{3}, \Go{g-8}{8}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-18}{18}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-26}{26}, \Go{g-34}{34}, \Go{g-39}{39}, \Go{g-41}{41}, \Go{g-49}{49}, \Go{g-50}{50}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-61}{61}, \Go{g-62}{62}, \Go{g-64}{64}, \Go{g-65}{65}, \Go{g-67}{67}, \Go{g-68}{68}, \Go{g-70}{70}, \Go{g-74}{74}, \Go{g-79}{79}, \Go{g-80}{80}, \Go{g-82}{82}}
\GRef{6}{Harris Hancock, \emph{Lectures on the Theory of Elliptic Functions}, vol.~I. New York: Wiley, 1910.}{\Go{g-29}{29}, \Go{g-41}{41}, \Go{g-52}{52}, \Go{g-60}{60}, \Go{g-83}{83}}
\GRef{7}{James Harkness and Frank Morley, \emph{A Treatise on the Theory of Functions}. New York: Macmillan, 1893.}{\Go{g-1}{1}, \Go{g-5}{5}, \Go{g-14}{14}, \Go{g-15}{15}, \Go{g-18}{18}, \Go{g-19}{19}, \Go{g-32}{32}, \Go{g-35}{35}, \Go{g-38}{38}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-51}{51}, \Go{g-55}{55}, \Go{g-58}{58}, \Go{g-59}{59}, \Go{g-65}{65}, \Go{g-75}{75}, \Go{g-77}{77}, \Go{g-81}{81}, \Go{g-82}{82}}
\GRef{8}{James Harkness and Frank Morley, \emph{Introduction to the Theory of Analytic Functions}. New York: Macmillan, 1898.}{\Go{g-4}{4}, \Go{g-29}{29}, \Go{g-31}{31}, \Go{g-34}{34}, \Go{g-60}{60}, \Go{g-66}{66}, \Go{g-67}{67}, \Go{g-73}{73}}
\clearpage\Drop{misprints}{0}{Misprints of the print}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the print}
\noindent The French text follows the print, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the page of the print, its reading and the reading that is meant. The English translation has the corrected reading.\par\medskip
\MisHead
\Mis{1}{9}{$\Pow{f}{\nu}(a)$}{$\Pow{f}{(\nu)}(a)$}{the derivative of order $\nu$ is meant}
\Mis{2}{54}{$\sum_{0}^{\infty} \frac{1}{a + b\Pow{\nu}{2}}$}{$\sum_{1}^{\infty} \frac{1}{a + b\Pow{\nu}{2}}$}{the right-hand sides give the sum from $\nu = 1$}
\Mis{3}{66}{$Q_1\left(\nu + \smfrac{1}{2}\right)$}{$Q_1\left(\nu + \smfrac{1}{2},t\right)$}{$Q_1$ is a function of $\tau$ and $t$, formula (18)}
\Mis{4}{69}{Eulero et sulla}{Eulero e sulla}{Italian title}
\Mis{5}{69}{matematiche et fisiche}{matematiche e fisiche}{Italian title}
\Mis{6}{69}{integrali à differenze}{integrali a differenze}{Italian title}
\Mis{7}{69}{mat.\ et fis}{mat.\ e fis}{Italian title}
\Mis{8}{95}{$\varphi(\tau)$}{$\overline{\varphi}_1(\tau)$}{the periodic function of p.~35}
\Mis{9}{105}{Gramm}{Gram}{J.-P. Gram}
\Mis{10}{133}{$\rule[.5ex]{18pt}{.5pt}\;\infty$}{$\Segment{1}{\infty}$}{the first number has dropped out}
\clearpage\Drop{edition}{0}{Text, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Text, sources and credits}
\noindent This edition contains the whole of Ernst Lindelöf's \emph{Le calcul des résidus et ses applications à la théorie des fonctions}, published in Paris by Gauthier-Villars in 1905 in the \emph{Collection de monographies sur la théorie des fonctions} edited by Émile Borel, with its title page, preface, index and table of contents. The publisher's lists of books at the front and the back of the print are left out.

\Subhead{Reading the text}
\noindent The \Go{list-1}{contents} give the page of each part in both languages. The letters at the head of a page open the same part in the other language. The author's table of contents, in \Go{fr-7}{French} and \Go{en-7}{English}, leads to the chapters and sections. The numbers in the outer margin are the page numbers of the print. Each opens the corresponding page in the other language. References to formulas, articles and pages lead to the place named.\par

\Subhead{The printed text}
\noindent The French text goes back to the \LaTeX{} transcription that Joshua Hutchinson, Andrew D.~Hwang and the Online Distributed Proofreading Team made for \href{https://www.gutenberg.org/ebooks/29781}{Project Gutenberg} in 2009, from page images of the Cornell University Library. For this edition the whole of it was compared with a \href{https://archive.org/details/lecalculdesrsi00linduoft}{scan of the print}, page by page and formula by formula. 78~errors were corrected, and two changes that the volunteers had made on purpose and noted in their file were taken back. Full stops and commas at the end of displayed formulas were not compared. Ten misprints of the book are kept and \Go{misprints}{listed}; the volunteers had already corrected six of these places. The four figures and Cauchy's sign for the sum of residues are drawn anew after the print. The titles of the chapters, which the print sets in capitals, have the small letters of its table of contents. The page and line breaks follow the layout of this reader.\par\smallskip
\noindent The English text is an AI translation of the whole book. The formulas were carried over from the French by a program. The English was read whole beside the French.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-6.2 Sol at reasoning effort max translated the book in December 2026 (Batch API). On 22~December 2026 three readers, Anthropic Claude Opus 5.6 at effort high, compared the French with the scan. A fourth, the same model at the same effort, judged their findings on the scan. Two further readers, the same model at the same effort, read the whole English text beside the French. Claude Opus 5.6 at effort max corrected both texts and made the glossary's list of sources. Claude Opus 5.6 at effort high compiled the printed glossary, the notation guide and this reader. On 23~December 2026 GPT-6.2 Sol at reasoning effort max translated the prose in which the author speaks anew (the preface, the history and the remarks between the proofs, 179 paragraphs), with a description of the author's way of writing, and Claude Opus 5.6 at effort xhigh read the new paragraphs beside the French. On 24~December 2026 it translated all other paragraphs anew as well, 381 in number, and three readers, Claude Opus 5.6 at effort medium, read them beside the French. Every paragraph of the English is thus the second translation.\par\smallskip
\noindent Ernst Lindelöf died in 1946, and the book appeared in 1905. It is in the public domain in the European Union and in the United States. The transcription of Project Gutenberg is in the public domain as well. The project dedicates its rights in the translation, the corrections, the editing and the typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}